\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\newcommand{\versiondate}{December 22, 2026}
\hypersetup{
  pdftitle={Frobenius Genericity and Transcendence without Heights in Positive Characteristic},
  pdfauthor={Dakota Charles Baker},
  pdfsubject={Version 3, \versiondate},
  pdfkeywords={Carlitz module, Drinfeld modules, Frobenius difference equations, algebraic independence}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}{Theorem}
\newtheorem{introcor}{Corollary}
\newtheorem*{mainthm}{Theorem A}
\newtheorem*{thmB}{Theorem B}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fbar}{\overline{\mathbb{F}}_q}
\newcommand{\Ci}{\mathbb{C}_\infty}
\newcommand{\Cv}{\mathbb{C}_v}
\newcommand{\ki}{k_\infty}
\newcommand{\kbar}{\overline{k}}
\newcommand{\eC}{e_C}
\newcommand{\pit}{\tilde{\pi}}
\newcommand{\vth}{\vartheta}
\newcommand{\Tate}{\mathbb{T}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\cU}{\mathcal{U}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\Zbar}{\overline{\mathcal{Z}}}
\newcommand{\Ga}{\mathbb{G}_a}
\newcommand{\Aff}{\mathbb{A}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Neg}{Neg}
\DeclareMathOperator{\BC}{BC}
\DeclareMathOperator{\vect}{vec}

\title[Frobenius genericity and transcendence without heights]{Frobenius
Genericity and Transcendence without Heights in Positive Characteristic}

\author{Dakota Charles Baker}
\email{dcb@dakotacharlesbaker.com}
\date{Version 3 (\versiondate)}


\begin{document}

\begin{abstract}
Let $\Fq$ be a finite field, $k=\Fq(\theta)$, and let $\Ci$ be the
completion of an algebraic closure of $\Fq((1/\theta))$.  We isolate one
principle about Frobenius and use it in two directions.  Backward, the
purely inseparable points $\theta^{q^{-N}}$ of the Frobenius orbit of the
leg $t=\theta$ are generic, at a rate that no algebraic construction of
moderate degree can match; this lets relations among special values be
lifted to relations among functions with no height of the transcendental
point, no product formula, and no algebraicity hypothesis on the inputs.
Forward, Frobenius multiplies local contact by $q$ at each step while
global height stays bounded, so bounded additive data are either in general
position or satisfy an additive relation of bounded degree. The height-free
argument concerns backward lifting at the transcendental point. Several
proofs use heights of auxiliary algebraic data.

Backward, we prove a Frobenius incidence formula $\dim X=1+D+p_0$ for
Frobenius difference systems marked along a regular backward orbit, and
deduce Denis's Schanuel-type conjecture for the Carlitz module, in the form
stated by Pellarin: if $u_1,\dots,u_n\in\Ci$ are linearly independent over
$k$, then
$\trdeg_k k(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n))\ge n$.  In particular
$\eC(1)$ and $\eC(\eC(1))$ are algebraically independent over $k$.  We
prove the same incidence formula at every place for coherent Gauss
branches. For a rigid analytically trivial pre-$t$-motive with polynomial
Frobenius matrix $\Phi$ and $\det\Phi=c(t-\theta)^s$, $c\ne0$, an
invertible Gauss-field solution of the residual comparison equation
with an invertible residual matrix over $\Fbar(t)$ gives comparison
periods whose transcendence degree equals the motivic Galois group
dimension. For Drinfeld modules of every rank at every finite place,
we prove an incidence formula for logarithms, quasi-logarithms and
their hyperderivatives with inputs in the domain of convergence of the
Drinfeld exponential.
At every finite place $v$ we prove the $v$-adic analogue of Denis's
conjecture for inputs in the convergence disc of the $v$-adic Carlitz
exponential, with no exceptional place.  With the backward orbit and
classical inputs we prove the conjecture of Chang, Chen and Mishiba that the
kernel of their map from $\infty$-adic to $v$-adic multiple zeta values is
generated by $\zeta_A(q-1)$, at every finite place, and the Brownawell--Masser finiteness conclusion for curves in every
power of the Carlitz module.
Forward, we prove Poonen's uniform boundedness conjecture for torsion of
Drinfeld modules with an explicit polynomial bound and a polynomial contact
bound for Carlitz logarithms on curves. We also obtain a functional
Schanuel inequality for the formal Carlitz exponential.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

\subsection{Setting}
\label{subsec:setting}

Let $\Fq$ be a finite field with $q$ elements and characteristic $p$, let
$A=\Fq[\theta]$ and $k=\Fq(\theta)$, let $\ki=\Fq((1/\theta))$, and let
$\Ci$ be the completion of an algebraic closure of $\ki$, with
$\vth:=|\theta|>1$.  We write $\kbar$ for the algebraic closure of $k$ in
$\Ci$.  The Carlitz factorials are $D_0=1$ and
$D_h=(\theta^{q^h}-\theta)D_{h-1}^{\,q}$, and the Carlitz exponential is
\[
  \eC(z)=\sum_{h\ge0}\frac{z^{q^h}}{D_h}\qquad(z\in\Ci).
\]
It is entire, $\Fq$-linear, and its kernel is $A\pit$, where $\pit$ is the
Carlitz period \cite{Car35}; see \cite{Gos96,Tha04}.
The pair $(\Ci,\eC)$ is the positive-characteristic counterpart of
$(\mathbb{C},\exp)$; for the transcendence theory of the Carlitz module,
Drinfeld modules and Anderson $t$-motives see
\cite{Wad41,Yu86,Yu97,Thi95,ABP04,Pap08,CP12}.

Throughout, $t$ is a new variable.  For a power series or Laurent series
$f=\sum_i a_it^i$ with coefficients in $\Ci$ and an integer $j$ we write
$f^{(j)}=\sum_i a_i^{q^j}t^i$ (the coefficient twist; it is defined for
negative $j$ because $\Ci$ is perfect), and we apply it to matrices entry by
entry.  For $u\in\Ci$ the Anderson generating function
\[
  f_u(t)=\sum_{m\ge0}\eC\!\left(\frac{u}{\theta^{m+1}}\right)t^m
        =\sum_{h\ge0}\frac{u^{q^h}}{D_h\,(\theta^{q^h}-t)}
  \qquad(|t|<\vth)
\]
satisfies $f_u^{(1)}=(t-\theta)f_u+\eC(u)$.  It is the basic example of a
\emph{Frobenius system}: a column of functions $g$ with $g^{(1)}=\Phi g$ for
a matrix $\Phi$ that is rational in $t$ and in finitely many numerical
coefficients.  The point $t=\theta$, where $\Phi$ fails to be invertible,
is the \emph{leg}. Here the regularized function $g_u=(t-\theta)f_u$
has $g_u(\theta)=-u$, and $\eC(u)$ enters through the twist equation
(Section~\ref{subsec:leg}).

\subsection{The method in one paragraph}
\label{subsec:method-intro}

Frobenius multiplies size by a fixed power $Q$ of $q$ at each step, while
the algebraic cost of one step grows more slowly.  Read backward along the
orbit $\theta,\theta^{1/Q},\theta^{1/Q^2},\dots$ of the leg, fix a
finitely generated coefficient field $E\supseteq k$. A nonzero
polynomial over $E$ of degree less than $Q^N/d_E$ cannot vanish at
$\theta^{1/Q^N}$, with $d_E$ as in Lemma~\ref{lem:G1}. In the valued
form, the coefficients lie in the finite extension $M$ of the Gauss
field specified in Lemma~\ref{lem:G2}. Under its bounds
$E_0D_t<Q^N$ and $L_0(D_z+1)\le Q^N$, the value at
$(\theta^{1/Q^N},b^{1/Q^N})$ has absolute value between the Gauss norm
and $|\theta|^{D_t/Q^N}$ times that norm.  A relation among special values at
the leg, transported along the orbit by the equation $g^{(1)}=\Phi g$, thus
becomes an approximate relation among the \emph{functions} at the Gauss
point.  Exceptionally small values at a transcendental point are not ruled
out by a Liouville inequality; instead they are organized into an
algebraic set, the approximate locus, on which every nonzero restriction is
moderate.  Read forward, the same fact says that a local contact is
multiplied by $q^l$ on the $l$-th Frobenius row while global height stays
flat, so that bounded additive data either are in general position, with a
quantitative gain, or satisfy an additive relation of bounded degree.  In
both directions, exact invariance under Frobenius is an additive condition,
and additive conditions are linear algebra over the skew field of the
Frobenius operator.

Anderson, Brownawell and Papanikolas \cite[\S\S3.4.3--3.4.5]{ABP04} use a
block of backward-root zeros in their lifting argument.  Chang
\cite[Theorem~1.2]{Cha09} gives a backward-orbit determinant criterion for
lifting at a marking algebraic over $k$.  Theorem~A allows the coefficient
data to vary and to be transcendental over $k$, and includes local purity
and the incidence dimension term.

``Without heights'' in the title refers to the lifting step of the backward
direction: no height and no Liouville estimate is used at the
transcendental point.  The proofs of Theorems~\ref{thm:vadic},
\ref{thm:bm} and~\ref{thm:torsion} below do use heights of auxiliary
algebraic data.

\subsection{Denis's conjecture}
\label{subsec:denis}

Denis \cite[p.~76]{Den95} conjectured an analogue of Schanuel's conjecture
for the Carlitz exponential, for inputs algebraic over $\ki$ and with the
derivatives of $\eC$ in $\theta$.  Pellarin \cite[Conjecture~2.1, p.~849]{Pel17}, attributing
it to Denis, states the following form, without derivatives and for
arbitrary elements of $\Ci$.
We deduce it from Theorem~A below.

\begin{introthm}[Denis's conjecture for the Carlitz module, in Pellarin's
form]
\label{thm:DS}
For every finite field $\Fq$, every integer $n\ge0$, and all
$u_1,\dots,u_n\in\Ci$ linearly independent over $k$,
\[
  \trdeg_k k\bigl(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n)\bigr)\ge n .
\]
\end{introthm}

Applied to a $k$-basis of $\langle u_1,\dots,u_n\rangle_k$ chosen among the
$u_i$, Theorem~\ref{thm:DS} gives, for every finite list
$u_1,\dots,u_n\in\Ci$,
$\trdeg_kk(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n))\ge\dim_k\langle
u_1,\dots,u_n\rangle_k$, the form in which Theorem~\ref{thm:vadic} is stated.

\begin{introcor}\label{cor:tower}
For every finite field $\Fq$, the numbers $\eC(1)$ and $\eC(\eC(1))$ are
algebraically independent over $k$.
\end{introcor}

Before Theorem~\ref{thm:DS}, the following cases were known.  For $u_i$
algebraic over $k$ the statement is the analogue of the
Lindemann--Weierstrass theorem, due to Thiery \cite{Thi95}; for $n=1$ it
goes back to Wade \cite{Wad41,Wad46} and Yu \cite{Yu86}; when the
$\eC(u_i)$ are algebraic it is Papanikolas's theorem on Carlitz logarithms
\cite[Theorem~1.2.6]{Pap08}, proved with the criterion of Anderson,
Brownawell and Papanikolas \cite{ABP04}; Denis had proved cases of it by
Mahler's method \cite{Den06}, and Estienne gave a proof of Papanikolas's
theorem by Mahler's method \cite{Est26}.  Denis proved that $\pit$ and
$\eC(1)$ are algebraically independent when $q\ge3$
\cite[Corollaire~2(a)]{Den95}.

\emph{Concurrent work.}  The December 11 revision of Todorov's preprint,
first circulated on December 9, proves that $\eC(1)$ and $\pit$ are algebraically
independent over $k$ for every $q$, including $q=2$
\cite[v2, Theorem~3]{Tod26}; that
$\trdeg_kk\bigl(\pit,\eC(\alpha_1),\dots,\eC(\alpha_t)\bigr)=t+1$ whenever
$\alpha_1,\dots,\alpha_t\in\kbar$ are linearly independent over $k$, which is
Denis's conjecture on the $k$-vector space $\kbar+k\pit$
\cite[v2, Theorem~4]{Tod26}; the corresponding statement with the Hasse
hyperderivatives of $\eC$ at algebraic arguments \cite[v2, Theorem~5,
Corollary~6]{Tod26}; and a criterion for the algebraic independence of
values of Carlitz factorial series, with the transcendence of $\pit$ over
the field they generate \cite[v2, Theorems~1 and~2]{Tod26}.  The case
$(u_1,u_2)=(1,\pit)$ of Theorem~\ref{thm:DS}, and the case of inputs
$\pit,\alpha_1,\dots,\alpha_t$ with $\alpha_i\in\kbar$, are Todorov's
Theorems~3 and~4, and we do not claim them as new.  Todorov's statements
concern algebraic arguments together with $\pit$; they do not include
arbitrary arguments in $\Ci$, the incidence formula of Theorem~A, or
Corollary~\ref{cor:tower} and its special case, the transcendence of
$\eC(\eC(1))$.  Conversely, Theorem~\ref{thm:DS} does not cover the forms
with derivatives, Denis's \cite{Den95} or Todorov's.

\subsection{The Frobenius incidence formula}
\label{subsec:incidence-intro}

The backward direction of the method has a general form, a statement about
Frobenius systems from which Theorem~\ref{thm:DS} follows together with a
Kummer-type computation (Section~\ref{sec:partI}).  We state it informally
here and precisely in Section~\ref{sec:main}.  Let $g$ be a solution of a
Frobenius system on a curve $C$ over a finite field whose matrix and its
inverse are regular at every point $a_i=a^{1/Q^i}$ of the backward orbit of
a marking $a$ (a \emph{good} marking, Definition~\ref{def:good}); let $\xi$
be any numerical tuple containing the marking, the coefficients of the
system, any further parameters and the observed value $y=g_\xi(a)$; let $X$
be the algebraic locus of $\xi$ over the finite field, and $D$ the
transcendence degree of the solution over $\Ci(C)$.  Keep the marking fixed
and vary the other coordinates of $\xi$ on $X$; the \emph{incidence} is the
analytic set of points $x$ near $\xi$ at which the observation $y(x)$ still
equals the value $g_x(a)$ of the solution branch.

\begin{mainthm}[the Frobenius incidence formula; informal form, stated
precisely in Section~\ref{sec:main}]
For a good marking, every local component through $\xi$ of the incidence
has dimension $\dim X-1-D$.  In particular $\dim X=1+D+p_0$, where $p_0$ is
the local dimension of the incidence at $\xi$.
\end{mainthm}

For comparison: at an algebraic base, the transcendence degree of the
periods of a rigid analytically trivial $t$-motive equals the dimension of
its difference Galois group, by Papanikolas \cite[Theorem~1.1.7]{Pap08}, extended to
periods and logarithms of Drinfeld modules by Chang and Papanikolas
\cite{CP12}; for Carlitz zeta values see Chang, Papanikolas and Yu
\cite{CPY11}; for hyperderivatives of periods see Maurischat \cite{Mau22}, Namoijam \cite{Nam25}
and, under hypotheses on the Galois representation, Maurischat and
Namoijam \cite{MN26}.  In Theorem~A the coefficients and the marking may be
transcendental.

The proof of Theorem~\ref{thm:DS} in Section~\ref{sec:partI} applies the
inequality~\eqref{eq:main-ineq} of Theorem~A to the system of the Anderson
generating functions $(t-\theta)f_{u_i}$, with marking $\theta$; this gives
a comparison between the transcendence degree of the special values and that
of the functions (Theorem~\ref{thm:leg}), and Proposition~\ref{prop:kummer}
computes the latter.

\subsection{Every place}
\label{subsec:finite-intro}

Let $v$ be a finite place of $k$, given by a monic irreducible $P\in A$ of
degree $d$, normalized by $v(P)=1$, and let $\Cv$ be the completion of an
algebraic closure of $k_v$.  The $v$-adic Carlitz exponential
$e_{C,v}(u)=\sum_{i\ge0}u^{q^i}/D_i$ converges exactly on
$v(u)>c_v:=1/(q^d-1)$.

\begin{introthm}[$v$-adic Schanuel for the Carlitz module]
\label{thm:vadic}
For every finite place $v$ and every finite list $u_1,\dots,u_n\in\Cv$ with
$v(u_i)>c_v$,
\[
  \trdeg_k k\bigl(u_1,\dots,u_n,e_{C,v}(u_1),\dots,e_{C,v}(u_n)\bigr)
  \ \ge\ \dim_k\langle u_1,\dots,u_n\rangle_k .
\]
There is no exceptional finite place, and no exception for $q=2$.
\end{introthm}

For $v$-adic Carlitz logarithms of algebraic points, linear independence over
$\kbar$ is Bosser's $P$-adic Baker theorem \cite{Bos15}. In the weight-one
case of their preprint, Adam and Denis claim algebraic independence at
every finite place for $k$-linearly independent Carlitz logarithms of
algebraic points of positive valuation \cite[Th\'eor\`eme~2, p.~2]{AD25}.
On the inverse disc the logarithm of $e_{C,v}(u_i)$ is $u_i$, so their
claim covers the case of algebraic exponential images.
For algebraic data
at finite places, Chen proved a $v$-adic form of the criterion of Anderson,
Brownawell and Papanikolas \cite[Theorem~2.2.2]{Che25}, and Matsuzuki
derived from it the $v$-adic form of Papanikolas's equality between
functional and numerical transcendence degrees at every finite place
\cite[Theorem~4.4]{Mat26}, and proved algebraic independence results for
$v$-adic Carlitz multiple polylogarithms at places of degree one
\cite[Theorem~1.1]{Mat26}; Chang, Wei and Yu \cite{CWY24} proved the
algebraic independence of the $v$-adic crystalline--de~Rham periods of CM
Carlitz motives. Theorem~\ref{thm:vadic} gives the joint bound for the
inputs and their exponential images throughout the open disc.

The incidence formula itself holds at every place, finite or infinite, for
solutions with a prescribed boundary behaviour at the Gauss point, the
\emph{coherent Gauss branches} of Section~\ref{subsec:everyplace}.

\begin{thmB}[the incidence formula at every place; informal form, stated
precisely in Section~\ref{subsec:everyplace}]
Let $g$ be a coherent Gauss branch of a Frobenius system on a curve over a
finite field, at a place of the field of the marking, whose matrix and its
inverse are regular along the whole backward orbit of the marking.  Then
every local component through $\xi$ of the incidence has dimension
$\dim X-1-D$, and $\dim X=1+D+p_0$.
\end{thmB}

Theorem~B allows transcendental data. For one Frobenius system over
$\kbar(t)$, the two-place comparison theorem
(Theorem~\ref{thm:twoplace}) equates the functional transcendence degrees
of invertible Gauss-field comparison matrices satisfying the comparison
equation with invertible residual matrices over $\Fbar(t)$ at the two
places. Theorems~B and~\ref{thm:twoplace} give the equality between the
transcendence degree of comparison periods and the motivic Galois group
dimension (Theorem~\ref{thm:motivic}). This applies to rigid analytically
trivial pre-$t$-motives with polynomial Frobenius matrix $\Phi$,
$\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$, and an invertible Gauss-field
solution of \eqref{eq:residual} with $B_v\in\GL_r(\Fbar(t))$.

For a Drinfeld module of any rank over $\Cv$, with inputs in the domain
of convergence of its exponential and with no hypothesis on reduction,
Theorem~\ref{thm:packet} computes the functional transcendence degree of
the logarithm and quasi-logarithm packet with hyperderivatives.
Theorems~B and~\ref{thm:packet} give the corresponding incidence formula
(Theorem~\ref{thm:drinfeld-incidence}), which yields a second proof of
Theorem~\ref{thm:vadic} in the Carlitz case.

\subsection{Classical inputs: multiple zeta values and unlikely
intersections}
\label{subsec:partIII-intro}

Throughout we include the empty index, with
$\zeta_A(\varnothing)=\zeta_A(\varnothing)_v=1$, in the spans and
algebras at both places.
Thakur's multiple zeta values $\zeta_A(\mathbf{s})$ at the infinite place
span a $k$-algebra $\cZ$, and the $v$-adic values $\zeta_A(\mathbf{s})_v$ of
Chang and Mishiba \cite{CM21} span a $k$-algebra $\cZ_v$; let $\Zbar$ and
$\Zbar_v$ be the $\kbar$-algebras they generate.  Chang, Chen and Mishiba
constructed a $\kbar$-algebra homomorphism $\phi_v\colon\Zbar\to\Zbar_v$
with $\phi_v(\zeta_A(\mathbf{s}))=\zeta_A(\mathbf{s})_v$, which restricts to
a $k$-algebra homomorphism $\cZ\to\cZ_v$, showed that its kernel contains
$\zeta_A(q-1)$ \cite[Theorem~1.2.3]{CCM22}, and conjectured that the kernel
is generated by $\zeta_A(q-1)$ over $\kbar$
\cite[Conjecture~5.4.1]{CCM22}. Tsui states the conjecture over $k$
\cite[v2, Conjecture~4.1]{Tsu26b}.

\begin{introthm}[the kernel of the finite-place map]
\label{thm:ccm}
For every finite place $v$ of $k$,
\[
  \ker\bigl(\phi_v\colon\cZ\to\cZ_v\bigr)=\zeta_A(q-1)\,\cZ
  \qquad\text{and}\qquad
  \ker\bigl(\phi_v\colon\Zbar\to\Zbar_v\bigr)=\zeta_A(q-1)\,\Zbar .
\]
\end{introthm}

Let $C_a$ denote the Carlitz action of $a\in A$, and for a row
$a\in A^n$ write $[a]x=\sum_iC_{a_i}(x_i)$.

\begin{introthm}[Brownawell--Masser, every power]
\label{thm:bm}
Let $K$ be any algebraically closed field containing $k$, and let
$X\subset\Ga^n$ be an irreducible algebraic curve over $K$ such that
$[a]|_X\not\equiv0$ for every nonzero $a\in A^n$.  Then only finitely many
$x\in X(K)$ satisfy two independent Carlitz-linear relations, that is, have
$\rk R_x\ge2$, where $R_x=\{a\in A^n:[a]x\text{ is a Carlitz torsion
point}\}$.
\end{introthm}

For prime $q=p$ the statement is Brownawell and Masser's conjecture
\cite[Conjecture, p.~3]{BM22}. They proved the case $n=3$ in that setting
\cite[Theorem, p.~4]{BM22} and state in \S1 that their work extends
immediately to arbitrary finite fields. Theorem~\ref{thm:bm} treats
arbitrary powers of the module, including $n\ge4$. The case $n=2$
follows from Scanlon's analogue of the Manin--Mumford conjecture for
Drinfeld modules of generic characteristic \cite[Theorem~1]{Sca02},
since for $n=2$ the points with $\rk R_x\ge2$ are the Carlitz torsion
points of $\Ga^2$ (a submodule of rank $2$ of $A^2$ contains $cA^2$ for
some $c\ne0$), and by that theorem a curve containing infinitely many of
them is the translate, by a torsion point, of a one-dimensional connected
algebraic $A$-submodule of $\Ga^2$, which some $[a]$ with $a\ne0$ kills
because $\mathrm{End}(C)=A$.
Brownawell and Masser's earlier work
on additive groups \cite{BM17} is a precursor. Binyamini, Novikov and Saettone discuss the
higher-dimensional conjecture in \cite[arXiv v1, p.~6]{BNS26a} and
\cite[arXiv v2, p.~5]{BNS26b}.
For curves in arbitrary finite products of Drinfeld modules of generic
characteristic, Goel \cite{Goe26BH} extends the bounded-height theorem of
Bombieri, Masser and Zannier; this gives bounded height, not the finiteness
asserted in Theorem~\ref{thm:bm}.
The proof of Theorem~\ref{thm:ccm} uses the backward orbit in its Zariski
form and the classical lifting criterion at an algebraic point; the proof of
Theorem~\ref{thm:bm} uses it in its degree form, together with heights and
counting.

\subsection{The forward direction}
\label{subsec:forward-intro}

\begin{introthm}[uniform boundedness of torsion]
\label{thm:torsion}
Let $\phi$ be a Drinfeld $\Fq[T]$-module of rank $R\ge1$ over a finite
extension $L$ of $\Fq(t)$, where $T\mapsto t$, of arbitrary inseparability
degree, and put $D=[L:\Fq(t)]$, $E_R=4(R+1)(2R+1)$ and
$C_{q,R}=10^7(R+1)^4q^{8R}$.  For every torsion point $x\in L$ of exact
monic $\Fq[T]$-order $a$,
\[
  q^{\deg a}\le (C_{q,R}D)^{E_R},\qquad\text{and}\qquad
  |\phi(L)_{\mathrm{tors}}|\le (C_{q,R}D)^{RE_R}.
\]
\end{introthm}

This is Poonen's uniform boundedness conjecture for Drinfeld modules
\cite[Conjecture~2]{Poo97} in polynomial form, for the coefficient ring
$\Fq[T]$; Corollary~\ref{cor:torsionA} gives the bound for a general
coefficient ring.  Poonen proved rank one and bounded the primary part for a fixed prime
and a fixed extension in rank two. Schweizer bounded primary torsion
uniformly over extensions of bounded degree in rank two for a fixed prime. P\'al treated rank two
over $\mathbb F_2(T)$. Ingram recovered Ghioca's bound in terms of bad
reduction and obtained uniform bounds for certain simple families with
parameters of bounded inseparable degree.
Pink and
R\"utsche proved open image for each module, and Ray proved maximal adelic
image for almost all Drinfeld modules in a family; the survey of Armana, Ho
and Papikian lists the general case as open \cite{Poo97,Sch-rank2,Pal-q2,
Ing13a,Ing13b,PR09,Ray26,AHP24}.
The proof of Theorem~\ref{thm:torsion} uses only the forward direction:
Moore determinants of finite additive spaces of torsion points, the
amplification of contact along Frobenius rows, and the extraction of
isogenies of bounded degree from a vanishing Moore exterior product.

The forward direction also gives the following two functional statements.
For an algebraically closed field $F\supseteq k$, a smooth projective curve
$\Gamma/F$, and $Y_1,\dots,Y_m\in F(\Gamma)$ such that no nonzero
$a\in A^m$ makes $[a]Y$ constant, let $\lambda=\log_C$ be the formal
Carlitz logarithm and $\Lambda_i(s)=\lambda(Y_i(s)-Y_i(P))$ in a local
parameter $s$ at a point $P$ where the $Y_i$ are regular.

\begin{introthm}[polynomial contact]
\label{thm:contact}
There exist constants $c,C$ such that, for every nonzero polynomial
$G\in F[Z_1,\dots,Z_m]$ of degree at most $M$, $M\ge1$,
$\ord_sG(\Lambda(s))\le c(M+1)^C$.  In particular the $\Lambda_i$ are
algebraically independent over $F$.  The constants can be taken uniform
over a fixed \'etale coordinate chart, and can be computed from the curve,
the functions and the chart.
\end{introthm}

\begin{introthm}[a functional Carlitz--Schanuel inequality]
\label{thm:axs}
Let $B$ be an algebraically closed field containing $k$, let $R$ be a
complete equicharacteristic local domain with residue field $B$, containing
$B$ as a coefficient field and a quotient of a formal power series ring in
finitely many variables, and let $L=\Frac R$.  Let $x_1,\dots,x_n$ in the
maximal ideal of $R$ be linearly independent over $k$, and let
$y_i=\eC(x_i)$ formally.  If $K/B$ is generated by the $x_i$, the $y_i$ and
any further finite list of formal functions, then
$\trdeg_BK\ge n+\rho_L(K)$, where $\rho_L$ is the Frobenius rank of
Definition~\ref{def:rhoL}.
\end{introthm}

For $n\ge1$ and $R=B[[s]]$, the field $K=B(x_1,\dots,x_n,\eC(x_1),\dots,
\eC(x_n))$ contains a nonconstant element of $B((s))$, for instance
$x_1$, which is nonzero and lies in $sB[[s]]$; so $\rho_L(K)\ge1$
(Section~\ref{subsec:axs}), and Theorem~\ref{thm:axs} gives
$\trdeg_BK\ge n+1$, the analogue of Ax's theorem \cite{Ax71} for the
Carlitz exponential.

Kowalski \cite[Theorem~1.1 and \S\S6.1--6.2]{Kow12} obtains the bound
$n+1$ for an additive series over $\mathbb F_p$ of algebraic degree greater
than $n$ over $\mathbb F_p(\mathrm{Fr})$, with inputs in
$s\mathbb F_p[[s]]$ linearly independent over $\mathbb F_p[\mathrm{Fr}]$.
He discusses an eigenvalue condition over the skew polynomial ring in
Frobenius and the role of the transcendental parameter $\theta$ in the
Carlitz coefficients.
Kowalski proved positive-characteristic Ax--Schanuel results for
formal maps \cite{Kow19}. His survey discusses proved additive cases
and describes joint work with Gogolok on Hasse--Schmidt differential
versions \cite[\S\S3 and~4B]{Kow24}.
Binyamini, Novikov and Saettone proved an Ax--Lindemann theorem for a
product of two Drinfeld modules of equal rank \cite{BNS26b}.
Di Vizio and Pellarin proved a differential
transcendence statement of Ax--Lindemann--Weierstrass type involving the
Carlitz module \cite{DVP25}.

\section{Notation and conventions}
\label{sec:prelim}

\subsection{Fields and norms}
We keep the notation of Section~\ref{subsec:setting}.  Absolute values on
$\Ci$ are normalized by $|\theta|=\vth>1$, and every radius below is a
power of $\vth$.  For a complete non-archimedean field $\cA$ and variables
$t,z=(z_1,\dots,z_a)$, the Gauss norm of
$\sum c_{\alpha\beta}t^\alpha z^\beta$ is $\max|c_{\alpha\beta}|$; it is
multiplicative \cite[5.1.2, Proposition~1]{BGR84}.  The coefficient twist raises coefficients to the $q$-th
power and fixes $t$ and $z$, so it multiplies the logarithm of the Gauss
norm by $q$.  On tuples we use the maximum norm.

\subsection{Loci and degrees}
For a field $\Omega$ containing a finite field $\mathbb{F}$ and a tuple
$\xi\in\Omega^N$, the \emph{locus} of $\xi$ over $\mathbb{F}$ is the
smallest closed subset of $\Aff^N_{\mathbb{F}}$ containing $\xi$; it is
$\mathbb{F}$-irreducible, and its dimension is
$\trdeg_{\mathbb{F}}\mathbb{F}(\xi)$.  The degree of a closed set is the sum
of the degrees of its geometric components; the degree of a polynomial is
its total degree.

\subsection{Twists}
The letter $\sigma$ always denotes a coefficient twist, fixing the
comparison variable; its direction is stated where it is used.  In
Lemma~\ref{lem:R2}, $\sigma f=f^{(-1)}$; in Lemma~\ref{lem:L} and in
Section~\ref{sec:main}, $\sigma$ raises coefficients to the $q$-th (there
the $Q$-th) power; the Anderson--Thakur system of
Section~\ref{subsec:ccm} is written $F^{(-1)}=\Phi F$.

\subsection{Frobenius orbits}
For an element $a$ of a perfect field of characteristic $p$ and a power
$Q$ of $q$, the \emph{backward orbit} of $a$ is $a_N=a^{1/Q^N}$,
$N\ge0$.  When $a=\theta$ we call it the backward orbit of the leg.

\subsection{Carlitz module}
The Carlitz module is $C_\theta(X)=\theta X+X^q$, extended to an
$\Fq$-algebra map $a\mapsto C_a$ from $A$ to $\Fq$-linear polynomials.  A
row $a\in A^n$ acts by $[a]x=\sum_iC_{a_i}(x_i)$.  The formal Carlitz
logarithm is $\log_C(X)=\sum_{j\ge0}l_jX^{q^j}$ with $l_0=1$ and
$l_j=l_{j-1}/(\theta-\theta^{q^j})$.

\section{The method}
\label{sec:method}

The lemmas below are used in the proofs of
Sections~\ref{sec:main}--\ref{sec:partIV}; Table~\ref{tab:method} records
where.  The section closes with a description, in words, of how the lemmas
combine in the backward and the forward direction.

\subsection{Lemma G: the backward orbit is generic}
\label{subsec:lemmaG}

Lemma~G has three forms, in the Zariski topology, in degree, and in a
discretely valued field.

\begin{lemma}[G0, Zariski form]
\label{lem:G0}
Let $\Omega$ be a perfect field of characteristic $p$ and $a\in\Omega$ an
element transcendental over $\Fp$.  For every power $Q>1$ of $p$ the
elements $a^{1/Q^N}$, $N\ge0$, are pairwise distinct.  Consequently a
nonzero polynomial over a subfield of $\Omega$ vanishes at only finitely
many of them, and a fixed matrix of rational functions over such a
subfield is regular and has its generic rank at all but finitely many of
them.
\end{lemma}

\begin{proof}
If $a^{1/Q^N}=a^{1/Q^M}$ with $N<M$, then raising to the power $Q^M$ gives
$a^{Q^{M-N}}=a$, so $a$ is a root of $X^{Q^{M-N}}-X$ and lies in a finite
field, a contradiction.  A nonzero polynomial has finitely many roots.  For
the last clause apply this to the common denominator of the entries and to
one nonzero minor of maximal size.
\end{proof}

\begin{lemma}[G1, degree form]
\label{lem:G1}
Let $F$ be an algebraically closed field containing $k$, and let
$E\subseteq F$ be a finitely generated field containing $k$.  Choose a
transcendence basis $\mathcal B$ of $E/\Fq$ containing $\theta$, and let
$d_E=[E:\Fq(\mathcal B)]$.  Then for every $n\ge0$
\[
  [E(\theta^{q^{-n}}):E]\ \ge\ q^n/d_E .
\]
In particular a nonzero polynomial over $E$ of degree less than $q^n/d_E$
does not vanish at $\theta^{q^{-n}}$.
\end{lemma}

\begin{proof}
Since $\theta$ belongs to the transcendence basis $\mathcal B$, the
polynomial $X^{q^n}-\theta$ is irreducible over $\Fq(\mathcal B)$, so
$[\Fq(\mathcal B)(\theta^{q^{-n}}):\Fq(\mathcal B)]=q^n$.  In the compositum
$E(\theta^{q^{-n}})$ of $E$ and $\Fq(\mathcal B)(\theta^{q^{-n}})$ over
$\Fq(\mathcal B)$,
$q^n\le[E(\theta^{q^{-n}}):\Fq(\mathcal B)]=[E(\theta^{q^{-n}}):E]\,d_E$.
The last sentence follows because the minimal polynomial of
$\theta^{q^{-n}}$ over $E$ divides every polynomial over $E$ vanishing at
it.
\end{proof}

The valued form needs a Gauss field.  Fix $a\ge0$, let $L$ be the
completion of $\ki(b_1,\dots,b_a)$ for the Gauss norm in independent
variables $b=(b_1,\dots,b_a)$, and let $\cC$ be a completed algebraic
closure of $L$.  For a complete field $M$ with $L\subseteq M\subset\cC$ and
$[M:L]\le E_0<\infty$, let $\kappa_L=\mathbb{F}'(\bar b)$ and $\kappa_M$ be
the residue fields ($\mathbb{F}'$ the residue field of $\ki$), let
$\kappa_s$ be the separable closure of $\kappa_L$ in $\kappa_M$, and let
$L_0$ be the least power of $p$ with $\kappa_M^{L_0}\subseteq\kappa_s$; then
$L_0\le E_0$.

\begin{lemma}[G2, valued form]
\label{lem:G2}
Let $N\ge0$, $B=q^N$ and $\delta_N=(\theta^{1/B},b^{1/B})$.  Let
$G=\sum c_{iJ}t^iz^J\in M[t,z]$, the sum over $0\le i\le D_t$ and
$J\in[0,D_z]^a$, with
\[
  E_0D_t<B\qquad\text{and}\qquad L_0(D_z+1)\le B .
\]
Then $|G(\delta_N)|=\max_i\vth^{i/B}\max_J|c_{iJ}|$.  In particular
$\|G\|\le|G(\delta_N)|\le\vth^{D_t/B}\|G\|$, where $\|G\|$ is the Gauss
norm.
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{app:method}]
Three steps.  (1) Residue independence: $\bar b$ is a $p$-basis of the
separable extension $\kappa_s$ of $\kappa_L$, so the monomials
$\bar b^{K/B}$, $K\in[0,B)^a$, are a basis of $\kappa_s(\bar b^{1/B})$ over
$\kappa_s$; since $\kappa_M\subseteq\kappa_s(\bar b^{1/L_0})$, a mixed-radix
count shows that the $\bar b^{J/B}$ with $J\in[0,B/L_0)^a$ are linearly
independent over $\kappa_M$.  (2) Orthogonality in $z$: for $J$ in that
range, $|\sum_Jc_Jb^{J/B}|=\max_J|c_J|$.  (3) Separation in $t$: the value
group of $M(b^{1/B})$ has denominators at most $E_0$, and $E_0D_t<B$ keeps
the absolute values $|S_i|\vth^{i/B}$ of the coefficients of distinct powers
of $\theta^{1/B}$ apart, so no cancellation occurs.
\end{proof}

\begin{remark}\label{rem:G2sharp}
The condition $L_0(D_z+1)\le B$ cannot be dropped: for $a=1$ and
$M=L(b^{1/p})$ one has $E_0=L_0=p$, and $G=z^{B/p}-b^{1/p}$ has Gauss norm
$1$ and vanishes at $b^{1/B}$.  Over $M=L$ one has $L_0=1$.
\end{remark}

\subsection{Lemma R: Frobenius rigidity}
\label{subsec:lemmaR}

Lemma~R says, in four metrics, that a quantity of bounded size under an
operator that multiplies size by $Q$ is zero.

\begin{lemma}[R1, contraction]
\label{lem:R1}
Let $Q>1$ and $K>0$ be real numbers.  If a real number $\alpha\ge0$
satisfies $\alpha\le K\alpha^Q$, then $\alpha=0$ or
$\alpha\ge K^{-1/(Q-1)}$.
\end{lemma}

\begin{proof}
If $\alpha>0$, divide by $\alpha$: $1\le K\alpha^{Q-1}$.
\end{proof}

In the proofs, $\alpha$ is the supremum of $|P(g)|$ over the unit ball of a
space $\mathcal J$ of polynomial equations, $g$ a solution of a Frobenius
system and $\mathcal J$ stable under the system in the sense that every
$P\in\mathcal J$ is the twist of some $P'\in\mathcal J$ composed with the
system's matrix.  Then $|P(g)|=|P'(g)|^Q$ up to the norm of the matrix,
and Lemma~\ref{lem:R1} turns ``approximately zero'' into ``exactly zero''.

\begin{lemma}[R2, descent {\cite[Lemma~3.3.2]{Pap08}}]
\label{lem:R2}
Let $\Tate=\Ci\langle t\rangle$ be the Tate algebra of power series
converging on $|t|\le1$, and let $\sigma f=f^{(-1)}$ on $\Frac\Tate$.  The
fixed field of $\sigma$ on $\Frac\Tate$ is $\Fq(t)$.  Likewise, for any
field $F$ containing $\Fq$, the fixed field of the coefficientwise $q$-th
power on $F(T)$ is $\Fq(T)$.
\end{lemma}

For the second statement let $f\in F(T)$ with $\sigma f=f$, where
$\sigma$ is the coefficientwise $q$-th power, and write $f=P/R$ with
$P,R\in F[T]$ coprime and $R$ monic.  Then $\sigma f=\sigma P/\sigma R$
with $\sigma R$ monic, and $\sigma P,\sigma R$ are coprime because
$\operatorname{Res}(\sigma P,\sigma R)=\sigma(\operatorname{Res}(P,R))\ne0$.
By uniqueness of the reduced form, $\sigma P=P$ and $\sigma R=R$, so every
coefficient $c$ satisfies $c^q=c$, that is $c\in\Fq$.

\begin{lemma}[R4, powers]
\label{lem:R4}
Let $D$ be a smooth projective curve over an algebraically closed field.
A nonconstant $p^k$-th power in the function field of $D$ has pole degree
at least $p^k$.  In particular a $p^k$-th power of pole degree less than
$p^k$ is constant.
\end{lemma}

\begin{proof}
If $u=w^{p^k}$ with $w$ nonconstant, then $w$ has a pole, and the polar
divisor of $u$ is $p^k$ times that of $w$.
\end{proof}

The third form of Lemma~R, the \emph{Moore plateau}, is a height estimate
for the spaces spanned by the Frobenius rows of a vector of algebraic
points: the global height of the space spanned by the first $j$ rows is
bounded independently of $j$, while a local contact between two such
spaces is multiplied by $1+q+\dots+q^{m-1}$ over $m$ rows.  Its statement
needs the notation of Part~IV and is Lemma~\ref{lem:plateau} there.

\subsection{Lemma L: linearization}
\label{subsec:lemmaL}

Exact Frobenius invariance of an algebraic condition on a vector group is
an additive condition, and additive conditions are linear algebra over the
skew field of the Frobenius operator.  The two forms used below are the
following lemma and the extraction of isogenies from a dependence among
Frobenius rows, Lemma~\ref{lem:isog} of Part~IV.

\begin{lemma}[L, semilinear Casoratian]
\label{lem:L}
Let $F$ be an algebraically closed field containing $k$, and let $\sigma$
act on $F(T)$ by the $q$-th power on coefficients, fixing $T$.  Let $h$
run over a finite set of labels, let $R_h\in F(T)^\times$ have pairwise
distinct orders at $T=\infty$, and for each $h$ let
$z_{h,1},\dots,z_{h,d_h}\in F$ be linearly independent over $\Fq$.  Put
$\Lambda=\sum_hd_h$, let $\Psi$ be the semilinear map
$\Psi(w)_{h,j}=R_h\,\sigma(w_{h,j})$ on $F(T)^\Lambda$, and let
$w=(z_{h,j})$.  Then $w,\Psi w,\dots,\Psi^{\Lambda-1}w$ are linearly
independent over $F(T)$.
\end{lemma}

\begin{proof}
Otherwise the successive spans stabilize in fewer than $\Lambda$ steps at a
proper $\Psi$-stable subspace $U$.  Let $c$ be a nonzero vector annihilating
$U$ with support of least size.  Then $\sigma^{-1}(cR)$, with
$R=\mathrm{diag}(R_h)$, also annihilates $U$ and has the same support, so it
is proportional to $c$.  If two labels $h\ne h'$ met the support, the ratio
$R_h/R_{h'}$ would be of the form $\sigma(f)/f$, which has order $0$ at
infinity; so one label carries the support, and the coefficient ratios of
$c$ are $\sigma$-invariant, hence in $\Fq(T)$ by Lemma~\ref{lem:R2}.  This
contradicts the independence of the $z_{h,j}$ over $\Fq$, which is
equivalent to their independence over $\Fq(T)$.
\end{proof}

\subsection{The approximate locus}
\label{subsec:approx}

A transcendental point need not satisfy a Liouville inequality.  The
approximate-locus lemma organizes the polynomials that are abnormally small
at a point into the ideal of an algebraic set, on which every nonzero
restriction is moderate.  It is stated along a scale $l\to\infty$ and a
fixed free ultrafilter $\cU$ on $\mathbb{N}$; ``$\cU$-eventually
$\varphi(l)$'' means $\{l:\varphi(l)\}\in\cU$.  For a sequence $x_l\ge0$:
$\Neg(x)$ means that for every $c\in\mathbb{N}$, $\cU$-eventually
$x_l\le\vth^{-l^c}$.  A sequence of polynomials $P_l$ over finite fields
$\mathbb{F}_{q^{m_l}}$ has \emph{bounded complexity}, $\BC(P)$, if for some
$c$, $\cU$-eventually $\deg P_l\le l^c$ and $m_l\le l^c$.

The proof uses Koll\'ar's effective Nullstellensatz in the following form.

\begin{theorem}[Koll\'ar {\cite[Theorem~1.5, Corollary~1.7]{Kol88}}]
\label{thm:kollar}
Let $\kappa$ be a field, $N\ge2$, $d\ge3$, and let
$f_1,\dots,f_m\in\kappa[x_1,\dots,x_N]$ have degrees at most $d$ and
different from $2$.  If $h\in\kappa[x]$ vanishes at every common zero of
the $f_i$ in $\overline\kappa^{\,N}$, then there are $s$ with
$1\le s\le d^N$ and $g_1,\dots,g_m\in\kappa[x]$ with $h^s=\sum_ig_if_i$ and
$\deg(g_if_i)\le(1+\deg h)\,d^N$ for every $i$.
\end{theorem}

A generator of degree $2$ is first replaced by $x_1f,\dots,x_Nf,(x_1+1)f$.

Two further standard facts are used in the proofs of Theorems~A and~B
(Appendix~\ref{app:thmA} and Section~\ref{subsec:everyplace-proof}).

\begin{theorem}[separating linear coordinates]
\label{thm:sep}
Let $\kappa$ be an algebraically closed field, and let
$R\subseteq\Aff^n_\kappa$ be a reduced closed subscheme all of whose
irreducible components $R_1,\dots,R_c$ have dimension $b$.  For
$(\ell_1,\dots,\ell_b)$ in a nonempty Zariski-open subset of the space of
$b$-tuples of linear forms over $\kappa$, the restrictions of
$\ell_1,\dots,\ell_b$ to each $R_i$ form a separating transcendence basis
of $\kappa(R_i)$ over $\kappa$.
\end{theorem}

\begin{proof}
Since $\kappa$ is perfect, $\kappa(R_i)$ is separably generated over
$\kappa$, so $\Omega_{\kappa(R_i)/\kappa}$ has dimension $b$ over $\kappa(R_i)$,
and elements $z_1,\dots,z_b$ of $\kappa(R_i)$ form a separating transcendence
basis if and only if $dz_1,\dots,dz_b$ form a basis of
$\Omega_{\kappa(R_i)/\kappa}$ \cite[\S27]{Mat80}.
The differentials $dx_1,\dots,dx_n$ of the coordinates span
$\Omega_{\kappa(R_i)/\kappa}$.  Choose $b$ of them forming a basis, and write
the others in terms of them; for $\ell_j=\sum_k\lambda_{jk}x_k$ the condition
that $d\ell_1,\dots,d\ell_b$ be a basis is the nonvanishing of a $b\times b$
determinant that is a polynomial in the $\lambda_{jk}$ with coefficients in
$\kappa(R_i)$, and this polynomial is nonzero (take the $\ell_j$ to be the
chosen coordinates).  Expanding the coefficients of this polynomial in a $\kappa$-basis $(\varepsilon_\gamma)$ of $\kappa(R_i)$ writes it as $\sum_\gamma\Pi_\gamma(\lambda)\varepsilon_\gamma$ with $\Pi_\gamma\in\kappa[\lambda]$, not all zero; for $\lambda$ with entries in $\kappa$ it vanishes only if every $\Pi_\gamma(\lambda)$ does, so the bad $\lambda$ lie in the proper closed set $\{\Pi_\gamma=0\}$ for any $\gamma$ with $\Pi_\gamma\ne0$.  The
intersection of the $c$ nonempty open sets obtained for $R_1,\dots,R_c$ is
nonempty, because the $\lambda$-space is irreducible.
\end{proof}

\begin{theorem}[affinoid algebras]
\label{thm:affinoid}
Let $K$ be a complete nontrivially valued non-archimedean field, let
$T_d=K\langle Z_1,\dots,Z_d\rangle$ be the Tate algebra, and let $A$ be an
affinoid $K$-algebra.
\begin{enumerate}[label=(\alph*)]
\item (Noether normalization.) If $A\ne0$, there are $d\ge0$ and
a finite injective homomorphism $T_d\to A$
\cite[6.1.2, Theorem~1 and Corollary~2]{BGR84}.
Then $d=\dim A$, and the normalizing coordinates
can be taken to be polynomials over the prime field in given affinoid
generators of $A$, as the argument below shows.
\item (Nullstellensatz.)  $A$ is noetherian and Jacobson, its maximal ideals
have residue fields finite over $K$, and for an ideal $\mathfrak a$ of $A$
the functions vanishing at every point of $V(\mathfrak a)$ over an
algebraically closed complete extension form $\sqrt{\mathfrak a}$
\cite[6.1.1/3, 6.1.2/3 and 7.1.3/1]{BGR84}.
\item (Spectral seminorm.)  The supremum seminorm on $\operatorname{Max}A$
equals the spectral seminorm, and an element of supremum seminorm less than
$1$ has powers tending to $0$ in any residue norm \cite[6.2.1/1--2 and 6.2.3/2--3]{BGR84}.
\item (Completions.)  If $U\subseteq\operatorname{Sp}A$ is
an affinoid subdomain with algebra $A_U$ and $y\in U$, then $A\to A_U$
induces an isomorphism of the completed local rings at $y$
\cite[7.3.2, Proposition~3]{BGR84}.
\end{enumerate}
\end{theorem}

For the second clause of~(a), write $A=T_n/\mathfrak a$ with $X_i$ mapping to the
given generators.  If $\mathfrak a\ne0$, choose $f\in\mathfrak a$, $f\ne0$;
for suitable integers $N_i$ the automorphism $\sigma$ of $T_n$ with
$\sigma(X_i)=X_i+X_n^{N_i}$ for $i<n$ and $\sigma(X_n)=X_n$
makes $\sigma(f)$ distinguished in $X_n$
\cite[5.2.4, Propositions~1--2]{BGR84}.
Weierstrass division by $\sigma(f)$
\cite[5.2.1, Theorem~2]{BGR84} makes $T_n/\sigma(\mathfrak a)\cong A$ finite over
$K\langle X_1,\dots,X_{n-1}\rangle$, with $X_j$ ($j<n$) mapping to the image
of $\sigma^{-1}(X_j)=X_j-X_n^{N_j}$.  Induction on $n$ gives a finite
injection $T_d\to A$ in which each $Z_j$ maps to the image of a composite
of such inverse automorphisms applied to a variable.  Each of them maps a
polynomial with coefficients in the prime field to another such
polynomial, so the $Z_j$ map to polynomials in the given generators with
prime-field coefficients.  Moreover $d=\dim A$, since finite injections
preserve Krull dimension (the next paragraph) and $\dim T_d=d$.  Indeed,
the ring $T_d$ is noetherian and factorial \cite[5.2.6, Theorem~1]{BGR84},
and so is $T_d/(Z_1,\dots,Z_i)\cong K\langle Z_{i+1},\dots,Z_d\rangle$
(set $Z_1,\dots,Z_i$ equal to $0$), in which $Z_{i+1}$ is nonzero for
$i<d$; so the ideals $(Z_1,\dots,Z_i)$, $0\le i\le d$, form a strictly
increasing chain of primes, and $\dim T_d\ge d$.  Every maximal ideal of $T_d$ is generated by $d$
elements \cite[7.1.1, Proposition~3]{BGR84}, so it has height at most $d$
\cite[Corollary~11.16]{AM69}, and $\dim T_d\le d$.

Let $f\colon A\to B$ be a finite homomorphism of affinoid
$K$-algebras. For any ideal $J$ of $B$, put $I=f^{-1}(J)$.
Then $A/I\hookrightarrow B/J$ is finite and hence integral.
By lying over and the maximal-ideal criterion for integral extensions
\cite[Corollary~5.8 and Theorem~5.10]{AM69}, the image of
$\operatorname{Sp}(B/J)$ in $\operatorname{Sp}A$ is exactly $V(I)$,
a closed analytic set by~(b). If $J=B$ both quotient rings are zero
and the image is empty. Otherwise lying over and going up lift every
finite chain of primes of $A/I$, and incomparability makes the
contraction of every strict chain strict
\cite[Corollary~5.9 and Theorems~5.10--5.11]{AM69}. Thus
\[
  \dim(B/J)=\dim(A/I)=\dim(A/\sqrt I)\le\dim A .
\]
Equality with $\dim A$ holds precisely when $V(I)$ contains an
irreducible component of $\operatorname{Sp}A$ of dimension $\dim A$.
Indeed, the first prime in a chain of length $\dim A$ must be minimal,
and conversely such a component supplies a chain of that length.
In particular, taking $J=0$ gives $\dim B=\dim(A/\ker f)$ for
$B\ne0$, and a finite injection preserves dimension.

\begin{lemma}[the approximate locus]
\label{lem:approx}
Let $\cA$ be a non-archimedean valued field containing $\Fq$, with $|c|=1$
for $c\in\Fq^\times$.  Let $N\ge2$, let $\xi\in\cA^N$ with $\|\xi\|\le R$
for some $R\ge1$, and let $X\subseteq\Aff^N_{\Fq}$ be a closed set, cut out
by a fixed finite set of polynomials over $\Fq$, with $\xi\in X(\cA)$.
Then there are $e\in[0,\dim X]$, $c_V\in\mathbb{N}$ and
$\Fq$-irreducible closed sets $V_l\subseteq\Aff^N$ such that,
$\cU$-eventually, $V_l\subseteq X$, $\dim V_l=e$, $\deg V_l\le l^{c_V}$, and:
\begin{enumerate}[label=(\roman*)]
\item if $\BC(P)$ and $\cU$-eventually $P_l$ vanishes on $V_l$, then
$\Neg(|P_l(\xi)|)$; this holds uniformly: for each $c$,
$\Neg\bigl(\max\{|P(\xi)|:P\in I(V_l),\ \deg P\le l^c\}\bigr)$, and it holds
for $P_l$ over $\mathbb{F}_{q^{m_l}}$ with $m_l\le l^c$;
\item if $P_l\in\Fq[x]$, $\BC(P)$ and $\Neg(|P_l(\xi)|)$, then
$\cU$-eventually $P_l$ vanishes on $V_l$;
\item for every $c$ there is $c'$ such that, $\cU$-eventually, every
$P\in\Fq[x]$ with $\deg P\le l^c$ that does not vanish on $V_l$ satisfies
$|P(\xi)|\ge\vth^{-l^{c'}}$.
\end{enumerate}
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{app:method}]
Call a sequence of finite sets $G_l\subset\Fq[x]$ of polynomially bounded
size and degree \emph{admissible} if it contains the equations of $X$ and
$\Neg(\max_{g\in G_l}|g(\xi)|)$.  The dimension of the zero set of $G_l$ is
$\cU$-eventually constant; fix an admissible sequence minimizing it.
Evaluating a certificate of Theorem~\ref{thm:kollar} at $\xi$ shows that
every bounded-complexity polynomial vanishing on the zero set is
negligible at $\xi$, because a polynomially bounded root of a negligible
quantity is negligible.  The number of $\Fq$-components is polynomially
bounded, so a product argument selects one component carrying the
smallness; this is $V_l$, and minimality gives (ii), since adding a
non-vanishing negligible equation would lower the dimension by Krull's
theorem.  Part (iii) follows from (ii) by a diagonal choice of witnesses
along $\cU$.  The exponents $e$, $c_V$ and the map $c\mapsto c'$ are not
effective.
\end{proof}

\subsection{How the lemmas combine}
\label{subsec:combine}

\emph{Backward direction.}  The proofs of Theorem~A and of
Theorem~\ref{thm:DS} make four moves.
(1) The locus of
the numerical data is taken over the finite field, not over $k$; then a
polynomial relation $P$ with coefficients in the finite field commutes with
Frobenius.  (2) The Frobenius equation transports a relation at the leg to
the point $\theta^{1/Q^N}$ of the backward orbit, at algebraic cost of
degree $O(Q^N)$; for the Carlitz leg this is the identity
\eqref{eq:transport} of Section~\ref{sec:partI}.  (3) The backward orbit is
generic (Lemma~\ref{lem:G2}), so the transported relation is an approximate relation
among functions at the Gauss point.  (4) The approximate locus
(Lemma~\ref{lem:approx}) packages ``negligible'' into algebraic sets; a
dimension count and Lemma~\ref{lem:R1} make the relevant one exactly
invariant under Frobenius; Lemma~\ref{lem:R2} identifies
invariant data with data over $\Fq(t)$.  In these two proofs no height, no
product formula and no Liouville inequality at the transcendental point is
used.
The proof of Theorem~\ref{thm:vadic} also transports relations along the
backward orbit of the leg, at a finite place. It separates valuations using
the residue argument from the proof of Lemma~\ref{lem:G2} and a finite-place
shift. It selects approximation loci at two scales by cutting dimension
until a test passes, and uses heights of auxiliary algebraic data
(Section~\ref{sec:partII}). The joint slice uses the degree argument of
Lemma~\ref{lem:G1}.

\emph{Classical inputs.}  The proofs of Theorems~\ref{thm:ccm}
and~\ref{thm:bm} use the backward orbit at an algebraic point: in its
Zariski form (Lemma~\ref{lem:G0}) to propagate an integer rank along the
orbit, and in its degree form (Lemma~\ref{lem:G1}) to specialize a
Casoratian.

\emph{Forward direction.}  The proofs of Theorems~\ref{thm:torsion},
\ref{thm:contact} and~\ref{thm:axs} read the same fact forward: a local
quantity multiplied by $q$ at each Frobenius step, against a global budget
that does not grow (Lemma~\ref{lem:plateau}, Lemma~\ref{lem:R4}), forces
either a quantitative gain or an additive relation of bounded degree, which
Lemma~\ref{lem:L}, Lemma~\ref{lem:isog} or Theorem~\ref{thm:skew} then
analyses.

\begin{remark}[where characteristic $p$ enters]
\label{rem:charp}
The backward direction uses three facts about characteristic~$p$.  (i) A
polynomial with coefficients in the finite field commutes with the $Q$-th
power map, so the coefficient twist carries a relation among the data at the
leg to a relation among the twisted data.  (ii) After $N$ twists, the value
of such a polynomial $P$ at the transported data is the $Q^N$-th power of
the value of the same polynomial $P$ at the point $\theta^{1/Q^N}$ of the
backward orbit (for the Carlitz leg this is~\eqref{eq:transport}); the
degree of the relation evaluated there does not grow with $N$.  (iii) The
point $\theta^{1/Q^N}$ generates a purely inseparable extension of degree
$Q^N$ over a field in which $\theta$ belongs to a transcendence basis
(Lemma~\ref{lem:G1}), and Lemma~\ref{lem:G2} measures this genericity in a
discretely valued field.  Each of the three facts uses that the base has
characteristic~$p$.
\end{remark}

\begin{table}[ht]
\centering
\small
\caption{The lemmas of Section~\ref{sec:method}, and of Part~IV, cited by each
proof.}
\label{tab:method}
\begin{tabular}{@{}lccccccccccc@{}}
\toprule
Result & G0 & G1 & G2 & R1 & R2 & R4 & L & approx. & plateau & isog. & skew \\
& \ref{lem:G0} & \ref{lem:G1} & \ref{lem:G2} & \ref{lem:R1} & \ref{lem:R2}
& \ref{lem:R4} & \ref{lem:L} & \ref{lem:approx} & \ref{lem:plateau}
& \ref{lem:isog} & \ref{thm:skew} \\
\midrule
Theorem~A; Theorem~\ref{thm:DS} & & & $\bullet$ & $\bullet$ & $\bullet$ & & & $\bullet$ & & & \\
Theorem~\ref{thm:vadic} & & $\bullet$ & $\bullet^{*}$ & & & & & & & & \\
Theorem~\ref{thm:ccm} & $\bullet$ & & & & $\bullet$ & & & & & & \\
Theorem~\ref{thm:bm} & $\bullet$ & $\bullet$ & & & $\bullet$ & $\bullet$ & $\bullet$ & & & & \\
Theorem~\ref{thm:torsion} & & & & & & & & & $\bullet$ & $\bullet$ & \\
Theorem~\ref{thm:contact} & & $\bullet$ & & & $\bullet$ & $\bullet$ & $\bullet$ & & & & \\
Theorem~\ref{thm:axs} & & & & & & & & & & & $\bullet$ \\
\bottomrule
\end{tabular}
\par\smallskip
\textsuperscript{*}Residue steps in the proof, combined with a finite-place shift.
\end{table}

No lemma is cited by all seven results.  Theorem~\ref{thm:contact} shares
Lemmas~G1, R2, R4 and~L with Theorem~\ref{thm:bm}, whose proof uses it.
Theorems~\ref{thm:torsion} and~\ref{thm:axs} share no lemma of
Section~\ref{sec:method} with the backward results; what they share is the
principle behind Lemma~R, a local quantity multiplied by $q$ at each
Frobenius step against a bounded global budget.

\section{The Frobenius incidence formula}
\label{sec:main}

\subsection{Setting}
\label{subsec:main-setting}

Let $\mathbb{F}$ be a finite field with $Q$ elements, and let $C/\mathbb{F}$
be a smooth projective geometrically integral curve with full constant
field $\mathbb{F}$.  Write $c=\mathbb{F}(C)$ and fix an embedding
$\iota\colon c\to\Ci$; the corresponding point $a$ of $C$ is generic over
$\mathbb{F}$, and in affine coordinates we put $a_i=a^{1/Q^i}$, $i\ge0$.  We
use an affine open of $C$ whose complement consists of closed points; all
the $a_i$ lie in it.  The letter $T$ denotes the curve variable, or the tuple
of its affine coordinates; it is distinct from the marking $a$.

For a complete field $M$ containing $\mathbb{F}$, let $\cG_M(C)$ be the
completion of $M(C)$ for the constant-curve Gauss norm.  When $M$ is
perfect, the coefficient twist $\sigma$ fixes $c$ and acts on $M$ by the
$Q$-th power; in particular $\|\sigma f\|=\|f\|^Q$.

An \emph{observation}, flattened into a column with $n$ coordinates,
satisfies
\begin{equation}\label{eq:system}
  g=\Phi(x,T)^{-1}\,\sigma g,\qquad \sigma g=\Phi(x,T)\,g .
\end{equation}
At the marked tuple $x=\xi$ the matrices are rational over the field of the
specified coefficient data.  Direct sums and rectangular lists of
solution columns, zero, repeated and dependent columns, affine comparison
equations (by appending the constant coordinate $1$), and rational changes
of comparison coordinates that are invertible and regular along the backward
orbit are allowed.

\begin{definition}\label{def:good}
The marking $a$ is \emph{good} for~\eqref{eq:system} at $\xi$ if both
$\Phi(\xi,T)$ and $\Phi(\xi,T)^{-1}$ are regular at every point $a_i$,
$i\ge0$, of the backward orbit.  For a closed subset $X_0$ of the affine
space of the tuples containing $\xi$, a \emph{regular parameter
presentation} of the branch on $X_0$ consists of matrices $\Phi(x,T)$ and
$\Phi^{-1}(x,T)$, rational in $x$ and $T$ over $\mathbb F$, inverse to each
other on $X_0$, with a common denominator $\Delta(x,T)$ such that
$\Delta(\xi,a_i)\ne0$ and $\Phi(\xi,a_i)$ is invertible for every $i\ge0$,
the branch $g_x$ on $X_0$ being given by the local continuation of
Definition~\ref{def:continuation}.
\end{definition}

When the marking is good, the ideal of common denominators of $\Phi$ and
$\Phi^{-1}$ has, at each $a_i$, a generator that does not vanish there; the
proof uses a presentation whose single denominator is nonzero along the
whole backward orbit.  The branch $g$ in~\eqref{eq:system} is a solution in
the Gauss field, evaluated at the good marking by the local Frobenius
continuation of Definition~\ref{def:continuation}; where an entire solution
is given, this is its ordinary value.  As the parameters vary, $g_x$ denotes the same
solution branch.  For a $q$-twist system on a curve with constant field
$\mathbb{F}_{q^b}$ one first takes the $b$-fold iterate and $Q=q^b$.

Fix an $\mathbb F$-basis $(e_k)_{k\ge1}$ of the function field
$\mathbb F(C)$.  For a complete field $M\supseteq\mathbb F$ and finitely many
distinct $e_{k}$ and $\alpha_k\in M$ one has
$\|\sum_k\alpha_ke_k\|=\max_k|\alpha_k|$ (Lemma~\ref{lem:A-gauss}).

\begin{definition}[local continuation]
\label{def:continuation}
Let $X_0$ carry a regular parameter presentation.  A \emph{seed} is a column
$H=\sum_kh_ke_k$, a finite sum with $h_k\in\Ci^n$.  For a tuple $x$ of
$X_0$ put
\[
  R_{0,x}=H,\qquad R_{j+1,x}=\Phi(x,T)^{-1}\,\sigma R_{j,x}\quad(j\ge0).
\]
Lemma~\ref{lem:A-seed} shows that if $H$ is close enough to $g_\xi$ in the
Gauss norm, there is a neighbourhood $\mathcal P$ of $\xi$ in $X_0$, defined
by finitely many inequalities between absolute values of rational functions
of $x$, on which the limits
\begin{equation}\label{eq:continuation}
  g_x=\lim_{j\to\infty}R_{j,x}\ \text{(in $\cG_{\Ci}(C)^n$)},\qquad
  g_x(a_i)=\lim_{j\to\infty}R_{j,x}(a_i)\quad(i\ge0)
\end{equation}
exist, every $R_{j,x}$ being defined at every $a_i$; they do not depend on the seed among seeds within $\vth^{-L}$ of $g_\xi$ (Lemma~\ref{lem:A-seed}(3)); $g_\xi$ is the given branch; $\sigma g_x=\Phi(x,T)g_x$; and
$g_x(a_{i+1})^{[Q]}=\Phi(x,a_i)\,g_x(a_i)$, where $[Q]$ is the
coordinatewise $Q$-th power.  We call $x\mapsto g_x$ the \emph{local
continuation} of the branch, and $g_x(a)=g_x(a_0)$ its value at the
marking.  If $C=\mathbb P^1$ and $g_\xi$ is given by power series converging
on a closed disc $|T|\le\rho$, $\rho\ge\max(1,|a|)$, on which
$\Phi(\xi,T)^{-1}$ has no pole, then $g_\xi(a_i)$ is the value of those series
(Lemma~\ref{lem:A-seed}(7)).
\end{definition}

The \emph{fixed-marking fibre} $X_a$ of a closed set $X_0$ is the closed
subscheme of $X_0\otimes_{\mathbb F}c$ cut out by setting the marking
coordinates equal to those of $a$; it is defined over the field $c=\iota(c)$
of the marking.  We write $X_a^{\mathrm{an}}$ for the rigid analytic space over
$\Ci$ attached to $X_a\otimes_c\Ci$, whose points are the $x\in X_0(\Ci)$ with
marking coordinates $a$.  On $X_a^{\mathrm{an}}\cap\mathcal P$ the function
$x\mapsto g_x(a)$ is analytic (Lemma~\ref{lem:A-seed}(1)).  For an analytic
subset $\cI$ of a neighbourhood of $\xi$ in $X_a^{\mathrm{an}}$, the
\emph{local irreducible components} of $\cI$ at $\xi$ correspond to the
minimal primes $\mathfrak p$ of the local ring $\mathcal O_{\cI,\xi}$ of the
reduced germ of $\cI$ at $\xi$; the dimension of such a component is the
Krull dimension of $\mathcal O_{\cI,\xi}/\mathfrak p$, and
$\dim_\xi\cI$ is the Krull dimension of $\mathcal O_{\cI,\xi}$, the largest of
them.

\subsection{Statement}

\begin{mainthm}[the Frobenius incidence formula]
\label{thm:main}
Assume the marking is good (Definition~\ref{def:good}).
Let $\xi$ be a finite numerical tuple containing the coordinates of the
marking, all the coefficient data in~\eqref{eq:system}, any finite list of
additional numerical parameters, and the observation $y=g_\xi(a)$.  Let $X$
be the locus of $\xi$ over $\mathbb{F}$, and put
\[
  m=\dim X,\qquad D=\trdeg_{\Ci(C)}\Ci(C)(g_\xi).
\]
Let $X_a$ be the fixed-marking fibre of $X$.  On a neighbourhood of $\xi$ in
$X_a$ put $E(x)=y(x)-g_x(a)$ and
$\cI=\{x\in X_a^{\mathrm{an}}:E(x)=0\}$.  Then every local irreducible
component of $\cI$ through $\xi$ has dimension $m-1-D$.  In particular, with
$p_0=\dim_\xi\cI$,
\begin{equation}\label{eq:main}
  m=1+D+p_0 .
\end{equation}
Moreover there is a set $I$ of $D$ observation coordinates such that
$\{E=0\}=\{E_I=0\}$ as germs of zero sets on $X_a^{\mathrm{an}}$ at $\xi$.
Finally, if $X_0$ is an algebraic locus over $\mathbb{F}$ containing the
point, with a regular parameter presentation of the branch, then
\begin{equation}\label{eq:main-ineq}
  \dim X_0\ \ge\ 1+D+\dim_\xi\{x\in(X_0)_a^{\mathrm{an}}:E(x)=0\}.
\end{equation}
\end{mainthm}

\begin{remark}\label{rem:main-scope}
(1) The number $p_0$ is the Krull dimension of the local reduced analytic
incidence ring at $\xi$; Theorem~A does not identify it with the nullity of
the matrix of first derivatives of the observation equations.  (2) No Liouville
inequality is assumed for $\xi$, which may be transcendental in every
coordinate.  (3) At the marking $\theta^q$ of the Carlitz period system,
$\Phi^{-1}=t-\theta^q$ is not invertible, and the zero of the
Anderson--Thakur function there is genuine; such markings are excluded by
the regularity hypothesis.  (4) In~\eqref{eq:main-ineq} there is no
assertion of equality for an arbitrary $X_0$; the true locus in~\eqref{eq:main}
matters.
\end{remark}

\subsection{Outline of the proof}
\label{subsec:main-proof}

The complete proof is given in Appendix~\ref{app:thmA}; this subsection
describes its structure.  The proof has an easy half, the lower bound
$m-1-D$ for the dimension of every local component together with the germ
statement (Appendix~\ref{subsec:A-easy}), and a hard half, the
inequality~\eqref{eq:main-ineq} (Appendices~\ref{subsec:A-isolated}
and~\ref{subsec:A-reduction}), applied to $X_0=X$.

\emph{Local continuation.}  The coefficient Frobenius contracts on the
Gauss field: a rational seed for $g$, with its coefficients made free
parameters, converges under the iteration $g\mapsto\Phi^{-1}\sigma g$
uniformly on a neighbourhood of the marking.  Working on the unit disc with
the residue discs of the finitely many poles of the twisted denominators
removed makes every twisted denominator a unit, so rational systems with
poles inside the unit disc are covered.  This defines $g_x$ for $x$ near
$\xi$ and identifies it with the ordinary value where one exists.

\emph{The easy half and the germ statement.}  Let $W$ be the locus over
$\mathbb{F}$ of the tuple of functions $(\xi,T,g_\xi(T))$.  It dominates
$X\times C$ and has dimension $m+1+D$; it is invariant under the Frobenius
map defined by~\eqref{eq:system}, and it contains the numerical section,
because an equation on $W$ is an identity at the Gauss point and hence at
the marking.  The equations of $W$, descended through a bounded power of
the characteristic (the vertical equations), satisfy the contraction of
Lemma~\ref{lem:R1}, so they hold exactly on the deformed comparison
$g_x$ for $x$ near $\xi$.  A nonzero vertical minor on $W$ stays nonzero on
a late iterate of the section, because the absolute value of a fixed
nonzero rational function at $a_i$ tends to its Gauss norm.  This produces
$D$ coordinates $E_I$ with $\{E=0\}=\{E_I=0\}$ near $\xi$.  The fixed-marking
fibre has dimension $m-1$ at $\xi$, so cutting it by $D$ analytic functions
gives $p_0\ge m-1-D$ on every component.

\emph{The hard half.}  Suppose $m<1+D+p_0$.  The proof runs the four moves
of Section~\ref{subsec:combine} with two approximate loci at one scale.
Lemma~\ref{lem:approx} applied to the numerical point gives $V_\ell\subseteq
X$, and applied to the point together with the functions at the Gauss point
it gives $W_\ell$.  Lemma~\ref{lem:G2}, over a finite extension of the Gauss
field of an affinoid Noether normalization at the marking, transfers
vanishing at the backward orbit to vanishing at the Gauss point, and a
Hilbert-function count bounds $\dim W_\ell$ against $\dim V_\ell$.  If
$V_\ell=X$ this contradicts the value of $D$.  Otherwise the proof uses a
\emph{vertical Jacobian in Frobenius-power coordinates}: the equations of
$W_\ell$ descend through a bounded power of the characteristic, give a
nonsingular minor of the required size without assuming that a generic
fibre is geometrically reduced, and the minor is moved to an iterate of the
numerical section by the transport identity.  Lemma~\ref{lem:R1}, applied to
the space of these equations, makes them vanish exactly on the actual
comparison near the approximation, which yields coordinates $E_I$ with
$|I|$ equal to the excess dimension and
\[
  \|E(x)\|\le\exp(\ell^{O(1)})\,\|E_I(x)\|
\]
near $\xi$ on the fixed-marking fibre of $V_\ell$.  An explicit contracting
identity, obtained from the Nullstellensatz identity at an isolated zero
raised to a $p$-power, shows that $E_I$ is a finite map near $\xi$; the
centre then lies on $V_\ell$, against $V_\ell\ne X$.  Finally an affinoid
normalization over the field of the marking, followed by a finite extension
at its Gauss point, introduces the analytic dimension $p_0$ into the count,
and the functional rank does not drop on passing to the new marking.

\emph{Inputs.}  Besides Lemmas~\ref{lem:G2}, \ref{lem:R1}
and~\ref{lem:approx}, the proof uses Koll\'ar's theorem
(Theorem~\ref{thm:kollar}), separating linear coordinates over an
algebraically closed field (Theorem~\ref{thm:sep}), the facts on affinoid
algebras collected in Theorem~\ref{thm:affinoid}, and the dimension theory
of affine varieties and of noetherian local rings \cite{Har77,Mat80}.

\section{Part I: Denis's conjecture for the Carlitz module}
\label{sec:partI}

Theorem~\ref{thm:DS} follows from two statements about the Anderson
generating functions $f_u$: a comparison at the leg, which bounds the
transcendence degree of the special values from below by that of the
functions, and a Kummer-type computation of the latter.  The comparison is
a case of Theorem~A.

\subsection{The leg system}
\label{subsec:leg}

For $u\in\Ci$ put $g_u=(t-\theta)f_u$.  It converges on $|t|<\vth^q$, and
\begin{equation}\label{eq:leg}
  g_u^{(1)}=(t-\theta^q)\bigl(g_u+\eC(u)\bigr),\qquad g_u(\theta)=-u .
\end{equation}
Indeed $f_u^{(1)}=(t-\theta)f_u+\eC(u)$, and every term of
$f_u=\sum_hu^{q^h}/(D_h(\theta^{q^h}-t))$ with $h\ge1$ is regular at
$t=\theta$, while the term $h=0$ gives $(t-\theta)u/(\theta-t)=-u$.  The
map $u\mapsto g_u$ is $\Fq$-linear.  Iterating~\eqref{eq:leg}, with
$\Lambda_N(t)=\prod_{i=1}^N(t-\theta^{q^i})$, gives
$g_u^{(N)}=\Lambda_N(t)\,g_u+(\text{a polynomial in }t\text{ and }
\eC(u)^{q^{i}})$, with no denominator, and at $t=\theta$
\begin{equation}\label{eq:transport}
  g_u^{(N)}(\theta)=\bigl(g_u(\theta^{1/q^N})\bigr)^{q^N},
\end{equation}
because $\theta^{1/q^N}$ lies in the disc of convergence.  This is the
transport along the backward orbit of the leg (move~(2) of
Section~\ref{subsec:combine}).

\subsection{The leg comparison}

\begin{theorem}[comparison at the leg]
\label{thm:leg}
For every finite field $\Fq$, every $n\ge0$ and every
$u=(u_1,\dots,u_n)\in\Ci^n$,
\[
  \trdeg_{\Ci(t)}\Ci(t)\bigl(f_{u_1},\dots,f_{u_n}\bigr)\ \le\
  \trdeg_k k\bigl(u_1,\dots,u_n,\eC(u_1),\dots,\eC(u_n)\bigr),
\]
where the left side is computed in the field of Laurent series
$\Ci((t))$.
\end{theorem}

No independence hypothesis on $u$ is needed.

\begin{proof}
For $n=0$ there is nothing to prove.  We apply Theorem~A of
Section~\ref{sec:main} with $\mathbb F=\Fq$, $Q=q$, $C=\mathbb P^1$ with
affine coordinate $t$ (the curve variable $T$ of Section~\ref{sec:main}), and
the embedding $\Fq(t)\to\Ci$, $t\mapsto\theta$;
the marking is $a=\theta$, which is transcendental over $\Fq$, so
$a_i=\theta^{1/q^i}$.

\emph{The system.}  Put $e=(\eC(u_1),\dots,\eC(u_n))$ and let
$G=(g_{u_1},\dots,g_{u_n},1)^{\mathrm t}$.  By~\eqref{eq:leg},
$\sigma G=G^{(1)}=\Phi\,G$ with
\[
  \Phi(x,t)=\begin{pmatrix}(t-x_0^{\,q})\,I_n&(t-x_0^{\,q})\,x_Y\\0&1
  \end{pmatrix},\qquad
  \Phi(x,t)^{-1}=\begin{pmatrix}(t-x_0^{\,q})^{-1}I_n&-x_Y\\0&1
  \end{pmatrix},
\]
evaluated at $x_0=\theta$ and $x_Y=e$; this is an affine system, written with
the constant coordinate~$1$ as Section~\ref{subsec:main-setting} allows.  Both
matrices are regular at $t=a_i$ for every $i\ge0$, since
$a_i=\theta^{1/q^i}\ne\theta^q$; so the marking is good
(Definition~\ref{def:good}).  The single denominator $t-x_0^{\,q}$ does not
vanish at $(\theta,a_i)$ for any $i\ge0$, and $\Phi(\theta,a_i)$ is invertible,
so the matrices $\Phi^{\pm1}(x,t)$ form a regular parameter presentation of
the branch on the locus $X$ below.

\emph{The branch.}  Each $g_{u_i}$ converges on $|t|<\vth^q$, a disc
containing the closed unit disc and every $a_i$ (since
$|a_i|=\vth^{1/q^i}\le\vth$); so $G$ lies in the Gauss field of
$\mathbb P^1$ over $\Ci$.  Its branch values at the $a_i$ are its ordinary
values.  Indeed, write $\|h\|_\rho$ for the supremum of a power series $h$
on $|t|\le\rho$; for $\rho\ge1$ one has $\|\sigma h\|_\rho\le\|h\|_\rho^{\,q}$.
On $|t|\le\vth$ one has $|t-\theta^q|=\vth^q$, and the last coordinate of
$G$ is exact, so the iteration $H\mapsto\Phi^{-1}\sigma H$ of the local
continuation (Definition~\ref{def:continuation}) satisfies
$\|G-\Phi^{-1}\sigma H\|_\vth\le\vth^{-q}\|G-H\|_\vth^{\,q}$ for every column
$H$ whose last coordinate is $1$.  Started from a polynomial truncation of
$G$ of sufficiently high degree, so that $\|G-H\|_\vth<\vth^{q/(q-1)}$, it
therefore converges to $G$ uniformly on $|t|\le\vth$, and the value
of the branch at the marking is $G(\theta)=(-u_1,\dots,-u_n,1)$
by~\eqref{eq:leg}.  The same estimate holds, with the same constant, for
$\Phi(x,t)$ at every point $x$ of the fixed-marking fibre, because the
denominator $t-\theta^q$ does not involve $x_Y$; so the branch $G_x$ is
defined by the local continuation (Definition~\ref{def:continuation}) on a
neighbourhood of $\xi$ in that fibre, as Definition~\ref{def:good} requires.

\emph{The tuple.}  Take $\xi=(\theta,e,-u)$: the coordinate of the marking,
the coefficient data $e$ of $\Phi$ (the entry $\theta^q$ is a polynomial in
$\theta$), and the observation $y=(-u_1,\dots,-u_n)$ (the last entry $1$ of $G(\theta)$ is the appended constant coordinate).  Its locus $X$ over
$\Fq$ has
\[
  \dim X=\trdeg_{\Fq}\Fq(\theta,u,e)=1+\trdeg_kk(u,\eC(u)),
\]
because $\theta$ is transcendental over $\Fq$.  The functional degree is
\[
  D=\trdeg_{\Ci(t)}\Ci(t)(g_{u_1},\dots,g_{u_n})
   =\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n}),
\]
since $g_{u_i}=(t-\theta)f_{u_i}$; the field $\Ci(t)(f_{u_1},\dots,f_{u_n})$
lies in the fraction field of the Tate algebra, which is contained both in
the Gauss field and in $\Ci((t))$, so the two computations of $D$ agree.

\emph{Conclusion.}  The point $\xi$ lies in the incidence, since
$E(\xi)=y(\xi)-G_\xi(a)=0$, so the incidence germ at $\xi$ has dimension at
least $0$.  The inequality~\eqref{eq:main-ineq} of Theorem~A with $X_0=X$
gives $\dim X\ge1+D$, that is,
$\trdeg_kk(u,\eC(u))\ge\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n})$.
\end{proof}

\subsection{The Kummer input}

Let $\omega=f_{\pit}$; it satisfies $\omega^{(1)}=(t-\theta)\omega$.

\begin{proposition}\label{prop:kummer}
Let $\Fq$ be a finite field, $n\ge0$, and $u_1,\dots,u_n\in\Ci$.
\begin{enumerate}[label=(\alph*)]
\item If $\pit,u_1,\dots,u_n$ are linearly independent over $k$, then
$\omega,f_{u_1},\dots,f_{u_n}$ are algebraically independent over
$\Ci(t)$.
\item If $u_1,\dots,u_n$ are linearly independent over $k$, then
$f_{u_1},\dots,f_{u_n}$ are algebraically independent over $\Ci(t)$.
\end{enumerate}
\end{proposition}

The proof is given in Appendix~\ref{app:kummer}; we outline it.

\begin{proof}[Outline]
For (a) the base is a perfect field $F'\ni\theta$ containing the
$\eC(u_i)$, with the twist $\sigma$ on $F'(t)$; we take $F'=\Ci$.  A minimal algebraic
relation among $\omega,f_{u_1},\dots,f_{u_n}$ is a semi-invariant of an
affine twist; a semi-invariant of minimal degree is an additive polynomial
with twist-invariant coefficients; an inseparable additive relation is
reduced to a separable one because $t$ is a $p$-basis of $F'(t)$ fixed by
the twist; and an element of the fraction field of the Tate algebra fixed
by the twist lies in $\Fq(t)$ (Lemma~\ref{lem:R2}).  A final residue
computation at the poles turns the resulting linear relation over $\Fq(t)$
into a $k$-linear relation among $\pit,u_1,\dots,u_n$, which the hypothesis
excludes.  The functional transcendence of $\omega$ is proved elementarily,
and no theorem on the transcendence of numbers is used.  Part (b) follows
from (a) by a case distinction on whether $\pit$ lies in the $k$-span of
the $u_i$.
\end{proof}

When the $\eC(u_i)$ are algebraic, the statement over $\kbar(t)$ is part of
Papanikolas's theory: for his functions $\Omega$ and $L_\alpha$
\cite[\S6.1]{Pap08} it is \cite[Theorem~4.3.1(c), Proposition~4.3.3 and
Theorem~6.3.2(c)]{Pap08}, with \cite[Lemma~6.4.1]{Pap08} for general
logarithms; Hardouin gave a Kummer-type criterion
for difference equations in positive characteristic in Tannakian form
\cite[Theorem~2.1 and \S3]{Har}.

\subsection{Proofs of \texorpdfstring{Theorem~\ref{thm:DS} and
Corollary~\ref{cor:tower}}{Theorem 1 and Corollary 1}}

\begin{proof}[Proof of Theorem~\ref{thm:DS}]
Let $u_1,\dots,u_n$ be linearly independent over $k$.  By
Proposition~\ref{prop:kummer}(b) the left side of Theorem~\ref{thm:leg} is
$n$, so $\trdeg_kk(u,\eC(u))\ge n$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:tower}]
Theorem~\ref{thm:DS} with $n=1$ and $u_1=1$ gives that $\eC(1)$ is
transcendental over $k$; so $1$ and $\eC(1)$ are linearly independent over
$k$.  Theorem~\ref{thm:DS} with $n=2$ and $(u_1,u_2)=(1,\eC(1))$ gives
$\trdeg_kk(\eC(1),\eC(\eC(1)))\ge2$.
\end{proof}

\section{Part II: the finite places, and every place}
\label{sec:partII}

\subsection{Setting}
Let $P\in A$ be monic irreducible of degree $d$, let $v$ be the place it
defines, with $v(P)=1$ and $|x|=\exp(-v(x))$, and let $\Cv$ be the
completion of an algebraic closure of $k_v$, with the valuation extended.
Put $c_v=1/(q^d-1)$ and $L_i=\prod_{j=1}^i(\theta-\theta^{q^j})$, $L_0=1$.

\begin{lemma}\label{lem:vD}
$v(D_i)=(q^i-q^{i\bmod d})/(q^d-1)$ and $v(L_i)=\lfloor i/d\rfloor$.
Consequently $e_{C,v}(u)=\sum_iu^{q^i}/D_i$ converges exactly on $v(u)>c_v$
and $\log_{C,v}(y)=\sum_iy^{q^i}/L_i$ exactly on $v(y)>0$; on $v>c_v$ they
are mutually inverse additive isometries, and $e_{C,v}$ has no nonzero
period.
\end{lemma}

\begin{proof}
$X^{q^i}-X$ is square-free, so $v(\theta^{q^i}-\theta)$ is $1$ if $d\mid i$
and $0$ otherwise; sum the recurrences $D_i=(\theta^{q^i}-\theta)D_{i-1}^q$
and $L_i=(\theta-\theta^{q^i})L_{i-1}$.  On $v>c_v$ the first term of each
series strictly dominates the others.

As formal series, $\log_C$ is the compositional inverse of $\eC$
\cite[\S1.2.2]{Pap08}.  Indeed, the $\Fq$-linear series with linear
coefficient $1$ form a group under composition (solve for the coefficients
recursively), so $\eC$ has an inverse $m(X)=\sum_im_iX^{q^i}$ with
$m_0=1$.  The first recurrence says $\eC(\theta X)=\theta\eC(X)+\eC(X)^q$;
applying $m$ and substituting $X=m(Y)$ gives $m(\theta Y+Y^q)=\theta m(Y)$,
that is, $m_i(\theta-\theta^{q^i})=m_{i-1}$ for $i\ge1$, so $m_i=1/L_i$.
Next, $v(D_i)\le(q^i-1)c_v$ by the formula above, and
$v(L_i)\le(q^i-1)c_v$ because $q^i-1\ge(q^d-1)\lfloor i/d\rfloor$.  Hence, for $v(u)>c_v$ and
$v(y)>c_v$, the terms of the double series
\[
  \sum_{i,j\ge0}L_j^{-1}D_i^{-q^j}u^{q^{i+j}}
  \qquad\text{and}\qquad
  \sum_{i,j\ge0}D_j^{-1}L_i^{-q^j}y^{q^{i+j}}
\]
have valuations at least $q^{i+j}(v(u)-c_v)+c_v$ and
$q^{i+j}(v(y)-c_v)+c_v$, which tend to infinity.  Summing over $i$ first
gives $\log_{C,v}(e_{C,v}(u))$ and $e_{C,v}(\log_{C,v}(y))$, and summing
over each diagonal $i+j=N$ gives $u$ and $y$, by the two formal identities.
\end{proof}

Theorem~\ref{thm:vadic} is stated in Section~\ref{subsec:finite-intro}.
The independence field there is $k$, not $k_v$ or $\Fq$: for an algebraic
$u\ne0$ of large valuation, $u$ and $\theta u$ are linearly independent over
$\Fq$, but $e_{C,v}(\theta u)=\theta e_{C,v}(u)+e_{C,v}(u)^q$, so the
two-term list has transcendence degree at most one.

\subsection{Outline of the proof}

The complete proof is given in Appendix~\ref{app:vadic}; this subsection
describes its structure.
The backward argument at $v$ selects approximation loci at two
scales in place of Lemma~\ref{lem:approx}. It uses the residue
argument of Steps~1 and~2 of the proof of Lemma~\ref{lem:G2}
and a finite-place separation estimate. Choose a $k$-basis among
the $u_i$. The rank-zero case is immediate, so we may assume
this basis is the given list and $n\ge1$.

\emph{A Gauss point at $v$.}  As in Part~I, an affinoid Noether
normalization at the numerical point and an embedding over its Gauss point
produce a point $p_*$ whose evaluation kernel is a prescribed minimal prime,
isolated over every complete field containing the completed algebraic
closure, with a finite and explicit number of points over the Gauss
parameters.

\emph{A sharp effective distance lemma.} Let $Y$ be irreducible
of degree $H$ over a finite field $\kappa$, dominant over the
coordinates $B$ of the marked base $\mathbf b=(\theta,z_1,\ldots,z_h)$,
with Gauss variables $z_i$. Let $X$ denote the remaining coordinates
and $f\in\kappa[B,X]$ have degree at most $D\ge1$ and be nonzero
on $Y$. For $p=(\mathbf b,x)\in Y$ put $M=HD$ and
$R=\max(0,-v(x))$. If $T=v(f(p))>M+(M-1)R$, there is a point
$(\mathbf b,x')\in Y\cap V(f)$ with $v(x'-x)\ge(T-(M-1)R)/M$
on a $\kappa$-irreducible component of degree at most $HD$
dominant over the base.
The denominator is $HD$, and the lemma requires neither smoothness
nor separability. Each failed test cuts the dimension until a stage
passes.

\emph{Transfer between two scales.} Put $Q=q^N$ with
$[\kappa:\Fq]\mid N$, and let $\zeta$ be the residue lift of
$\theta$ in $\kappa$. Residue independence in the Gauss variables
first gives the valuation of each nonzero coefficient sum.
Since $v(\theta^{1/Q}-\zeta)=1/Q$, the short range of shifted
powers gives distinct valuations modulo the value group of the
field of $p_*$. This bounds each coefficient of the cleared
polynomial.
At $\theta^{1/q^s}$, $s=N^5$,
the same powers are integral.  After we divide out the common
denominator and restore the tails, the $q^s$-th power passes the test
for vanishing on the approximation locus (Lemma~\ref{lem:H-second}).

\emph{Stabilization.} Cartier operators bound the spaces of equations at
each scale. Take the components of the absolute models over $\kappa$
before passing to the generic fibre. Successive closed cuts using
Heintz's corrected binary B\'ezout inequality bound the degree uniformly
in the number of equations. Coordinate projections of the absolute
models bound the relative closed-point degrees, and a plateau lemma
stabilizes the models.

\emph{Carlitz arithmetic.}  Heights over the function field, a polynomial
small-height obstruction, cyclotomic inertia at auxiliary primes of large
degree, and the fullness of Kummer translations exclude short Carlitz
relations along the orbit.

\emph{The joint slice.}  Both isolated slices are placed in one algebraic
model of bounded degree, omitting the equation that relates their
coordinates by the long Frobenius power, which is imposed only at the
selected point.  A purely inseparable coordinate projection of degree
$q^\ell$ cannot lie in a model of smaller degree (Lemma~\ref{lem:G1}, in
the form of a hypersurface whose equation is $U'=U^{q^\ell}$), so
$q^\ell\le q^{O(N^2)}$ with $\ell=N^4$, a contradiction for large $N$.
In the joint slice the projection and degree are taken over $\Fbar$,
and in the stabilization they are taken over $\kappa$
\cite[Remark~2 and Lemma~2]{Hei83}.

\emph{Inputs.}  Affinoid Noether normalization, the affinoid
Nullstellensatz and the description and dimension of the image of a finite
affinoid morphism (Theorem~\ref{thm:affinoid} and the discussion
following it), elementary commutative
algebra \cite{AM69}, and Heintz's degree theory
\cite[Theorem~1, Remark~2, Lemma~2]{Hei83}, with the correction \cite{Hei85}.  For the Carlitz module the
coefficient curve is the line, and an elementary count of the elements of
$\mathbb F_{q^m}$ of degree $m$ replaces the Weil bound for curves over finite
fields \cite[Theorem~5.10]{Ros02} that a general coefficient curve would
need.

\subsection{Credit for \texorpdfstring{Theorem~\ref{thm:vadic}}{Theorem 2}}
Theorem~\ref{thm:vadic} is a $v$-adic analogue of Denis's conjecture
\cite{Den95,Pel17}. For algebraic exponential images on the inverse disc,
Bosser's $P$-adic Baker theorem \cite{Bos15} gives linear independence over
$\kbar$. Adam and Denis claim algebraic independence in this case for
$k$-linearly independent weight-one logarithms at every finite place
\cite[Th\'eor\`eme~2, p.~2]{AD25}. Their algebraic arguments are the
exponential images $e_{C,v}(u_i)$. Theorem~\ref{thm:vadic} bounds the
joint transcendence degree for arbitrary inputs in the stated disc.
For algebraic data, the $v$-adic criterion of Chen \cite{Che25} and Matsuzuki's
$v$-adic form of Papanikolas's equality \cite[Theorem~4.4]{Mat26} hold at
every finite place; Matsuzuki also proves algebraic independence for
$v$-adic Carlitz multiple polylogarithms at places of degree one
\cite[Theorem~1.1]{Mat26}.  Chang, Wei and Yu \cite{CWY24} treat $v$-adic
periods of CM Carlitz motives. For weight grading at finite places,
see Adam and Estienne \cite[viXra:2609.0043v1, \S1.2]{AE26}.

\subsection{Coherent Gauss branches and the incidence formula at every place}
\label{subsec:everyplace}

Let $\mathbb F$ be a finite field with $Q$ elements, let $C/\mathbb F$ be a
smooth geometrically integral projective curve, let $a$ be a geometric
generic point of $C$ (the marking of $\xi$), and let $w$ be a place of
$\mathbb F(a)$, finite or infinite.  Write $\mathbb C_w$ for the completion of an algebraic closure of
the completion of $\mathbb F(a)$ at $w$.  We use a fixed affine chart of $C$
containing the finite orbit of the centre of the place (only finitely many
points have to be avoided), and write $a_i=a^{1/Q^i}$ in its coordinates.
Let $\cG_w$ be the completion of $\mathbb C_w(C)$ for the generic Gauss
valuation.  Its residue field is $\overline{\mathbb F}(C)$; the
automorphism $\sigma$ raises coefficients to the $Q$-th power, fixes
$\mathbb F(C)$, and satisfies $\|\sigma h\|=\|h\|^Q$.

Let $x$ be a tuple of parameters containing the coordinates $a(x)$ of the
marking, and let $\Phi(x,t)\in\GL_n(\overline{\mathbb F}(x)(C))$ be a
rational matrix, defined together with its inverse at the points used
below (that is, at $(\xi,t)$, hence generically on $X\times C$).  Fix a numerical tuple $\xi$, and let $g\in\cG_w^n$ satisfy
\begin{equation}\label{eq:gauss-system}
  \sigma g=\Phi(\xi,t)\,g .
\end{equation}
Assume that $\Phi(\xi,t)$ and its inverse are regular at every $a_i$,
including $i=0$.  The tuple $x$ may contain further independent or dependent
parameters; besides the marking and the coefficients needed to specify
$\Phi$, it contains an output $y(x)\in\Aff^n$.  Affine Frobenius equations
are included by adjoining a constant coordinate~$1$.

\emph{Coherent values.}  Take a rational vector $R_0$, with coefficients
algebraic over the marked function field, sufficiently close to $g$ in the
Gauss norm, and put $R_{j+1,x}(t)=\Phi(x,t)^{-1}\sigma R_{j,x}(t)$.  For $x$
near $\xi$ with $a(x)=a$ the limits
\begin{equation}\label{eq:coherent}
  g_x(t)=\lim_{j\to\infty}R_{j,x}(t),\qquad
  g_{x,i}=\lim_{j\to\infty}R_{j,x}(a_i)
\end{equation}
exist (for finitely many initial $j$ an expression may be undefined at a
given point, and the limits use the eventually defined ones), they do not
depend on the seed, and they satisfy $g_{x,i+1}^{[Q]}=\Phi(x,a_i)g_{x,i}$,
where $[Q]$ is the coordinatewise $Q$-th power; this is
Lemma~\ref{lem:B-coherent} below, which also makes ``sufficiently close''
and ``near $\xi$'' precise.  We call the $g_{x,i}$ the \emph{coherent Gauss
values}, and $g$ a \emph{coherent Gauss branch}.  The coherent values are
characterized by the recursion and a boundary condition: a sequence
$(\gamma_i)_{i\ge0}$ with $\gamma_{i+1}^{[Q]}=\Phi(x,a_i)\gamma_i$ and
$\|\gamma_i-g_{x,i}\|<K^{-1/(Q-1)}$ for all large $i$, with $K$ as in
Lemma~\ref{lem:B-coherent}, is the sequence of coherent values
(Lemma~\ref{lem:B-coherent}(4)).

\begin{thmB}[the incidence formula at every place]
\label{thm:everyplace}
Suppose $y(\xi)=g_{\xi,0}$.  Let $X$ be the irreducible locus of $\xi$ over
$\overline{\mathbb F}$, and put
\[
  m=\dim X,\qquad D=\trdeg_{\mathbb C_w(C)}\mathbb C_w(C)(g).
\]
On the fixed-marking fibre $X_a$ put
$\cI=\{x:y(x)=g_{x,0}\}$.  Then every irreducible local analytic component
of $\cI$ through $\xi$ has dimension $m-1-D$.  In particular, if $p_0$ is
this local dimension, then
\begin{equation}\label{eq:everyplace}
  \dim X=1+D+p_0 .
\end{equation}
Locally, the incidence is cut out, set-theoretically, by $D$ linear
combinations of the comparison equations.
\end{thmB}

\begin{remark}\label{rem:everyplace}
(1) There is no hypothesis on whether the place $w$ is finite or infinite,
and none that the numerical parameters are algebraic.  (2) At the infinite
place, \eqref{eq:everyplace} is the formula~\eqref{eq:main} of Theorem~A for
the same class of branches.  The proof in Section~\ref{subsec:everyplace-proof} deduces Theorem~B from
Theorem~A, so the cut-out is in fact by $D$ observation coordinates, and,
when the coefficients of $\Phi$ lie in $\mathbb F$, the
inequality~\eqref{eq:main-ineq} holds at every place.
(3) Theorem~B concerns a given Gauss solution $g$, with
$D$ its functional transcendence degree; it says nothing about which $D$
occurs.  Theorems~\ref{thm:twoplace}, \ref{thm:motivic}
and~\ref{thm:packet} compute $D$ in the cases treated below.
\end{remark}

\subsection{Proof of Theorem~B}
\label{subsec:everyplace-proof}

Theorem~B is Theorem~A at the place $w$.  Theorem~A is stated, and proved
in Appendix~\ref{app:thmA}, for an arbitrary embedding of the field
$c=\mathbb F(C)$ of the marking into $\Ci$: the place of $c$ induced by the
embedding is an arbitrary closed point $P_a$ of $C$ (Lemma~\ref{lem:A-limit}
and Lemma~\ref{lem:A-interp} use only that the marking is generic and that
its residue field is finite).  The proof therefore consists of three
identifications: of the complete field $\mathbb C_w$ with $\Ci$, of the
coherent values with the local continuation, and of the locus over
$\overline{\mathbb F}$ with a locus over a finite field.

\begin{lemma}\label{lem:B-fields}
Let $w$ be a place of $\mathbb F(a)$.  There are a field isomorphism
$\psi\colon\mathbb C_w\to\Ci$ and a real number $\lambda>0$ with
$|\psi(z)|=|z|^\lambda$ for all $z\in\mathbb C_w$.
\end{lemma}

\begin{proof}
Let $\pi\in\mathbb F(a)$ have $w(\pi)=1$.  Since $\pi$ is not constant,
$\mathbb F(a)$ is a finite extension of $\Fp(\pi)$, and $w$ restricts to the
$\pi$-adic valuation of $\Fp(\pi)$; so the completion $\mathbb F(a)_w$ is a
finite extension of the closure $\Fp((\pi))$ of $\Fp(\pi)$, and an
algebraic closure $\Omega_w$ of $\mathbb F(a)_w$ is an algebraic closure of
$\Fp((\pi))$.  Likewise $\ki=\Fq((1/\theta))$ is finite over
$\Fp((1/\theta))$, and an algebraic closure $\Omega_\infty$ of $\ki$ is one of
$\Fp((1/\theta))$.  The map $\pi\mapsto1/\theta$ is an isomorphism
$\Fp((\pi))\to\Fp((1/\theta))$ with $|\psi(z)|=|z|^\lambda$, where
$\lambda=\log\vth/\log|\pi|^{-1}$.  It extends to an isomorphism
$\psi\colon\Omega_w\to\Omega_\infty$ of algebraic closures, and
$z\mapsto|\psi(z)|^{1/\lambda}$ is an absolute value on $\Omega_w$ extending
that of $\Fp((\pi))$; since an absolute value of a complete field extends
uniquely to an algebraic extension \cite[Chapter~II, Theorem~4.8]{Neu99},
$|\psi(z)|=|z|^\lambda$ on $\Omega_w$.  So $\psi$ is uniformly continuous in
both directions and extends to the completions.
\end{proof}

Fix $\psi$ and $\lambda$.  Applied to coefficients, $\psi$ maps
$\mathbb C_w\otimes_{\mathbb F}\mathbb F(C)$ onto $\Ci\otimes_{\mathbb F}
\mathbb F(C)$, and by the definition of the Gauss norm
(Lemma~\ref{lem:A-gauss}) $\|\psi f\|=\|f\|^\lambda$; so it extends to a
ring isomorphism $\psi\colon\cG_w\to\cG_{\Ci}(C)$, and $\psi\sigma=\sigma\psi$,
because $\psi(z^Q)=\psi(z)^Q$.  We identify $\overline{\mathbb F}\subset\mathbb C_w$
with its image in $\Ci$ through $\psi$ (so in particular $\mathbb
F\subset\Ci$), so that $\iota'=\psi|_{\mathbb F(a)}$ is an embedding of
$c=\mathbb F(C)\cong\mathbb F(a)$ into $\Ci$ in the sense of
Section~\ref{subsec:main-setting}, with marking $a'=\psi(a)$, and
$\psi(a_i)=a'_i$, because $Q^i$-th roots are unique.  Polynomials over
$\mathbb F$ satisfy $P(\psi(x))=\psi(P(x))$, so a tuple and its image under
$\psi$ have the same locus over $\mathbb F$ and over $\overline{\mathbb F}$.
On analytic spaces, $\psi$ maps the Tate algebra $\mathbb C_w\langle
Z_1,\dots,Z_N\rangle$ isomorphically onto $\Ci\langle Z_1,\dots,Z_N\rangle$,
the closed unit polydisc onto the closed unit polydisc, and the rational
domain $\{|f_i|\le r_i|f_0|\}$ onto $\{|\psi f_i|\le r_i^\lambda|\psi
f_0|\}$; hence it induces ring isomorphisms between affinoid algebras of
corresponding affinoid neighbourhoods and between the analytic local rings
at corresponding points, which preserve Krull dimensions and minimal primes.

\emph{The coefficient field.}  The coefficients of $\Phi$ and $\Phi^{-1}$
lie in a finite extension $\mathbb F_1=\mathbb F(\beta)$ of $\mathbb F$; let
$\mu\in\mathbb F[Z]$ be the minimal polynomial of $\beta$.  Writing each
coefficient as $\sum_kc_k\beta^k$ with $c_k\in\mathbb F$ and replacing
$\beta$ by a new coordinate $x_\beta$ gives matrices $\Phi'(x,x_\beta,t)$
and $\Phi'^{-1}(x,x_\beta,t)$ rational over $\mathbb F$ with
$\Phi'(x,\beta,t)=\Phi(x,t)$.  Put $\xi'=(\xi,\beta)$, and let $X'$ be the
locus of $\xi'$ over $\mathbb F$.

\begin{lemma}\label{lem:B-locus}
$\dim X'=\dim X$, and there is a Zariski open neighbourhood $U_0$ of $\xi'$
in the affine space such that $(X'\otimes_{\mathbb F}\overline{\mathbb
F})\cap U_0=(X\times\{\beta\})\cap U_0$ as reduced subschemes.  In particular, for every complete algebraically closed field
$\Omega\supseteq\mathbb C_w$ the points of $X'(\Omega)$ in $U_0$ are the
points $(x,\beta)$ with $x\in X(\Omega)$ and $(x,\beta)\in U_0$; since
$U_0$ is Zariski open and contains $\xi'$, the reduced analytic germs at
$\xi'$ of $X'_a$ and of $X_a\times\{\beta\}$ coincide.
\end{lemma}

\begin{proof}
Since $\beta$ is algebraic, $\trdeg_{\mathbb F}\mathbb F(\xi')=
\trdeg_{\overline{\mathbb F}}\overline{\mathbb F}(\xi)$.  The variety $X'$ is
geometrically reduced, $\mathbb F$ being perfect, and its geometric
components are the conjugates $\tau Z$, $\tau\in\mathrm{Gal}(\overline{\mathbb
F}/\mathbb F)$, of the locus $Z=X\times\{\beta\}$ of $\xi'$ over
$\overline{\mathbb F}$; all have dimension $\dim X$.  If $\xi'\in\tau Z$,
then $Z\subseteq\tau Z$, since $Z$ is the smallest closed set over
$\overline{\mathbb F}$ containing $\xi'$, and so $\tau Z=Z$.  The union $Y$
of the components other than $Z$ is therefore closed and misses $\xi'$; take
$U_0$ its complement.  A reduced analytic germ over an
algebraically closed complete field is determined by its set of points
(Theorem~\ref{thm:affinoid}(b)), which gives the last assertion.
\end{proof}

\begin{lemma}[coherent values]\label{lem:B-coherent}
In the setting of Section~\ref{subsec:everyplace} there are $\rho>0$ and
$K\ge1$ such that, with $\kappa=K^{-1/(Q-1)}$ and
$U=\{x\in X(\mathbb C_w):\|x-\xi\|\le\rho\}$, the following holds.
\begin{enumerate}[label=(\arabic*)]
\item For $x\in U$ the matrices $\Phi(x,t)^{\pm1}$ are defined, regular at
every $a_i$, and $\|\Phi(x,t)^{-1}\|\le K$, $\|\Phi(x,a_i)^{-1}\|\le K$ for
all $i\ge0$.
\item For $x\in U$ there is $g_x\in\cG_w^n$ with $\sigma g_x=\Phi(x,t)g_x$,
$g_\xi=g$ and $\|g_x-g\|<\kappa$.  For every rational
$R_0\in\mathbb C_w(C)^n$ with $\|R_0-g\|<\kappa$ (such $R_0$ with
coefficients algebraic over $\mathbb F(a)$ exist), the iterates $R_{j,x}$
converge to $g_x$; for each $i$ the value $R_{j,x}(a_i)$ is defined for all
large $j$; and $g_{x,i}=\lim_jR_{j,x}(a_i)$ exists and does not depend on
$R_0$.
\item $g_{x,i+1}^{[Q]}=\Phi(x,a_i)g_{x,i}$ for $i\ge0$.
\item Let $\gamma'_{i+1}{}^{[Q]}=\Phi(x,a_i)\gamma'_i$ for $i\ge0$.  If
$\|\gamma'_i-g_{x,i}\|<\kappa$ for all large $i$, or if
$\limsup_k\|R_0(a_k)-\gamma'_k\|<\kappa$ for some rational $R_0$ with
$\|R_0-g\|<\kappa$, then $\gamma'_i=g_{x,i}$ for all $i$.
\item The coordinates of $g_x$ and the values $g_{x,i}$ are analytic on $U$,
Lipschitz with constants independent of $i$.  If $P(T,Y)$ is a polynomial in
$Y$ whose coefficients are finite sums $\sum_kc_ke_k$, $c_k\in\mathbb C_w$,
and $P(T,g)\ne0$, then $|P(a_i,g_{\xi,i})|\to\|P(T,g)\|$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:B-fields} we may replace $\mathbb C_w$ by $\Ci$, $a$ by
$a'=\psi(a)$, the data by their images under $\psi$, and every norm by its
$\lambda$-th power; every assertion is invariant under this replacement.  By
Lemma~\ref{lem:B-locus}, points $x\in X$ near $\xi$ correspond to points
$(x,\beta)\in X'$ near $\xi'$, and $\Phi(x,t)=\Phi'(x,\beta,t)$.  Since
$\Phi'(\xi',T)$ and its inverse are regular at every $a_i$, the marking is
good for $\sigma g=\Phi'(\xi',T)g$, and Lemma~\ref{lem:A-goodden} gives a
regular parameter presentation $\Phi'^{\pm1}=\Delta^{-1}N^\pm$ on $X'$, with
$\Delta$ and the entries of $N^\pm$ finite sums $\sum_k\nu_k(x)e_k$,
$\nu_k\in\mathbb F[x]$, $e_k\in\mathbb F[C^{\mathrm{aff}}]$.  Let $\mathcal P$,
$w_0$, $M_0$, $c$, $s_\kappa$ and $\rho_{\mathcal P}$ be as in
Lemma~\ref{lem:A-seed}, built at $\xi'$, and write $R_P$ for the constant
$R_0$ of (P1) there (here $R_0$ denotes a seed).

\emph{The two presentations agree.}  Write an entry of the given $\Phi$ (or
$\Phi^{-1}$) as $N_B/D_B$ with $N_B,D_B$ polynomial over $\mathbb F$ in
$(x,x_\beta)$ and the affine coordinates.  The polynomial
$N^\pm D_B-N_B\Delta$ vanishes at $(\xi',t)$, which is generic on $X'\times C$,
so it vanishes on $X'\times C$, and $N^\pm(x',T)D_B(x',T)=N_B(x',T)\Delta(x',T)$
in $\Ci\otimes\mathbb F[C^{\mathrm{aff}}]$ for every $x'\in X'(\Ci)$.  On
$\mathcal P$, $\|\Delta(x',T)\|=|\Delta_\kappa(x')|\ge s_\kappa$, and
$\|D_B(x',T)\|=\|D_B(\xi',T)\|\ne0$ for $\|x'-\xi'\|$ small.  So for such
$x'$ the two matrices coincide in $\GL_n(\Ci(C))$, and the iterations of
Section~\ref{subsec:everyplace} and of Lemma~\ref{lem:A-seed} use the same
matrices.

\emph{Choice of $\rho$ and $K$.}  For $(x',w_0)\in\mathcal P$:
$\|\Phi'(x',T)^{\pm1}\|\le M_0$ by Lemma~\ref{lem:A-seed}(1);
$|\Delta(x',a_i)|=|\Delta_\kappa(x')|\,|\widehat\Delta(x',a_i)|\ge
s_\kappa c^{-1}$ by (P2) and Lemma~\ref{lem:A-seed}(2) with $N=1$; and each
entry of $N^-(x',a_i)$ is $\sum_k\nu_k(x')e_k(a_i)$ with
$|e_k(a_i)|=|e_k(a)|^{1/Q^i}\le\max(1,|e_k(a)|)$ and $|\nu_k(x')|\le
\max(1,R_P)^{\deg\nu_k}$ by (P1).  So $\Phi'(x',a_i)^{-1}$ is defined and bounded uniformly in $i$ and $x'$;
let $K_1\ge\max(1,M_0)$ bound it, and put $K=2K_1$.  The margin is used
only in~(4).  By
Lemma~\ref{lem:A-seed}(0),(1),(4), there is $\rho\le\rho_{\mathcal P}$ such
that $\|x-\xi\|\le\rho$ implies $((x,\beta),w_0)\in\mathcal P$, the
agreement above, and $\|g_{(x,\beta),w_0}-g\|<\kappa$.  Put
$g_x=g_{(x,\beta),w_0}$ and $\gamma_i(x)=g_x(a_i)$, the local continuation
and its values.  This proves (1) and the first sentence of (2); the
recursion $\gamma_{i+1}^{[Q]}=\Phi(x,a_i)\gamma_i$ is
Lemma~\ref{lem:A-seed}(6).  Seeds with algebraic coefficients exist because
$\overline{\mathbb F(a)}\otimes_{\mathbb F}\mathbb F(C)$ is dense in
$\cG_{\Ci}(C)$ (Lemma~\ref{lem:A-gauss}, and density of $\overline{\mathbb
F(a)}$ in $\Ci$).

\emph{Transport along the orbit.}  For $x\in U$ and $i\ge0$ put
$T_i(z)=\Phi(x,a_i)^{-1}z^{[Q]}$ on $\Ci^n$.  Each $T_i$ is additive, and
$\|T_i(z)\|\le K\|z\|^Q$.  If $S\in\Ci(C)^n$ is regular at $a_{i+1}$, then
$\sigma S$ is regular at $a_i$ and $(\sigma S)(a_i)=S(a_{i+1})^{[Q]}$, because
$f(a_{i+1})^Q=f(a_i)$ for $f\in\mathbb F[C^{\mathrm{aff}}]$.  By induction on
$j$, if $R_0$ is regular at $a_{i+j}$ then $R_{j,x}$ is regular at $a_i$ and
\begin{equation}\label{eq:B-transport}
  R_{j,x}(a_i)=T_i\circ T_{i+1}\circ\dots\circ T_{i+j-1}\bigl(R_0(a_{i+j})\bigr),
  \qquad\gamma_i=T_i\circ\dots\circ T_{i+j-1}(\gamma_{i+j}).
\end{equation}
The points $a_k$ are pairwise distinct (Lemma~\ref{lem:G0}) and $R_0$ has
finitely many poles, so $R_0$ is regular at $a_k$ for $k\ge k_0$.

\emph{Proof of (2).}  In the Gauss norm,
$R_{j,x}-g_x=\Phi^{-1}_{(j)}(x,T)\,\sigma^j(R_0-g_x)$ has norm at most
$K^{1+Q+\dots+Q^{j-1}}\|R_0-g_x\|^{Q^j}=\kappa(\|R_0-g_x\|/\kappa)^{Q^j}$, and
$\|R_0-g_x\|\le\max(\|R_0-g\|,\|g-g_x\|)<\kappa$; so $R_{j,x}\to g_x$.  For
the values, let $\varepsilon>0$ and choose $N$ with $\|G_{x,w_0,N}-g_x\|\le
\varepsilon$ and $\|G_{x,w_0,N}(a_k)-\gamma_k\|\le\varepsilon$ for all $k$
(\eqref{eq:A-unif}).  Each coordinate of the rational vector
$f=R_0-G_{x,w_0,N}$ is $0$ or satisfies $|f_m(a_k)|\to\|f_m\|$
(Lemma~\ref{lem:A-limit}), so
\[
  \limsup_{k\to\infty}\|R_0(a_k)-\gamma_k\|\le\max(\|R_0-g_x\|,\varepsilon).
\]
Taking $\varepsilon<\kappa$, there are $\kappa'<\kappa$ and $k_1\ge k_0$ with
$\|R_0(a_k)-\gamma_k\|\le\kappa'$ for $k\ge k_1$.  By~\eqref{eq:B-transport}
and the additivity of the $T_k$, for $i+j\ge k_1$
\[
  \|R_{j,x}(a_i)-\gamma_i\|\le K^{1+Q+\dots+Q^{j-1}}(\kappa')^{Q^j}
  =\kappa(\kappa'/\kappa)^{Q^j}\longrightarrow0\quad(j\to\infty).
\]
So $g_{x,i}=\lim_jR_{j,x}(a_i)$ exists and equals $\gamma_i=g_x(a_i)$, for
every admissible $R_0$.

\emph{Proof of (3)--(5).}  (3) is the recursion of the $\gamma_i$.  For (4),
in the first case $\delta_i=\|\gamma'_i-g_{x,i}\|$ satisfies, by the same
transport with the bound $K_1=K/2$ for $\|\Phi(x,a_k)^{-1}\|$,
$\delta_i\le K_1^{1+Q+\dots+Q^{j-1}}\delta_{i+j}^{Q^j}
=2^{-(1+Q+\dots+Q^{j-1})}\kappa\,(\delta_{i+j}/\kappa)^{Q^j}
\le2^{-(1+Q+\dots+Q^{j-1})}\kappa$ for all large $j$, so $\delta_i=0$; in the
second case the estimate of the proof of (2), with $\gamma'$ in place of
$\gamma$, gives $\lim_jR_{j,x}(a_i)=\gamma'_i$, and this limit is $g_{x,i}$.  (5) is Lemma~\ref{lem:A-seed}(1) and
Lemma~\ref{lem:A-limit}, since $g_{x,i}=g_x(a_i)$.
\end{proof}

\begin{proof}[Proof of Theorem~B]
By Lemma~\ref{lem:B-coherent}(2), the hypothesis $y(\xi)=g_{\xi,0}$ says that
$y(\xi)$ is the value at the marking of the local continuation $g_x$ at
$x=\xi$, and on $U$ the incidence is $\cI\cap U=\{x\in X_a\cap U:\
y(x)=g_x(a_0)\}$.  Apply $\psi$ (Lemma~\ref{lem:B-fields}) and pass to
$\xi'$ (Lemma~\ref{lem:B-locus}).  The result is an instance of
Section~\ref{sec:main}: the finite field $\mathbb F$ with $Q$ elements, the
curve $C$, the embedding $\iota'$ of $c$ into $\Ci$ with marking $a'$, the
system $\sigma g=\Phi'(x',T)g$, rational over $\mathbb F$, with the given
branch $\psi(g)$, and the tuple $\psi(\xi')$, which contains the marking, all
the coefficient data, the further parameters and the observation
$y=\psi(g_{\xi,0})=\psi(g)(a')$.  The marking is good, by the hypothesis of
Theorem~B and $\Phi'(\xi',T)=\Phi(\xi,t)$.  The locus of $\psi(\xi')$ over
$\mathbb F$ is $X'$, of dimension $m$; the functional transcendence degree is
\[
  \trdeg_{\Ci(C)}\Ci(C)(\psi g)=\trdeg_{\mathbb C_w(C)}\mathbb C_w(C)(g)=D,
\]
because $\psi$ is a field isomorphism $\cG_w\to\cG_{\Ci}(C)$ carrying
$\mathbb C_w(C)$ onto $\Ci(C)$.  By Lemma~\ref{lem:B-coherent}(2) and the
agreement of presentations in its proof, $\psi$ carries the incidence
$\cI\cap U$ onto the incidence of Theorem~A on the fixed-marking fibre of
$X'$ near $\psi(\xi')$, and by Lemma~\ref{lem:B-locus} and the paragraph
after Lemma~\ref{lem:B-fields}, $\psi$ induces an isomorphism of the analytic local rings of the
reduced germs at $\xi$ and at $\psi(\xi')$.  Theorem~A now gives: every
local irreducible component of $\cI$ at $\xi$ has dimension $m-1-D$;
$m=1+D+p_0$; and there is a set $I$ of $D$ observation coordinates with
$\{y-g_{x,0}=0\}=\{(y-g_{x,0})_I=0\}$ as germs at $\xi$ on $X_a$.  A
coordinate is a linear combination of the comparison equations, which gives
the last sentence of Theorem~B.
\end{proof}

The proof gives more than the statement of Theorem~B: the cut-out is by
$D$ observation coordinates; and when the coefficients of $\Phi$ lie in
$\mathbb F$, the inequality~\eqref{eq:main-ineq} holds at $w$ for every
algebraic locus $X_0$ over $\mathbb F$ containing $\xi$ that carries a
regular parameter presentation, by Lemma~\ref{lem:B-fields} and
Theorem~A.

\subsection{Two places, and \texorpdfstring{$t$}{t}-motives}
\label{subsec:twoplace}

Let $K=\kbar(t)$ and $k_c=\Fbar(t)$, let $\Theta\in\GL_r(K)$, and let $\sigma$
raise coefficients to the $q$-th power.  For a place $w$ of $k$ let $\cG_w$
be the Gauss completion of $\mathbb C_w(t)$, with the embedding of the common
algebraic coefficient field into $\mathbb C_w$ understood.

\begin{lemma}\label{lem:invsub}
Let $\cG$ be the Gauss completion of $\mathbb C_w(t)$; its residue field is
$k_c$, canonically lifted to a subfield.  Let $T(v)=C\sigma(v)$ on $\cG^m$
with $C\in\GL_m(k_c)$.  Every finite-dimensional $\cG$-subspace $U$ of
$\cG^m$ with $T(U)=U$ is defined over $k_c$.
\end{lemma}

\begin{proof}
Both $C$ and $C^{-1}$ have operator norm one.  Represent $U$ by a
normalized Plücker vector, using a maximal minor of a basis matrix to put
it in a unit-norm affine chart of the Grassmannian.  Reduction gives a
subspace $\overline U$ of the same dimension, invariant under the reduced
transformation, and its constant-coefficient lift $U_0$ is invariant under
$T$.  For the projective exterior-product distance of the two Plücker
points, $C$ preserves the distance and $\sigma$ raises it to the $q$-th
power; hence $d(U,U_0)=d(U,U_0)^q$.  The common reduction gives
$d(U,U_0)<1$, so $d(U,U_0)=0$.
\end{proof}

No finite-order hypothesis on $C$ is made.

\begin{theorem}[two-place comparison]
\label{thm:twoplace}
Suppose that at two places $w_1,w_2$ of $k$ there are matrices
$Y_i\in\GL_r(\cG_{w_i})$ and $B_i\in\GL_r(k_c)$ with
\[
  \sigma Y_i=\Theta\,Y_i\,B_i^{-1}\qquad(i=1,2).
\]
Then $\trdeg_KK(Y_1)=\trdeg_KK(Y_2)$, and for each $i$ this is also
$\trdeg_{\mathbb C_{w_i}(t)}\mathbb C_{w_i}(t)(Y_i)$.
\end{theorem}

\begin{proof}
Let $I_i$ be the ideal of $Y_i$ over $K$ in matrix coordinates and $V_i$
its variety.  For each degree $h$ the bounded-degree part $I_{i,\le h}$ is
stable with equality under $P(X)\mapsto(\sigma P)(\Theta XB_i^{-1})$.  Extend
scalars to $\cG_{w_j}$ and substitute $X=Y_jZ$; since
$\sigma Y_j=\Theta Y_jB_j^{-1}$, the resulting space of polynomials in $Z$ is
stable under $P(Z)\mapsto(\sigma P)(B_jZB_i^{-1})$.  This transformation has
constant rational coefficients, and its inverse has Gauss norm one, because
the entries of $B_i$ and $B_j$ lie in $k_c$ and their determinants are
nonzero elements of $k_c$.  By Lemma~\ref{lem:invsub} the transformed space
of equations has a basis over $k_c$ in every degree, so the transformed
variety $Y_j^{-1}(V_i)_{\cG_{w_j}}$ is defined over $k_c$.  It has an
invertible geometric point, since $V_i$ does, hence an invertible point
$Z_0$ over an algebraic extension of $k_c$, and so over an algebraic
extension of $K$.  Then $Y_jZ_0\in V_i$ over a common extension, and since
$Z_0$ is algebraic over $K$ and invertible,
\[
  \trdeg_KK(Y_j)=\trdeg_KK(Y_jZ_0)\le\dim V_i=\trdeg_KK(Y_i).
\]
Exchanging $i$ and $j$ gives equality.  For the last assertion, the
vectorized equation $\sigma\vect Y_i=(B_i^{-\mathrm t}\otimes\Theta)\vect Y_i$
has its matrix in $\GL_{r^2}(\kbar(t))$, because $\Fbar\subseteq\kbar$.
Lemma~\ref{lem:A-descent} (functional descent), whose proof uses only that the
coefficient field of the Gauss completion is complete, algebraically closed
and perfect and that $\sigma$ is the $q$-th power on it, applies verbatim with
$\mathbb C_{w_i}$ in place of $\Ci$, $C=\mathbb P^1$ and $K=\kbar$, and gives
$\trdeg_{\kbar(t)}\kbar(t)(Y_i)=\trdeg_{\mathbb C_{w_i}(t)}\mathbb
C_{w_i}(t)(Y_i)$.
\end{proof}

We use the dual $t$-motive convention: $\Psi^{(-1)}=\Phi\Psi$, so that
$\Theta=(\sigma\Phi)^{-1}$, and a rigid analytic trivialization $\Psi_\infty$
at the infinite place satisfies $\sigma\Psi_\infty=\Theta\Psi_\infty$.  For
a rigid analytically trivial pre-$t$-motive $M$ over $\kbar(t)$ write
$\Gamma_M$ for its Galois group in the sense of Papanikolas \cite{Pap08}.

\begin{theorem}[comparison periods at a finite place]
\label{thm:motivic}
Let $M$ be a rigid analytically trivial pre-$t$-motive over $\kbar$ given by
$\Phi\in\Mat_r(\kbar[t])$ with $\det\Phi=c(t-\theta)^s$, $c\in\kbar^\times$,
and let $\Theta=(\sigma\Phi)^{-1}$.  Let $v$ be a finite place of $k$, and
suppose there are $Y_v\in\GL_r(\cG_v)$ and $B_v\in\GL_r(\Fbar(t))$ with
\begin{equation}\label{eq:residual}
  \sigma Y_v=\Theta\,Y_v\,B_v^{-1}.
\end{equation}
Then
\[
  \trdeg_{\kbar}\kbar\bigl(Y_v^{\mathrm{coh}}(\theta)\bigr)=\dim\Gamma_M,
\]
where $Y_v^{\mathrm{coh}}(\theta)$ is the coherent Gauss value of $Y_v$ at
the marking $\theta$.
\end{theorem}

\begin{proof}
Fix embeddings of $\kbar$ into $\Ci$ and into $\Cv$ over $k$; the matrices
$\Phi$ and $\Theta=(\sigma\Phi)^{-1}\in\GL_r(\kbar(t))$ are the same in both.
Rigid analytic triviality gives $\Psi_\infty\in\GL_r(\Ci\langle t\rangle)$
with $\Psi_\infty^{(-1)}=\Phi\Psi_\infty$; twisting once,
$\sigma\Psi_\infty=\Theta\Psi_\infty$, and $\Ci\langle t\rangle\subseteq\cG_\infty$
isometrically.  Theorem~\ref{thm:twoplace} with $w_1=\infty$,
$Y_1=\Psi_\infty$, $B_1=1$, $w_2=v$, $Y_2=Y_v$, $B_2=B_v$ gives
\[
  \trdeg_{\Cv(t)}\Cv(t)(Y_v)=\trdeg_{\kbar(t)}\kbar(t)(Y_v)
  =\trdeg_{\kbar(t)}\kbar(t)(\Psi_\infty)=\dim\Gamma_M,
\]
the last equality by Papanikolas's theorem
\cite[Theorems~4.3.1 and~4.5.10]{Pap08}.

\emph{The hypotheses of Theorem~B.}  Take $\mathbb F=\Fq$, $Q=q$,
$C=\mathbb P^1$ with coordinate $t$, the marking $a=\theta$ (so that
$\mathbb F(a)=k$ and $w=v$), and the system
$\sigma\vect Y=\mathfrak A\,\vect Y$ with
$\mathfrak A=B_v^{-\mathrm t}\otimes\Theta$, which is satisfied by
$g=\vect Y_v$.  Since $\det\sigma\Phi=c^q(t-\theta^q)^s$, the entries of
$\Theta$ and of $\Theta^{-1}=\sigma\Phi$ are regular at every point other
than $\theta^q$; and $\theta^{1/q^i}\ne\theta^q$ for $i\ge0$, because
$\theta$ is transcendental over $\Fq$.  The entries of $B_v^{\pm1}$ lie in
$\Fbar(t)$, so their poles are algebraic over $\Fq$, and they are regular at
the transcendental points $\theta^{1/q^i}$.  So $\mathfrak A$ and
$\mathfrak A^{-1}$ are regular at every $a_i=\theta^{1/q^i}$, $i\ge0$.
Let $\varphi_1,\dots,\varphi_M\in\kbar$ be the coefficients of $\Phi$; the
coefficients of $\mathfrak A$ are rational over $\Fbar$ in $\varphi$, and
$\mathfrak A$ is rational over $\Fbar$ in $(\varphi,t)$.  Let $y$ be the
coherent value $\vect Y_v^{\mathrm{coh}}(\theta)=g_{\xi,0}$ of
Lemma~\ref{lem:B-coherent}, and $\xi=(\theta,\varphi,y)$.

\emph{The two dimensions.}  The locus $X$ of $\xi$ over $\Fbar$ has
dimension
\[
  m=\trdeg_{\Fbar}\Fbar(\theta,\varphi,y)
  =1+\trdeg_{\Fbar(\theta,\varphi)}\Fbar(\theta,\varphi,y)
  =1+\trdeg_{\kbar}\kbar(y),
\]
since $\Fbar(\theta,\varphi)$ is algebraic over $k$.  On the fixed-marking
fibre $X_\theta$ each $\varphi_l$ is a root of a fixed nonzero polynomial
over $\Fq(\theta)$ (an equation of $X$); it has finitely many roots, so near
$\xi$ every point of $X_\theta$ has $\varphi$-coordinates $\varphi$.  For
such $x=(\theta,\varphi,y')$ the system is the system at $\xi$, so
$g_{x,0}=g_{\xi,0}=y$ by Lemma~\ref{lem:B-coherent}(2), and the incidence is
$\{y'=y\}$: near $\xi$ it is the point $\xi$, and $p_0=0$.  Theorem~B gives
$m=1+D+0$ with
$D=\trdeg_{\Cv(t)}\Cv(t)(\vect Y_v)=\dim\Gamma_M$, which is the claim.

\emph{Invertibility} (not needed for the statement).  The coherent value matrix
$Y_i=Y_v^{\mathrm{coh}}(\theta^{1/q^i})$ is invertible.  By
Lemma~\ref{lem:B-coherent}(5) applied to $P=\det$, and $\det Y_v\ne0$,
$\det Y_i\ne0$ for all large $i$.  The recursion
$Y_{i+1}^{[q]}=\Theta(a_i)\,Y_i\,B_v(a_i)^{-1}$
(Lemma~\ref{lem:B-coherent}(3)) gives
$(\det Y_{i+1})^q=\det\Theta(a_i)\det Y_i/\det B_v(a_i)$, with both factors
nonzero; so $\det Y_i\ne0$ for every $i\ge0$.
\end{proof}

For the crystalline--de~Rham comparison for rigidified local shtukas,
see Hartl and Kim \cite[arXiv v3, Lemma~5.8 and Theorem~5.18]{HK20}.
Here \eqref{eq:residual} is a separate hypothesis.
For CM Carlitz motives, Chang, Wei and Yu
\cite[arXiv v3, Theorem~1.3.1 and \S1.3.2]{CWY24} prove algebraic
independence of their $v$-adic periods by exchanging the roles of
$v$ and $\infty$.

\subsection{Drinfeld modules of every rank}
\label{subsec:drinfeld}

Let $v$ be a finite place, let $\tau$ be the $q$-th power Frobenius, and let
\[
  \phi_\theta=\theta+\kappa_1\tau+\dots+\kappa_r\tau^r,\qquad\kappa_r\ne0,
\]
be a Drinfeld module over $\Cv$; no hypothesis on its reduction at $v$ is
made.  Write $\exp_\phi(z)=\sum_{m\ge0}\alpha_mz^{q^m}$, $\alpha_0=1$.  Let
$u_1,\dots,u_n$ lie in its domain of convergence, put $z_i=\exp_\phi(u_i)$,
and define
\[
  F_i(t)=\sum_{m\ge0}\frac{\alpha_mu_i^{q^m}}{\theta^{q^m}-t},\qquad
  G_i=(\sigma F_i,\dots,\sigma^rF_i),\qquad
  G_{i,j}=\partial_t^{(j)}G_i\quad(0\le j\le s),
\]
where $\partial_t^{(j)}$ is the $j$-th Hasse derivative in $t$ and $s\ge0$.
Let $K_\phi$ be the fraction field of the linear coefficients $\partial b$
of the endomorphisms $b\in\mathrm{End}_{\Cv}(\phi)$, and
$\ell=\dim_{K_\phi}\langle u_1,\dots,u_n\rangle$.

\begin{theorem}[the logarithm and quasi-logarithm packet]
\label{thm:packet}
\[
  \trdeg_{\Cv(t)}\Cv(t)\bigl(G_{i,j}(t):1\le i\le n,\ 0\le j\le s\bigr)
  =r(s+1)\ell .
\]
\end{theorem}

The proof of Theorem~\ref{thm:packet} is given after
Proposition~\ref{prop:D-exclusion}.

For $g\in\cG_v$ and $b=\sum_k\beta_k\tau^k\in\Cv\{\tau\}$ put
$b(g)=\sum_k\beta_k\sigma^k(g)$; then $(bc)(g)=b(c(g))$.  Let $\mathfrak D$
be the domain of convergence of $\exp_\phi$, the set of $u\in\Cv$ with
$|\alpha_m||u|^{q^m}\to0$; it depends only on $|u|$, so it is a disc, and it
is closed under addition and under multiplication by elements of absolute
value at most~$1$.

\begin{lemma}[the affine packet]\label{lem:D-affine}
\begin{enumerate}[label=(\arabic*)]
\item The Hasse derivatives $\partial_t^{(j)}$ satisfy
$\|\partial_t^{(j)}f\|\le\|f\|$ on $\Cv(t)$; they extend by continuity to a
higher derivation of $\cG_v$ that commutes with $\sigma$.
\item For $u\in\mathfrak D$ the series
$F_u(t)=\sum_{m\ge0}\alpha_mu^{q^m}/(\theta^{q^m}-t)$ converges in $\cG_v$;
$F_{u+u'}=F_u+F_{u'}$; and with $z=\exp_\phi(u)$,
\begin{equation}\label{eq:D-affine}
  (t-\theta)F_u=-z+\sum_{j=1}^r\kappa_j\sigma^jF_u .
\end{equation}
\item Put $X_u=(F_u,\sigma F_u,\dots,\sigma^{r-1}F_u)^{\mathrm t}$ and
$X_u^{(j)}=\partial_t^{(j)}X_u$.  Then $\sigma X_u^{(0)}=HX_u^{(0)}+c_u$ and
$\sigma X_u^{(j)}=HX_u^{(j)}+H'X_u^{(j-1)}$ for $j\ge1$, where $H$ is the
companion matrix
\[
  H=\begin{pmatrix}0&1&&\\&\ddots&\ddots&\\&&0&1\\
  \frac{t-\theta}{\kappa_r}&-\frac{\kappa_1}{\kappa_r}&\cdots&
  -\frac{\kappa_{r-1}}{\kappa_r}\end{pmatrix},
\]
$c_u=(0,\dots,0,z/\kappa_r)^{\mathrm t}$, and $H'=\partial_t^{(1)}H$ has the
single nonzero entry $1/\kappa_r$ in the lower left corner.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) On $\Cv[t]$, $\partial_t^{(j)}t^k=\binom kjt^{k-j}$, so
$\|\partial_t^{(j)}f\|\le\|f\|$.  If $\|v\|=1$, the Leibniz rule
\[
  \sum_{a=0}^j\partial_t^{(a)}v\,\partial_t^{(j-a)}(1/v)=0\qquad(j\ge1)
\]
gives
$\|\partial_t^{(j)}(1/v)\|\le1$ by induction on $j$, and the Leibniz rule
again gives $\|\partial_t^{(j)}(u/v)\|\le\|u/v\|$.  So each
$\partial_t^{(j)}$ is uniformly continuous and extends; the Leibniz rule and
$\partial_t^{(j)}\sigma=\sigma\partial_t^{(j)}$, true on $\Cv(t)$ because
$\sigma$ acts on coefficients and fixes $t$, persist.

(2) Since $|\theta|_v\le1$, $\|1/(\theta^{q^m}-t)\|=1$, so the $m$-th term
has Gauss norm $|\alpha_mu^{q^m}|\to0$.  Additivity holds termwise.  For
\eqref{eq:D-affine} write
$(t-\theta)/(\theta^{q^m}-t)=(\theta^{q^m}-\theta)/(\theta^{q^m}-t)-1$.
Summing, and using $\sum_m\alpha_mu^{q^m}=z$ and the recursion
$(\theta^{q^m}-\theta)\alpha_m=\sum_{j=1}^{\min(r,m)}\kappa_j\alpha_{m-j}^{q^j}$
($m\ge1$; the term $m=0$ vanishes),
\[
  (t-\theta)F_u=-z+\sum_{j=1}^r\kappa_j\sum_{m'\ge0}
  \frac{\alpha_{m'}^{q^j}u^{q^{m'+j}}}{\theta^{q^{m'+j}}-t}
  =-z+\sum_{j=1}^r\kappa_j\sigma^jF_u ;
\]
the rearrangement is legitimate because the double family is a null family
in $\cG_v$.

(3) The first $r-1$ rows of $\sigma X_u=HX_u+c_u$ are tautological, and the
last is~\eqref{eq:D-affine} solved for $\sigma^rF_u$.  Apply
$\partial_t^{(j)}$: by the Leibniz rule, since $H$ is linear in $t$ and $c_u$
is constant, $\partial_t^{(j)}(HX_u)=HX_u^{(j)}+H'X_u^{(j-1)}$ and
$\partial_t^{(j)}c_u=0$ for $j\ge1$; and $\partial_t^{(j)}$ commutes with
$\sigma$.
\end{proof}

\begin{lemma}[endomorphisms]\label{lem:D-endo}
Let $\Omega$ be an algebraically closed complete field containing $k$, and
$\phi$ a Drinfeld module over $\Omega$ as above.
\begin{enumerate}[label=(\arabic*)]
\item $\partial\colon\mathrm{End}_\Omega(\phi)\to\Omega$ is an injective ring
homomorphism, and $\mathrm{End}_\Omega(\phi)$ is a commutative, finitely
generated $A$-module.  In particular every $\partial b$ is integral over $A$,
and if $\Omega=\Cv$ then $|\partial b|_v\le1$.
\item For $b\in\mathrm{End}_{\Cv}(\phi)$ and $u\in\mathfrak D$:
$b(\exp_\phi u)=\exp_\phi(\partial b\,u)$, and $b(F_u)=F_{\partial b\,u}$.
\item $\exp_\phi$ is injective on $\mathfrak D$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) $\partial(bc)=\partial b\,\partial c$ because the constant term of a
composite is the product of the constant terms.  If $b\ne0$ and $\partial
b=0$, let $\beta_j\tau^j$, $j\ge1$, be the lowest term of $b$.  The
coefficient of $\tau^j$ in $b\phi_\theta=\phi_\theta b$ gives
$\beta_j\theta^{q^j}=\theta\beta_j$, so $\theta^{q^j}=\theta$, which is
impossible since $\theta$ is transcendental over $\Fq$.  So $\partial$ is
injective, and $\mathrm{End}(\phi)$, embedded in a field, is commutative.
For finite generation, let $L_m\subseteq\Omega$ be the set of leading
coefficients of the endomorphisms of $\tau$-degree $m$, together with $0$.
Comparing the coefficients of $\tau^{m+r}$ gives
$\beta_m\kappa_r^{q^m}=\kappa_r\beta_m^{q^r}$; the roots of this equation form
an $\Fq$-space of dimension $r$, and $L_m$ is an $\Fq$-subspace of it.
Since $\phi_\theta b$ has leading coefficient $\kappa_r\beta_m^{q^r}$, the
map $\beta\mapsto\kappa_r\beta^{q^r}$ injects $L_m$ into $L_{m+r}$.  So along
each residue class of $m$ modulo $r$ the dimensions do not decrease and are
at most $r$; hence there is $m_0$ with $\dim L_{m+r}=\dim L_m$ for $m\ge m_0$.
For $m\ge m_0+r$, every endomorphism of degree $m$ therefore differs from
some $\phi_\theta b'$, with $\deg b'=m-r$, by an endomorphism of lower
degree.  By induction on the degree, $\mathrm{End}(\phi)$ is generated as an
$A$-module by the endomorphisms of degree less than $m_0+r$, which form an
$\Fq$-space of dimension at most $r(m_0+r)$.  A finitely generated faithful
$A$-module on which $b$ acts gives integrality of $b$ over $A$
(Cayley--Hamilton), and applying $\partial$, with $\partial\phi_a=a$, gives
integrality of $\partial b$.  Elements of $\Cv$ integral over
$A\subseteq\mathcal O_v$ have absolute value at most $1$.

(2) An $\Fq$-linear power series $E=\sum_me_mz^{q^m}$ with
$E(\theta z)=\phi_\theta(E(z))$ is determined by $e_0$, since
$(\theta^{q^m}-\theta)e_m=\sum_{j=1}^{\min(r,m)}\kappa_je_{m-j}^{q^j}$.  Both
$b\circ\exp_\phi$ and $\exp_\phi\circ\partial b$ have this property and
linear coefficient $\partial b$, so they are equal as series; evaluating
both convergent series at $u\in\mathfrak D$, with $\partial b\,u\in\mathfrak
D$ by (1), gives the first identity.  For the second, the coefficient of
$1/(\theta^{q^M}-t)$ in $b(F_u)=\sum_k\beta_k\sigma^kF_u$ is
$\sum_k\beta_k\alpha_{M-k}^{q^k}u^{q^M}$, which is $u^{q^M}$ times the
coefficient of $z^{q^M}$ in $b\circ\exp_\phi$, that is
$\alpha_M(\partial b\,u)^{q^M}$.

(3) If $\exp_\phi(u)=0$, let $P$ be the monic irreducible element defining
$v$; then $\exp_\phi(P^Nu)=\phi_{P^N}(\exp_\phi u)=0$ for all $N$.  If
$u_0\in\mathfrak D\smallsetminus\{0\}$, then $\sup_m|\alpha_m||u_0|^{q^m}<
\infty$, so $|\alpha_m|\varepsilon^{q^m-1}<1$ for all $m\ge1$ once
$\varepsilon$ is small, and on $|y|<\varepsilon$ the linear term dominates:
$|\exp_\phi(y)|=|y|$.  Since $|P^Nu|\to0$, this forces $P^Nu=0$, so $u=0$.
\end{proof}

In the next two lemmas $w$ is a finite place of $k$, $\cG_w$ the Gauss
completion of $\mathbb C_w(t)$, $\mathcal O_w$ its valuation ring, and
$\mathfrak k=\Fbar(t)$ its residue field, lifted canonically.  Let $T$ be an
$r$-th root of $t$, and $\mathfrak k_\infty=\Fbar((1/T))$ with the absolute value
$|T|=\varrho>1$; the residual twist $\bar\sigma$ ($q$-th power on the coefficients
in $\Fbar$) acts isometrically on $\mathfrak k_\infty$ and fixes $T$.

\begin{lemma}[slopes]\label{lem:D-slopes}
For $l=1,2$ let $\varphi_l=A_l\sigma$ on $\cG_w^{a_l}$ with
$A_l\in\GL_{a_l}(\mathcal O_w)$ (entries of $A_l$ and $A_l^{-1}$ in
$\mathcal O_w$).  Suppose there are $S_l\in\GL_{a_l}(\Fq(T))$ and real
$\alpha>\beta$ such that, for the norms $\|v\|_l=\|S_l^{-1}v\|$ on
$\mathfrak k_\infty^{a_l}$, the reductions $\bar\varphi_l=\bar A_l\bar\sigma$
satisfy $\|\bar\varphi_1v\|_1\ge\varrho^\alpha\|v\|_1$ and
$\|\bar\varphi_2v\|_2\le\varrho^\beta\|v\|_2$.  If $U\subseteq\cG_w^{a_1}$ is a
subspace with $\varphi_1(U)\subseteq U$ and $f\colon U\to\cG_w^{a_2}$ is
linear with $f\varphi_1=\varphi_2f$, then $f=0$.
\end{lemma}

\begin{proof}
Since $\varphi_1$ is injective and $\sigma$-semilinear, $\varphi_1(U)$ is a
subspace of the same dimension, so $\varphi_1(U)=U$.  Choose a maximal minor
of a basis matrix of $U$ of largest absolute value and normalize by it: this
gives a basis $u_1,\dots,u_d$ of $U$ with entries in $\mathcal O_w$ and an
identity block, so that $\|\sum c_ku_k\|=\max|c_k|$ and $U_0=U\cap\mathcal
O_w^{a_1}=\bigoplus\mathcal O_wu_k$.  Its reduction $\bar U$ has dimension
$d$, and $\varphi_1(U_0)\subseteq U_0$ gives $\bar\varphi_1(\bar U)=\bar U$.
If $f\ne0$, scale $f$ so that $\max_k\|f(u_k)\|=1$; then $f(U_0)\subseteq
\mathcal O_w^{a_2}$, the reduction $\bar f\colon\bar U\to\mathfrak k^{a_2}$ is
nonzero, and $\bar f\bar\varphi_1=\bar\varphi_2\bar f$.  Extend scalars to
$\mathfrak k_\infty$; $\bar\varphi_1$ is bijective on
$\bar U_\infty=\mathfrak k_\infty\bar U$, and $\bar f$ is bounded,
$\|\bar fv\|_2\le c\|v\|_1$.  From $\bar f=\bar\varphi_2^{\,j}\bar f
\bar\varphi_1^{-j}$ and $\|\bar\varphi_1^{-1}v\|_1\le\varrho^{-\alpha}\|v\|_1$,
\[
  \|\bar fv\|_2\le \varrho^{\beta j}\,c\,\varrho^{-\alpha j}\|v\|_1\to0\qquad(j\to\infty),
\]
so $\bar f=0$, a contradiction.
\end{proof}

Let $\phi^w_\theta=\theta+\kappa^w_1\tau+\dots+\kappa^w_r\tau^r$ be a
Drinfeld module over $\mathbb C_w$ with $|\kappa^w_j|\le1$ and
$|\kappa^w_r|=1$, let $H^w$, $H'^w$ be its matrices as in
Lemma~\ref{lem:D-affine}, and put $K_w=\mathbb C_w(t)$.  Let $V$ be the row
space $K_w^r$ with the semilinear bijection $\Theta(R)=\sigma(R)H^w$.  Let
$\mathcal M=\mathbb C_w\{\tau\}$, a $\mathbb C_w[t]$-module through
$c\cdot m=cm$ and $t\cdot m=m\phi^w_\theta$, on which $\tau$ acts by left
multiplication.

\begin{lemma}[the difference module]\label{lem:D-module}
\begin{enumerate}[label=(\arabic*)]
\item $\mathcal M$ is free over $\mathbb C_w[t]$ on $1,\tau,\dots,\tau^{r-1}$,
and in these coordinates $\tau$ acts by $R\mapsto\sigma(R)H^w$; so
$V=K_w\otimes_{\mathbb C_w[t]}\mathcal M$ with $\Theta=\tau$.
\item $V$ is simple: its only $\Theta$-stable subspaces are $0$ and $V$.
\item If $S\in\Mat_r(K_w)$ satisfies $H^wS=\sigma(S)H^w$, then all poles of
the entries of $S$ are algebraic over $\Fq$, and for some $a\in\Fq[t]
\smallsetminus\{0\}$ the map $R\mapsto R\,aS$ is right multiplication on
$\mathcal M$ by an element $b\in\mathrm{End}_{\mathbb C_w}(\phi^w)$.
\item There is no $S\in\Mat_r(K_w)$ with $H^wS-\sigma(S)H^w=H'^w$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The elements $\tau^a(\phi^w_\theta)^k$, $0\le a<r$, $k\ge0$, have the
distinct $\tau$-degrees $a+rk$ and nonzero leading coefficients, so they are
a left $\mathbb C_w$-basis of $\mathcal M$; that is the freeness, since
$t^k\cdot\tau^a=\tau^a(\phi^w_\theta)^k$.  Moreover
$\tau\cdot(p(t)\cdot\tau^a)=(\sigma p)(t)\cdot\tau^{a+1}$, and
$\tau\cdot\tau^{r-1}=\tau^r=\frac{t-\theta}{\kappa^w_r}\cdot1
-\sum_{j=1}^{r-1}\frac{\kappa^w_j}{\kappa^w_r}\cdot\tau^j$, because
$t\cdot1=\phi^w_\theta$.  So $\tau$ maps the row $R$ to $\sigma(R)H^w$.

(2) Let $W\ne0$ be a $\Theta$-stable subspace.  Then $W\cap\mathcal M$ is
stable under left multiplication by $\mathbb C_w$ and by $\tau$, so it is a
left ideal $\mathfrak a\ne0$ of $\mathbb C_w\{\tau\}$ (it is nonzero:
multiply an element of $W$ by a common denominator in $\mathbb C_w[t]$).
Division with remainder, $m=hg+m'$ with $\deg m'<\deg g$, by an element
$g\in\mathfrak a$ of least degree (possible because the leading coefficient
of $g$ is nonzero) shows $\mathfrak a=\mathbb C_w\{\tau\}g$, so $\mathcal M/(W\cap\mathcal M)$ is finite-dimensional over
$\mathbb C_w$.  Since $t$ acts $\mathbb C_w$-linearly on it, it is killed by
a nonzero polynomial in $t$, and $K_w\otimes(\mathcal M/W\cap\mathcal M)=0$;
by flatness, $V=K_w(W\cap\mathcal M)\subseteq W$.

(3) Let $o(\gamma)$ be the largest pole order of an entry of $S$ at
$\gamma\in\mathbb C_w$.  The entries of $H^w$ are polynomials, and those of
$(H^w)^{-1}$ have poles only at $\theta$.  At $\gamma\ne\theta$ the identities
$\sigma(S)=H^wS(H^w)^{-1}$ and $S=(H^w)^{-1}\sigma(S)H^w$ give
$o_{\sigma S}(\gamma)=o(\gamma)$, and $o_{\sigma S}(\gamma)=o(\gamma^{1/q})$;
so $o(\gamma)=o(\gamma^{1/q})$ for $\gamma\ne\theta$.  If $o(\gamma)>0$ and
$\gamma$ is not algebraic over $\Fq$, its two-sided orbit
$\{\gamma^{q^k}:k\in\mathbb Z\}$ is infinite.  If it does not contain $\theta$,
$o$ is constant and positive on it, which is impossible.  If it does,
$\gamma=\theta^{q^{k_0}}$ and $o(\theta^{q^k})$ is constant for $k\ge0$ and
constant for $k\le-1$, hence $0$ on both half-lines, again a contradiction.
Clearing the poles, all in $\Fbar$, by a product $a\in\Fq[t]\smallsetminus
\{0\}$ of minimal polynomials, $S_1=aS$ has polynomial entries and still
satisfies $H^wS_1=\sigma(S_1)H^w$, since $\sigma(a)=a$.  So $f(R)=RS_1$ maps
$\mathcal M$ into itself, is $\mathbb C_w[t]$-linear and commutes with
$\tau$.  With $b=f(1)$ and $m=\sum_kc_k\tau^k=\sum_kc_k\tau^k\cdot1$ we get
$f(m)=mb$; and $f(t\cdot1)=t\cdot f(1)$ reads $\phi^w_\theta b=b\phi^w_\theta$.

(4) Multiplying by $(H^w)^{-1}$ on the left and taking traces,
$\mathrm{tr}\,S-\sigma(\mathrm{tr}\,S)=\mathrm{tr}\bigl((H^w)^{-1}H'^w\bigr)
=(\det H^w)'/\det H^w=1/(t-\theta)$, by Jacobi's formula and
$\det H^w=\pm(t-\theta)/\kappa^w_r$.  Let $h=\mathrm{tr}\,S\in K_w$ and
$\mathcal P$ its finite set of poles.  Comparing principal parts in
$h-\sigma(h)=1/(t-\theta)$, and using that the principal part of $\sigma(h)$
at $\gamma$ is the twist of that of $h$ at $\gamma^{1/q}$: for $\gamma\ne\theta$,
$\gamma\in\mathcal P\iff\gamma^{1/q}\in\mathcal P$, and $\theta$ or
$\theta^{1/q}$ lies in $\mathcal P$.  If $\theta^{1/q}\in\mathcal P$, then
$\theta^{1/q^k}\in\mathcal P$ for all $k\ge1$; if $\theta\in\mathcal P$, then
$\theta^{q^k}\in\mathcal P$ for all $k\ge0$.  Both contradict finiteness,
since $\theta$ is transcendental over $\Fq$.
\end{proof}

For $u_1,\dots,u_n\in\mathfrak D$ let $\mathbf X\in\cG_v^N$, $N=nr(s+1)$, be
the column of the $X^{(j)}_{u_i}$, $1\le i\le n$, $0\le j\le s$.  By
Lemma~\ref{lem:D-affine}(3), $\sigma\mathbf X=\mathbf H\mathbf X+\mathbf c$,
where $\mathbf H\in\GL_N(\Cv[t])$ is block diagonal in $i$ and block lower
bidiagonal in $j$, with diagonal blocks $H$ and subdiagonal blocks $H'$, and
$\mathbf c$ has the entries $z_i/\kappa_r$ in the last rows of the blocks
$(i,0)$ and $0$ elsewhere.

\begin{proposition}[functional exclusion]\label{prop:D-exclusion}
If the coordinates of $\mathbf X$ are algebraically dependent over $\Cv(t)$,
there are $b_1,\dots,b_n\in\mathrm{End}_{\Cv}(\phi)$, not all zero, and
$a\in A\smallsetminus\{0\}$ with $\phi_a\bigl(\sum_ib_i(z_i)\bigr)=0$.
\end{proposition}

\begin{proof}
\emph{(a) Relations.}  Let $K=\Cv(t)$, let $d$ be the degree of a nonzero
relation, and $\mathcal J$ the $K$-space of polynomials of degree at most
$d$ over $K$ vanishing at $\mathbf X$.  The semilinear map
$\mathcal T(P)(Y)=(\sigma P)(\mathbf HY+\mathbf c)$ is injective and maps
$\mathcal J$ into itself, because $\sigma(P(\mathbf X))=(\sigma
P)(\sigma\mathbf X)$; so $\mathcal T(\mathcal J)=\mathcal J$.  The space
$\mathcal J\ne0$ contains no nonzero constant.  Fix a basis $P_\lambda$ and
write $\mathcal T(P_\lambda)=\sum_\mu c_{\lambda\mu}P_\mu$.

\emph{(b) An auxiliary place.}  Let $E\subseteq\Cv$ be the field generated
over $\Fq$ by $\theta$, the $\kappa_j$, $\kappa_r^{-1}$, the $z_i$, and the
coefficients of the rational functions of $t$ occurring in the $P_\lambda$
and the $c_{\lambda\mu}$.  Choose a transcendence basis $\theta,y_1,\dots,
y_e$ of $E/\Fq$ and $0\ne h\in\Fq[\theta,y]$ such that the $\kappa_j$,
$\kappa_r^{-1}$ and $z_i$ are integral over $\Fq[\theta,y][1/h]$.  Choose a
finite place $w$ of $k$ whose monic generator does not divide $h$, residues
$\bar y\in\Fbar^e$ with $\bar h(\bar\theta,\bar y)\ne0$, and lifts
$\tilde y_l\in\mathbb C_w$ of the $\bar y_l$ that are algebraically
independent over $k$; this is possible because every residue disc of
$\mathbb C_w$ is uncountable while an algebraic closure of a countable field
is countable.  Then $\theta\mapsto\theta$, $y_l\mapsto\tilde y_l$ maps
$\Fq[\theta,y][1/h]$ into the valuation ring of $\mathbb C_w$, and it extends
to an embedding $\varepsilon\colon E\to\mathbb C_w$.  As integral elements
go to integral elements, $|\varepsilon(\kappa_j)|\le1$,
$|\varepsilon(\kappa_r)|=1$ and $|\varepsilon(z_i)|\le1$.  Write
$\phi^w,H^w,\mathbf H^w,\mathbf c^w,z_i^w,P^w_\lambda,c^w_{\lambda\mu}$ for
the images.  The identities $\mathcal T(P_\lambda)=\sum c_{\lambda\mu}P_\mu$
are identities over $E(t)$ and are preserved by $\varepsilon$, which commutes
with $q$-th powers; ranks over $E(t)$ are preserved by $\varepsilon$ and by
extending scalars to $K_w=\mathbb C_w(t)$.  So
$\mathcal J^w=\sum_\lambda K_wP^w_\lambda\ne0$ is stable under
$\mathcal T^w(P)=(\sigma P)(\mathbf H^wY+\mathbf c^w)$ and contains no nonzero
constant.

\emph{(c) Slopes.}  The entries of $\mathbf H^w$ lie in
$\mathcal O_{\mathbb C_w}[t]$, and $\det H^w=\pm(t-\theta)/\kappa^w_r$ has
Gauss norm $1$, so $\mathbf H^w\in\GL_N(\mathcal O_w)$.  With
$S=\mathrm{diag}(1,T,\dots,T^{r-1})$, a direct computation gives
$T^{-1}S^{-1}\bar H S$: ones on the superdiagonal, $(1-\bar\theta T^{-r})/\bar
\kappa_r$ in the lower left corner, and entries
$-\bar\kappa_{b-1}T^{b-r-1}/\bar\kappa_r$, $2\le b\le r$, in the last row;
and $T^{-1}S^{-1}\bar H'S$ has the single entry $T^{-r}/\bar\kappa_r$.  With
$\mathbf S=\mathrm{diag}(S,\dots,S)$ it follows that $\mathbf S^{-1}\bar{\mathbf
H}\mathbf S=T\mathbf U$ with $\mathbf U\in\GL_N(\Fbar[[1/T]])$: it is block
lower triangular, and modulo $1/T$ its diagonal blocks are a cyclic shift
with corner $1/\bar\kappa_r\ne0$.  Two consequences.  (i) For $h\ge1$ and
$\bar{\mathbf H}_h=\bar\sigma^{h-1}(\bar{\mathbf H})\cdots\bar{\mathbf H}$, one
has $\mathbf S^{-1}\bar{\mathbf H}_h\mathbf S=T^h\mathbf U_h$ with $\mathbf
U_h$ invertible over $\Fbar[[1/T]]$, so
$\det(\bar{\mathbf H}_h-1)=\det(T^h(\mathbf U_h-T^{-h}))\ne0$.  (ii) Let
$\mathcal S_d$ be the space of homogeneous polynomials of degree $d$ in
$Y_1,\dots,Y_N$, and $\rho_d(P)(Y)=(\sigma P)(\mathbf H^wY)$ on
$\mathcal S_d\otimes\cG_w$.  In the monomial basis $\rho_d=A_d\sigma$ with
$A_d\in\GL(\mathcal O_w)$.  In the coordinates $P\mapsto P(\mathbf SZ)$,
whose matrix is diagonal with entries powers of $T$, the reduction is
$P\mapsto T^d(\bar\sigma P)(\mathbf UZ)$, and so
$\|\bar\rho_dP\|=\varrho^d\|P\|$.

\emph{(d) A distinguished solution at $w$.}  Let $\mathbb F_{q^h}$ contain the
coefficients of $\bar{\mathbf H}$ and $\bar{\mathbf c}$.  The affine map
$\mathfrak a(x)=\bar{\mathbf H}^{-1}(\bar\sigma x-\bar{\mathbf c})$ preserves
$\mathbb F_{q^h}(t)^N$, and $\mathfrak a^h$ is affine there with linear part
$\bar{\mathbf H}_h^{-1}$, since $\bar\sigma^h$ is the identity on
$\mathbb F_{q^h}(t)$.  By (i) it has a unique fixed point $\bar x$, and
$\mathfrak a(\bar x)$ is another, so $\mathfrak a(\bar x)=\bar x$.  Lift
$\bar x$ to $X_0\in\Fbar(t)^N\subseteq K_w^N$ and iterate
$\Psi(X)=(\mathbf H^w)^{-1}(\sigma X-\mathbf c^w)$: since
$\|\Psi(X)-\Psi(X')\|\le\|X-X'\|^q$ and $\|\Psi(X_0)-X_0\|<1$, the iterates
converge to $X^0\in\cG_w^N$ with $\sigma X^0=\mathbf H^wX^0+\mathbf c^w$.

\emph{(e) The transported relations hold at $X^0$.}  For $P\in\mathcal J^w$
put $P^\sharp(Y)=P(X^0+Y)$.  Since $\mathbf H^w(X^0+Y)+\mathbf c^w=\sigma
X^0+\mathbf H^wY$, one has $\mathcal T^w(P)^\sharp=\rho(P^\sharp)$ with
$\rho=\bigoplus_d\rho_d$.  The $\cG_w$-span $\mathcal J^\sharp$ of the
$P^\sharp$ is $\rho$-stable and contains no nonzero constant, translation
being an automorphism that fixes constants.  So the projection
$\pi_{>0}$ to positive degrees is injective on $\mathcal J^\sharp$, its image
$U$ is $\rho$-stable, and $f(\pi_{>0}Q)=\pi_0(Q)$ is a linear map
$U\to\cG_w$ with $f\rho=\sigma f$.  On
$\bigoplus_{1\le d'\le d}\mathcal S_{d'}$, (ii) gives
$\|\bar\rho v\|\ge\varrho\|v\|$; Lemma~\ref{lem:D-slopes} with $\alpha=1$, $\beta=0$
gives $f=0$.  So every $P\in\mathcal J^w$ vanishes at $X^0$, and $X^0$
satisfies a nonconstant polynomial relation over $K_w$.

\emph{(f) A rational linear relation.}  Let $d_0\ge1$ be the least degree of
a nonzero $P\in K_w[Y]$ with $P(X^0)=0$, and $\mathfrak J_0$ the space of such
$P$ of degree at most $d_0$; it is $\mathcal T^w$-stable.  Taking the top
homogeneous part is injective on $\mathfrak J_0$, with $\rho_{d_0}$-stable
image $U_{d_0}$.  For $1\le j<d_0$, $f_j(P_{d_0})=[P(X^0+Y)]_j$ (the part of
degree $j$) extends to a linear map $\cG_wU_{d_0}\to\mathcal
S_j\otimes\cG_w$ with $f_j\rho_{d_0}=\rho_jf_j$; Lemma~\ref{lem:D-slopes}
with $\alpha=d_0$, $\beta=j$ gives $f_j=0$.  The coefficient of $Y^\gamma$,
$1\le|\gamma|<d_0$, in $P(X^0+Y)$ is $(\partial_Y^{(\gamma)}P)(X^0)$, and
$\partial_Y^{(\gamma)}P$ has degree less than $d_0$; by minimality
$\partial_Y^{(\gamma)}P=0$.  Taylor's formula then gives
$P(Y+Y')=P(Y)+P_{d_0}(Y')$, so $P_{d_0}$ is additive and $P=P(0)+P_{d_0}$.
A nonzero additive homogeneous polynomial of degree $d_0$ is
$\sum_ic_iY_i^{d_0}$ with $d_0=p^a$ (the binomial coefficients
$\binom{d_0}{k}$, $0<k<d_0$, all vanish mod $p$ only for $d_0=p^a$, by
Lucas's theorem).  Since $\mathbb C_w$ is perfect, $1,t,\dots,t^{p^a-1}$ is a
basis of $K_w$ over $K_w^{p^a}$; write $c_i=\sum_lc_{i,l}^{p^a}t^l$ and
$P(0)=\sum_lc_{0,l}^{p^a}t^l$.  Then
$0=\sum_lt^l\bigl(c_{0,l}+\sum_ic_{i,l}X^0_i\bigr)^{p^a}$.  For
$g_l\in\cG_w$ one has $\|\sum_lg_l^{p^a}t^l\|=\max_l\|g_l\|^{p^a}$, by
reduction to $\Fbar(t)$, where $1,\dots,t^{p^a-1}$ are independent over
$\Fbar(t^{p^a})$.  Hence $c_{0,l}+\sum_ic_{i,l}X^0_i=0$ for each $l$, with
some $(c_{i,l})_i\ne0$, and the space $W_R$ of rows $R\in K_w^N$ with
$RX^0\in K_w$ is nonzero.  It is stable under
$\Theta_N(R)=\sigma(R)\mathbf H^w$, because $\sigma(RX^0)=\sigma(R)
(\mathbf H^wX^0+\mathbf c^w)$.

\emph{(g) Removing the jets.}  Write rows as $R=(R_{i,j})$ with blocks
$R_{i,j}\in K_w^r$.  Then $\Theta_N(R)_{i,j}=\sigma(R_{i,j})H^w+\sigma(R_{i,j+1})
H'^w$, with $R_{i,s+1}=0$.  So $F_k=\{R:R_{i,j}=0\text{ for }j>k\}$ is
$\Theta_N$-stable, and $F_k/F_{k-1}\cong V^n$ with $\Theta$ acting blockwise
($V$ as in Lemma~\ref{lem:D-module}).  Let $k_0$ be least with $W_R\cap
F_{k_0}\ne0$, and suppose $k_0\ge1$.  Then $W_R\cap F_{k_0}$ embeds into
$F_{k_0}/F_{k_0-1}\cong V^n$; a minimal nonzero stable subspace $N$ of its
image is simple, and some block projection $\mathrm{pr}_i$ is nonzero on $N$,
hence an isomorphism $N\to V$ by Lemma~\ref{lem:D-module}(2).  Let $\tilde N$
be the preimage of $N$ in $W_R\cap F_{k_0}$.  The map
$R\mapsto(R_{i,k_0},R_{i,k_0-1})$ is equivariant from $F_{k_0}$ to
$V\oplus V$ with $\Theta_2(A,B)=(\sigma(A)H^w,\sigma(B)H^w+\sigma(A)H'^w)$, and
the image of $\tilde N$ is a $\Theta_2$-stable subspace projecting
isomorphically onto the first summand.  So it is a graph
$\{(A,AS)\}$ with $S\in\Mat_r(K_w)$, and stability gives
$\sigma(A)\sigma(S)H^w+\sigma(A)H'^w=\sigma(A)H^wS$ for all $A$, that is
$H^wS-\sigma(S)H^w=H'^w$, against Lemma~\ref{lem:D-module}(4).  Hence
$W_0=W_R\cap F_0\ne0$.

\emph{(h) A torsion relation at $w$.}  On $F_0\cong V^n$ the operator
$\Theta_N$ acts blockwise, so, as in (g), $W_0$ contains a stable subspace
isomorphic to $V$; let $\iota\colon V\to W_0$ be an injective equivariant
map.  Its components $\mathrm{pr}_i\iota$ are endomorphisms of $V$, not all
zero, given by matrices $S_i$ with $H^wS_i=\sigma(S_i)H^w$.  By
Lemma~\ref{lem:D-module}(3) there are $a_1\in\Fq[t]\smallsetminus\{0\}$ and
$b_i\in\mathrm{End}_{\mathbb C_w}(\phi^w)$, not all zero, such that
$R\mapsto Ra_1S_i$ is right multiplication by $b_i$; and $a_1\iota$ still
maps into $W_0$, since $\sigma(a_1)=a_1$.  Applying $a_1\iota$ to the row of
$1\in\mathcal M$, the row $R_*$ whose block $(i,0)$ is the row of $b_i$ lies
in $W_0$, so $R_*X^0\in K_w$.  Let $F^0_i$ be the first coordinate of the
block $(i,0)$ of $X^0$.  The first $r-1$ rows of the system give that block
as $(F^0_i,\sigma F^0_i,\dots,\sigma^{r-1}F^0_i)$, and the last row gives
$\phi^w_\theta(F^0_i)=tF^0_i+z^w_i$.  The map
$e_i\colon\mathcal M\to\cG_w/K_w$, $m\mapsto m(F^0_i)\bmod K_w$, is
$\mathbb C_w$-linear, satisfies $e_i(\tau m)=\sigma e_i(m)$, and
$e_i(t\cdot m)=m(tF^0_i+z^w_i)\equiv t\,e_i(m)$, since
$m(z^w_i)\in\mathbb C_w$.  So $e_i(\sum_ap_a(t)\cdot\tau^a)\equiv
\sum_ap_a\sigma^aF^0_i$, and
$R_*X^0\equiv\sum_ie_i(b_i)=\sum_ib_i(F^0_i)\pmod{K_w}$.  Hence
$f=\sum_ib_i(F^0_i)\in K_w$, and, as the $b_i$ commute with
$\phi^w_\theta$,
\[
  \phi^w_\theta(f)-tf=\beta,\qquad\beta=\sum_ib_i(z^w_i)\in\mathbb C_w .
\]
If $f$ had a pole not algebraic over $\Fq$, its forward orbit under
$\gamma\mapsto\gamma^q$ would be infinite; take the last pole $\gamma_*$ on
that orbit.  Then $\kappa^w_r\sigma^r(f)$ has a pole at $\gamma_*^{q^r}$ and
none of $f$, $tf$, $\sigma^j(f)$ $(j<r)$ has one there, which is impossible.
So the poles of $f$ are algebraic over $\Fq$, and
$h=a_2f\in\mathbb C_w[t]$ for some $a_2\in\Fq[t]\smallsetminus\{0\}$, with
$\phi^w_\theta(h)-th=a_2\beta$.  The additive map
$\Lambda(\sum_jh_jt^j)=\sum_j\phi^w_{\theta^j}(h_j)$ kills $\phi^w_\theta(h)-th$
(both terms go to $\sum_j\phi^w_{\theta^{j+1}}(h_j)$) and sends $a_2\beta$ to
$\phi^w_{a_2(\theta)}(\beta)$.  So $\phi^w_{a_2(\theta)}\bigl(\sum_ib_i(z^w_i)\bigr)=0$.

\emph{(i) Return to $v$.}  Let $m_0$ bound the $\tau$-degrees of the $b_i$,
and fix $(i_0,k_0)$ with $\tau^{k_0}$-coefficient of $b_{i_0}$ nonzero.  The
conditions ``$\deg b_i\le m_0$, $b_i\phi_\theta=\phi_\theta b_i$,
$\phi_{a_2(\theta)}(\sum_ib_i(z_i))=0$, and $\beta_{i_0,k_0}u=1$'' are polynomial
equations in the coefficients of the $b_i$ and one variable $u$, with
coefficients in $E_0=\Fq(\theta,\kappa,z)$.  They have a solution in
$\mathbb C_w$ for the data $\varepsilon(\kappa),\varepsilon(z)$.  By the
Nullstellensatz a system over $E_0$ has a solution in one algebraically
closed field containing $E_0$ if and only if $1$ is not in the ideal it
generates, a condition on $E_0$ alone; as $\varepsilon$ is an isomorphism of
$E_0$ onto its image, the system for $\kappa,z$ has a solution in $\Cv$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packet}]
Since $G_{i,j}=\sigma X_{u_i}^{(j)}$ coordinatewise and $\sigma$ is an
automorphism of $\cG_v$ preserving $\Cv(t)$, the transcendence degree in the
theorem is that of the coordinates of $\mathbf X$.

\emph{Lower bound.}  Reorder so that $u_1,\dots,u_\ell$ is a
$K_\phi$-basis of $\langle u_1,\dots,u_n\rangle$.  If the $r(s+1)\ell$
coordinates of the $X^{(j)}_{u_i}$, $i\le\ell$, were dependent,
Proposition~\ref{prop:D-exclusion} would give $b_i$, not all zero, and
$a\ne0$ with $\phi_a(\sum_{i\le\ell}b_i(z_i))=0$.  By
Lemma~\ref{lem:D-endo}(1),(2), $|a\,\partial b_i|_v\le1$ and
$\phi_a(\sum_ib_i(\exp_\phi u_i))=\exp_\phi\bigl(a\sum_i\partial b_i\,u_i\bigr)$,
so Lemma~\ref{lem:D-endo}(3) gives $\sum_i\partial b_i\,u_i=0$ with
$\partial b_i\in K_\phi$ not all zero, a contradiction.

\emph{Upper bound.}  Let $i>\ell$.  Clearing denominators in $K_\phi=
\Frac\,\partial\mathrm{End}(\phi)$, there are $b\ne0$ and $b_{i'}$
($i'\le\ell$) in $\mathrm{End}(\phi)$ with
$\partial b\,u_i=\sum_{i'}\partial b_{i'}u_{i'}$, and
Lemma~\ref{lem:D-endo}(2) and additivity give
$b(F_{u_i})=\sum_{i'}b_{i'}(F_{u_{i'}})$.  Over $\Cv$, with $\mathcal
M_v=\Cv\{\tau\}$ as in Lemma~\ref{lem:D-module}, write
$b=\sum_ap_a(t)\cdot\tau^a$; since $\phi_\theta^k(F_u)=t^kF_u+\nu_k$ with
$\nu_k\in\Cv[t]$ (by $\phi_\theta(F_u)=tF_u+z$), one gets
$b(F_{u_i})=R_bX_{u_i}+\nu$ with $\nu\in\Cv[t]$ and $R_b=(p_a)\ne0$, and
likewise for the $b_{i'}$.  Put $K=\Cv(t)$.  Since
$\sigma(RX_u)=\Theta(R)X_u+\sigma(R)c_u$, every $\Theta^h(R_b)X_{u_i}$ lies in
$K(X_{u_1},\dots,X_{u_\ell})$; by Lemma~\ref{lem:D-module}(2) over $\Cv$ (its
proof uses only that the field is algebraically closed and $\kappa_r\ne0$),
the $\Theta^h(R_b)$ span $K^r$, so the coordinates of $X_{u_i}$ lie in
$K(X_{u_1},\dots,X_{u_\ell})$ and are affine-linear in them over $K$.  The
Leibniz rule for $\partial_t^{(j)}$ puts the jets $X^{(j)}_{u_i}$ in the
$K$-span of $1$ and the $X^{(j')}_{u_{i'}}$, $j'\le j$, $i'\le\ell$.  Hence
the transcendence degree is at most $r(s+1)\ell$.
\end{proof}

Put $P_{i,j,h}=\partial_t^{(j)}\sigma^hF_i(t)|_{t=\theta}$ for $0\le j\le s$
and $1\le h\le r$.  Evaluating \eqref{eq:D-affine} at $t=\theta$, where
$(t-\theta)\alpha_0u_i/(\theta-t)=-u_i$ and every other series converges by
the bound $|\theta^{q^l}-\theta|\ge\delta$ $(l\ge1)$ of the proof of
Theorem~\ref{thm:drinfeld-incidence}, gives
\begin{equation}\label{eq:drinfeld-u}
  u_i=z_i-\sum_{h=1}^r\kappa_hP_{i,0,h}.
\end{equation}
Let $\xi=(\theta,\kappa_1,\dots,\kappa_r,u_1,\dots,u_n,z_1,\dots,z_n,
(P_{i,j,h}))$, to which any further numerical parameters may be added, and
let $X$ be its $\Fbar$-locus.  For $x$ near $\xi$ on the fixed-marking fibre $X_\theta$, let $\mathbf
G^{\mathrm{coh}}_x(\theta)$ be the coherent value at $\theta$
(Section~\ref{subsec:everyplace}) of the solution of the system displayed in
the proof below, with the coefficients $\kappa(x)$, $z(x)$ of $x$ (the system depends on
$x$ only through $\theta,\kappa(x),z(x)$); the
\emph{incidence} is the set of $x$ whose $P$-coordinates equal
$\mathbf G^{\mathrm{coh}}_x(\theta)$, and $p_{0,v}$ is its local dimension at
$\xi$.

\begin{theorem}[Drinfeld incidence at every finite place]
\label{thm:drinfeld-incidence}
\[
  \dim X=1+r(s+1)\dim_{K_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
Equivalently, for $\xi$ as displayed,
\[
  \trdeg_kk\bigl(\kappa,u,z,(P_{i,j,h})\bigr)
  =r(s+1)\dim_{K_\phi}\langle u_1,\dots,u_n\rangle+p_{0,v}.
\]
The incidence is locally pure, and is cut out set-theoretically by as many
linear combinations of comparison equations as the functional degree on the
right.
\end{theorem}

\begin{proof}
Let $\mathbf X$ be as before Proposition~\ref{prop:D-exclusion} and
$\mathbf G=\sigma\mathbf X$, whose coordinates are the $G_{i,j}$.  Applying
$\sigma$ to $\sigma\mathbf X=\mathbf H\mathbf X+\mathbf c$
(Lemma~\ref{lem:D-affine}(3)) gives
\[
  \sigma\begin{pmatrix}\mathbf G\\1\end{pmatrix}=\mathfrak A
  \begin{pmatrix}\mathbf G\\1\end{pmatrix},\qquad
  \mathfrak A=\begin{pmatrix}\sigma\mathbf H&\sigma\mathbf c\\0&1\end{pmatrix},
  \qquad
  \det\mathfrak A=\Bigl(\pm\frac{t-\theta^q}{\kappa_r^q}\Bigr)^{n(s+1)} ,
\]
where $\sigma\mathbf H$, $\sigma\mathbf c$ have their coefficients raised to
the $q$-th power; $\mathfrak A$ is rational over $\Fq$ in $(\theta,\kappa,z,t)$.
We apply Theorem~B with $\mathbb F=\Fq$, $C=\mathbb P^1$, the marking $\theta$
(so $w=v$), the branch $g=(\mathbf G,1)\in\cG_v^{N+1}$, the tuple $\xi$
(which contains the marking, the coefficients $\kappa,z$, the further
parameters $u$ and any others), and the output $((P_{i,j,h}),1)$.

\emph{Goodness.}  The entries of $\mathfrak A$ are polynomial in $t$, and
those of $\mathfrak A^{-1}$ have poles only at $t=\theta^q$; since $\theta$ is
transcendental over $\Fq$, $\theta^{1/q^k}\ne\theta^q$ for all $k\ge0$.

\emph{The output is the coherent value.}  Let $\epsilon\in\Fbar$ be the
Teichm\"uller representative of the residue of $\theta$ at $v$ and
$\delta=|\theta-\epsilon|\in(0,1)$.  For $l\ge1$, $k\ge0$:
$\theta^{q^l}-\theta^{1/q^k}=(\epsilon^{q^l}-\epsilon^{1/q^k})+
((\theta-\epsilon)^{q^l}-(\theta-\epsilon)^{1/q^k})$; the first bracket is $0$
or a unit, and in the second $|\theta-\epsilon|^{q^l}<|\theta-\epsilon|^{1/q^k}$,
so $|\theta^{q^l}-\theta^{1/q^k}|\ge\delta$.  Every coordinate of $\mathbf G$ is
a series $\sum_m\alpha_m^{q^h}u_i^{q^{m+h}}(\theta^{q^{m+h}}-t)^{-(j+1)}$ with
$h\ge1$; it therefore converges at every $a_k=\theta^{1/q^k}$, uniformly in
$k$, with terms bounded by $\delta^{-(s+1)}|\alpha_mu_i^{q^m}|^{q^h}$.  Let
$\gamma_k$ be the column of these values, with last entry $1$; then
$\gamma_0=((P_{i,j,h}),1)$.  The identity $\sigma(\mathbf G,1)=\mathfrak
A(\mathbf G,1)$ is obtained (Lemma~\ref{lem:D-affine}) by summing over $m$
identities between rational functions of $t$ with poles in
$\{\theta^{q^l}:l\ge1\}$, followed by a reindexing through the recursion of
the $\alpha_m$; at $t=a_k$ all the series involved are null families, so the
same computation gives $\gamma_{k+1}^{[q]}=\mathfrak A(\xi,a_k)\gamma_k$,
because the $q$-th power of the value at $a_{k+1}$ of such a series is the
value at $a_k$ of its twist.  Let $R^{(M)}$ be the truncation of
$(\mathbf G,1)$ to the terms $m\le M$, a rational vector.  Then
$\|R^{(M)}-g\|\to0$ and $\sup_k\|R^{(M)}(a_k)-\gamma_k\|\to0$ as $M\to\infty$,
so Lemma~\ref{lem:B-coherent}(4) gives $\gamma_k=g_{\xi,k}$ for all $k$; in
particular the output of $\xi$ is $g_{\xi,0}$.

\emph{Conclusion.}  By Theorem~\ref{thm:packet},
$D=\trdeg_{\Cv(t)}\Cv(t)(\mathbf G,1)=r(s+1)\ell$.  Theorem~B gives
$\dim X=1+D+p_{0,v}$ and local purity of the incidence, and its proof
(Section~\ref{subsec:everyplace-proof}) gives the cut-out by $D$ of the
comparison coordinates.  Finally
$\dim X=\trdeg_{\Fbar}\Fbar(\theta,\kappa,u,z,P)=1+\trdeg_kk(\kappa,u,z,P)$,
because $\Fbar(\theta)$ is algebraic over $k$; this is the second form.
\end{proof}

\begin{remark}[the Carlitz module]
\label{rem:carlitz-everyplace}
For the Carlitz module, $r=1$, $\kappa_1=1$ and $K_\phi=k$.  Indeed, if
an endomorphism $b$ of $C$ has $\tau$-degree $m$ and leading coefficient
$\beta_m$, comparing the coefficients of $\tau^{m+1}$ in $bC_\theta=C_\theta b$
gives $\beta_m=\beta_m^q$, so $\beta_m\in\Fq^\times$, and $b-C_{\beta_m\theta^m}$
has lower degree; by induction on the degree every endomorphism is some
$C_a$ with $a\in A$, so $\mathrm{End}(C)=A$ and $\partial C_a=a$.  With $s=0$,
\eqref{eq:drinfeld-u} gives $u_i=z_i-P_{i,0,1}$, and
Theorem~\ref{thm:drinfeld-incidence} reads
$\trdeg_kk(u,e_{C,v}(u))=\dim_k\langle u\rangle_k+p_{0,v}$ for
$u_1,\dots,u_n$ in the convergence disc of $e_{C,v}$.  This contains
Theorem~\ref{thm:vadic}, by a second route that uses no Kummer arithmetic.
\end{remark}

\subsection{Credit for \texorpdfstring{Sections~\ref{subsec:everyplace}--\ref{subsec:drinfeld}}{Sections 6.4-6.7}}

Theorem~B is the formula~\eqref{eq:main} of Theorem~A at
every place.  When the coefficient data are algebraic, $p_0=0$ and the
solution lies in the class of entire solutions to which Chen's $v$-adic
criterion \cite[Theorem~2.2.2]{Che25} applies, the equality of the
functional and the numerical transcendence degree is Matsuzuki's
\cite[Theorem~4.4]{Mat26}, at every finite place, derived from that
criterion; Theorem~B
adds transcendental data with the term $p_0$, general Gauss branches and
general curves, and its proof uses no criterion of
Anderson--Brownawell--Papanikolas type.  The nearest prior of
Theorem~\ref{thm:twoplace} is Matsuzuki's comparison of functional
transcendence degrees across two places in one difference domain
\cite[\S5]{Mat26}, by Picard--Vessiot theory and for his class of motives;
Theorem~\ref{thm:twoplace} allows arbitrary constant residual matrices.
Mishiba proved the $v$-adic functional theory of periods of $t$-motives,
for \'etale-normalized periods, and the $v$-adic criterion in rank one
\cite{Mis12}.  Theorem~\ref{thm:motivic} uses Papanikolas's functional theorem
\cite{Pap08}. For the algebraic independence of the specified CM
Carlitz periods see \cite[arXiv v3, Theorem~1.3.1]{CWY24}.
For results at infinity on periods, logarithms and their
hyperderivatives see \cite{CP12,Mau18,NP24,MN26}.
Theorem~B is deduced from
Theorem~A, whose proof in Appendix~\ref{app:thmA} does not depend on the
place of the marking.

\section{Part III: the backward orbit at an algebraic point}
\label{sec:partIII}

\subsection{The kernel of the finite-place map}
\label{subsec:ccm}

For a nonempty index $\mathbf s=(s_1,\dots,s_r)$ of positive integers, of weight
$\mathrm{wt}(\mathbf s)=\sum s_i$, Thakur's multiple zeta value is
\[
  \zeta_A(\mathbf s)=\sum\frac{1}{a_1^{s_1}\cdots a_r^{s_r}}\in\ki,
\]
the sum over monic $a_i\in A$ with $\deg a_1>\dots>\deg a_r\ge0$
\cite{Tha04}.
Chang and Mishiba defined $v$-adic values $\zeta_A(\mathbf s)_v\in k_v$
through an $\infty$-adic presentation of $\zeta_A(\mathbf s)$ by Carlitz
multiple star polylogarithms at integral points, continued $v$-adically
\cite[Theorem~5.2.5, Definition~6.1.1]{CM21}.
Including $1$ as in Section~\ref{subsec:partIII-intro}, let
$\Zbar$ and $\Zbar_v$ be the $\kbar$-algebras they generate, and $\phi_v$ the homomorphism of
Section~\ref{subsec:partIII-intro} \cite[Theorem~1.2.3]{CCM22}.
Theorem~\ref{thm:ccm} is stated there.

The proof is given in Appendix~\ref{app:ccm}. It uses the
Anderson--Brownawell--Papanikolas criterion at infinity, Chang's refined
criterion at the finite place, and the statements of Chang, Chen and
Mishiba and of Chang and Mishiba listed there as (E1)--(E4).

\emph{Credit.}  The map $\phi_v$, the inclusion
$(\zeta_A(q-1))\subseteq\ker\phi_v$ and the conjecture are due to Chang,
Chen and Mishiba \cite{CCM22}; the $v$-adic values to Chang and Mishiba
\cite{CM19,CM21}. Chen \cite[Remark~3.3.6]{Che25} gives homogeneity
over $\kbar$ in degree one. For the polynomial structure
at infinity see Lai \cite{Lai26}, and for weight grading and linear
descent at infinity see Chang \cite{Cha14}. The lifting criterion is
due to Anderson, Brownawell and Papanikolas \cite{ABP04}, with Chang's
refinement \cite{Cha09} and Chen's $v$-adic form \cite{Che25}.
Tsui \cite[v2, Theorems~1.2 and~1.3, Remark~1.5]{Tsu26a} and,
independently, Adam and Estienne
\cite[viXra:2609.0043v1, Th\'eor\`emes~3 and~5, p.~2]{AE26}
state weight grading and scalar extension from $k$ to $\kbar$ for
two algebras at every finite place $v$. One is generated by $v$-adic
Carlitz multiple polylogarithms at algebraic points in the convergence
domain with all coordinates nonzero. The other is generated by
$v$-adic multiple zeta values.
We adapt Tsui's finite-place Frobenius
column for strict sums \cite[v2, \S\S3.1--3.3]{Tsu26a}. Tsui states the
kernel conjecture over $k$ in \cite[v2, Conjecture~4.1]{Tsu26b}.
Appendix~\ref{app:ccm} obtains
the reverse inclusion by descent through the infinite place.

\subsection{Curves in powers of the Carlitz module}
\label{subsec:bm}

Theorem~\ref{thm:bm} is stated in Section~\ref{subsec:partIII-intro}.
Equivalently, with $R_x=\{a\in A^n:[a]x\text{ is Carlitz torsion}\}$, the
set of $x\in X(K)$ with $\rk R_x\ge2$ is finite.  It holds for the module
$C_\theta=\theta+\tau_q$ for every power $q$ of $p$.

Let $F$ be an algebraically closed field containing $k$, $\Gamma/F$ a
smooth projective curve, and $Y_1,\dots,Y_m\in F(\Gamma)$ free modulo
constants for the Carlitz action.  Write $q=p^e$.  Use the formal series
$\lambda(X)=\log_C X=\sum_{j\ge0}l_jX^{q^j}$ and
$\mathcal G(X)=\sum_{j\ge1}g_jX^{q^{-j}}$, $g_1=1$,
$g_{j+1}=(\theta-\theta^{q^{-j}})g_j$, negative powers of $q$ denoting
Frobenius roots in a perfect closure.  At each pole fix a uniformizer $z$
and group the negative Laurent exponents into chains $-d,-dp,-dp^2,\dots$
with $d>0$, $p\nmid d$.  For an additive row
$P_i(X)=\sum_{h=0}^Hc_{ih}X^{p^h}$, $c_{ih}\in F$, not all zero, the
coefficient of any one chain exponent in $\sum_iP_i(\lambda Y_i)$ or in
$\sum_iP_i(\mathcal GY_i)$, formed from the principal parts of the $Y_i$,
is a finite sum; at the negative end, chain exponents $-dp^j$ with $j<0$
are allowed.

\begin{lemma}[two-ended principal parts]
\label{lem:twoended}
There are integers $C_1,C_2$, depending only on the principal parts of the
$Y_i$ and on $q$, such that:
\begin{enumerate}[label=(\arabic*)]
\item in $\sum_iP_i(\lambda Y_i)$, for every $n\ge C_1(H+1)$, at least one
coefficient at some chain exponent $-dp^{e(n+i)+r}$, with
$0\le i<C_2(H+1)$ and $0\le r<e$, is nonzero;
\item in $\sum_iP_i(\mathcal GY_i)$, the coefficients do not all vanish
for sufficiently negative chain indices.
\end{enumerate}
The constants in (1) are computable from the principal parts over a
presented finitely generated field of definition.
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{app:twoended}]
The coefficients of the chain $-dp^{b+eu}$ in $Y_i$, twisted, form
polynomials $S_{i,\rho,b}(T)=\sum_u\alpha_{i,\rho,b+eu}^{q^{-u}}
\prod_{v<u}(T-\theta^{q^{-v}})$ with $S(C_\theta Y)=TS(Y)$; expanded in an
$\Fq$-basis they give a matrix over $\Fq[T]$ of full rank $m$ exactly when
the $Y_i$ are free.  Both $l_j$ and $g_j$ satisfy
$s_{j-1}=(\theta-\theta^{q^j})s_j$ away from the endpoint, so the
coefficient at one output index is
$\sum_{h,j}A_{h,j}s_{n+a_h}^{p^h}z_{h,j}^{q^n}$ with $A_{h,j}$ independent of
$n$ and not all zero.  The matrix of these sums at $n,\dots,n+L-1$ is a
specialization at $T=\theta$, after the twist $\sigma^n$, of the semilinear
matrix of Lemma~\ref{lem:L} with multipliers
$R_h=(T^{p^h}-\theta^{p^{r-b_h}q})^{-1}$ of distinct orders at infinity, so
its determinant is a nonzero rational function, whose numerator has degree
at most $CL^2p^H$ with coefficients in a fixed finitely generated field $E$.
At the positive end it does not vanish at $\theta^{q^{-n}}$ for
$n\ge C_1(H+1)$ by Lemma~\ref{lem:G1}; at the negative end the points
$\theta^{q^{-n}}$, $n\to-\infty$, are pairwise distinct and the fixed
numerator has finitely many zeros (Lemma~\ref{lem:G0}).
\end{proof}

The complete proof is given in Appendix~\ref{app:bm}; we outline it.

\begin{proof}[Outline of the proof of Theorem~\ref{thm:bm}]
\emph{Reductions.}  Constant rows are split off, and intersection points
are algebraic when the curve is defined over $\kbar$.

\emph{The two-ended principal-part theorem.}  Lemma~\ref{lem:twoended}
above.

\emph{Contact, heights, counting.}  Theorem~\ref{thm:contact}, proved in
Section~\ref{subsec:contact} from Lemma~\ref{lem:twoended} and without
Theorem~\ref{thm:bm}, bounds the
contact of polynomials with local Carlitz logarithms.  A projective
coefficient-degree lemma and the negative end bound coarsened heights; a
translated height theorem, with arbitrarily many constant coordinates, bounds
the height of points with two independent relations by $O(1+\log[k(y):k])$;
an expanding-radius count, by Weierstrass preparation and Newton polygons,
bounds the number of such points of bounded degree polylogarithmically; and
a polynomial Lehmer bound with inseparable degrees closes the argument over
$\kbar$ in the manner of Pila and Zannier \cite{PZ08}.

\emph{Descent.}  Transcendental coefficients are removed by bounded
ramification and specialization, by induction on the transcendence degree
of the field of definition.
\end{proof}

\emph{Credit.} Brownawell and Masser formulate the conjecture for
$q=p$ \cite[Conjecture, p.~3]{BM22} and prove its $n=3$ case
\cite[Theorem, p.~4]{BM22}, with an explicit extension remark for
arbitrary finite fields in \S1. Their Proposition~1 gives bounded
absolute height for a single homogeneous relation. Their relative
height bound for a single row with target algebraic over $k$ appears
in \cite[\S10, Lemma~18, (62)]{BM22}. The relative part of
Theorem~\ref{thm:I-height} allows two independent projected rows and
translated targets from fixed constants that may have positive relative
height. Their Proposition~2 is a Lehmer-type bound stronger than the
polynomial one used here. The case $n=2$ follows from
\cite[Theorem~1]{Sca02}.
Their work on additive groups with Frobenius
structure \cite{BM17} preceded it.  For the Lehmer-type input see also Denis,
David and Pacheco, Demangos, and Bosser and Galateau
\cite{Den-Lehmer,DP,Dem,BG}.  For curves in powers of the multiplicative group
over $\overline{\mathbb Q}$ the corresponding finiteness theorem is due to
Bombieri, Masser and Zannier \cite{BMZ99} and to Maurin \cite{Mau08}.

\section{Part IV: the forward direction}
\label{sec:partIV}

\subsection{Uniform boundedness of torsion}
\label{subsec:torsion}

In this subsection $A_0=\Fq[T]$, $K_0=\Fq(t)$, the structure map sends $T$
to $t$, and $\phi_T(X)=tX+g_1X^q+\dots+g_RX^{q^R}$ with $g_R\ne0$.  The
letter $T$ belongs to the coefficient ring and $t$ to the coefficient
field.  Valuations $v$ on a global function field $F$ have value group
$\mathbb Z$, $\log|z|_v=-v(z)$ (logarithms are to base $q$, so
$|z|_v=q^{-v(z)}$), $d_v=[\kappa(v):\Fq]$, and heights are
unnormalized: $h_F(z)=\sum_vd_v\log^+|z|_v$.

Theorem~\ref{thm:torsion} is stated in
Section~\ref{subsec:forward-intro}.  For a general coefficient ring it
gives the following bound.

\begin{corollary}\label{cor:torsionA}
Let $K$ be a global function field with full constant field $\Fq$, let $A$
be the ring of functions regular away from a fixed place, choose a
nonconstant $t\in A$, put $k_A=[K:\Fq(t)]$, and let $r\ge1$, $d\ge1$ and
$R=k_Ar$.  For every Drinfeld $A$-module $\phi$ of rank $r$ over a finite
extension $L/K$ with $[L:K]=d$,
\[
  |\phi(L)_{\mathrm{tors}}|\le
  \bigl(10^7(R+1)^4q^{8R}k_Ad\bigr)^{4R(R+1)(2R+1)} .
\]
\end{corollary}

\begin{proof}
For restriction to the polynomial ring see
\cite[Remark~5.2(2)]{AHP24}. Here $t$ has a pole, and only
at the designated place. Thus $A$ is the integral closure of
$\Fq[t]$ in $K$ (the inverse image of the affine line under
$t$ omits just that place). It is finite torsion-free over this
principal ideal domain, hence free of rank $k_A$, even if
$K/\Fq(t)$ is inseparable. Consequently $|A/tA|=q^{k_A}$ and
$\deg_X\phi_t=|A/tA|^r=q^{k_Ar}$, giving restricted rank $R$.
Every nonzero ideal $\mathfrak a$ of $A$ meets $\Fq[t]$
nontrivially since $A/\mathfrak a$ is finite. Thus every
$A$-torsion point is torsion for the restriction. Apply the
second bound of Theorem~\ref{thm:torsion} with $[L:\Fq(t)]=k_Ad$.
\end{proof}

\emph{The marked space.}  Let $x\ne0$ be a torsion point of exact order
$a$, $n=\deg a$, $N=q^n$.  Scale the module so that $x=1$, and put
$x_i=\phi_{T^i}(1)$ for $0\le i<n$, $X=(x_0,\dots,x_{n-1})$ and
$V=\langle x_0,\dots,x_{n-1}\rangle_{\Fq}$; $V$ is stable under $\phi_T$.  If
$n>R$, the field $F=\Fq(x_0,\dots,x_{n-1})$ contains $t,g_1,\dots,g_R$, and
we replace $L$ by $F$ and put $D=[F:\Fq(t)]$. For $n\le R$
retain $F=L$ and $D=[L:\Fq(t)]$. Let
$\lambda_v=\max_{g_i\ne0}\log|g_i|_v/(q^i-1)$, $h=\sum_vd_v\lambda_v$ and
$H=h+2nD$.  For $1\le j\le n$ let
$W_j(X)=\langle X,X^{[q]},\dots,X^{[q^{j-1}]}\rangle$, where $X^{[q^l]}$ is
the coordinatewise $q^l$-th power, and let $H_j(X)$ be the height of its
Pl\"ucker coordinates over $F$.

\begin{lemma}[R3, the Moore plateau]
\label{lem:plateau}
In this setting $0\le H_j(X)\le H/(q-1)$ for $1\le j\le n$.
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{app:torsionlemmas}]
At each place, an $\Fq$-basis of $V$ adapted to the valuation filtration
computes the logarithmic maximum of the $j$-row Moore minors as
$\sum_{i\le j}q^{j-i}(m_i(v)-\lambda_v)$.  Summing over places,
$H_j(X)=\sum_{i\le j}q^{j-i}c_i$ with $c_i=\sum_vd_vm_i(v)-h$, and $H_n(X)=0$
because the full Moore determinant is a nonzero scalar.  Hence
$H_j(X)=-\sum_{i>j}q^{j-i}c_i$, and the local lower bound $c_i\ge-H$ gives
the claim by summing a geometric series.
\end{proof}

The right side does not grow with $j$.  At a pair consisting of a place and
an inertia element $\tau$ at that place, subtracting the row $X^{[q^l]}$
from the row $\tau(X)^{[q^l]}$ gains $q^l$ times the local contact, so over
$m$ rows the saving is $(1+q+\dots+q^{m-1})$ times the contact, against the
bounded heights of the two Moore spaces.  When the $2m$ rows are dependent,
the following lemma applies.

\begin{lemma}[isogenies from a dependence]
\label{lem:isog}
Let $\tau$ be an $\Fq$-embedding of $F$ into an algebraic closure,
$Y=\tau(X)$ and $\psi=\tau\phi$. Write $x_c=\phi_c(1)$ and
$y_c=\tau(x_c)=\psi_c(1)$ for $c\in A_0/(a)$. Suppose the $2m$
rows $X^{[q^l]},Y^{[q^l]}$, $0\le l<m$, are linearly dependent
and $n>2m+R$. If $\tau$ is an $\Fq(t)$-embedding, there are monic
$b_1,b_2\in A_0$ of degree at most $m$ and isogenies
$\eta\colon\phi\to\psi$, $\nu\colon\psi\to\phi$ of Frobenius
degree at most $(R+1)m$ with $\eta(x_c)=y_{b_1c}$,
$\nu(y_c)=x_{b_2c}$ and $\nu\eta=\phi_{b_1b_2}$.

More generally there are $0\le i,j<m$ with $\min(i,j)=0$ and
$t^{q^i}=\tau(t)^{q^j}$ for which the same conclusion holds
after raising the coefficients and marked points on the $\phi$
side to $q^i$ and those on the $\psi$ side to $q^j$. The existence
of isogenies in both directions without twisting requires $\tau(t)=t$.
\end{lemma}

\begin{proof}[Outline; the proof is in Appendix~\ref{app:torsionlemmas}]
Choose a nonzero row $U(X)-W(Y)$ of additive polynomials of least maximal
Frobenius degree $l<m$ vanishing on $\Gamma=\{(x_c,y_c)\}$; it has a nonzero
linear part.  The row $U\phi_T-W\psi_T$ also vanishes on $\Gamma$.  Left
division in the ring of additive polynomials, minimality, and a B\'ezout
count against $|\Gamma|=q^n>q^{2l+R}$ give an additive $\chi_T$ with
$U\phi_T=\chi_TU$ and $W\psi_T=\chi_TW$. Removing the lowest
Frobenius powers on the source sides gives
separable isogenies from the indicated twists to $\chi$. Both
powers are trivial when $\tau(t)=t$. Factoring multiplication by
annihilators of their kernels gives $\eta$ and $\nu$.
\end{proof}

The complete proof is given in Appendix~\ref{app:torsion}; we outline it.

\begin{proof}[Outline of the proof of Theorem~\ref{thm:torsion}]
\emph{Two global estimates.}  At every place, torsion points lie in a local
size window (an upper bound by escape of the forward iterates, a lower bound
from the linear term).  The product formula then gives a Fourier bound
$N\le q^RH$ and the Moore plateau, Lemma~\ref{lem:plateau}.

\emph{Local approximation.}  An exact energy identity shows that a large
rational torsion space approximates every local torsion point, with a
global error budget that saves a power of $N$; in particular the places of
bad behaviour are few.  Their number is an output of the argument, not an
input.

\emph{The ramification dichotomy.} For a separating variable $z$
of $F$, Lemma~\ref{lem:G-diff} expresses the degree of the
different, multiplied by $[\Omega:F]$, as the weighted sum of
uniformizer displacements over the nonidentity inertia
restrictions. By~\eqref{eq:G-contact} these give lower bounds for
relative marked-vector valuations, losing one unit of normalized
contact on $S$.
If the $2m$ Frobenius rows of $X$ and $\tau(X)$ are independent, the
amplified contact and Lemma~\ref{lem:plateau} bound the weighted contact by
$4Hq^{-m}$.  If they are dependent, Lemma~\ref{lem:isog} gives isogenies of
bounded degree, and the local approximation shows that high contact then
forces $\tau$ to act trivially on the marking.  Summing gives a bound for
the different.

\emph{Logarithmic differentials and closing.}  An identity among logarithmic
differentials of the marked coordinates, which are $S$-units for a set $S$
of places controlled above, bounds their height by the different and $|S|$;
we use the separating-variable criterion
\cite[VIII, Proposition~5.4 and Corollary~5.6]{Lan02} and compute the divisor of
$dz$ locally over the maximal unramified subextension.
Combining the
bounds with $N\le q^RH$ eliminates every quantity that depends on $\phi$ or
$L$ and gives the first bound; the second follows from the structure of
finite $\Fq[T]$-modules.
\end{proof}

\emph{Why the bound is uniform.}  The quantities that depend on the module
are the coefficient height $h$, hence $H=h+2nD$, the local quantities at the
places of bad behaviour, and the different of $F/\Fq(z)$; those that depend
on $L$ are $D$ and the different.  The bad places enter through a set $S$ of
places whose degree is at most a constant times $HN^{-\beta}$ plus $2nD$:
the energy estimate charges each bad place a fixed amount against a budget
that is a negative power of $N$ times $H$, so the number of bad places is an
output of the argument, not an input.  In the closing inequality every
occurrence of $H$ on the right carries a factor $C\,D\,N^{-\alpha}$ or
$N^{-\beta}$, with $\beta=1/(2R+1)$, $\alpha=\beta/(4(R+1))$ and
$C=10^6(R+1)^4q^{7R}$, which depend only on $q$ and $R$; note
$\alpha,\beta\le1/3$.  So
either $N^\alpha\le2CD$, or $H\le2CD^2nN^{\beta/4}$; in the second case the
Fourier bound $N\le q^RH$ gives $N^{1-\beta/4}\le2Cq^RD^2n$, and, since
$n\le3N^{1/4}$ for every $n$, $N^{2/3}\le6Cq^RD^2$.  In either case
$N\le(10Cq^RD)^{1/\alpha}$, which is the first bound with
$10Cq^R=C_{q,R}$ and $1/\alpha=E_R$.  No modular curve, rational-point
theorem on moduli or isogeny theorem is used.  The bound on the bad places
plays the part that the count of cusps plays in the function-field form of
Szpiro's inequality for elliptic curves with a rational torsion point;
here the genus of the base is bounded through the different.

\emph{Credit.} Poonen formulated the conjecture and proved the
rank-one case \cite[Conjecture~2 and Theorem~1]{Poo97}.
In rank two he bounded the primary torsion for a fixed prime over a
fixed extension \cite[Theorem~6]{Poo97}. For Schweizer's uniform
bound on primary torsion for a fixed prime over extensions of bounded degree and the use of gonality,
see \cite{Sch-rank2,Sch04} and
\cite[Theorem~5.3 and \S5.2]{AHP24}.
For more general coefficient rings see
\cite[arXiv v3, Corollary~11.4]{CKK15}.
Armana excluded prime torsion in specified ranges for primes
of degrees three and four, and obtained a conditional uniform
bound in rank two for extensions of $\Fq(T)$ of degrees
$1\le d\le q$ \cite[Th\'eor\`eme~1.4 and Corollaire~1.6]{Arm12}.
Ingram \cite[arXiv v3, Corollary~1.2 and Theorem~1.4]{Ing13a}
recovered Ghioca's bound in terms of the number of places of bad
reduction and deduced the existence of non-torsion points of small
canonical height from uniform boundedness at fixed field and rank.
Ghioca also proved Lehmer-type inequalities \cite{Ghi07}.  Differents of torsion fields,
including the wild case, are treated by Chen and Lee \cite{CL13}, Gardeyn
\cite{Gar02} and Taguchi \cite{Tag92}, and local monodromy by Mornev
\cite{Mor24};
Moore determinants
and Galois-stable $\Fq$-spaces appear in \cite{Mor24}. Appendix~\ref{app:torsion}
uses Moore determinants and the different to obtain the bounds in
Theorem~\ref{thm:torsion}.

\subsection{Polynomial contact for Carlitz logarithms}
\label{subsec:contact}

Theorem~\ref{thm:contact} is stated in Section~\ref{subsec:forward-intro}.

\begin{proof}[Outline; the proof is in Appendix~\ref{app:contact}]
Let $L=F(\Gamma)$ and $t$ a separating parameter.  The Hasse--Taylor
homomorphism $t\mapsto t+S$ extends to $L[Z]$ by
$\mathfrak DZ_i=Z_i+\lambda(\mathfrak DY_i-Y_i)$; write
$\mathfrak D=\sum_jD_jS^j$, which is iterative.  Put
$I_B=(D_iG:0\le i\le B)$.

\emph{A component cannot persist.}  Let $V$ be an irreducible component of
$I_B$ of dimension $s$, of degree and local length at most $A_B$, a
polynomial in $M+B$ by B\'ezout.  In $s+1$ suitable coordinates the prime of
$V$ is generated by one polynomial $F_0$, monic for a graded order, with
coefficients of pole degree at most $C_DA_B$.  If $V$ is also a component of
$I_{B'}$ with $B'-B\ge A_Bp^k$, then $\mathfrak DF_0\equiv F_0\bmod S^{p^k}$.
The elements of $L$ invariant modulo $S^{p^k}$ are the $p^k$-th powers, so
after the translation $Z\mapsto Z+L_k(Y)$, with $L_k$ the truncation of
$\lambda$ below degree $p^k$, the coefficients of $F_0$ are $p^k$-th powers;
those of bounded pole degree are constant by Lemma~\ref{lem:R4}.  The top
coefficient of the translation difference is then a nonzero additive
polynomial $P$ with constant coefficients and
$f_\beta+P(L_k(Y))\in L^{p^k}$ for some $f_\beta$ of bounded pole degree.
The positive end of Lemma~\ref{lem:twoended} provides a
nonzero Laurent coefficient at an exponent not divisible by $p^k$, a
contradiction.

\emph{Order bound.}  So the dimension drops at least once in every
interval of polynomial length, and $I_B$ is the unit ideal for some
$B\le C(M+1)^C$.  A unit certificate $1=\sum_{i\le B}b_iD_iG$ with
polynomially bounded pole degrees, evaluated along the branch
$Z=\Lambda(s)$, where $D_iG$ becomes the $i$-th Hasse derivative of
$G(\Lambda(s))$, bounds the order of $G(\Lambda(s))$.
\end{proof}

\emph{Credit.}  The template is Ax's theorem \cite{Ax71}; for positive
characteristic see Kowalski \cite{Kow19,Kow24}; Binyamini, Novikov and
Saettone prove Ax--Lindemann for products of two Drinfeld modules
\cite{BNS26b}.  Independence of Carlitz logarithms at algebraic points is
due to Denis \cite{Den06} and Papanikolas \cite{Pap08}.

\subsection{A functional Carlitz--Schanuel inequality}
\label{subsec:axs}

\begin{definition}\label{def:rhoL}
In the setting of Theorem~\ref{thm:axs}, for a finitely generated subfield
$K/B$ of $L$ put
$\rho_L(K)=\limsup_{j\to\infty}\frac1j\log_p[L^{p^j}K:L^{p^j}]$.
\end{definition}

If $K$ contains the images of a set of coordinates generating $R$ as a
complete local $B$-algebra, then $\rho_L(K)=\dim R$; a nonconstant $p$-th
power is not assigned rank zero.  Indeed, if $f\in K$ is nonconstant,
Appendix~L.1(a) gives a largest $c$ with $f\in L^{p^c}$; write
$f=g^{p^c}$.  Then $g\notin L^p$, so $X^{p^i}-g^{p^i}$ is irreducible over
$L^{p^i}$ for every $i$, and applying $z\mapsto z^{p^c}$ gives
$[L^{p^j}(f):L^{p^j}]=p^{j-c}$ for $j\ge c$; hence $\rho_L(K)\ge1$.

The first statement follows from field degrees.  The $p^j$-th power map is an
isomorphism of $L$ onto $L^{p^j}$, and $B$ is perfect.  Put
$r=\dim R$.  By Cohen's structure theorem, $R$ is finite over a power
series subring $P=B[[y_1,\dots,y_r]]$ \cite[Tag~032D]{Stacks}, taking
$B$ as the coefficient field in the proof there.
The ring $P$ is free over $P^p=B[[y_1^p,\dots,y_r^p]]$ on the monomials
$y^\alpha$ with $0\le\alpha_\nu<p$.  These monomials therefore form a basis
of $L_P=\Frac P$ over $L_P^p$: they span, since $1/b=b^{p-1}/b^p$, and they
stay independent, by clearing denominators.  So $[L_P:L_P^p]=p^r$.  As
$[L:L_P]$ is finite and $[L^p:L_P^p]=[L:L_P]$, computing $[L:L_P^p]$
through $L_P$ and through $L^p$ gives $[L:L^p]=p^r$.  Hence
$[L:L^{p^j}]=p^{rj}$, and $\rho_L(K)\le r$ for every $K$.  Conversely,
write $R=B[[X_1,\dots,X_N]]/\mathfrak a$, with $X_\nu$ mapping to the given
coordinates $x_\nu$.  The ring $B[[X]]$ is spanned over
$B[[X]]^{p^j}=B[[X_1^{p^j},\dots,X_N^{p^j}]]$ by the monomials $X^\alpha$
with $0\le\alpha_\nu<p^j$, so $R=\sum_\alpha R^{p^j}x^\alpha$, and, since
$1/b=b^{p^j-1}/b^{p^j}$, $L=L^{p^j}(x_1,\dots,x_N)$.  If the $x_\nu$ lie
in $K$, then $L^{p^j}K=L$ for every $j$, and $\rho_L(K)=r$.

Write $q=p^e$, let $\tau$ act by $\tau u=u^p\tau$, and let
$\cD=B((\tau))$ and $\mathcal R=B[[\tau]]$, acting on formal functions by
additive series.  The Carlitz exponential is the element
$\mathbf E=\sum_{i\ge0}D_i^{-1}\tau^{ei}$ of $\mathcal R$.

\begin{theorem}[skew rank]
\label{thm:skew}
Let $X$ and $Y$ be $n\times h$ matrices of finite additive $p$-polynomials
over $B$, and put $M=Y-\mathbf EX$.  Suppose there is a solution $w$ of
$Mw=0$ on a left $\cD$-vector space such that the entries of $Xw$ have no
nonzero $k$-linear relation.  Then $M$ has full row rank over $\cD$.
\end{theorem}

The proof is given in Appendix~\ref{app:skew}.

The proof of Theorem~\ref{thm:axs} is given in Appendix~\ref{app:axs}.

For Kowalski's additive-series result, see Section~\ref{subsec:forward-intro}.

\appendix

\section{Proofs for \texorpdfstring{Section~\ref{sec:method}}{Section 3}}
\label{app:method}

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:G2}}{Lemma 3.3}}

\emph{Step 1: residue independence.}  The residue field of $L$ is
$\kappa_L=\mathbb F'(\bar b)$ with $\bar b$ algebraically independent over
the finite field $\mathbb F'$, so $\bar b$ is a $p$-basis of $\kappa_L$.  The
residue field $\kappa_M$ is finite over $\kappa_L$, of degree at most
$f(M/L)\le[M:L]\le E_0$, so $\kappa_s$ is finite separable over $\kappa_L$;
hence $\kappa_s=\kappa_s^p\kappa_L$ and $\bar b$ is a $p$-basis of
$\kappa_s$.  Therefore $\{\bar b^{K/B}:K\in[0,B)^a\}$ is a basis of
$\kappa_s(\bar b^{1/B})=\kappa_s^{1/B}$ over $\kappa_s$.  By the choice of
$L_0$, $\kappa_M\subseteq\kappa_s^{1/L_0}=\kappa_s(\bar b^{1/L_0})$, and
$L_0\le[\kappa_M:\kappa_s]\le E_0$.  Suppose
$\sum_{J\in[0,B/L_0)^a}\gamma_J\bar b^{J/B}=0$ with $\gamma_J\in\kappa_M$,
and write $\gamma_J=\sum_{K\in[0,L_0)^a}\gamma_{JK}\bar b^{K/L_0}$ with
$\gamma_{JK}\in\kappa_s$.  Since $\bar b^{J/B}\bar b^{K/L_0}=
\bar b^{(J+K\cdot B/L_0)/B}$ and the exponents $J+K\cdot B/L_0$ are pairwise
distinct points of $[0,B)^a$ (mixed radix), every $\gamma_{JK}$ vanishes,
and so does every $\gamma_J$.

\emph{Step 2: orthogonality in $z$.}  Let $c_J\in M$ for
$J\in[0,D_z]^a$; since $L_0(D_z+1)\le B$, these $J$ lie in $[0,B/L_0)^a$.
Then $|\sum_Jc_Jb^{J/B}|=\max_J|c_J|$: divide by $\pi\in M$ with
$|\pi|=\max_J|c_J|$; the residue of $b^{J/B}$ is $\bar b^{J/B}$, because
$B$-th roots are unique in characteristic $p$, and by Step~1 the reduction
$\sum_J\overline{(c_J/\pi)}\,\bar b^{J/B}$ is not zero.

\emph{Step 3: separation in $t$.}  Put
$S_i=\sum_Jc_{iJ}b^{J/B}$, so that $G(\delta_N)=\sum_iS_i\theta^{i/B}$ and,
by Step~2, $|S_i|=\max_J|c_{iJ}|$.  The elements $S_i$ lie in the
compositum of $M$ with $L(b^{1/B})$, whose degree over $L(b^{1/B})$ is at
most $E_0$; adjoining $b^{1/B}$ does not change the value group of $L$,
which is $\vth^{\mathbb Z}$, so the absolute values of the nonzero $S_i$ lie
in $\vth^{(1/e_1)\mathbb Z}$ with $e_1\le E_0$.  If two nonzero terms
$S_i\theta^{i/B}$ and $S_{i'}\theta^{i'/B}$ with $i\ne i'$ had the same
absolute value, then $e_1(i-i')/B$ would be an integer; but
$0<e_1|i-i'|\le E_0D_t<B$.  So the nonzero terms have pairwise distinct
absolute values, and the ultrametric inequality is an equality:
$|G(\delta_N)|=\max_i|S_i|\vth^{i/B}=\max_i\vth^{i/B}\max_J|c_{iJ}|$.  The
last sentence of the lemma follows because $1\le\vth^{i/B}\le\vth^{D_t/B}$.
\qed

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:approx}}{the approximate-locus lemma}}

We use the following elementary facts about the scale $l$ and the free
ultrafilter $\cU$.  A sequence $x_l\ge0$ is \emph{moderate} if for some $c$,
$\cU$-eventually $x_l\le\vth^{l^c}$.
\begin{enumerate}[label=(U\arabic*)]
\item Sums of negligible sequences are negligible, and a moderate sequence
times a negligible one is negligible.  If $k_l\le l^c$ and $x$ is negligible,
so is $x^{1/k_l}$.
\item A sequence with values in a fixed finite set of integers is
$\cU$-eventually constant.
\item If every sequence $P_l\in S_l$ satisfies $\varphi_l(P_l)$
$\cU$-eventually, then $\cU$-eventually $\varphi_l(P)$ holds for all
$P\in S_l$.  (Otherwise choose a witness on the set where it fails.)
\item If for every $c$, $\cU$-eventually some $P\in S_l$ has
$x(P)\le\vth^{-l^c}$, then some sequence $P_l\in S_l$ has $x(P_l)$
negligible.  (Let $c(l)$ be the largest $c\le l$ with $l$ in the set for
$c$, and choose a witness for $c(l)$.)
\item If $P$ has coefficients of absolute value at most $1$ and degree at
most $\Delta$, and $\|x\|\le R$ with $R\ge1$, then $|P(x)|\le R^\Delta$.
\end{enumerate}

\emph{Admissible systems.}  Call a sequence of finite sets
$G_l\subset\Fq[x]$ \emph{admissible} if for some $c$, $\cU$-eventually $G_l$
contains the fixed equations $G_X$ of $X$, $|G_l|\le l^c$, every $g\in G_l$
has degree at most $l^c$, and $\max_{g\in G_l}|g(\xi)|$ is negligible.  The
constant sequence $G_X$ is admissible.  By (U2) the dimension of the zero set
of $G_l$ is $\cU$-eventually a constant $\dim(G)\in\{-1,\dots,N\}$; fix an
admissible $G$ with $e:=\dim(G)$ minimal.

\emph{Evaluating a certificate.}  Let $G$ be admissible and first take $P_l\in\Fq[x]$ of bounded complexity vanishing on the zero set of $G_l$. Use the quadratic replacements of
Theorem~\ref{thm:kollar} only in applying that theorem, keeping $G_l$
as the admissible list. The auxiliary list has the same zero set and
negligible values, since $|x_ig(\xi)|\le R|g(\xi)|$. With
$d_l=\max(3,\max\deg G_l)\le l^c$,
Theorem~\ref{thm:kollar} gives $P_l^s=\sum_gh_gg$ with $s\le d_l^N$ and
$\deg(h_gg)\le(1+\deg P_l)d_l^N$, all over $\Fq$; by (U5),
$|P_l(\xi)|^s\le R^{(1+\deg P_l)d_l^N}\max_g|g(\xi)|$, and by (U1)
$|P_l(\xi)|$ is negligible.  With $P=1$ this shows that the zero set is
$\cU$-eventually nonempty, so $e\ge0$.

\emph{One component carries the smallness.}  Let $Z_l$ be the zero set of
$G_l$, with $\Fq$-irreducible components $Z_{l,1},\dots,Z_{l,k_l}$.
Work over $\Fbar$. Starting with $\Aff^N$, impose the equations
one at a time. At each stage sum $d_l^{\dim V}\deg V$ over the
irreducible components $V$ of the current closed set. A component
contained in the next zero set is retained. If the cut on $V$
is proper and nonempty, each component of the cut has dimension
$\dim V-1$ by the principal ideal theorem and the dimension formula
for affine domains. Their total degree is at most $d_l\deg V$ by
the two-set B\'ezout inequality \cite[Theorem~1]{Hei83}, with
the correction \cite{Hei85}, applied to closed sets. Here the
reduced hypersurface has degree at most the degree of the equation,
by factoring it. Empty cuts contribute zero and a zero equation
changes nothing. Removing repeated or contained pieces can only
decrease the sum. It follows that
\[
  k_l\le\deg Z_l\le\sum_V d_l^{\dim V}\deg V\le d_l^N\le d_l^{N+1},
\]
where $V$ now runs over the geometric components of $Z_l$ and
the ground-field components correspond to disjoint Frobenius
orbits of these components.

Put $D_i=\deg Z_{l,i}$. For each geometric component $W$ of
$Z_{l,i}$ take equations of degree at most $\deg W$ cutting it out
set-theoretically \cite[Proposition~3]{Hei83}. The products formed by
choosing one equation for each $W$ vanish on the union, and at any
point outside the union one can choose every factor nonzero.
Their degrees are at most $\sum_W\deg W=D_i$. For the whole affine
space take the single zero equation. Thus the space of all polynomials
of degree at most $D_i$ vanishing on $Z_{l,i}$ cuts it out. This space
is Frobenius-stable, so its reduced row echelon basis in the monomial
coordinates is fixed by Frobenius, by uniqueness. Take this basis
over $\Fq$ as $G_{l,i}$, using $\{0\}$ for the zero space. Then
$1\le |G_{l,i}|\le\binom{N+D_i}{N}$, polynomially bounded in $l$
since $N$ is fixed.
Let $g_{l,i}\in G_{l,i}$ attain
$\mu_{l,i}=\max_{G_{l,i}}|g(\xi)|$.  The product $\prod_ig_{l,i}$ vanishes on
$Z_l$ and has degree at most $\deg Z_l$, so $\prod_i\mu_{l,i}$ is negligible;
since $(\min_i\mu_{l,i})^{k_l}\le\prod_i\mu_{l,i}$, so is $\min_i\mu_{l,i}$.
Let $i(l)$ attain the minimum and put $V_l=Z_{l,i(l)}$ and
$G'_l=G_l\cup G_{l,i(l)}$.  Then $G'$ is admissible with zero set $V_l$;
minimality gives $\dim V_l\ge e$, and $V_l\subseteq Z_l$ gives equality.
Also $\deg V_l\le d_l^{N+1}\le l^{c(N+1)}=:l^{c_V}$, and $V_l\subseteq X$.

\emph{Parts (i)--(iii).}  Part (i) is the certificate argument for $G'$; its
uniform form follows by (U3).  For $P$ over $\mathbb F_{q^{m}}$ with
$m\le l^c$, write $P=\sum_{j<m}\omega_jP_j$ with an $\Fq$-basis $(\omega_j)$
of $\mathbb F_{q^m}$ and $P_j\in\Fq[x]$; every Frobenius conjugate of $P$
vanishes on $V_l$, which is defined over $\Fq$, and the matrix
$(\omega_j^{q^i})$ is invertible, so each $P_j$ vanishes on $V_l$ and
$|P(\xi)|\le\max_j|P_j(\xi)|$.  For (ii), if $P_l$ did not vanish on $V_l$
$\cU$-eventually, then, since the geometric components of $V_l$ are
conjugate of dimension $e$ and $P_l$ is defined over $\Fq$,
$\dim(V_l\cap\{P_l=0\})\le e-1$; but $G'\cup\{P_l\}$ is admissible,
contradicting minimality.  For (iii), if no $c'$ worked for some $c$, then
for every $c'$ there would be, $\cU$-eventually, a $P$ of degree at most
$l^c$ not vanishing on $V_l$ with $|P(\xi)|<\vth^{-l^{c'}}$; (U4) turns these
witnesses into one sequence with negligible values, against (ii).  \qed

\section{Proof of \texorpdfstring{Lemma~\ref{lem:twoended}}{Lemma 7.1}}
\label{app:twoended}

For a chain $\rho=(P,d)$ write $\alpha_{i,\rho,j}$ for the coefficient of
$z^{-dp^j}$ in $Y_i$ (zero if absent), and for $0\le b<e$ put
\[
  S_{i,\rho,b}(T)=\sum_{u\ge0}\alpha_{i,\rho,b+eu}^{\,q^{-u}}
  \prod_{v=0}^{u-1}\bigl(T-\theta^{q^{-v}}\bigr)\in F[T],
\]
a polynomial.  The coefficient of $z^{-dp^{b+eu}}$ in
$C_\theta Y=\theta Y+Y^q$ is $\theta\alpha_{b+eu}+\alpha_{b+e(u-1)}^q$, so,
with $\beta_u=\alpha_{b+eu}^{q^{-u}}$, the symbol of $C_\theta Y$ is
$\sum_u(\theta^{q^{-u}}\beta_u+\beta_{u-1})\prod_{v<u}(T-\theta^{q^{-v}})=
\sum_u\beta_u\prod_{v<u}(T-\theta^{q^{-v}})\bigl(\theta^{q^{-u}}+
T-\theta^{q^{-u}}\bigr)=T\,S_{\rho,b}(Y)$.  Hence $S(C_aY)=a(T)S(Y)$ for
$a\in A$.  The symbol is $\Fq$-linear and injective modulo constants,
because the chains partition the negative exponents and the transformation
is triangular.  Expanding the coefficients of each block in an $\Fq$-basis
of their span gives a matrix $\mathcal S(Y)$ over $\Fq[T]$, and $Y$ is free
if and only if $\mathcal S(Y)$ has rank $m$ over $\Fq(T)$: a polynomial
dependence among its columns is a Carlitz row whose principal parts all
vanish, and a rational function without poles on a complete curve is
constant.

Both ends satisfy $s_{j-1}=(\theta-\theta^{q^j})s_j$ away from the endpoint,
where $s_j=l_j$ for $j\ge0$ and $s_{-j}=g_j$ for $j\ge1$.  Fix a chain $\rho$
and an output residue $r$ modulo $e$.  For the term of index $h$ let
$b\in[0,e-1]$ with $b\equiv r-h\pmod e$ and $a=(r-b-h)/e$.  The contribution
of the input index $b+eu$ to the output index $en+r$ uses $s_{n+a-u}^{p^h}$,
and the recurrence gives, for the block,
\[
  s_{n+a}^{p^h}\sum_ic_{ih}\sum_v\bigl([T^v]S_{i,\rho,b}(T)\bigr)^{p^{r-b}q^n}
  \theta^{vp^h},
\]
valid for $n\ge C(H+1)$ at the positive end and for all sufficiently
negative $n$ at the negative end.  Choosing an $\Fq$-basis $z_{h,j}$ of the
span of the twisted coefficients, the total coefficient at the output index
is $\sum_{h,j}A_{h,j}s_{n+a_h}^{p^h}z_{h,j}^{q^n}$ with $A_{h,j}$ independent
of $n$.  For some $(\rho,r)$ not all $A_{h,j}$ vanish.  To see this,
write $S_{i,\rho,b}(T)=\sum_jw_j\mu_{ij}(T)$, where $(w_j)$ is an
$\Fq$-basis of the span of the coefficients of the $S_{i,\rho,b}$,
$1\le i\le m$, and $\mu_{ij}\in\Fq[T]$; these $\mu_{ij}$ are the entries of
the rows of $\mathcal S(Y)$ that belong to $(\rho,b)$.  Since
$r-b\equiv h\pmod e$ and $q=p^e$, raising to the power $p^{r-b}$ acts on
$\Fq$ as $x\mapsto x^{p^h}$.  So we may take $z_{h,j}=w_j^{p^{r-b}}$, and
then $A_{h,j}=\sum_ic_{ih}\mu_{ij}^{(h)}(\theta^{p^h})$, where
$\mu^{(h)}$ denotes $\mu$ with its coefficients raised to the power $p^h$.
For fixed $h$, as $r$ runs over the residues modulo $e$, so does $b$.  If
all $A_{h,j}$ vanished for every $(\rho,r)$, the column vector
$(c_{ih})_i$ would therefore be killed by the matrix $\mathcal S(Y)^{(h)}$,
with its coefficients raised to the power $p^h$, specialized at
$T=\theta^{p^h}$.  That matrix has rank $m$ over $\Fq(T)$, as
$x\mapsto x^{p^h}$ is an automorphism of $\Fq$, and the specialization is
a field embedding $\Fq(T)\to F$ because $\theta$ is transcendental over
$\Fq$; so the specialized matrix has rank $m$, and all $c_{ih}$ would
vanish.

Fix such a pair, let $\Lambda\le C_2(H+1)$ be the number of columns, and form
the matrix of these sums at $n,n+1,\dots,n+\Lambda-1$, dividing each column
by $s_{n+a_h}^{p^h}$.  By the recurrence, its $i$-th row in block $h$ is
$\bigl(\prod_{\nu<i}\sigma^\nu R_h\bigr)\sigma^i(z_{h,j})$, with
$R_h(T)=(T^{p^h}-\theta^{p^{r-b_h}q})^{-1}$, followed by $\sigma^n$ on the
coefficients and $T=\theta$; the orders of the $R_h$ at infinity are the
distinct numbers $p^h$.  By Lemma~\ref{lem:L} the unspecialized determinant
is a nonzero rational function; after clearing denominators its numerator
has degree at most $C\Lambda^2p^H$ and coefficients in a finitely generated
field $E$ independent of $H$ and of the $c_{ih}$, since only the finitely
many twists $r-b_h$ and nonnegative iterates of $\sigma$ occur.  The
specialization is nonzero when the numerator does not vanish at
$\theta^{q^{-n}}$.  At the positive end, Lemma~\ref{lem:G1} gives
$[E(\theta^{q^{-n}}):E]\ge q^n/d_E$, which exceeds $C\Lambda^2p^H$ for
$n\ge C_1(H+1)$; so the block is invertible and the coefficients cannot all
vanish there.  At the negative end the points $\theta^{q^{-n}}$,
$n\to-\infty$, are pairwise distinct (Lemma~\ref{lem:G0}) and the fixed
numerator and denominator have finitely many zeros, so the block is
invertible for all sufficiently negative $n$.  \qed

\section{Proofs of \texorpdfstring{Lemmas~\ref{lem:plateau} and~\ref{lem:isog}}{the torsion lemmas}}
\label{app:torsionlemmas}

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:plateau}}{the Moore plateau}}
At each place $v$ choose an $\Fq$-basis of $V$ adapted to the valuation
filtration, so that the logarithmic size of a nonzero combination is the
largest size of the basis elements it involves; let the sizes, in the
changed coordinates $m_v(y)=\log|\rho_vy|_v$ with $\log|\rho_v|_v=\lambda_v$,
be $m_1(v)\ge\dots\ge m_n(v)$.  For basis vectors $y_1,\dots,y_j$ ordered by
increasing size, Moore's formula writes their Moore determinant as a
product over $i\le j$ of $q^{i-1}$ factors $y_i+c$, with $c$ in the span of
$y_1,\dots,y_{i-1}$, each of the size of $y_i$ by adaptedness; so its size is
$\prod_i|y_i|^{q^{i-1}}$, and the largest of these over $j$-subsets, attained
by the $j$ largest vectors, gives the logarithmic maximum
$\sum_{i\le j}q^{j-i}(m_i(v)-\lambda_v)$ of the $j$-row Moore minors at $v$.
The change of basis is over $\Fq$, with inverse over $\Fq$, and does not
change this maximum.  Put
$c_i=\sum_vd_vm_i(v)-h$.  Summing over $v$,
$H_j(X)=\sum_{i\le j}q^{j-i}c_i$, and $H_n(X)=0$ because the full Moore
determinant is a nonzero scalar.  Hence $H_j(X)=-\sum_{i>j}q^{j-i}c_i$.  A
nonzero point killed by $a$ has $m_v\ge-A_{a,v}$ at every place, with
$\sum_vd_vA_{a,v}=2nD$, by Lemma~\ref{lem:G-window} of
Appendix~\ref{app:torsion}; so $c_i\ge-2nD-h=-H$, and
$H_j(X)\le H\sum_{i>j}q^{j-i}\le H/(q-1)$.  Heights are nonnegative.  \qed

\subsection{Proof of \texorpdfstring{Lemma~\ref{lem:isog}}{the isogeny lemma}}
Work over the algebraic closure. Choose a nonzero row $U(X)-W(Y)$ of additive polynomials of least maximal
Frobenius degree $l$, $l<m$, vanishing on $\Gamma=\{(x_c,y_c):
c\in A_0/(a)\}$; both entries are nonzero because each Moore list of length
$m$ is independent, and the row has a nonzero linear part, since otherwise
its $q$-th root would be a smaller row.  As $\Gamma$ is stable under $T$, the
row $U\phi_T-W\psi_T$ also vanishes on $\Gamma$, with Frobenius degree at
most $l+R$. For the division argument name a coordinate of degree $l$ first,
interchanging the sides temporarily if needed. Subtract a left
multiple of the first row from the second to reduce the first
coordinate below degree $l$. This is division of $U\phi_T$ by
$U$ with quotient on the left, possible over any field.
A nonzero remainder with both
coordinates of degree less than $l$ contradicts minimality.  If its other
coordinate has degree $l'$ with $l\le l'\le l+R$, the two rows are ordinary
polynomials in $(X,Y)$ of degrees $q^l$ and $q^{l'}$ whose top forms
$u_lX^{q^l}-w_lY^{q^l}$ and $cY^{q^{l'}}$, $c\ne0$, have no common zero on the
line at infinity; since every plane curve meets the line at infinity, the
two curves have no common component, so by B\'ezout they have at most
$q^{l+l'}\le q^{2l+R}$ common zeros, and they cannot contain $\Gamma$, which
has $q^n>q^{2l+R}$ points.  So the remainder
is zero, and there is an additive $\chi_T$ with $U\phi_T=\chi_TU$ and
$W\psi_T=\chi_TW$. In the original ordering let $i,j$ be the lowest nonzero indices in
$U,W$ respectively.
Then $\min(i,j)=0$, and comparison at those indices gives
$d\chi_T=t^{q^i}=\tau(t)^{q^j}$. Its Frobenius degree is $R$.
Write $U=U_0\circ(X\mapsto X^{q^i})$ and
$W=W_0\circ(X\mapsto X^{q^j})$. Cancelling on the right gives
separable isogenies $U_0\colon\phi'\to\chi$ and
$W_0\colon\psi'\to\chi$ from the stated twists. Write
$x'_c=x_c^{q^i}$ and $y'_c=y_c^{q^j}$. Then
$U_0(x'_c)=W_0(y'_c)$.

Take $b_1,b_2$ to be the characteristic polynomials of $T$
on $\ker W_0,\ker U_0$, respectively, with polynomial $1$ on a
zero space. Each is monic of degree at most $l$ and annihilates
its kernel. Division with quotient on the left gives
$\widehat W_0 W_0=\psi'_{b_1}$ and
$\widehat U_0 U_0=\phi'_{b_2}$, since a remainder of smaller
degree vanishing on the full separable kernel is zero.
Right cancellation gives the intertwining identities for the
quotients and $W_0\widehat W_0=\chi_{b_1}$,
$U_0\widehat U_0=\chi_{b_2}$. Thus
$\eta=\widehat W_0U_0$ and $\nu=\widehat U_0W_0$ have Frobenius
degree at most $Rl+l\le(R+1)m$, with
$\eta(x'_c)=y'_{b_1c}$, $\nu(y'_c)=x'_{b_2c}$ and
$\nu\eta=\phi'_{b_1b_2}$. If $\tau(t)=t$, transcendence gives
$i=j=0$. Conversely untwisted isogenies in both directions with
lowest indices $u,v$ force $\tau(t)=t^{q^u}$ and
$t=\tau(t)^{q^v}$, hence $u=v=0$ and $\tau(t)=t$. \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:contact}}{Theorem 6}}
\label{app:contact}

Let $L=F(\Gamma)$ and $t$ a separating parameter.  The Hasse--Taylor
homomorphism $L\to L[[S]]$, $t\mapsto t+S$, extends to $L[Z]$ by
$\mathfrak DZ_i=Z_i+\lambda(\mathfrak DY_i-Y_i)$; writing
$\mathfrak D=\sum_jD_jS^j$, one has $D_iD_j=\binom{i+j}{i}D_{i+j}$, by
uniqueness of expansion in a separating parameter on $L$ and by additivity
of $\lambda$ on the $Z_i$.

\emph{Degree bounds.}  Fix an affine smooth model of $\Gamma$ whose
coordinate ring contains $t$ and the $Y_i$; below, degrees are total
degrees in $t$, the $Y_i$ and $Z$.  As $L/F(t)$ is separable, each $Y_i$ is
a root of a nonzero $\Phi_i\in F[t,X]$ of total degree $\delta_i$ with
$\Delta_i=\partial_X\Phi_i(t,Y_i)\ne0$.  Fix $i$, write $y=Y_i$ and
$\Phi=\Phi_i$, and define $\Phi^{[a,b]}\in F[t,X]$, of degree at most
$\delta_i-a-b$, by $\Phi(t+S,X+H)=\sum_{a,b\ge0}\Phi^{[a,b]}(t,X)S^aH^b$;
thus $\Phi^{[0,0]}=\Phi$ and $\Phi^{[0,1]}=\partial_X\Phi$.  Applying
$\mathfrak D$ to $\Phi(t,y)=0$ gives $\Phi(t+S,y+\eta)=0$ with
$\eta=\sum_{j\ge1}(D_jy)S^j$, and for $j\ge1$ the coefficient of $S^j$ gives
\[
  \partial_X\Phi(t,y)\,D_jy=-\sum_{2a+b\ge2}\Phi^{[a,b]}(t,y)
  \sum_{i_1+\dots+i_b=j-a}D_{i_1}y\cdots D_{i_b}y ,
\]
the inner sum over $i_1,\dots,i_b\ge1$ (for $b=0$ it is $1$ if $a=j$ and
$0$ otherwise), so that every index on the right is less than $j$.  By
induction on $j$, $D_jy=N_j(t,y)/\partial_X\Phi(t,y)^{2j-1}$ with
$N_j\in F[t,X]$ of degree at most $(2j-1)\delta_i$.  Indeed, the term of
index $(a,b)$ has denominator exponent $1+2(j-a)-b\le2j-1$, and after
multiplication by $\partial_X\Phi^{\,2a+b-2}$ its numerator has degree at
most
\[
  (\delta_i-a-b)+(2a+b-2)(\delta_i-1)+(2(j-a)-b)\delta_i
  =(2j-1)\delta_i-(3a+2b-2),
\]
where $3a+2b-2>0$.  Now put $\delta=\sum_i\delta_i$ and
$\Delta=\prod_i\Delta_i$, of degree at most $\delta$, and invert $\Delta$ on
the model.  Then each $D_jY_i$, $j\ge1$, is a polynomial of degree at most
$(2j-1)\delta$ divided by $\Delta^{2j-1}$.  As $\lambda=\sum_vl_vX^{q^v}$
and $q^v$-th powers are additive on $L[[S]]$,
\[
  D_jZ_i=\sum_{v:\,q^v\mid j}l_v\,(D_{j/q^v}Y_i)^{q^v}\in L
  \qquad(j\ge1),
\]
and its term of index $v$ is a polynomial of degree at most
$(2j-q^v)\delta$ divided by $\Delta^{2j-q^v}$; so $D_jZ_i$, too, is a
polynomial of degree at most $(2j-1)\delta$ divided by $\Delta^{2j-1}$.
Write $G(Z+H)=\sum_\beta G_\beta(Z)H^\beta$, with $\deg G_\beta\le
M-|\beta|$.  Since $\mathfrak D$ fixes $F$, the element $D_iG$ is the sum
over $\beta$ of $G_\beta(Z)$ times products of $|\beta|$ factors
$D_{j_k}Z_{\iota_k}$ with $j_k\ge1$ and $\sum_kj_k=i$.  So
$\Delta^{2i}D_iG$ is a polynomial of degree at most $M$ in $Z$ and of total
degree at most $M+2i\delta$.  Hence the $D_iG$, $i\le B$, after a common
clearing of denominators by $\Delta^{2B}$, have total degree at most
$C_\Gamma(M+B+1)$ and degree at most $M$ in $Z$.

\emph{A component cannot persist.}  Put $I_B=(D_iG:0\le i\le B)$ in $L[Z]$.
Let $V$ be an irreducible component of $I_B$; by B\'ezout the degree of its
closure on the model and its local length are at most
$A_B=C_\Gamma(C_\Gamma(M+B+1))^{m+1}$.  Suppose $V$ is also a component of
$I_{B'}$ with $B'>B$.  Let $s=\dim_LV$, choose $s$ coordinates forming a
transcendence basis of its function field and one more; the prime of the
image of $V$ under the projection to these $s+1$ coordinates is generated by
one irreducible $F_0$, normalized to have leading
coefficient $1$ for a fixed graded order, with $\deg_ZF_0\le A_B$ and
coefficients of pole degree at most $C_\Gamma A_B$ (project the closure to
$t$ and the $s+1$ coordinates; the Gauss norm is multiplicative at each
place, so a factor's coefficient height is at most that of the product).
With $\ell\le A_B$ the local length, $F_0^\ell\in I_B$ locally; applying
$\mathfrak D$ and reducing modulo the prime of $V$ gives $D_jF_0\in I(V)$ for
$1\le j\le\lfloor(B'-B)/\ell\rfloor$ (by induction on $j$: if $D_iF_0\in I(V)$
for $i<j$, the Leibniz rule gives $D_{j\ell}(F_0^\ell)\equiv(D_jF_0)^\ell$
modulo $I(V)$, and $D_{j\ell}$ maps $I_B$ into $I_{B+j\ell}\subseteq
I_{B'}\subseteq I(V)$, because $D_iD_k=\binom{i+k}{i}D_{i+k}$; as $I(V)$ is
prime, $D_jF_0\in I(V)$), and since $D_jF_0$ uses only the
selected coordinates and has smaller leading monomial, $D_jF_0=0$.  If
$B'-B\ge A_Bp^k$, then $\mathfrak DF_0\equiv F_0\bmod S^{p^k}$.

Let $L_k(X)=\sum_{q^j<p^k}l_jX^{q^j}$; modulo $S^{p^k}$ the variables
$Z_i-L_k(Y_i)$ are invariant.  The elements $u\in L$ with
$\mathfrak Du\equiv u\bmod S^{p^k}$ are exactly $L^{p^k}$, since $L/F(t)$
is finite separable and $1,t,\dots,t^{p^k-1}$ is a basis over $L^{p^k}$.  So
the coefficients of $F_0(Z+L_k(Y))$ lie in $L^{p^k}$.  Let $Z^\beta$ be the
largest monomial with nonzero coefficient in $F_0(Z+U)-F_0(Z)$.  The
coefficients of $F_0$ above $\beta$ are unchanged by translation, hence lie
in $L^{p^k}$; if $p^k>C_\Gamma A_B$, their pole bound makes them constant
(Lemma~\ref{lem:R4}).  The coefficient of $Z^\beta$ in the translation
difference is additive in $U$, by comparing two consecutive translations, so
it is $P(U)=\sum c_{ih}U_i^{p^h}$, nonzero, with constant coefficients and
$p^h\le A_B$; and the coefficient of $Z^\beta$ in $F_0(Z+L_k(Y))$ gives
$f_\beta+P(L_k(Y))\in L^{p^k}$ with $f_\beta$ of pole degree at most
$C_\Gamma A_B$.  Take a positive-end block of Lemma~\ref{lem:twoended}(1)
with chain indices $j$ in the range $\log_p(C_\Gamma A_B+1)<j<k$; it exists
if $k$ is a large fixed multiple of $\log_p(2A_B)$, and its coefficients use
only terms of $L_k$.  One of them is nonzero; it cannot be cancelled by
$f_\beta$, whose poles are bounded; but every nonconstant Laurent exponent
of a $p^k$-th power is divisible by $p^k$.  This contradiction shows that a
component cannot persist from $B$ to
$B'=B+A_Bp^{\lceil C'_\Gamma\log_p(2A_B)\rceil+C'_\Gamma}$.

\emph{Dimension drop and the order bound.}  Starting from $B=0$, unless
$I_B$ is the unit ideal, a component of maximal dimension cannot persist to
$B'$, so the dimension drops; it can drop at most $m$ times, and iterating
gives $I_B=L[Z]$ for some $B\le C(M+1)^C$.  Then the $D_iG$, $i\le B$, have
no common zero in $\overline L^{\,m}$.  Theorem~\ref{thm:kollar} with
$h=1$, $N=\max(m,2)$ and $d=\max(3,M)$, applied after replacing each $D_iG$
of degree $2$ as in the line following Theorem~\ref{thm:kollar} and, if
$m=1$, after adjoining a dummy variable that is then set to $0$, gives
$1=\sum_{i\le B}b_iD_iG$ with $b_i\in L[Z]$ and $\deg(b_iD_iG)\le d^N$;
this case is \cite[Corollary~1.9]{Kol88}.  Multiplied by $\Delta^{2B}$,
such an identity is a solution of a linear system over $L$.  Its unknowns
are the coefficients of the $b_i$, at most $(B+1)\binom{d^N+m}{m}$ of them;
its matrix entries are the coefficients of the $\Delta^{2B}D_iG$; and its
right-hand side is $\Delta^{2B}$ in the equation for the constant term and
$0$ elsewhere.  All of these are polynomials of degree at most $C_\Gamma(M+B+1)$ in $t$
and the $Y_i$; their poles lie in the finite set of points of $\Gamma$ off
the model, and at each such point their pole orders are at most
$C_\Gamma(M+B+1)$ times the largest pole order of $t$ and the $Y_i$ there.
So a minor with $\mu$ rows has pole degree at most $\mu\,C_\Gamma(M+B+1)$
times the sum of the pole degrees of $t$ and the $Y_i$.  The system is
consistent, so a nonsingular square subsystem of maximal size implies the
other equations; setting the remaining unknowns to $0$, Cramer's rule gives
a solution whose entries are quotients of two minors, and the pole degree
of a quotient is at most the sum of the pole degrees of its numerator and
denominator.  So the coefficients of the $b_i$ can be chosen with pole
degrees bounded by a polynomial in $M+B+1$.  Evaluate at $t=t(P)+s$ and
$Z=\Lambda(s)$: $D_iG$ becomes the $i$-th Hasse derivative of $G(\Lambda(s))$,
which has order at least $J-i$ if $G(\Lambda(s))$ has order $J$; the pole
degrees of the $b_i$ then bound $J$ by a polynomial in $M$, and if
$G(\Lambda(s))$ were zero the identity would be impossible.  At a point
outside the chart, use a rational local uniformizer and Laurent
coefficients.  This proves Theorem~\ref{thm:contact}.  \qed

\section{Proof of Theorem~A}
\label{app:thmA}

We keep the notation of Section~\ref{sec:main}: $\mathbb F$ has $Q$
elements, $\sigma$ raises coefficients to the $Q$-th power and fixes the
curve variable, and the system is~\eqref{eq:system}.  For a matrix
$\Phi(x,T)$ whose entries are rational in $x$ and $T$ over $\mathbb F$ put
$\Phi^{[j]}(x,T)=\Phi(x^{[Q^j]},T)$, where $x^{[Q^j]}$ is the coordinatewise
$Q^j$-th power, and
\[
  \Phi_N=\Phi^{[N-1]}\cdots\Phi^{[1]}\Phi,\qquad
  \Phi^{-1}_{(N)}=\Phi^{-1}(\Phi^{-1})^{[1]}\cdots(\Phi^{-1})^{[N-1]},
\]
so that a solution of~\eqref{eq:system} at $x$ satisfies
$\sigma^Ng=\Phi_N(x,T)g$ and $g=\Phi^{-1}_{(N)}(x,T)\sigma^Ng$.  The
\emph{Frobenius map} on tuples and the \emph{numerical section} are
\begin{equation}\label{eq:A-frob}
  \mathfrak F(x,T,Y)=\bigl(x^{[Q]},T,\Phi(x,T)Y\bigr),\qquad
  S(x)=\bigl(x,\mathbf a(x),y(x)\bigr),
\end{equation}
where $\mathbf a(x)$ is the tuple of marking coordinates of $x$ and $y(x)$
its observation coordinates.  For a power $J$ of $p$ and a column $Y$ we
write $Y^{\langle J\rangle}=(Y_1^J,\dots,Y_n^J)$; for a matrix $A$ of rational
functions, $A^{\langle J\rangle}$ is the entrywise $J$-th power, including the
powers of its variables, so $(AY)^{\langle J\rangle}=A^{\langle
J\rangle}Y^{\langle J\rangle}$.  This operation is different from $\sigma$.

Since $\mathbb F$ is a finite field, every lemma of Section~\ref{sec:method}
stated over $\Fq$ holds verbatim over $\mathbb F$; we use
Lemma~\ref{lem:approx} in this form, with its free ultrafilter $\cU$ and the
terms ``negligible'' ($\Neg$), ``bounded complexity'' and ``moderate'' of
Section~\ref{subsec:approx} and Appendix~\ref{app:method}.  We use the
following consequence of Lemma~\ref{lem:R1} repeatedly: if $K\ge1$ and
$0\le\alpha\le K\alpha^Q$, then $\alpha=0$ or $\alpha\ge K^{-1/(Q-1)}$.

\subsection{The Gauss norm on a curve, and functional descent}

Fix an $\mathbb F$-basis $(e_k)_{k\ge1}$ of $\mathbb F(C)$ that extends an
$\mathbb F$-basis of the affine coordinate ring $\mathbb F[C^{\mathrm{aff}}]$
consisting of monomials in the affine coordinates.

\begin{lemma}\label{lem:A-gauss}
Let $M\supseteq\mathbb F$ be a complete non-archimedean field.  The rule
$\|\sum_k\alpha_ke_k\|=\max_k|\alpha_k|$, for finite sums with $\alpha_k\in
M$, does not depend on the choice of the basis, is multiplicative on
$M\otimes_{\mathbb F}\mathbb F(C)$, and extends to a multiplicative norm on
$M(C)$, the constant-curve Gauss norm; $\cG_M(C)$ is the completion.  The
same equality holds for every finite $\mathbb F'$-linearly independent list of elements of $\mathbb F'(C)=\mathbb F'\otimes_{\mathbb F}\mathbb F(C)$, for a finite extension $\mathbb F'\subseteq
M$ of $\mathbb F$.  If $M$ is perfect then $\|\sigma f\|=\|f\|^Q$.  If the residue field of $M$ is algebraic over $\mathbb F$ (for instance
$M=\Ci$), the subspace $M\otimes_{\mathbb F}\mathbb F(C)$ is dense in
$\cG_M(C)$.  For every $M$, the closure of $M\otimes_{\mathbb F}\mathbb F(C)$
in $\cG_M(C)$ contains every quotient $u/v$ of elements of
$M\otimes_{\mathbb F}\mathbb F(C)$ for which there are $\lambda\in M^\times$
and $v_0\in\mathbb F'(C)^\times$, $\mathbb F'\subseteq M$ a finite extension
of $\mathbb F$, with $\|v-\lambda v_0\|<\|v\|$.
\end{lemma}

\begin{proof}
A change of $\mathbb F$-basis is given by matrices with entries in
$\mathbb F$, whose inverses also have entries in $\mathbb F$, so both
change the maximum of the coefficient norms by a factor at most $1$; this
gives independence of the basis, and the statement for independent lists in
$\mathbb F'(C)$ follows after extending the constants, which does not change
$\max|\alpha_k|$.  For multiplicativity, scale $f$ and $g$ to norm $1$ and
reduce modulo the maximal ideal of the valuation ring of $M$: the
reductions are nonzero elements of $\kappa_M\otimes_{\mathbb F}\mathbb F(C)$,
which is a domain because $C$ is geometrically integral, so their product is
nonzero and $\|fg\|=1$.  The extension to quotients is then formal.  The
twist acts by $\sum\alpha_ke_k\mapsto\sum\alpha_k^Qe_k$.  For the closure statement, scale so that $\lambda=1$ and $\|v\|=1$, and write
$v=v_0+r$ with $\|r\|<1$; then $\|v_0\|=1$,
$f=uv_0^{-1}\sum_{m\ge0}(-r/v_0)^m$, and
$v_0^{-1}\in\mathbb F'(C)\subseteq M\otimes_{\mathbb F}\mathbb F(C)$.  If the
residue field of $M$ is algebraic over $\mathbb F$, every $v$ with $\|v\|=1$
has such a $v_0$, the Teichm\"uller lift of its reduction, and density
follows.  Without that assumption density fails: on $C=\mathbb P^1$, if
$b\in M$ is a unit whose residue is transcendental over $\mathbb F$, then
$1/(T-b)$ has distance $1$ from $M\otimes_{\mathbb F}\mathbb F(T)$, because
its reduction $1/(T-\bar b)$ has no denominator in $\mathbb F[T]$.
\end{proof}

Elements of the closure of $M\otimes_{\mathbb F}\mathbb F(C)$ in $\cG_M(C)$
(all of $\cG_M(C)$ when the residue field of $M$ is algebraic over
$\mathbb F$) are therefore the convergent sums $\sum_k\alpha_ke_k$ with
$\alpha_k\to0$, and we call the $\alpha_k$ their \emph{coordinates}.  Over a
general complete field we use coordinates only for such elements; the
iterates of Lemma~\ref{lem:A-seed} and their limits are among them, by the
closure statement with $v_0=h_H(\Delta^\natural)_{(N)}$.

\begin{lemma}[functional descent]
\label{lem:A-descent}
Let $K\subseteq\Ci$ be a subfield containing $\mathbb F$, let $\Phi\in\GL_n(K(C))$, and let
$g\in\cG_{\Ci}(C)^n$ satisfy $\sigma g=\Phi g$.  Then
$\trdeg_{K(C)}K(C)(g)=\trdeg_{\Ci(C)}\Ci(C)(g)$.
\end{lemma}

\begin{proof}
Let $K_1$ be the algebraic closure of $K$ in $\Ci$; it is perfect.  For
$H\ge0$ let $\mathcal L_H$ be the $\Ci(C)$-space of polynomials of degree at
most $H$ in $n$ variables, with coefficients in $\Ci(C)$, vanishing at $g$.
If $P(g)=0$ then $0=\sigma(P(g))=(\sigma P)(\Phi g)$, so the map
$P\mapsto(\sigma P)\circ\Phi$, which is $\sigma$-semilinear and injective,
maps $\mathcal L_H$ into itself; since $\sigma$ is an automorphism of
$\Ci(C)$, it maps $\mathcal L_H$ onto a subspace of the same dimension, so
$\mathcal L_H=(\sigma\mathcal L_H)\circ\Phi$.  Fix a nonconstant
$T_0\in\mathbb F(C)$ and a basis $\omega_1,\dots,\omega_d$ of $\mathbb F(C)$
over $\mathbb F(T_0)$.  Every element of $\Ci(C)$ is uniquely
$\sum_jr_j(T_0)\omega_j$ with $r_j\in\Ci(T_0)$, and we write each $r_j$ as a
quotient of coprime polynomials with monic denominator; the coefficients so
obtained are the \emph{coefficients} of the element.  Let $M_1$ be the field
generated over $K_1$ by the coefficients of the entries of the reduced row
echelon basis of $\mathcal L_H$, with respect to the monomial basis.  The
row echelon basis of $(\sigma\mathcal L_H)\circ\Phi$ is obtained from
$\sigma$ of that of $\mathcal L_H$ by a substitution with coefficients in
$K_1(C)$ and a reduction, so its coefficients lie in $M_1^Q$, because
$K_1=K_1^Q\subseteq M_1^Q$.  By uniqueness of the reduced row echelon form,
$M_1\subseteq M_1^Q$, so $M_1$ is perfect.  A finitely generated perfect
extension of the perfect field $K_1$ is algebraic, since
$[M_1:M_1^p]=p^{\trdeg_{K_1}M_1}$; hence $M_1=K_1$.  So every
$\mathcal L_H$ has a basis over $K_1(C)$, the ideals of relations of $g$ over
$K_1(C)$ and over $\Ci(C)$ have the same Hilbert function, and the two
transcendence degrees agree.  Finally $K_1(C)$ is algebraic over $K(C)$.
\end{proof}

\subsection{A denominator good along the whole backward orbit}

\begin{lemma}\label{lem:A-goodden}
Assume the marking is good for~\eqref{eq:system} at $\xi$, and let $X$ be
the locus of $\xi$ over $\mathbb F$.  Then $X$ carries a regular parameter
presentation (Definition~\ref{def:good}).
\end{lemma}

\begin{proof}
Let $K_{\mathrm{fin}}=\mathbb F(\xi)$; it contains the marking and the
coefficients of $\Phi(\xi,T)^{\pm1}$.  The ideal of common denominators of
the entries of $\Phi(\xi,T)^{\pm1}$ in $K_{\mathrm{fin}}[C^{\mathrm{aff}}]$
is generated by finitely many $d_1,\dots,d_r$, and by regularity at $a_i$
some $d_j$ does not vanish at $a_i$, for each $i$.  The nonzero elements of
$\Lambda=\sum_jK_{\mathrm{fin}}d_j$ have pole divisor bounded by a fixed
divisor, so their zeros are closed points of $C_{K_{\mathrm{fin}}}$ of degree
at most a fixed $B_0$ over $K_{\mathrm{fin}}$.  Let $T_0$ be a nonconstant
affine coordinate.  The element $z=T_0(a)\in K_{\mathrm{fin}}$ is
transcendental over $\mathbb F$, so $K_{\mathrm{fin}}$ has a discrete
valuation $v$ with $v(z)\ne0$ (extend the $z$-adic valuation of a purely
transcendental subfield containing $z$); since
$v(z^{1/Q^i})=v(z)/Q^i$, the ramification index, hence the degree, of
$K_{\mathrm{fin}}(T_0(a_i))$ over $K_{\mathrm{fin}}$ is at least
$Q^i/|v(z)|$.  So for $i\ge i_0$ the point $a_i$ has degree larger than
$B_0$, and no nonzero element of $\Lambda$ vanishes there.  For the finitely
many $i<i_0$ the conditions $\sum_j\lambda_jd_j(a_i)=0$ define proper
subspaces of $K_{\mathrm{fin}}^r$, and finitely many proper subspaces of a
vector space over an infinite field do not cover it.  So some
$\Delta_\xi=\sum_j\lambda_jd_j$ is nonzero at every $a_i$.  Since
$\mathbb F(\xi)$ is the function field of $X$, the entries of
$\Delta_\xi\Phi(\xi,T)^{\pm1}$ and $\Delta_\xi$ are rational functions on
$X\times C$; clearing denominators in $x$ that do not vanish at $\xi$ gives
$\Delta(x,T)$ and $\Phi^{\pm1}(x,T)=\Delta(x,T)^{-1}N^{\pm}(x,T)$ with
$N^\pm$ polynomial in $x$, inverse to each other on $X$, since this holds at
the generic point $\xi$.
\end{proof}

\subsection{The local continuation}

Let $X_0$ carry a regular parameter presentation
$\Phi^{\pm1}=\Delta^{-1}N^{\pm}$, where $\Delta$ and the entries of $N^\pm$
are finite sums $\sum_k(\cdot)(x)e_k$ with coefficients in $\mathbb F[x]$.
Multiplying $\Delta$ and $N^\pm$ by a common denominator in
$\mathbb F[C^{\mathrm{aff}}]$, which does not vanish at the generic points
$a_i$, we may and do assume that $\Delta$ and the entries of $N^\pm$ have
coefficients in $\mathbb F[x]$ and involve only $e_k\in\mathbb
F[C^{\mathrm{aff}}]$.
Write $\Delta(x,T)=\sum_{k\in K_\Delta}\Delta_k(x)e_k$, choose $\kappa$ with
$|\Delta_\kappa(\xi)|=\max_k|\Delta_k(\xi)|$, and put
$\widehat\Delta=\Delta/\Delta_\kappa$.  The reduction of $\widehat\Delta(\xi,T)$
is a nonzero element of $\mathbb F'(C)$ for a finite extension $\mathbb F'$
of $\mathbb F$; let $\Delta^\natural=\sum_k\tau_ke_k$ be its Teichm\"uller
lift, so that $\eta_0:=\max_k|\Delta_k(\xi)/\Delta_\kappa(\xi)-\tau_k|<1$.
The twists $(\Delta^\natural)^{[j]}$ run through finitely many nonzero
elements of $\mathbb F'(C)$, each nonzero at the generic point $a$, so
$c_3:=\min_j|(\Delta^\natural)^{[j]}(a)|>0$.  Let $c_e=\max(1,\max_{k\in
K_\Delta}|e_k(a)|)$, and let $j_\Delta$ be such that
$c_e\eta_0^{Q^j}<c_3$ for $j\ge j_\Delta$.  A seed is $H_w=\sum_{k\in
K_H}w_ke_k$, with the finitely many coordinates $w=(w_k)\in\Ci^{n\times
K_H}$ treated as parameters; $j_0$ denotes their number.

\begin{lemma}[local continuation]
\label{lem:A-seed}
There are constants $R_0,s_\kappa,s_j\ (j<j_\Delta),M_0\ge1,L$, with
$L>\log_\vth M_0/(Q-1)+1$, and a seed $w_0$ with $\|H_{w_0}-g_\xi\|\le\vth^{-L}$,
such that the following holds.  Let $\mathcal P$ be the set of $(x,w)$, with
$x$ a point of $X_0$ and $w$ a seed vector, over a complete perfect field
$\mathcal K\supseteq\Ci$ or $\mathcal K\supseteq K_0$ for the field $K_0$
below, satisfying
\begin{enumerate}[label=(P\arabic*)]
\item $\|x\|\le R_0$ and $\|w\|\le R_0$;
\item $|\Delta_\kappa(x)|\ge s_\kappa$, and
$|\Delta_k(x)-\tau_k\Delta_\kappa(x)|\le\eta_0|\Delta_\kappa(x)|$ for
$k\in K_\Delta$;
\item $|\Delta^{[j]}(x,a)|\ge s_j|\Delta_\kappa(x)|^{Q^j}$ for $0\le j<j_\Delta$;
\item every coordinate $\rho_m(x,w)$ of $N^-(x,T)\sigma H_w-\Delta(x,T)H_w$
satisfies $|\rho_m(x,w)|\le\vth^{-L}|\Delta_\kappa(x)|$.
\end{enumerate}
Then $(\xi,w_0)\in\mathcal P$, and:
\begin{enumerate}[label=(\arabic*)]
\setcounter{enumi}{-1}
\item There is $\rho_{\mathcal P}>0$ such that every point of the box (P1)
at distance at most $\rho_{\mathcal P}$ from a point of $\mathcal P$ lies in
$\mathcal P$.
\item On $\mathcal P$, $\|\Phi(x,T)^{\pm1}\|\le M_0$; the iterates
$G_{x,w,N}=\Phi^{-1}_{(N)}(x,T)\sigma^NH_w$ converge in $\cG_{\mathcal K}(C)^n$
to a solution $g_{x,w}$ of~\eqref{eq:system} at $x$, with
$\|G_{x,w,N+1}-G_{x,w,N}\|\le\vth^{-Q^N}$; every $G_{x,w,N}$ is defined at
every $a_i$, and there is $c\ge1$ with
\begin{equation}\label{eq:A-unif}
  |G_{x,w,N+1}(a_i)-G_{x,w,N}(a_i)|\le c^{N+1}\vth^{-Q^N}
  \qquad(i\ge0,\ (x,w)\in\mathcal P),
\end{equation}
so that $g_{x,w}(a_i)=\lim_NG_{x,w,N}(a_i)$ exists, uniformly in $i$ and
$(x,w)$.  The coordinates of $g_{x,w}$ and its values $g_{x,w}(a_i)$ are
uniform limits of rational functions of $(x,w)$ whose denominators are
bounded below on $\mathcal P$; in particular they are analytic and
Lipschitz on $\mathcal P$, with constants independent of $i$.
\item Let $h_H\in\mathbb F[C^{\mathrm{aff}}]\smallsetminus\{0\}$ be a common
denominator of the $e_k$, $k\in K_H$ ($h_H=1$ when they all lie in
$\mathbb F[C^{\mathrm{aff}}]$, as for polynomial seeds on $\mathbb P^1$).
Writing $G_{x,w,N}=\mathrm{Num}_N/(h_H\widehat\Delta_{(N)})$ with
$\widehat\Delta_{(N)}=\prod_{j<N}\widehat\Delta^{[j]}$, and
$(\Delta^\natural)_{(N)}=\prod_{j<N}(\Delta^\natural)^{[j]}\in\mathbb F'(C)$,
so that $\|\widehat\Delta_{(N)}-(\Delta^\natural)_{(N)}\|<1$ on (P2), the
numerator is a
polynomial of degree $O(N+1)$ in finitely many fixed elements of
$\mathbb F[C^{\mathrm{aff}}]$, $\|h_H\|=\|\widehat\Delta_{(N)}\|=1$,
$|\widehat\Delta_{(N)}(x,a_i)|\ge c^{-N}$, and
$\min(1,|h_H(a)|)\le|h_H(a_i)|\le\max(1,|h_H(a)|)$ for all $i$.
\item (Seed independence.)  If $(x,w),(x,w')\in\mathcal P$ and
$\|w-w'\|\le\vth^{-L}$, then $g_{x,w}=g_{x,w'}$ and
$g_{x,w}(a_i)=g_{x,w'}(a_i)$ for all $i$.
\item $g_{\xi,w_0}=g_\xi$.
\item (Continuation of identities.)  If $P(T,Y)$ is a polynomial in $Y$ whose
coefficients are finite sums $\sum_kc_ke_k$, and $P(T,g_{x,w})=0$ in
$\cG_{\mathcal K}(C)$, then $P(a_i,g_{x,w}(a_i))=0$ for every $i\ge0$.
\item $g_{x,w}(a_{i+1})^{[Q]}=\Phi(x,a_i)g_{x,w}(a_i)$ for $i\ge0$.
\item If $C=\mathbb P^1$ with coordinate $T$, the entries of $g_\xi$ are power
series converging on $|T|\le\rho$ with $\rho\ge\max(1,|a|)$, and
$\Phi(\xi,T)^{-1}$ has no pole on that disc, then $g_\xi(a_i)$ is the value
of the series at $a_i$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose $R_0=\max(1,\|\xi\|,\|g_\xi\|)$, which bounds the coordinates of
every seed within $\vth^{-L}$ of $g_\xi$,
$s_\kappa=|\Delta_\kappa(\xi)|$, and $s_j=|\widehat\Delta^{[j]}(\xi,a)|$;
$s_j\ne0$ because $\Delta^{[j]}(\xi,a)=\Delta(\xi,a_j)^{Q^j}\ne0$.  On the
set defined by (P1)--(P2), $\|\widehat\Delta(x,T)-\Delta^\natural\|\le\eta_0<1$,
so $\|\Delta(x,T)\|=|\Delta_\kappa(x)|\ge s_\kappa$ and
$\|\Phi(x,T)^{\pm1}\|\le\|N^\pm(x,T)\|/s_\kappa\le M_0$ for a constant $M_0$
depending on $R_0$.  Choose $L$ as stated.  By Lemma~\ref{lem:A-gauss} there
is a seed $w_0$ with $\|H_{w_0}-g_\xi\|\le\vth^{-L}$; since
$g_\xi=\Phi^{-1}\sigma g_\xi$,
$\Phi^{-1}\sigma H_{w_0}-H_{w_0}=\Phi^{-1}\sigma(H_{w_0}-g_\xi)-(H_{w_0}-g_\xi)$
has norm at most $\max(M_0\vth^{-LQ},\vth^{-L})=\vth^{-L}$, which is (P4) at
$(\xi,w_0)$.  So $(\xi,w_0)\in\mathcal P$.  All constants are values of
$|\cdot|$ on elements algebraic over the field $c$ of the marking, and we
let $K_0$ be a finite extension of the completion $K_a$ of $c$ containing
such elements and $\mathbb F'$.

(0) Each condition has the form $|F|\ge s|G|$ or $|F|\le r|G|$ with $F,G$
polynomial in $(x,w)$ over $K_0$ and $|G|$ either $1$ or a power of
$|\Delta_\kappa|$.  On the box these polynomials are Lipschitz with a common
constant $\Lambda$.  If $p_0\in\mathcal P$ and $\|p-p_0\|\le\rho_{\mathcal
P}:=\vth^{-1}\min(1,\sigma_{\min}/\Lambda)$, where $\sigma_{\min}>0$ is the smallest of the lower bounds that (P2)--(P4) impose on $|F(p_0)|$ in the conditions of the first kind and on $|G(p_0)|$, and of the numbers $r\,s_\kappa^{\,e}$ for the conditions $|F|\le r|G|$, $|G|=|\Delta_\kappa|^e$, of the second kind, then
$|F(p)-F(p_0)|<|F(p_0)|$ in a condition of the first kind, so
$|F(p)|=|F(p_0)|$; in particular $|\Delta_\kappa(p)|=|\Delta_\kappa(p_0)|$, and
the conditions of the second kind persist, since $|F(p)|\le\max(|F(p_0)|,\Lambda\rho_{\mathcal P})\le r|G(p_0)|=r|G(p)|$.

(1)--(2) Put $R_{x,w}=\Phi^{-1}\sigma H_w-H_w$; by (P4),
$\|R_{x,w}\|\le\vth^{-L}$.  Then $G_{N+1}-G_N=\Phi^{-1}_{(N)}\sigma^NR$, of
norm at most $M_0^{1+Q+\dots+Q^{N-1}}\vth^{-LQ^N}\le\vth^{-Q^N}$.  On (P2),
$\|\widehat\Delta^{[j]}(x,T)-(\Delta^\natural)^{[j]}\|\le\eta_0^{Q^j}$; evaluating
at $a$ costs at most the factor $c_e$, so $|\widehat\Delta^{[j]}(x,a)|=
|(\Delta^\natural)^{[j]}(a)|\ge c_3$ for $j\ge j_\Delta$, and (P3) gives
$|\widehat\Delta^{[j]}(x,a)|\ge s_j$ for $j<j_\Delta$.  Since $\widehat\Delta$
has coefficients in $\mathcal K$ and the $e_k$ coefficients in $\mathbb F$,
$\widehat\Delta^{[j]}(x,a_i)^{Q^i}=\widehat\Delta^{[i+j]}(x,a)$; hence
$|\widehat\Delta^{[j]}(x,a_i)|\ge c_{\mathrm{low}}:=\min(1,c_3,\min_js_j)$ for
all $i,j\ge0$.  Every fixed $f\in\mathbb F[C^{\mathrm{aff}}]$ satisfies
$f(a_i)=f(a)^{1/Q^i}$, so $|f(a_i)|\le\max(1,|f(a)|)$.  The difference
$G_{N+1}-G_N$ equals $\mathrm{Num}'_N/(h_H\widehat\Delta_{(N+1)})$, where
$\mathrm{Num}'_N$ is a polynomial of degree $O(N+1)$ in finitely many fixed
$f_l\in\mathbb F[C^{\mathrm{aff}}]$ (the $e_k$ occurring in $N^\pm$ and
$\Delta$, and the $h_He_k$, $k\in K_H$, since
$\sigma^NH_w=\sum_kw_k^{Q^N}e_k$), with
$\|\mathrm{Num}'_N\|=\|G_{N+1}-G_N\|$ by multiplicativity; the fixed factor
$|h_H(a_i)|^{-1}\le\max(1,|h_H(a)|^{-1})$ is absorbed into $c$.
Choose among the monomials in the $f_l$ of degree at most $d$ an
$\mathbb F$-basis of their span; expressing $\mathrm{Num}'_N$ in it does not
change its norm (Lemma~\ref{lem:A-gauss}), and each basis monomial has
absolute value at most $c_f^d$ at every $a_i$, with $c_f=\max_l\max(1,
|f_l(a)|)$.  This gives~\eqref{eq:A-unif} and (2).  The coordinates of
$G_{x,w,N}$ (expanding $1/\widehat\Delta_{(N)}$ as a geometric series around
$(\Delta^\natural)_{(N)}$, as in the proof of Lemma~\ref{lem:A-gauss}) and its
values at $a_i$ are rational in $(x,w)$ over $K_0$, with denominators
bounded below on $\mathcal P$, and converge uniformly; this gives
analyticity.  For the Lipschitz bounds let $(x,w),(x',w')\in\mathcal P$,
$\delta=\|(x,w)-(x',w')\|$, $d_N=\|G_{x,w,N}-G_{x',w',N}\|$ and
$d'_N=\sup_i|G_{x,w,N}(a_i)-G_{x',w',N}(a_i)|$.  From
$G_{x,w,N+1}-G_{x',w',N+1}=\bigl(\Phi(x,T)^{-1}-\Phi(x',T)^{-1}\bigr)\sigma G_{x,w,N}
+\Phi(x',T)^{-1}\sigma\bigl(G_{x,w,N}-G_{x',w',N}\bigr)$
we get $d_{N+1}\le\max(\Lambda_1\delta,M_0d_N^{\,Q})$, where $\Lambda_1$ is a
Lipschitz constant of $x\mapsto\Phi(x,T)^{-1}=N^-(x,T)/\Delta(x,T)$ on
$\mathcal P$ in the Gauss norm (finite by (P1)--(P2), since
$\|\Delta(x,T)\|=|\Delta_\kappa(x)|\ge s_\kappa$) times $R_0^{\,Q}\ge\|\sigma G_{x,w,N}\|$.
Evaluating the same identity at $a_i$, with $(\sigma f)(a_i)=f(a_{i+1})^Q$, gives
$d'_{N+1}\le\max(\Lambda'_1\delta,M'_0d_N'^{\,Q})$, where $M'_0$ bounds
$|\Phi(x',a_i)^{-1}|$ and $\Lambda'_1$ is a Lipschitz constant of
$x\mapsto\Phi(x,a_i)^{-1}$ times $\sup_{i,N}|G_{x,w,N}(a_i)|^Q$, both uniform in
$i$ because $|\widehat\Delta(x,a_i)|\ge c_{\mathrm{low}}$ and every fixed
$f\in\mathbb F[C^{\mathrm{aff}}]$ satisfies $|f(a_i)|\le\max(1,|f(a)|)$; and
$d_0=\|w-w'\|$, $d'_0\le c'_f\|w-w'\|$ with $c'_f=c_f\max(1,|h_H(a)|^{-1})$.  With
$K=\max(1,c'_f,\Lambda_1,\Lambda'_1)$ and $M=\max(M_0,M'_0)$, if
$\delta\le(MK^{Q-1})^{-1/(Q-1)}$, then induction on $N$ gives
$d_N,d'_N\le K\delta$ for all $N$, so $\|g_{x,w}-g_{x',w'}\|\le K\delta$ and
$|g_{x,w}(a_i)-g_{x',w'}(a_i)|\le K\delta$ for every $i$.  Here
$\sup_{i,N}|G_{x,w,N}(a_i)|$ is finite, uniformly on $\mathcal P$,
by~\eqref{eq:A-unif} and $|H_w(a_i)|\le c'_fR_0$.  For larger $\delta$ both
differences are bounded by $\max(R_0,\sup_{i,N}|G_{x,w,N}(a_i)|)$, since
$\|G_{x,w,N}\|\le R_0$; so the Lipschitz bounds hold on all of $\mathcal P$,
with a constant independent of $i$.
The limit satisfies $g=\Phi^{-1}\sigma g$ because $G_{N+1}=\Phi^{-1}\sigma
G_N$.

(3) By Lemma~\ref{lem:A-gauss}, $\|H_w-H_{w'}\|=\|w-w'\|\le\vth^{-L}$.  The difference $G_{x,w,N}-G_{x,w',N}=\Phi^{-1}_{(N)}
\sigma^N(H_w-H_{w'})$ has norm at most
$(M_0^{1/(Q-1)}\vth^{-L})^{Q^N}\le\vth^{-Q^N}$, and the evaluation estimate
of (1) applies to it; so the limits and the limits of the values coincide.
The condition $\|w-w'\|\le\vth^{-L}$ cannot be dropped: two seeds at the same
$x$ may approximate solutions of~\eqref{eq:system} that differ by a nonzero
solution $h$ of $\sigma h=\Phi(x,T)h$.  For the system of
Theorem~\ref{thm:leg}, $h=(\omega^{(1)},0,\dots,0)$ with
$\omega^{(1)}=(t-\theta)\omega$ satisfies $\sigma h=\Phi h$, has
$\|h\|=\vth^{q/(q-1)}$, and $h(\theta)\ne0$; when $R_0\ge\vth^{q/(q-1)}$ and
$K_H$ contains the monomials $1,t,\dots,t^M$ for $M$ large, adding to $w_0$ a
fine truncation of $h$ gives a second seed at $\xi$ satisfying (P1)--(P4)
whose limit is $g_\xi+h$.

(4) $G_{\xi,w_0,N}-g_\xi=\Phi^{-1}_{(N)}\sigma^N(H_{w_0}-g_\xi)$ has norm at
most $\vth^{-Q^N}$.

(5) The coefficients of $P$ have bounded absolute value at every $a_i$, and
$|G_N(a_i)|,|g(a_i)|$ are bounded uniformly in $i$ and $N$.  The rational
function $P(T,G_N)=P(T,G_N)-P(T,g)$ has Gauss norm $O(\vth^{-Q^N})$ and the
shape of (2), so its value at $a_i$ is $O(c^{N+1}\vth^{-Q^N})$; and
$P(a_i,G_N(a_i))\to P(a_i,g(a_i))$.

(6) Evaluate $G_{N+1}=\Phi^{-1}\sigma G_N$ at $a_i$: since
$(\sigma f)(a_i)=f(a_{i+1})^Q$ for $f$ with coefficients in $\mathcal K$,
$G_{N+1}(a_i)=\Phi(x,a_i)^{-1}G_N(a_{i+1})^{[Q]}$, and let $N\to\infty$.

(7) For $\rho\ge1$ let $\|\cdot\|_\rho$ be the supremum norm on $|T|\le\rho$;
then $\|\sigma h\|_\rho\le\|h\|_\rho^Q$ and $\|h\|\le\|h\|_\rho$.  Let
$M_\rho=\max(1,\|\Phi(\xi,T)^{-1}\|_\rho)$.  Take the seed to be a polynomial
truncation of $g_\xi$ (enlarging $K_H$ if necessary) with $\|g_\xi-H\|_\rho<\min(\vth^{-L},
M_\rho^{-1/(Q-1)})$.  Then $\|G_N-g_\xi\|_\rho\le(M_\rho^{1/(Q-1)}
\|H-g_\xi\|_\rho)^{Q^N}\to0$, so $G_N(a_i)$ tends to the value of the series at
$a_i$, because $|a_i|\le\max(1,|a|)\le\rho$; by (3) it also tends to
$g_\xi(a_i)$.
\end{proof}

The local continuation of Definition~\ref{def:continuation} is
$g_x:=g_{x,w_0}$ for $x$ with $(x,w_0)\in\mathcal P$; by (0) these $x$ form a
neighbourhood of $\xi$ in $X_0$.

\begin{lemma}\label{lem:A-limit}
For a nonzero $f\in\Ci(C)$, $|f(a_i)|\to\|f\|$ as $i\to\infty$.  If $P(T,Y)$
is as in Lemma~\textup{\ref{lem:A-seed}(5)} and $P(T,g_\xi)\ne0$, then
$|P(a_i,g_\xi(a_i))|\to\|P(T,g_\xi)\|$; in particular
$P(a_i,g_\xi(a_i))\ne0$ for all large $i$.
\end{lemma}

\begin{proof}
Write $f=u/v$ with $u,v\in\Ci\otimes\mathbb F[C^{\mathrm{aff}}]$ and
normalize $\|u\|=1$.  Then $u=u_0+r$ with $u_0\ne0$ the Teichm\"uller lift of
the reduction, in $\mathbb F'(C)$, and $\|r\|<1$.  The twists of $u_0$ run
through a finite set of nonzero functions, nonzero at $a$, and
$u_0(a_i)^{Q^i}=u_0^{[i]}(a)$, so $|u_0(a_i)|\to1$; and $r$ lies in a fixed
finite-dimensional space, so $|r(a_i)|\le\|r\|\max_m|b_m(a)|^{1/Q^i}$ for a
fixed basis $(b_m)$ of monomials, which is eventually less than $1$.  So
$|u(a_i)|\to1$, and likewise for $v$.  For the second statement choose $N$
with $\|P(T,G_N)-P(T,g_\xi)\|<\|P(T,g_\xi)\|$ and with
$|P(a_i,G_N(a_i))-P(a_i,g_\xi(a_i))|<\|P(T,g_\xi)\|/2$ for all $i$, which is
possible by~\eqref{eq:A-unif}; then $\|P(T,G_N)\|=\|P(T,g_\xi)\|$, and the
first statement applied to the fixed rational function $P(T,G_N)$ gives the
claim.
\end{proof}

\subsection{Vertical equations}

Let $V$ be an $\mathbb F$-irreducible closed set in an affine space with
coordinates $x$, let $\mathcal D$ be a geometrically integral affine
$\mathbb F$-variety with coordinates $T$, and let
$W\subseteq V\times\mathcal D\times\Aff^n$ be $\mathbb F$-irreducible and
dominant over $V\times\mathcal D$.  Put $\mathcal K=\mathbb F(V\times\mathcal
D)$, $b=\dim W-\dim V-\dim\mathcal D$ and $c_0=n-b$, and let $R$ be the
reduced geometric generic fibre, the reduced subscheme of
$\Aff^n_{\overline{\mathcal K}}$ underlying the generic fibre of $W$.

\begin{lemma}[vertical equations]
\label{lem:A-vertical}
There are a power $J$ of $p$, a degree $H$, and polynomials
$P_\lambda(x,T,Z)$, $\lambda\in\Lambda$, such that:
\begin{enumerate}[label=(\roman*)]
\item each $P_\lambda(x,T,Y^{\langle J\rangle})$ vanishes on $W$;
\item the coefficient rows of the $P_\lambda$ in the monomials $Z^\alpha$,
$|\alpha|\le H$, form a $\mathcal K$-basis of the space $\mathcal J$ of
$P\in\mathcal K[Z]_{\le H}$ such that $P(Y^{\langle J\rangle})$ vanishes on $R$,
and they also form a $\overline{\mathcal K}$-basis of the corresponding
space over $\overline{\mathcal K}$;
\item the matrix $\bigl(\partial P_\lambda/\partial Z_j\,(x,T,Y^{\langle
J\rangle})\bigr)_{\lambda,j}$ has a $c_0$-rowed minor that does not vanish
identically on $W$;
\item if $V$ and $W$ are cut out by polynomials of degree at most $\delta$,
then $J$, $H$, $|\Lambda|$, the degrees of the $P_\lambda$ after clearing
denominators in $(x,T)$, and the degree of the minor in~(iii), are bounded
by a polynomial in $p\delta$ depending only on the ambient
dimensions (the factor $p$ comes from rounding $J$ up to a power of $p$;
for $\delta\ge p$ the bound is a polynomial in $\delta$).
\end{enumerate}
\end{lemma}

\begin{proof}
The generic fibre of $W$ is irreducible of dimension $b$ over $\mathcal K$,
so every irreducible component $R_1,\dots,R_s$ of $R$ has dimension $b$, and
under the degree hypothesis in~(iv), $\deg R$ is bounded polynomially
in $\delta$ by the successive closed cuts of Appendix~\ref{app:method}
over $\overline{\mathcal K}$, with the base coordinates specialized
to the generic point and the degree bound $\max(1,\delta)$.
By Theorem~\ref{thm:sep} there are linear forms $\ell_1,\dots,\ell_b$ over
$\overline{\mathcal K}$ restricting to a separating transcendence basis of
each $\overline{\mathcal K}(R_i)$; complete them to linear coordinates
$\ell_1,\dots,\ell_n$.  For $b<j\le n$ the closure of the image of $R_i$ under
$(\ell_1,\dots,\ell_b,\ell_j)$ is an irreducible hypersurface with equation
$\varphi_{ij}$, and we let $h_j$ be the product of the distinct
$\varphi_{ij}$.  Since $\ell_j$ is separable algebraic over
$\overline{\mathcal K}(\ell_1,\dots,\ell_b)$ in $\overline{\mathcal K}(R_i)$,
$\partial\varphi_{ij}/\partial\ell_j$ does not vanish identically on $R_i$,
and the other factors of $h_j$ do not vanish identically on $R_i$ either,
being equations of different irreducible hypersurfaces; so
$\partial h_j/\partial\ell_j\ne0$ at a generic point of every $R_i$, while
$\partial h_j/\partial\ell_k=0$ for $k>b$, $k\ne j$.  Hence $h_{b+1},\dots,h_n$
have $c_0$ independent gradients at a generic point of each $R_i$, and $\deg
h_j\le\deg R$.  Let $H\ge\max_j\deg h_j$.

Let $f_1,\dots,f_t$ be polynomials of degree at most $\delta$ cutting out $W$;
over $\mathcal K$ they cut out $R$ set-theoretically.  Let $J$ be a power of
$p$ with $J\ge\max(3,\delta)^{\max(n,2)}$.  If $P\in\overline{\mathcal K}[Z]_{\le H}$
and $P(Y^{\langle J\rangle})$ vanishes on $R$, let $P^{[1/J]}$ be $P$ with its
coefficients replaced by their $J$-th roots; then
$P(Y^{\langle J\rangle})=(P^{[1/J]}(Y))^J$, and $P^{[1/J]}$ has degree at
most $H$ and vanishes on $R$, so Theorem~\ref{thm:kollar} (after the
replacement of degree-$2$ generators described there) gives
$(P^{[1/J]})^s=\sum_ig_if_i$ with $s\le J$ and
$\deg(g_if_i)\le(1+H)\max(3,\delta)^{\max(n,2)}$ (adding a dummy variable
if $n=1$); hence $P(Y^{\langle J\rangle})=(P^{[1/J]})^{J-s}\sum_ig_if_i$, with
multipliers of degree at most $D_1=JH+(1+H)\max(3,\delta)^{\max(n,2)}$.  Conversely such an identity makes
$P(Y^{\langle J\rangle})$ vanish on $R$.  So $\mathcal J\otimes\overline{\mathcal
K}$ and the corresponding space over $\overline{\mathcal K}$ are both the
projection to the $P$-coordinates of the solution space of one linear system
with coefficients in $\mathcal K$, whose unknowns are the coefficients of
$P$ and of multipliers of degree at most $D_1$; a linear system over
$\mathcal K$ has a basis of solutions over $\mathcal K$, which gives~(ii),
with $P_\lambda$ the rows of the reduced echelon basis.  By Cramer's rule
their coefficients are rational functions on $V\times\mathcal D$ of degree
polynomial in $p\delta$, since $J<p\max(3,\delta)^{\max(n,2)}$, which
gives~(iv) for them.

For~(iii), let $h_j^{[J]}$ be $h_j$ with its coefficients raised to the
$J$-th power.  Then $h_j^{[J]}(Y^{\langle J\rangle})=h_j^J$ vanishes on $R$,
so $h_j^{[J]}$ lies in the $\overline{\mathcal K}$-span of the $P_\lambda$,
and
\[
  \frac{\partial h_j^{[J]}}{\partial Z_k}(Y^{\langle J\rangle})
  =\Bigl(\frac{\partial h_j}{\partial Y_k}(Y)\Bigr)^J,
\]
because the exponents are integers, fixed by the $J$-th power.  So the matrix
of~(iii) has rank at least $c_0$ at a generic point of $R_1$, and some
$c_0$-rowed minor $\mu$, which has coefficients in $\mathcal K$, does not
vanish identically on $R_1$.  The group
$\mathrm{Aut}(\overline{\mathcal K}/\mathcal K)$ permutes the components of
$R$ transitively, because the generic fibre of $W$ is irreducible, and it
fixes $\mu$; so $\mu$ vanishes identically on no $R_i$, hence not on $W$.
\end{proof}

Suppose moreover that $\mathcal D$ is the argument space of a system
$\Phi(x,T)$ on $V$, and that $W$ is mapped into itself, dominantly, by the
map $\mathfrak F$ of~\eqref{eq:A-frob}.  For a point $v$ of $V$ over a complete
perfect field $M\supseteq\mathbb F$ at which the coefficient matrix of the
$P_\lambda$ is defined, let $\mathcal J(v,T)$ be the $\cG_M(\mathcal D)$-span of
the specialized rows $P_\lambda(v,T,Z)$, normed by the maximum of the
coefficient norms, and for a solution $g_v$ of $\sigma g_v=\Phi(v,T)g_v$ in
the Gauss field put
\begin{equation}\label{eq:A-alpha}
  \alpha_v=\sup\bigl\{|P(T,g_v^{\langle J\rangle})|:\ P\in\mathcal
  J(v,T),\ \|P\|\le1\bigr\}.
\end{equation}

\begin{lemma}[contraction]
\label{lem:A-contract}
Generically on $V\times\mathcal D$,
$\mathcal J(x,T)=\mathcal J(x^{[Q]},T)\circ\Phi(x,T)^{\langle J\rangle}$.  If at
$v$ the rows have full rank $|\Lambda|$ at $v$ and at $v^{[Q]}$, and
$\Phi(v,T)$ is invertible, then
\[
  \alpha_v\le\max\bigl(1,\|\Phi(v,T)^{-1}\|\bigr)^{JH}\alpha_v^{\,Q},
\]
so $\alpha_v=0$ or $\alpha_v\ge\max(1,\|\Phi(v,T)^{-1}\|)^{-JH/(Q-1)}$.
\end{lemma}

\begin{proof}
If $P'\in\mathcal J$, then $P'(x^{[Q]},T,(\Phi Y)^{\langle J\rangle})=
P'(x^{[Q]},T,\Phi^{\langle J\rangle}Y^{\langle J\rangle})$ vanishes on $W$
because $\mathfrak F(W)\subseteq W$, so $P'(x^{[Q]},T,\Phi(x,T)^{\langle
J\rangle}Z)\in\mathcal J$.  The map $P'\mapsto P'(x^{[Q]},T,\Phi^{\langle
J\rangle}Z)$ is injective, and the field endomorphism $x\mapsto x^{[Q]}$ of
$\mathbb F(V)$ is injective, so the image has dimension $|\Lambda|$; this
gives the identity.  As an identity of row spaces it says that all
$(|\Lambda|+1)$-minors of the stacked coefficient matrices vanish; this
holds on $V$, so at $v$, and with full ranks on both sides the specialized
row spaces coincide.  The rows at $v^{[Q]}$ are the twists of the rows at
$v$, because the $P_\lambda$ have coefficients in $\mathbb F$; so every
$P\in\mathcal J(v,T)$ is $(\sigma P')(T,\Phi(v,T)^{\langle J\rangle}Z)$ with
$P'\in\mathcal J(v,T)$.  For $\|P\|\le1$ the substitution
$Z\mapsto(\Phi(v,T)^{-1})^{\langle J\rangle}Z$ in degree at most $H$ gives
$\|P'\|^Q=\|\sigma P'\|\le\max(1,\|\Phi(v,T)^{-1}\|)^{JH}$, and
\[
  |P(T,g_v^{\langle J\rangle})|=|(\sigma P')((\sigma g_v)^{\langle
  J\rangle})|=|\sigma(P'(T,g_v^{\langle J\rangle}))|=|P'(T,g_v^{\langle
  J\rangle})|^Q\le\|P'\|^Q\alpha_v^Q .
\]
The dichotomy is Lemma~\ref{lem:R1}.
\end{proof}

\begin{lemma}[coordinate control]
\label{lem:A-coord}
Let $\mathcal P_1,\dots,\mathcal P_{c_0}$ be polynomials in $Z$ over a
complete field, vanishing at $Z=y^{\langle J\rangle}$ and at $Z=z^{\langle
J\rangle}$, where $y,z$ are columns of length $n$, and suppose the
$c_0\times c_0$ block of $\partial\mathcal P/\partial Z$ at $y^{\langle
J\rangle}$ in the columns outside a set $I$ of $n-c_0$ indices is invertible.
Put $E=y-z$.  There is $M\ge1$, depending on the inverse of that block and on
bounds for the coefficients of the Taylor expansion of the $\mathcal P_i$ at
$y^{\langle J\rangle}$, such that, if $\|E\|\le1$, $\max_{j\notin I}|E_j|^J\le M\max(\|E_I\|^J,\|E\|^{2J})$; and if
$M\|E\|^J<1$, then $\|E\|\le\max(1,M)\|E_I\|$.
\end{lemma}

\begin{proof}
Since $J$ is a power of $p$, $z^{\langle J\rangle}=y^{\langle J\rangle}-
E^{\langle J\rangle}$.  The Taylor expansion of $\mathcal P$ at
$y^{\langle J\rangle}$, with Hasse derivatives as coefficients, gives
$0=\mathcal P(z^{\langle J\rangle})=-\nabla\mathcal P\cdot E^{\langle
J\rangle}+O(\|E\|^{2J})$; solve for the columns outside $I$ with the inverse
block.  If $M\|E\|^J<1$ and the maximum of $|E_j|$ is attained outside $I$,
the alternative $\|E\|^J\le M\|E\|^{2J}$ is impossible unless $E=0$, so
$\|E\|^J\le M\|E_I\|^J$; if it is attained in $I$, $\|E\|=\|E_I\|$.
\end{proof}

\subsection{The lower bound and the germ statement}
\label{subsec:A-easy}

Let $X$ be the locus of $\xi$, with the regular parameter presentation of
Lemma~\ref{lem:A-goodden}, and $\mathcal P$ as in Lemma~\ref{lem:A-seed}.
Let $W$ be the locus over $\mathbb F$ of the tuple $(\xi,T,g_\xi(T))$, that
is, the zero set of the polynomials $P(x,T,Y)$ over $\mathbb F$ with
$P(\xi,T,g_\xi)=0$ in $\cG_{\Ci}(C)$; it lies in $X\times
C^{\mathrm{aff}}\times\Aff^n$.

\emph{Dimension.}  By Lemma~\ref{lem:A-gauss}, $\Ci\otimes_{\mathbb F}
\mathbb F(C)\to\cG_{\Ci}(C)$ is injective, so $\mathbb F(\xi)(C)$ has
transcendence degree $m+1$ over $\mathbb F$ and $W$ dominates $X\times C$;
by Lemma~\ref{lem:A-descent} with $K=\mathbb F(\xi)$,
\begin{equation}\label{eq:A-dimW}
  \dim W=m+1+D .
\end{equation}

\emph{Invariance.}  If $P$ vanishes on $W$, applying $\sigma$ to
$P(\xi,T,g_\xi)=0$ and using $\sigma g_\xi=\Phi(\xi,T)g_\xi$ gives
$P(\mathfrak F(\xi,T,g_\xi))=0$, so $\mathfrak F$ maps $W$ into $W$; it is
dominant onto $W$, because it is finite and radicial on the base and
invertible on the fibres.

\emph{The section.}  If $P$ vanishes on $W$, Lemma~\ref{lem:A-seed}(5) gives
$P(\xi,a,g_\xi(a))=0$, that is $P(S(\xi))=0$, since $y(\xi)=g_\xi(a)$; as
$\xi$ is generic on $X$,
\begin{equation}\label{eq:A-section}
  S(X)\subseteq W .
\end{equation}

\emph{The equations hold on the deformed branch.}  Apply
Lemma~\ref{lem:A-vertical} to $(V,\mathcal D,W)=(X,C^{\mathrm{aff}},W)$; here
$b=D$ and $c_0=n-D$.  The coefficient matrix of the $P_\lambda$ has full rank
over $\mathbb F(X\times C)\cong\mathbb F(\xi)(C)$, so some maximal minor
$\mathrm m(x,T)$ satisfies $\mathrm m(\xi,T)\ne0$, and by continuity
$\|\mathrm m(x,T)\|=\|\mathrm m(\xi,T)\|$ for $x$ near $\xi$ in $X$; also
$\|\mathrm m(x^{[Q]},T)\|=\|\mathrm m(x,T)\|^Q\ne0$.  The rows satisfy
$P_\lambda(\xi,T,g_\xi^{\langle J\rangle})=0$, and $x\mapsto g_x$ is continuous
in the Gauss norm (Lemma~\ref{lem:A-seed}(1)), so
$P_\lambda(x,T,g_x^{\langle J\rangle})\to0$ as $x\to\xi$.  Expressing a
polynomial of norm at most $1$ of $\mathcal J(x,T)$ in the rows by Cramer's
rule with the minor $\mathrm m$ shows $\alpha_x\to0$, while the separation of
Lemma~\ref{lem:A-contract} is at least $\max(1,M_0)^{-JH/(Q-1)}$, uniformly on
$\mathcal P$.  Hence $\alpha_x=0$ for $x$ in a neighbourhood of $\xi$ in $X$:
\begin{equation}\label{eq:A-exact}
  P_\lambda(x,T,g_x^{\langle J\rangle})=0\qquad\text{for all }\lambda.
\end{equation}
Applying $\sigma^N$ and $\sigma^Ng_x=\Phi_N(x,T)g_x$, the polynomials
$P_\lambda(x^{[Q^N]},T,\Phi_N(x,T)^{\langle J\rangle}Z)$ vanish at
$Z=g_x^{\langle J\rangle}$, and by Lemma~\ref{lem:A-seed}(5) (after multiplying by $\prod_{j<N}\Delta^{[j]}(x,T)^{JH}$, a finite sum $\sum_kc_ke_k$ that does not vanish at $T=a$ on $\mathcal P$) at $T=a$ and
$Z=g_x(a)^{\langle J\rangle}$.

\emph{The minor at the section.}  Let $\mu$ be the minor of
Lemma~\ref{lem:A-vertical}(iii).  Since $\mu$ does not vanish on $W$,
$\mu(\xi,T,g_\xi^{\langle J\rangle})\ne0$ in the Gauss field, and
Lemma~\ref{lem:A-limit} gives $\mu(\xi,a_N,g_\xi(a_N)^{\langle J\rangle})\ne0$
for some $N$.  By Lemma~\ref{lem:A-seed}(6), iterated,
$g_\xi(a_N)^{[Q^N]}=\Phi_N(\xi,a)g_\xi(a)$, so
\begin{equation}\label{eq:A-transport}
  \mathfrak F^N(S(\xi))=\bigl(\xi^{[Q^N]},a,\Phi_N(\xi,a)y(\xi)\bigr)
  =\bigl(\xi,a_N,g_\xi(a_N)\bigr)^{[Q^N]},
\end{equation}
and since $\mu$ has coefficients in $\mathbb F$, $\mu$ does not vanish at
$\mathfrak F^N(S(\xi))$.  For $x\in X_a$ near $\xi$ put
\[
  \mathcal P_\lambda(x,Z)=P_\lambda\bigl(x^{[Q^N]},a,\Phi_N(x,a)^{\langle
  J\rangle}Z\bigr).
\]
Its Jacobian in $Z$ at $Z=y(x)^{\langle J\rangle}$ is
$(\partial P_\lambda/\partial Z)(\mathfrak F^N(S(x)))\cdot\Phi_N(x,a)^{\langle
J\rangle}$, of rank at least $c_0$ at $x=\xi$, because $\Phi_N(\xi,a)$ is
invertible by goodness.  By the Cauchy--Binet formula we may choose $c_0$ of
the $\mathcal P_\lambda$ and a set $I$ of $D$ coordinates such that the
$c_0\times c_0$ block in the columns outside $I$ is invertible at $\xi$, hence
near $\xi$ with bounded inverse; the columns may differ from those of $\mu$.

\emph{Two zeros.}  At $Z=y(x)^{\langle J\rangle}$ the $\mathcal P_\lambda$
vanish for $x\in X$ near $\xi$, by~\eqref{eq:A-section} and
$\mathfrak F^N(W)\subseteq W$, the denominators of $\mathfrak F^N$ being nonzero
at $S(x)$ on $\mathcal P$; at $Z=g_x(a)^{\langle J\rangle}$ they vanish by the
last paragraph.  Lemma~\ref{lem:A-coord}, with $E(x)=y(x)-g_x(a)$, which is
small near $\xi$, gives $\|E(x)\|\le M\|E_I(x)\|$ near $\xi$ in $X_a$.  This is
the germ statement $\{E=0\}=\{E_I=0\}$ of Theorem~A, with $|I|=D$.

\emph{The lower bound.}  The marking projection $X\to C$ is dominant, since
the marking of $\xi$ is generic, and $X_a\otimes_c\Ci$ is the base change of
its generic fibre, which is irreducible of dimension $m-1$; so
$X_a\otimes_c\Ci$ is equidimensional of dimension $m-1$.
Write $A_\xi$ for the algebraic local ring at the closed point
$\xi$. For every minimal prime $\mathfrak p$ of $A_\xi$ we have
$\dim(A_\xi/\mathfrak p)=m-1$ by the affine dimension formula
\cite[Corollary~14.5(1)]{Mat80}. This local ring $A_\xi$ is
excellent, hence universally catenary \cite[(34.A)--(34.B)]{Mat80}.
By Ratliff's theorem \cite[Tags~0AW2 and~0AW6]{Stacks}, each
\[
  \widehat{A_\xi}/\mathfrak p\widehat{A_\xi}
      \cong\widehat{A_\xi/\mathfrak p}
\]
is equidimensional, of dimension $m-1$ by
\cite[Tag~07NV]{Stacks}. These spectra form a finite closed cover
of $\operatorname{Spec}\widehat{A_\xi}$, since every prime
contracts to a prime containing some minimal prime of $A_\xi$.
Every irreducible component of the union is therefore a component
of a member of the cover. Thus $\widehat{A_\xi}$ is equidimensional.

The analytic local ring $\mathcal O=\mathcal O_{X_a^{\mathrm{an}},\xi}$
is the quotient of the ring of convergent germs in $x-\xi$ by
the fibre equations. Recall that the germ ring is noetherian by
Weierstrass division \cite[5.2.1, Theorem~2]{BGR84}. Indeed, for a
nonzero nonunit germ a linear change makes its lowest homogeneous
part nonzero on the last axis. After shrinking the last
radius and taking the other radii sufficiently small in comparison,
rescaling makes it distinguished in the last variable up to a scalar.
Division on such a polydisc common to the divisor and dividend
makes the quotient by this germ finite over the germ ring in one
fewer variable. Induction starting with the field now gives finite
generation of every ideal containing the germ.
Truncation in $x-\xi$ gives the same jets for polynomials and
convergent germs, hence both local rings have completion
$\Ci[[x-\xi]]$ modulo the extended fibre ideal. This complete
local ring is catenary \cite[(34.A)--(34.B)]{Mat80}. Along the
flat local map from $\mathcal O$ to its completion, catenarity
and equidimensionality descend, and dimension is preserved
\cite[Tags~00MC, 0AW4 and~07NV]{Stacks}. Thus for a minimal
prime $\mathfrak q$ over $(E_I)$ in $\mathcal O$ we obtain
\[
  \dim(\mathcal O/\mathfrak q)
   =m-1-\operatorname{ht}(\mathfrak q)\ge m-1-D
\]
by Krull's height theorem, since $|I|=D$.
By the germ statement and Theorem~\ref{thm:affinoid}(b) on an affinoid neighbourhood of $\xi$, the ideals of $\mathcal O$ generated by $E$ and by $E_I$ have the same radical, so these are the local components of $\cI$ at $\xi$:
\begin{equation}\label{eq:A-lower}
  \text{every local irreducible component of $\cI$ at $\xi$ has dimension}
  \ \ge m-1-D .
\end{equation}

\subsection{Backward interpolation over a discretely valued field}

The field $c$ of the marking carries the restriction of the absolute value
of $\Ci$; it is nontrivial, since otherwise $c$ would embed into the
algebraic residue field of $\Ci$.  It corresponds to a closed point $P_a$ of
$C$; let $K_a$ be the completion, $\vth_a>1$ the inverse absolute value of a
uniformizer at $P_a$, and $\mathbb F'$ a finite extension of $\mathbb F$
containing the residue field of $P_a$.  Let $K_0\supseteq K_a\mathbb F'$ be
a finite extension, $\zeta=(\zeta_1,\dots,\zeta_h)$ independent variables,
$\mathfrak L$ the completion of $K_0(\zeta)$ for the Gauss norm, and
$L\supseteq\mathfrak L$ a finite extension of degree at most $E_0$.  Let $e_1$
be the ramification index of $L$ over $K_a$, and $L_0$ the residue exponent of
$L$ over $\mathfrak L$ defined before Lemma~\ref{lem:G2}.  Put $\mathcal
D=C^{\mathrm{aff}}\times\Aff^h$, with argument variables $(T,t)$, and
$\delta_N=(a_N,\zeta^{1/Q^N})$.  Fix a divisor $D_\infty$ on $C$ bounding the
poles of the affine coordinates, and put $c_C=\deg D_\infty$.

\begin{lemma}[backward interpolation]
\label{lem:A-interp}
Let $B=Q^N$, and let $G=\sum_{J\in[0,D_z]^h}G_J(T)t^J$ with $G_J\in
L\otimes_{\mathbb F}\mathbb F[C^{\mathrm{aff}}]$ of degree at most $D_t$ in the
affine coordinates.  If $2e_1c_CD_t<B$ and $L_0(D_z+1)\le B$, then
\[
  \vth_a^{-c_CD_t/B}\|G\|\le|G(\delta_N)|\le\vth_a^{c_CD_t/B}\|G\| .
\]
\end{lemma}

\begin{proof}
For $f\in\mathbb F'(C)$, $f(a_N)^B=f^{[B]}(a)$, where $f^{[B]}$ is the
conjugate of $f$ under the $N$-th power of the Frobenius of $\mathbb
F'/\mathbb F$.  The embedding of $\mathbb F'(C)$ into $\Ci$ induces a place
$\Pi$ above $P_a$, unramified, and $|f(a)|=\vth_a^{-\ord_\Pi f}$; so
$|f(a_N)|=\vth_a^{-\ord_{\Pi_N}(f)/B}$ with $\Pi_N$ the conjugate place
$\varphi^{-N}\Pi$, which has residue field $\mathbb F'$.  The space of
elements of $\mathbb F'[C^{\mathrm{aff}}]$ of degree at most $D_t$ has an
$\mathbb F'$-basis $f_1,\dots,f_r$ with pairwise distinct orders $o_k$ at
$\Pi_N$, because the successive quotients of the order filtration embed into
the residue field $\mathbb F'$; and $|o_k|\le c_CD_t$, since the poles are
bounded by $D_tD_\infty$ and the number of zeros by the number of poles.
Write $G=\sum_k\sum_Jc_{kJ}f_kt^J$ with $c_{kJ}\in L$; by
Lemma~\ref{lem:A-gauss} applied over $L$, and the Gauss norm in $t$,
$\|G\|=\max_{k,J}|c_{kJ}|$.  Steps~1 and~2 of the proof of
Lemma~\ref{lem:G2} (Appendix~\ref{app:method}) apply verbatim with $K_0$ in
place of $\ki$, since the residue field of $\mathfrak L$ is $\kappa_{K_0}(\bar
\zeta)$ with $\kappa_{K_0}$ finite: so $S_k=\sum_Jc_{kJ}\zeta^{J/B}$ satisfies
$|S_k|=\max_J|c_{kJ}|$, using $L_0(D_z+1)\le B$.  Now
$G(\delta_N)=\sum_kS_kf_k(a_N)$.  Since $|S_k|=\max_J|c_{kJ}|$ with $c_{kJ}\in L$, the absolute values of the nonzero $S_k$ lie in the value group of $L$, which is $\vth_a^{(1/e_1)\mathbb Z}$.  If two nonzero terms $S_kf_k(a_N)$ and
$S_{k'}f_{k'}(a_N)$ with $k\ne k'$ had the same absolute value, then
$e_1(o_k-o_{k'})/B$ would be an integer, while $0<e_1|o_k-o_{k'}|\le
2e_1c_CD_t<B$.  So $|G(\delta_N)|=\max_k|S_k|\vth_a^{-o_k/B}$, which gives the
claim.
\end{proof}

For $C=\mathbb P^1$ with the marking $\theta$ this is a variant of Lemma~\ref{lem:G2}.

\subsection{The isolated problem}
\label{subsec:A-isolated}

\emph{Setting.}  Let $K_0,\zeta,\mathfrak L,L$ be as above, let $\mathcal M$
be the completion of an algebraic closure of $L$, and put $d=1+h$ and
$\delta_0=(a,\zeta)$.  Let $\eta$ be a finite tuple with coordinates in $L$
whose coordinates include those of $\delta_0$, with locus $X$ over
$\mathbb F$ of dimension $r$, and let $\delta(x)$ be the corresponding
coordinate projection, so $\delta(\eta)=\delta_0$.  Let $\Phi(x,T)$ be a
system with a regular parameter presentation on $X$ that is good along the
orbit at $\eta$, independent of $t$, and let $\mathcal P$ be a domain of Lemma~\ref{lem:A-seed} over $K_0$ (in the application, the one built at $\xi$) whose seed coordinates are among the coordinates of $X$ and which contains $\eta$, so that the local continuation $x\mapsto g_x$, with the seed read off from the coordinates of $x$, is defined near $\eta$ over every complete perfect field containing $L$.  Assume that $y(\eta)=g_\eta(a)$ and that
$\eta$ is an isolated zero of $E(x)=y(x)-g_x(a)$ on the fixed-marking fibre
$X_{\delta_0}=\{x\in X:\delta(x)=\delta_0\}$, over $\mathcal M$.

\begin{proposition}\label{prop:A-isolated}
In this setting,
$r\ge d+\trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal D)(g_\eta)$.
\end{proposition}

\begin{proof}
Let $\cG$ be the completion of $\mathcal M(\mathcal D)$ for the Gauss norm,
put $D_{\mathcal M}=\trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal
D)(g_\eta)$ and $\mathfrak a=(\eta,T,t,g_\eta)\in\cG^{N'}$, and let
\[
  \mathfrak F(x,T,t,Y)=(x^{[Q]},T,t,\Phi(x,T)Y),\qquad
  S(x)=(x,\delta(x),y(x)).
\]
By Lemma~\ref{lem:A-seed}(1)--(2) at $\eta$: the approximants $G_j$ of
$g_\eta$ have coefficients in $L$, are rational in $T$ of degree $O(j+1)$ with
normalized denominators whose values at $a$ and at every $a_i$ have inverse
at most $c^{j}$, and approximate $g_\eta$ to within $c^{j+1}\vth^{-Q^j}$ in
the Gauss norm, at $a$ and at every $a_i$.  The $N$-fold iterate
$\mathfrak F^N$ is rational of degree $O(Q^N)$, and its denominator
$\prod_{j<N}\Delta^{[j]}(x,a)$ has inverse at most $c^{O(Q^N)}$ at $S(\eta)$.

\emph{Step 1: two approximate loci.}  Apply Lemma~\ref{lem:approx} to $\eta$
in $L$, with the closed set $X$, and to $\mathfrak a$ in $\cG$, with the
closed set $X\times\mathcal D\times\Aff^n$, with the same ultrafilter.  This
gives $\mathbb F$-irreducible $V_l\subseteq X$ and $W_l\subseteq X\times
\mathcal D\times\Aff^n$, of $\cU$-eventually constant dimensions $e$ and $w$,
and degrees at most $l^{c_V}$, $l^{c_W}$; each is cut out over $\mathbb F$ by
polynomials of degree at most its degree (Appendix~\ref{app:method}).  All
statements below hold $\cU$-eventually.

\emph{Step 2: containment and dominance.}  An equation of $V_l$ of degree at
most $\deg V_l$ is negligible at $\eta$ by Lemma~\ref{lem:approx}(i), hence
at $\mathfrak a$, hence vanishes on $W_l$ by Lemma~\ref{lem:approx}(ii); so
$W_l\subseteq V_l\times\mathcal D\times\Aff^n$.
For either coordinate projection below, the closure of the image
has degree at most the degree of the source, by
\cite[Remark~2 and Lemma~2]{Hei83} applied componentwise to the
closed source. Indeed, for each irreducible geometric source
component a general complementary affine plane meets its image
closure in as many points as its degree, all in the image.
The plane can avoid the lower-dimensional complement of
a dense open subset contained in the image. Their nonempty
fibres are disjoint open and closed parts of the inverse cut on that
component, whose degree is at most the component degree by the
linear-section bound \cite[Remark~2(2)]{Hei83}, corrected in
\cite{Hei85}. Thus if the image closure is proper in the proposed
target, the bounded-degree equations and descent of
Appendix~\ref{app:method} give an equation over $\mathbb F$
of degree at most the source degree which does not vanish
identically on that target.
In particular $\delta\colon V_l\to\mathcal D$ is dominant.
Otherwise such a polynomial $P$ of degree at most $\deg V_l$,
nonzero on $\mathcal D$, would vanish on $\delta(V_l)$, so $|P(a,\zeta)|$ would be negligible; but
writing $P=\sum_JP_J(T)t^J$ with some $P_J\ne0$ on $C^{\mathrm{aff}}$,
$|P(a,\zeta)|=\max_J|P_J(a)|\ge\vth_a^{-c_C\deg P}$, because $P_J(a)\ne0$
and the order of $P_J$ at $P_a$ is at most its number of poles.  The map
$W_l\to V_l\times\mathcal D$ is dominant: otherwise some $P(x,T,t)$ over
$\mathbb F$ of bounded complexity would vanish on $W_l$ and not on
$V_l\times\mathcal D$; writing $P=\sum_{k,J}P_{kJ}(x)e_kt^J$, some $P_{kJ}$ does
not vanish on $V_l$, while $\|P(\eta,T,t)\|=\max|P_{kJ}(\eta)|$ is negligible,
so every $P_{kJ}$ vanishes on $V_l$ by Lemma~\ref{lem:approx}(ii).  Put
\[
  b=w-e-d,\qquad \nu=e-d;\qquad\text{then }b\ge0,\ \nu\ge0 .
\]

\emph{Step 3: invariance and the section.}  If $P$ is an equation of $W_l$
with coefficients in $\mathbb F$ and of bounded complexity, then $P(\mathfrak F(\mathfrak a))=\sigma(P(\mathfrak
a))$, because $P$ has coefficients in $\mathbb F$ and $\sigma g_\eta=
\Phi(\eta,T)g_\eta$; so $|P(\mathfrak F(\mathfrak a))|=|P(\mathfrak a)|^Q$ is
negligible, and after multiplication by $\Delta^{\deg P}$, which does not
vanish on $W_l$ (its Gauss norm at $\mathfrak a$ is a fixed positive number),
Lemma~\ref{lem:approx}(ii) shows that $P\circ\mathfrak F$ vanishes on $W_l$.
So $\mathfrak F$ maps $W_l$ into itself, dominantly as in
Section~\ref{subsec:A-easy}.  Next let $P$ again be an equation of $W_l$
with coefficients in $\mathbb F$ and of bounded complexity, and substitute the approximant $G_l$: the rational
function $P(\eta,T,t,G_l)$ differs from $P(\mathfrak a)$ by a moderate
multiple of $c^{l+1}\vth^{-Q^l}$, so it has negligible Gauss norm; its
numerator has degree polynomial in $l$, so its value at $\delta_0$ is at most a
moderate multiple of its Gauss norm (evaluate a basis of monomials, as in
the proof of Lemma~\ref{lem:A-seed}); and the denominator has moderate inverse
at $a$.  Since $G_l(a)$ is within $c^{l+1}\vth^{-Q^l}$ of $g_\eta(a)=y(\eta)$,
$|P(S(\eta))|$ is negligible, and Lemma~\ref{lem:approx}(ii) gives
\begin{equation}\label{eq:A-SV}
  \overline{\mathfrak F(W_l)}=W_l,\qquad S(V_l)\subseteq W_l .
\end{equation}

\emph{Step 4: one-iterate transfer.}  Let $U=l^{c_U}$, and let $B=Q^N$ be the
least power of $Q$ with $B>2e_1c_Cc_1U(l+1)$ and $B\ge L_0(U+1)$, where $c_1\ge2$ is such that $(c_1-1)(j+1)$ bounds the $T$-degrees of $\mathrm{Num}_j$ and of $h_H\widehat\Delta_{(j)}$; so $B$ is bounded by a polynomial
in $l$. For polynomials $P$ with coefficients in $\mathbb F$ we claim:
\begin{equation}\label{eq:A-transfer}
  \deg P\le U,\quad P\circ\mathfrak F^N\circ S\equiv0\ \text{on }V_l
  \quad\Longrightarrow\quad P\equiv0\ \text{on }W_l .
\end{equation}
Indeed, clearing the denominator of $\mathfrak F^N$, $P\circ\mathfrak F^N\circ
S$ becomes a polynomial over $\mathbb F$ of degree $O(BU)$ vanishing on $V_l$,
so its value at $\eta$ is negligible, and since the denominator has moderate
inverse at $\eta$, $|P(\mathfrak F^N(S(\eta)))|$ is negligible.  As
in~\eqref{eq:A-transport},
\[
  \mathfrak F^N(S(\eta))=\bigl(\eta,\delta_N,g_\eta(a_N)\bigr)^{[B]},
\]
using $\delta_N^{[B]}=\delta_0$, $g_\eta(a_N)^{[B]}=\Phi_N(\eta,a)g_\eta(a)$ and
$y(\eta)=g_\eta(a)$.  Since $P$ has coefficients in $\mathbb F$,
$|P(\eta,\delta_N,g_\eta(a_N))|=|P(\mathfrak F^N(S(\eta)))|^{1/B}$ is
negligible.  Replace $g_\eta$ by $G_l$: the numerator $\mathrm{Num}$ of $P(\eta,T,t,G_l)$ over the denominator $(h_H\widehat\Delta_{(l)})^{\deg P}$ has $T$-degree at most $c_1U(l+1)$ and $t$-degree at most
$U$, and $|\mathrm{Num}(\delta_N)|$ is negligible, because the error and the
inverse denominator at $a_N$ are controlled uniformly in $N$.  By
Lemma~\ref{lem:A-interp}, $\|\mathrm{Num}\|\le\vth_a|\mathrm{Num}(\delta_N)|$
is negligible, hence so is $\|P(\mathfrak a)\|$, and
Lemma~\ref{lem:approx}(ii), in the uniform form given by~(U3) of
Appendix~\ref{app:method}, gives~\eqref{eq:A-transfer}.

\emph{Step 5: the Hilbert count.}  For an $\mathbb F$-irreducible closed
$Z\subseteq\Aff^{n'}$ of dimension $e'$ and degree at most $\Delta$, let
$\mathrm{HF}_Z(H)$ be the dimension of the space of restrictions to $Z$ of
polynomials of degree at most $H$.  For every set $S$ of $e'+1$ coordinates
there is a nonzero relation among them on $Z$ of degree at most $\Delta$, an
equation of the closure of the projection; with a degree-compatible
monomial order, its leading monomial divides every monomial whose exponents
at the coordinates of $S$ are all at least $\Delta$.  So a standard monomial
has at most $e'$ exponents at least $\Delta$, and
\[
  \mathrm{HF}_Z(H)\le2^{n'}\Delta^{n'}(H+1)^{e'} .
\]
By~\eqref{eq:A-transfer}, $P\mapsto P\circ\mathfrak F^N\circ S$, with
denominators cleared, is injective from the restrictions of degree at most
$U$ to $W_l$ into the restrictions of degree $O(BU)$ to $V_l$, so
$\mathrm{HF}_{W_l}(U)\le2^{n'}l^{c_Vn'}(O(BU))^e$.  If $w\ge2e+1$, then $W_l$
has $2e+1$ coordinates algebraically independent on it, whose monomials give
$\mathrm{HF}_{W_l}(U)\ge U^{2e+1}/(2e+1)!$.  Since $B=O(Ul)$, this is impossible
once $c_U$ exceeds a constant depending only on $c_V$, $n'$ and $e$, which
are fixed before $c_U$ is chosen.  Hence $w\le2e$, that is,
\begin{equation}\label{eq:A-bnu}
  0\le b\le\nu .
\end{equation}

\emph{Step 6: a close point on the fixed-marking fibre.}  We show that there
is $\hat v\in V_l(\mathcal M)$ with $\delta(\hat v)=\delta_0$ and
$\|\hat v-\eta\|$ negligible.  Let $T_0$ be a nonconstant affine coordinate,
let $\beta(x)$ be the $d$ coordinates $(T_0,\zeta)$ of $\delta(x)$, and let
$z$ be the remaining coordinates of $x$, including the other marking
coordinates.  The coordinates of $\beta(\eta)=(T_0(a),\zeta)$ are
algebraically independent over $\Fbar$.  Each geometric component of $V_l$
maps dominantly to $\mathcal D$, the components being conjugate, and its
generic fibre over $\Fbar(\beta)$ has dimension $\nu$. Choose
$m=O(\log l)$ with $Q^m$ exceeding both $\deg V_l$ and the degree
of the following avoidance polynomial. Disjointness of the centre
$\{L=0\}$ at infinity from the parts at infinity of the projective
closures of the generic fibres suffices for finiteness of the
projection. The Chow forms give this avoidance condition with
degree polynomial in $\deg V_l$.  For an equidimensional affine variety
$V$ of dimension $\nu$, a Chow form of its projective closure is
multihomogeneous of degree $\deg V$ in each of $\nu+1$ groups of
variables, and it vanishes at given linear forms exactly when their common
zero set meets that closure \cite[arXiv v1, \S1.2.2, pp.~12--13]{KPS01}.
Taking the first form to be the hyperplane at infinity leaves a polynomial
of degree at most $\nu\deg V$ in the coefficients of $L_1,\dots,L_\nu$.
The generic fibres of the components of $V_l$ have total degree at most
$\deg V_l$: over an algebraic closure of $\Fbar(\beta)$ their union is the
intersection of $V_l$ with the linear space on which $\beta$ takes its
generic value, degree does not change when the algebraically closed ground
field is extended, and the B\'ezout inequality
\cite[arXiv v1, \S1.2.1]{KPS01} bounds the degree of that intersection by
$\deg V_l$.  So the product of their Chow forms has degree at most
$\nu\deg V_l$. Expanding the coefficients of
their product in an $\Fbar$-basis of $\Fbar(\beta)$, as in the proof of
Theorem~\ref{thm:sep}, gives a nonzero polynomial over $\Fbar$ of at
most that degree whose nonvanishing ensures the avoidance. The grid
over $\mathbb F_{Q^m}$ therefore contains coefficients for linear
forms $L_1,\dots,L_\nu$ in $z$ making the projection finite on those
fibres. Because $\beta(\eta)$ is generic over $\Fbar$, the fibre
of $V_l$ over $\beta(\eta)$ is the base change of the generic
fibre, so the projection stays finite there and is surjective
onto $\Aff^\nu$. Its fibre over $(L_i(z(\eta)))_i$ is a nonempty
finite set $\{z'_1,\dots,z'_s\}$, with $s\le\deg V_l$ by the
closed linear-section bound of Appendix~\ref{app:method}.
Choose one more linear form $L_*$ over $\mathbb F_{Q^m}$ such that
$|L_*(z'_i-z(\eta))|=\|z'_i-z(\eta)\|$ for all $i$.
For each $z'_i\ne z(\eta)$ the reduction of
$(z'_i-z(\eta))/\lambda_i$, with $|\lambda_i|=\|z'_i-z(\eta)\|$,
is nonzero. The resulting linear vanishing condition excludes
at most a $1/Q^m$ fraction of the coefficient grid, even over
an extension of the residue field. Since $s<Q^m$, some coefficient
vector avoids every such condition. The image of the generic fibre under
$(L_1,\dots,L_\nu,L_*)$ is a closed hypersurface; by integrality of $L_*$ over
$\Fbar(\beta)[L_1,\dots,L_\nu]$ its equation can be written
$\Psi(\beta,L,L_*)=c(\beta)L_*^{m'}+\dots$, with $c$ a nonzero polynomial in
$\beta$ alone, $\Psi$ over $\mathbb F_{Q^m}$, and degree polynomial in $l$.
Then $\Psi(\beta(x),L(z),L_*(z))$ vanishes on $V_l$, so its value at $\eta$ is
negligible by Lemma~\ref{lem:approx}(i); and $|c(T_0(a),\zeta)|\ge
\vth_a^{-c_C\deg c}$ as in Step~2.  Writing
$\Psi(\beta(\eta),L(z(\eta)),Z)=c\prod_i(Z-\rho_i)$, some root $\rho_i$ is
negligibly close to $L_*(z(\eta))$; every root is $L_*(z'_j)$ for some $j$,
because the image of the finite fibre is the zero set of $\Psi$; and by the
choice of $L_*$, $\|z'_j-z(\eta)\|$ is negligible.  Finally the other marking
coordinates take only finitely many values over $T_0=T_0(a)$ on $X$, at
mutual distances bounded below, so negligible closeness forces equality;
thus $\hat v=(\beta(\eta),z'_j)$ satisfies $\delta(\hat v)=\delta_0$.

\emph{Step 7: two rank witnesses.}  Apply Lemma~\ref{lem:A-vertical} to
$(V_l,\mathcal D,W_l)$; the vertical dimension is $b$, so $c_0=n-b$, and $J$,
$H$, the rows $P_\lambda$ and the minor $\mu_W$ have degrees polynomial in $l$.
By~\eqref{eq:A-transfer}, applied with $U\ge\deg\mu_W$, there is $N_1$ with
$Q^{N_1}$ polynomial in $l$ such that $\mu_W$ does not vanish on $\mathfrak
F^{N_1}(S(V_l))$.  The polynomials
\[
  \mathcal P_\lambda(x,Z)=P_\lambda\bigl(x^{[Q^{N_1}]},\delta(x),
  \Phi_{N_1}(x,\delta(x))^{\langle J\rangle}Z\bigr),
\]
with denominators cleared, have bounded complexity, and their Jacobian in
$Z$ at $y(x)^{\langle J\rangle}$ has, by Cauchy--Binet, a $c_0$-minor $\nu_V$,
in the columns outside a set $I$ of $b$ coordinates, that does not vanish on
$V_l$; by Lemma~\ref{lem:approx}(iii), $|\nu_V(\eta)|^{-1}$ is moderate.  Some
maximal minor $\mathrm m$ of the coefficient rows of the $P_\lambda$ does not
vanish on $V_l\times\mathcal D$; expanding it as $\sum\mathrm m_{kJ}(x)e_kt^J$,
some $\mathrm m_{kJ}$ does not vanish on $V_l$, so $\|\mathrm
m(\eta,T,t)\|^{-1}$ is moderate.  A polynomial of degree at most $l^{c}$ with
coefficients of absolute value at most $1$ is Lipschitz with constant
$\vth^{l^{c'}}$ on the box, so there is $c_3$ such that, with
$\gamma_l=\vth^{-l^{c_3}}$, both bounds persist, up to a factor $2$, for all
$v$ with $\|v-\eta\|\le\gamma_l$; we also take $\gamma_l$ smaller than the
radius $\rho_{\mathcal P}$ of Lemma~\ref{lem:A-seed}(0).

\emph{Step 8: exact zeros at actual points.}  Let $v\in V_l(\mathcal M)$ with
$\delta(v)=\delta_0$ and $\|v-\eta\|\le\gamma_l$.  The rows
$P_\lambda(x,T,t,Y^{\langle J\rangle})$ vanish on $W_l$, so their values at
$\mathfrak a$ are negligible, and
$\|P_\lambda(v,T,t,g_v^{\langle J\rangle})\|$ is at most that plus
$\vth^{l^{c}}\|v-\eta\|$, by the Lipschitz bound of
Lemma~\ref{lem:A-seed}(1).  With the moderate inverse of $\mathrm m$, $\alpha_v$
is at most a moderate multiple of this, while the separation of
Lemma~\ref{lem:A-contract} is at least $\max(1,M_0)^{-JH/(Q-1)}\ge
\vth^{-l^{c''}}$.  Lemma~\ref{lem:A-contract} applies at $v$: the rows have
full rank at $v$ and at $v^{[Q]}$ (by the witness $\mathrm m$ and
$\|\mathrm m(v^{[Q]},T,t)\|=\|\mathrm m(v,T,t)\|^Q$), $W_l$ is
$\mathfrak F$-invariant by Step~3, and $\Phi(v,T)$ is invertible.  Choosing
$c_3$ large enough, $\alpha_v=0$.  So $P_\lambda(v,T,t,g_v^{\langle
J\rangle})=0$ for all $\lambda$, and as in Section~\ref{subsec:A-easy} the
$\mathcal P_\lambda(v,Z)$ vanish at $Z=g_v(a)^{\langle J\rangle}$.  They also
vanish at $Z=y(v)^{\langle J\rangle}$, by~\eqref{eq:A-SV} and invariance.

\emph{Step 9: the small-error coordinates.}  Lemma~\ref{lem:A-coord}, with
the pivot block of Step~7, whose inverse is moderate, gives $M_l\le
\vth^{l^{c}}$ and, after shrinking $\gamma_l$ on the same scale so that
$M_l\|E(v)\|^J<1$,
\begin{equation}\label{eq:A-EI}
  \|E(v)\|\le M_l\|E_I(v)\|\qquad(v\in V_l,\ \delta(v)=\delta_0,\
  \|v-\eta\|\le\gamma_l),\qquad |I|=b .
\end{equation}

\emph{Step 10: finiteness and membership.}  By isolation and
Theorem~\ref{thm:affinoid}(b) there are $\rho_0,B_0,C_0$, independent of $l$,
with $\|x-\eta\|^{B_0}\le C_0\|E(x)\|$ for $x\in X_{\delta_0}$ with
$\|x-\eta\|\le\rho_0$: the coordinates $x_i-\eta_i$ have a power in the ideal
generated by the $E_j$ in the affinoid algebra of a neighbourhood on which
$\eta$ is the only zero.  Take $\gamma_l\le\rho_0$, choose
$\varepsilon_l=\vth^{-l^{c_4}}$ with $C_0M_l\varepsilon_l<\frac12\gamma_l^{B_0}$,
and let
\[
  \mathcal U_l=\bigl\{v\in V_l^{\mathrm{an}}:\ \delta(v)=\delta_0,\
  \|v-\eta\|\le\gamma_l,\ \|E_I(v)\|\le\varepsilon_l\bigr\}.
\]
On $\mathcal U_l$, $\|v-\eta\|^{B_0}\le C_0M_l\varepsilon_l<\frac12
\gamma_l^{B_0}$, so the rescaled coordinates $u_i=(v_i-\eta_i)/\gamma_l$ have
supremum norm at most $2^{-1/B_0}<1$.  The map
$E_I/\varepsilon_l\colon\mathcal U_l\to\mathbb B^b$ is finite: present the
affinoid algebra of $\mathcal U_l$ as a quotient of
$\mathcal M\langle w_1,\dots,w_b,u_1,\dots,u_k\rangle$, with $w=E_I/\varepsilon_l$;
by Theorem~\ref{thm:affinoid}(c) there are $m'$ and series $f_i$ of Gauss norm
at most $\lambda<1$ with $u_i^{m'}\equiv f_i$ modulo the ideal; replacing
$u_i^{m'}$ by $f_i$ writes every series of norm at most $1$, modulo the ideal,
as an element of $\sum_{\alpha\in[0,m')^k}\mathcal M\langle w\rangle u^\alpha$
plus a series of norm at most $\lambda$, and iterating, the affinoid algebra
is generated over $\mathcal M\langle w\rangle$ by finitely many monomials.
The fibre $V_l\cap\{\delta=\delta_0\}$ is the base change of the generic fibre
of $V_l\to\mathcal D$, because $\delta_0$ is generic over $\mathbb F$, so it is
equidimensional of dimension $\nu$, and its analytic local ring at $\hat v$ is
equidimensional of dimension $\nu$ by the completed local ring argument in the lower bound of
Appendix~\ref{subsec:A-easy}, over $\mathcal M$ at $\hat v$; the point $\hat v$ lies in $\mathcal U_l$
with all inequalities strict, since $\|\hat v-\eta\|$ and
$\|E_I(\hat v)\|\le\|E(\hat v)-E(\eta)\|$ are negligible.  By
Theorem~\ref{thm:affinoid}(d) there is an irreducible component $Z$ of
$\mathcal U_l$ through $\hat v$ of dimension at least $\nu$. The closed-image
formula following Theorem~\ref{thm:affinoid}, applied to the restriction
to $Z$, gives
\[
  \nu\le\dim Z=\dim\operatorname{im}(Z)\le b\le\nu ,
\]
where the last inequality is~\eqref{eq:A-bnu}. The image is all of
$\mathbb B^b$, since the Tate algebra in $b$ variables is a domain
of dimension $b$. So some $v_0\in\mathcal U_l$ has $E_I(v_0)=0$, hence
$E(v_0)=0$ by~\eqref{eq:A-EI}, hence $v_0=\eta$ by isolation.  (If $b=0$,
\eqref{eq:A-EI} says $E=0$ near $\eta$ on the fibre, and $\hat v=\eta$.)  So
$\eta\in V_l$; as $\eta$ is generic on $X$ and $V_l\subseteq X$, $V_l=X$ and
$e=r$.

\emph{Step 11: conclusion.}  By~\eqref{eq:A-SV}, $S(\eta)\in W_l$, and by
invariance $\mathfrak F^N(S(\eta))\in W_l$ for all $N$, the denominators being
nonzero by goodness.  Fix $l$ in the ultrafilter set and an equation $P$ of
$W_l$.  As in Step~4, $P(\eta,\delta_N,g_\eta(a_N))=0$ for every $N$.  With
the approximants $G_{\lfloor N/2\rfloor}$, the numerator of $P(\eta,T,t,G_{\lfloor N/2\rfloor})$ over $(h_H\widehat\Delta_{(\lfloor N/2\rfloor)})^{\deg P}$ has $T$-degree $O(N)$ and fixed $t$-degree,
and its value at $\delta_N$ tends to $0$; by Lemma~\ref{lem:A-interp} its Gauss
norm tends to $0$, so $P(\mathfrak a)=0$.  Thus $W_l$ contains the locus of
$\mathfrak a$, whose dimension is
$r+d+\trdeg_{\mathbb F(\eta)(\mathcal D)}\mathbb F(\eta)(\mathcal D)(g_\eta)\ge
r+d+D_{\mathcal M}$.  With $w\le2e=2r$ this gives $r\ge d+D_{\mathcal M}$.
\end{proof}

\subsection{Reduction to the isolated problem}
\label{subsec:A-reduction}

Let $X_0$ be an algebraic locus over $\mathbb F$ containing $\xi$, with a
regular parameter presentation, and put
\[
  h_0=\dim_\xi\{x\in(X_0)_a^{\mathrm{an}}:E(x)=0\}.
\]
We prove $\dim X_0\ge1+D+h_0$, which is~\eqref{eq:main-ineq}.

\emph{Step 1: the parameter domain.}  Let $\mathcal P$, $K_0$ and the seed
coordinates $w$, $j_0$ in number, be as in Lemma~\ref{lem:A-seed} for $X_0$,
and $P_0=(\xi,w_0)$.  The conditions (P1)--(P4) define a rational domain over
$K_0$, whose affinoid algebra $\mathcal O(\mathcal P)$ is generated by the
rescaled coordinates and one inverse or quotient coordinate for each
condition.  Let $\mathcal Y_0\subseteq\mathcal P$ be the analytic subset defined
over $K_0$ by the equations of $X_0$, by setting the marking coordinates equal
to those of $a$ (which lie in $c\subseteq K_0$), and by
$y(x)=g_{x,w}(a)$; its algebra is a quotient $\mathcal O(\mathcal Y_0)$ of
$\mathcal O(\mathcal P)$.  Over $\Ci$, on the neighbourhood of $P_0$ where $\|x-\xi\|\le\rho_{\mathcal P}$
and $\|w-w_0\|\le\min(\rho_{\mathcal P},\vth^{-L})$, one has
$g_{x,w}=g_{x,w_0}=g_x$ by Lemma~\ref{lem:A-seed}(0) and~(3); so there
$\mathcal Y_0$ is the product of the incidence of $X_0$ with a ball in the
$w$-coordinates, and its local dimension at $P_0$ is $h_0+j_0$.

\emph{Step 2: a component.}  Let $\mathfrak q_*$ be the kernel of evaluation
at $P_0$ on $\mathcal O(\mathcal Y_0)$, a prime ideal.  We claim that some
minimal prime $\mathfrak P\subseteq\mathfrak q_*$ has
$h:=\dim\mathcal O(\mathcal Y_0)/\mathfrak P\ge h_0+j_0$.  The minimal primes
not contained in $\mathfrak q_*$ contain an element not vanishing at $P_0$,
so they do not meet a neighbourhood of $P_0$; hence the germ of
$\mathcal Y_0\otimes\Ci$ at $P_0$ lies in the union of the
$V(\mathfrak P')\otimes\Ci$ with $\mathfrak P'\subseteq\mathfrak q_*$
minimal.  For each such $\mathfrak P'$, the quotient
$\mathcal O(\mathcal Y_0)/\mathfrak P'$ is a nonzero affinoid domain.
A finite injection $T_{h'}\to\mathcal O(\mathcal Y_0)/\mathfrak P'$ over $K_0$
(Theorem~\ref{thm:affinoid}(a)) stays finite after completed base change to
$\Ci$, so $\dim(\mathcal O(\mathcal Y_0)/\mathfrak P'\widehat\otimes\Ci)\le h'$,
and local dimensions are bounded by the dimension of any affinoid
neighbourhood (Theorem~\ref{thm:affinoid}(d)).  So $h_0+j_0\le\max h'$.

\emph{Step 3: normalization and the Gauss point.}  Let $\mathcal
Y=\operatorname{Sp}(\mathcal O(\mathcal Y_0)/\mathfrak P)$, an integral
affinoid of dimension $h$.  Its algebra is nonzero since $\mathfrak P$ is
prime.  By Theorem~\ref{thm:affinoid}(a) there is a finite injection
$T_h=K_0\langle Z_1,\dots,Z_h\rangle\to\mathcal O(\mathcal Y)$ whose
coordinates $Z_i$ are polynomials in the presentation coordinates.
Let $\mathfrak L$ be the common Gauss completion of $\Frac T_h$ and
$K_0(Z)$: polynomials are dense in $T_h$ and inversion is continuous
on nonzero elements. Let $\zeta=(Z_1,\dots,Z_h)$ be the Gauss point,
and $\mathcal M$ the completion of an
algebraic closure of $\mathfrak L$.  The field $\Frac\mathcal O(\mathcal Y)$ is
finite over $\Frac T_h$; choose an embedding into $\mathcal M$ over
$\Frac T_h$.  This gives an injective ring homomorphism
\begin{equation}\label{eq:A-gausspoint}
  \iota\colon\mathcal O(\mathcal Y)\hookrightarrow\mathcal M,\qquad
  |\iota(f)|\le|f|_{\sup},
\end{equation}
where the bound holds because $f$ has a minimal polynomial
$f^m+c_1f^{m-1}+\dots+c_m$ over $\Frac T_h$ with $c_i\in T_h$, $T_h$ being
integrally closed; by lying over, every root of its specialization at a point
of the unit polydisc is a value of $f$, so $\|c_i\|\le|f|_{\sup}^i$, and
$|\iota(f)|\le\max_i\|c_i\|^{1/i}\le|f|_{\sup}$.  Let $p_*=(x_*,w_*)$ be the
point of $\mathcal Y(\mathcal M)$ with presentation coordinates $\iota(\cdot)$;
it satisfies (P1)--(P4), the equations of $X_0$, has marking $a$, and
$y(x_*)=g_{x_*,w_*}(a)$.  Let $L$ be the field generated over $\mathfrak L$ by
the coordinates of $p_*$; it is a finite extension of $\mathfrak L$.

Let $\eta$ be the tuple consisting of $x_*$, $w_*$, the finitely many
Teichm\"uller constants $\tau_k$ of (P2) and scalars of the presentation, and
$\zeta$.  Let $X$ be its locus over $\mathbb F$, $r=\dim X$, and $\delta(x)$
the projection to the marking coordinates and the $\zeta$-coordinates, so
$\delta(\eta)=(a,\zeta)=\delta_0$ and $d=1+h$.  The $\tau_k$ and the scalars
are algebraic over $\mathbb F(a)$, and $\zeta$ is a polynomial in the
presentation coordinates, which are rational in $(x_*,w_*)$ over the field
they generate; since $x_*\in X_0$,
\begin{equation}\label{eq:A-r}
  r\le\dim X_0+j_0 .
\end{equation}

\emph{Step 4: the hypotheses of the isolated problem.}  The system and its
presentation are those of $X_0$, pulled back to $X$; goodness at $\eta$ and the
estimates of Lemma~\ref{lem:A-seed} hold because $p_*$ satisfies (P1)--(P4);
by Lemma~\ref{lem:A-seed}(0) the points of $X_{\delta_0}$ near $\eta$ lie in
the domain.  It remains to show that $\eta$ is an isolated zero of $E$ on
$X_{\delta_0}$.  Let $v'\in X_{\delta_0}(\mathcal M)$ be close to $\eta$ with
$E(v')=0$, and let $p=(x(v'),w(v'))$.  (a) By Lemma~\ref{lem:A-seed}(0),
$p\in\mathcal P(\mathcal M)$.  (b) The $\tau$- and scalar coordinates of $v'$
are roots of fixed polynomials, whose distinct roots are at mutual distance
bounded below, so they equal those of $\eta$; hence the relation expressing
$\zeta$ in the presentation coordinates gives $Z(p)=\zeta$.  (c) The point
$p$ lies in $\mathcal Y_0$, since $x(v')$ satisfies the equations of $X_0$, has
marking $a$, and $E(v')=0$.  Let $\gamma_*$ be an element of the product of
the minimal primes of $\mathcal O(\mathcal Y_0)$ other than $\mathfrak P$, not
in $\mathfrak P$; then $\iota(\gamma_*)\ne0$, so $\gamma_*(p)\ne0$ for $p$ close
to $p_*$, and since $(g\gamma_*)^k=0$ for every $g\in\mathfrak P$ and some $k$,
every $g\in\mathfrak P$ vanishes at $p$.  So $p\in\mathcal Y(\mathcal M)$ lies
in the fibre of the finite map $\mathcal Y\to\mathbb B^h$ over $\zeta$, which
is finite, because each presentation coordinate satisfies a monic equation
over $T_h$.  As $v'$ is determined by $p$ and the constants, $\eta$ is
isolated.

\emph{Step 5: the functional rank does not go down.}  Choose coordinates
$i_1,\dots,i_D$ with $g_{\xi,i_1},\dots,g_{\xi,i_D}$ algebraically independent
over $\Ci(C)$.  For $H\ge0$ let $\mathfrak M_H$ be the finite set of products
$e_kg^\mu$ with $k\le H$ and $|\mu|\le H$, $g^\mu=\prod_sg_{i_s}^{\mu_s}$.
At $P_0$ the elements of $\mathfrak M_H$ are $\Ci$-linearly independent.  By
Lemma~\ref{lem:A-seed}(1), their coordinates are analytic functions on
$\mathcal P$, that is, elements of $\mathcal O(\mathcal P)$, and finitely many
linearly independent null sequences are already independent on a finite set
of coordinates; so some finite minor $\Delta_H$ of the coordinate matrix
satisfies $\Delta_H(P_0)\ne0$.  Then $\Delta_H\notin\mathfrak q_*\supseteq
\mathfrak P$, so $\iota(\Delta_H)\ne0$ by~\eqref{eq:A-gausspoint}, and
$\mathfrak M_H$ evaluated on $g_{p_*}$ is $\mathcal M$-linearly independent.
Since this holds for all $H$, the $g_{p_*,i_s}$ are algebraically independent
over $\mathcal M(C)$, and also over $\mathcal M(\mathcal D)=\mathcal
M(C)(t_1,\dots,t_h)$, because they do not involve $t$ and the $t$-monomials
are linearly independent over $\cG_{\mathcal M}(C)$.  Hence
\begin{equation}\label{eq:A-rank}
  \trdeg_{\mathcal M(\mathcal D)}\mathcal M(\mathcal D)(g_\eta)\ge D .
\end{equation}

\emph{Step 6: conclusion.}  Proposition~\ref{prop:A-isolated}, with
\eqref{eq:A-r}, Step~2 and~\eqref{eq:A-rank}, gives
\[
  \dim X_0+j_0\ge r\ge1+h+D\ge1+h_0+j_0+D,
\]
so $\dim X_0\ge1+D+h_0$.

\subsection{End of the proof of Theorem~A}
By Lemma~\ref{lem:A-goodden} the true locus $X$ carries a regular parameter
presentation, so~\eqref{eq:main-ineq} with $X_0=X$ gives $m\ge1+D+p_0$, where
$p_0=\dim_\xi\cI$ is the largest dimension of a local irreducible component of
$\cI$ at $\xi$.  By~\eqref{eq:A-lower} every such component has dimension at
least $m-1-D$.  Hence every local irreducible component of $\cI$ at $\xi$ has
dimension exactly $m-1-D$, and $m=1+D+p_0$.  The germ statement was proved in
Section~\ref{subsec:A-easy}.  \qed

\emph{Where the hypotheses are used.}  Goodness of the marking is used in
Lemma~\ref{lem:A-goodden}, in the lower bounds (P3) and~\eqref{eq:A-unif}, and
in~\eqref{eq:A-transport}; genericity of the marking over $\mathbb F$ in
Lemmas~\ref{lem:A-goodden}, \ref{lem:A-limit} and~\ref{lem:A-interp} and in
Steps~2 and~6 of the isolated problem; the regular parameter presentation of
$X_0$ in the construction of $\mathcal P$.  Theorem~\ref{thm:kollar} enters
through Lemmas~\ref{lem:approx} and~\ref{lem:A-vertical},
Theorem~\ref{thm:sep} through Lemma~\ref{lem:A-vertical}, and
Theorem~\ref{thm:affinoid} in Step~10 of the isolated problem and Steps~2--4
above.  In the application to Theorem~\ref{thm:DS} (Section~\ref{sec:partI}),
$C=\mathbb P^1$, $\mathbb F=\Fq$, the base field of every affinoid is a finite extension of $\ki$, a completed Gauss field over one or a finite extension of such a field, or $\Ci$ or $\mathcal M$, and the fields to
which Theorems~\ref{thm:kollar} and~\ref{thm:sep} are applied are
$\Fq$ and algebraic closures of function fields over $\Fq$; the hypotheses of
the three cited statements hold in each case.

\section{Proof of \texorpdfstring{Proposition~\ref{prop:kummer}}{Proposition 5.2}}
\label{app:kummer}

Throughout, $L=\Ci((t))$, $\sigma$ is the coefficientwise $q$-th power on
$L$, which fixes $t$, $B=\Ci(t)\subseteq L$, and $a=t-\theta$.  For $u\in\Ci$,
$f_u=\sum_{i\ge0}\eC(u/\theta^{i+1})t^i$, and $\sigma f_u=af_u+\eC(u)$
(Section~\ref{subsec:setting}).  The proof of~(a) has three parts: an
abstract statement about semi-invariants over a difference field, its
application over $B$, and a computation with the Carlitz exponential.  The
transcendence of a number is not used; the period $\pit$ enters only through
$\eC(\pit)=0$.

\subsection{Semi-invariants over a difference field of characteristic \texorpdfstring{$p$}{p}}

Let $B$ be any field of characteristic $p$ with a ring endomorphism $\sigma$,
let $a\in B^\times$, $n\ge0$ and $b\in B^n$, and write $B^\sigma$ for the fixed
field.  Say that $(B,\sigma,a)$ satisfies \emph{(NC)} if $a^r\sigma(h)=a^sh$
with $r\ne s$ in $\mathbb N$ and $h\in B$ forces $h=0$.  Let $\theta_b$ be the
ring endomorphism of $B[X_1,\dots,X_n]$ equal to $\sigma$ on $B$ with
$\theta_b(X_i)=aX_i+b_i$, and say that $b$ satisfies \emph{Rel} if there are
$e\ge0$, $c\in(B^\sigma)^n\smallsetminus\{0\}$ and $h\in B$ with
\begin{equation}\label{eq:F-rel}
  \textstyle\sum_ic_ib_i^{p^e}=\sigma(h)-a^{p^e}h .
\end{equation}
For $G\in K[X]$ ($K$ a commutative ring) and $1\le i\le n$ let $\tau_iG\in
K[X][Y]$ be $G$ with $X_i$ replaced by $X_i+Y$, and $\partial_{i,j}G$ the
coefficient of $Y^j$.  Then $\partial_{i,0}G=G$; for $j\ge1$,
$\partial_{i,j}G$ is $0$ or of degree $\le\deg G-j$; over $B$,
$\partial_{i,j}(\theta_bG)=a^j\theta_b(\partial_{i,j}G)$, since the ring map
equal to $\theta_b$ on $B[X]$ with $Y\mapsto aY$ intertwines $\tau_i$ with
$\theta_b$; and substituting $X_i\mapsto0$, $Y\mapsto X_i$ in $\tau_iG$
returns $G$.  Consequently, if $\tau_iG=G+h_i(Y)$ with $h_i\in K[Y]$ for every
$i$, then $G=G(0)+\sum_ih_i(X_i)$ (substitute successively $X_1=\dots=X_k=0$).
If $(X+Y)^d=X^d+Y^d$ in $K[X,Y]$ for a field $K$ of characteristic $p$, then
$d$ is a power of $p$: writing $d=p^em$ with $p\nmid m$, the coefficient of
$X^{p^e}Y^{p^e(m-1)}$ in $(X^{p^e}+Y^{p^e})^m$ is $m\ne0$.

\begin{lemma}\label{lem:F-A4}
Assume \textup{(NC)}.  If $F\in B[X]\smallsetminus B$ and
$a^m\theta_b(F)=a^wF$ for some $m,w\in\mathbb N$, then $b$ satisfies Rel.
\end{lemma}

\begin{proof}
Among all $(G,m',w')$ with $G\in B[X]\smallsetminus B$ and
$a^{m'}\theta_b(G)=a^{w'}G$ choose one with $\deg G$ minimal.  For $j\ge1$,
$a^{m'+j}\theta_b(\partial_{i,j}G)=a^{m'}\partial_{i,j}(\theta_bG)=
a^{w'}\partial_{i,j}G$, so by minimality $\phi_{i,j}:=\partial_{i,j}G\in B$, and
then $a^{m'+j}\sigma(\phi_{i,j})=a^{w'}\phi_{i,j}$; by (NC),
$\phi_{i,j}=0$ unless $m'+j=w'$, in which case $\phi_{i,j}\in B^\sigma$.  If
$w'\le m'$ all $\phi_{i,j}$ vanish, so $G=G(0)\in B$, a contradiction; so
$d:=w'-m'\ge1$, and with $c_i=\phi_{i,d}\in B^\sigma$ we get
$G=g_0+\sum_ic_iX_i^d$ with $g_0\in B$ and $c\ne0$.  Comparing $\tau_iG$ for
$c_i\ne0$ with $G+c_iY^d$ gives $(X_i+Y)^d=X_i^d+Y^d$, so $d=p^e$.  Now
$\theta_b(G)=\sigma(g_0)+\sum_ic_ib_i^{p^e}+a^{p^e}\sum_ic_iX_i^{p^e}$ and
$\theta_b(G)=a^{p^e}G$; comparing constant terms, \eqref{eq:F-rel} holds with
$h=-g_0$.
\end{proof}

\begin{lemma}\label{lem:F-A7}
Assume \textup{(NC)}.  Let $E\supseteq B$ be an integral domain with an
endomorphism extending $\sigma$, also written $\sigma$, and let
$\omega,f_1,\dots,f_n\in E$ with $\omega\ne0$, $\sigma\omega=a\omega$ and
$\sigma f_i=af_i+b_i$.  If $\omega,f_1,\dots,f_n$ are algebraically dependent
over $B$, then $b$ satisfies Rel.
\end{lemma}

\begin{proof}
Let $\Sigma$ be the endomorphism of $R=B[X_0,X_1,\dots,X_n]$ equal to $\sigma$
on $B$ with $\Sigma X_0=aX_0$ and $\Sigma X_i=aX_i+b_i$, and $I\ne0$ the
kernel of $X_0\mapsto\omega$, $X_i\mapsto f_i$.  Evaluation intertwines $\Sigma$
and $\sigma$, so $\Sigma(I)\subseteq I$.  The image under $\Sigma$ of
$X_0^mX^\mu$ is $a^{m+|\mu|}X_0^mX^\mu$ plus a combination of $X_0^mX^\nu$ with
$\nu\le\mu$, $\nu\ne\mu$.  Order exponents lexicographically and take $P\in
I\smallsetminus\{0\}$ whose largest exponent $(m_0,\mu_0)$ is minimal, with
coefficient $1$ there; with $w=m_0+|\mu_0|$, $\Sigma(P)-a^wP\in I$ has smaller
exponents, so $\Sigma(P)=a^wP$.  Write $P=\sum_mX_0^mP^{(m)}$ with
$P^{(m)}\in B[X_1,\dots,X_n]$; then $a^m\theta_b(P^{(m)})=a^wP^{(m)}$ for every
$m$.  If some $P^{(m)}\notin B$, Lemma~\ref{lem:F-A4} applies.  Otherwise
$a^m\sigma(P^{(m)})=a^wP^{(m)}$ gives $P^{(m)}=0$ for $m\ne w$ by (NC), so
$P=P^{(w)}X_0^w$ and $0=P^{(w)}\omega^w$, impossible.
\end{proof}

\subsection{The base field \texorpdfstring{$\Ci(t)$}{C(t)}}

\begin{lemma}\label{lem:F-B}
\begin{enumerate}[label=(\alph*)]
\item If $P,R,N\in\Ci[t]$, $P,R$ are coprime, $R$ is monic and
$\sigma(P)R=\sigma(R)N$, then $\sigma(R)=R$ and $N=\sigma(P)$.
\item $B^\sigma=\Fq(t)$.
\item $(B,\sigma,a)$ satisfies \textup{(NC)}.
\item If $x\in B$ and $\sigma(x)-ax\in\Ci[t]$, then the monic reduced
denominator of $x$ lies in $\Fq[t]$.
\item If $b\in B^n$ satisfies Rel, then there are
$c\in\Fq[t]^n\smallsetminus\{0\}$ and $h\in B$ with
$\sum_ic_i(t)b_i=\sigma(h)-(t-\theta)h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $\sigma(P)$ and $\sigma(R)$ are coprime, as $\sigma$ applied to a B\'ezout
identity shows, so $\sigma(R)\mid R$; both are monic of the same degree.
(b) is the second statement of Lemma~\ref{lem:R2}.  (c) Let $x=P/R\ne0$ be in
reduced form.  If $\sigma(x)=a^mx$ with $m\ge1$, then
$\sigma(P)R=\sigma(R)a^mP$, and (a) gives $\sigma(P)=a^mP$, impossible by
degrees; if $a^m\sigma(x)=x$ with $m\ge1$, apply this to $1/x$.  (d) With
$\rho=\sigma(x)-ax$, $\sigma(P)R=\sigma(R)(aP+\rho R)$; apply (a) and
Lemma~\ref{lem:R2}.  (e) First reduce $e$ to $0$.  Every $x\in B$ can be
written $x=\sum_{j<p}t^jx_j^p$ with $x_j\in B$: write $x=PR^{p-1}/R^p$ and
take $p$-th roots of the coefficients of $PR^{p-1}$ in residue classes of
exponents modulo $p$, $\Ci$ being perfect; and $\sum_{j<p}t^jz_j^p=0$ in $L$
forces every $z_j=0$, since the nonzero terms have $t$-orders in distinct
classes modulo $p$.  If~\eqref{eq:F-rel} holds with $e\ge1$, write
$c_i=\sum_jt^jc_{ij}^p$ and $h=\sum_jt^jh_j^p$; then
$y_j=\sum_ic_{ij}b_i^{p^{e-1}}-\sigma(h_j)+a^{p^{e-1}}h_j$ satisfies
$\sum_jt^jy_j^p=0$, since $\sigma$ fixes $t$ and $a^{p^e}=(a^{p^{e-1}})^p$; so
every $y_j=0$, and similarly $\sigma(c_{ij})=c_{ij}$.  Choosing $j$ with
$(c_{ij})_i\ne0$ gives~\eqref{eq:F-rel} with $e-1$.  With $e=0$, $c_i\in
B^\sigma=\Fq(t)$; multiply by a common denominator in $\Fq[t]$, which $\sigma$
fixes.
\end{proof}

\subsection{The Carlitz step}

We use: $|D_m|=\vth^{mq^m}$, so for $|z|\le1$ the terms $z^{q^m}/D_m$ with
$m\ge1$ have absolute value at most $\vth^{-q}|z|$, and $|\eC(z)|=|z|$;
hence, for $u\ne0$, the coefficient $\eC(u/\theta^{i+1})$ of $f_u$ has absolute
value $|u|\vth^{-(i+1)}$ for all large $i$, $f_u$ lies in the Tate algebra
$\Tate$ of power series converging on $|t|\le1$, and $f_u\ne0$.  Also
$f_{u+v}=f_u+f_v$, $f_{cu}=cf_u$ for $c\in\Fq$, $f_{\theta u}=tf_u+\eC(u)$,
and so, by induction on the degree, for $\alpha\in\Fq[t]$ there is
$r\in\Ci[t]$ with $f_{\alpha(\theta)u}=\alpha(t)f_u+r$.

\begin{lemma}[window lemma]
\label{lem:F-R}
If $\lambda\in\Fq[[t]]$, $g\in\Tate\smallsetminus\{0\}$ and $\lambda g\in\Tate$,
then $\lambda\in\Fq(t)$.
\end{lemma}

\begin{proof}
Write $g=\sum\beta_jt^j$, $\lambda=\sum c_mt^m$ and $\lambda g=\sum\alpha_Nt^N$.
Let $\mathsf M=\max_j|\beta_j|$ and $J$ the last index with $|\beta_J|=\mathsf
M$; choose $N_0\ge J$ with $|\alpha_N|<\mathsf M$ for $N\ge N_0$.  The set
$W$ of $w\in\Fq^{J+1}$ with $|\sum_{j\le J}\beta_jw_j|<\mathsf M$ is an
$\Fq$-subspace not containing the $J$-th basis vector, so some nonzero
$(\ell_0,\dots,\ell_J)\in\Fq^{J+1}$ annihilates $W$.  For $N\ge N_0$,
$\sum_{j\le J}\beta_jc_{N-j}=\alpha_N-\sum_{J<j\le N}\beta_jc_{N-j}$ has
absolute value less than $\mathsf M$, so $(c_{N-j})_{j\le J}\in W$ and
$\sum_j\ell_jc_{N-j}=0$.  So $\ell(t)\lambda$ is a polynomial, with
$\ell=\sum\ell_jt^j\ne0$.
\end{proof}

It plays the role of the first statement of Lemma~\ref{lem:R2} here, with a direct proof.

\begin{lemma}\label{lem:F-Z}
If $w\in\Ci$ and $f_w\in B$, then $w=0$.
\end{lemma}

\begin{proof}
By $\sigma f_w-af_w=\eC(w)\in\Ci$ and Lemma~\ref{lem:F-B}(d), $Rf_w=P$ with
$P\in\Ci[t]$ and $R=\sum_{j\le d}\kappa_jt^j\in\Fq[t]$ monic.  If $w\ne0$, let
$x_i$ be the coefficients of $f_w$; for $N>\deg P$ large, $0=\sum_{j\le
d}\kappa_jx_{N-j}$, while $|\kappa_jx_{N-j}|<|x_{N-d}|$ for $j<d$ because
$|x_i|=|w|\vth^{-(i+1)}$ and $|\kappa_j|\le1$.  This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:F-C}
Let $u_1,\dots,u_n\in\Ci$, $c\in\Fq[t]^n$ and $h\in B$ with
$\sum_ic_i(t)\eC(u_i)=\sigma(h)-(t-\theta)h$.  Then there are $\alpha,\alpha_0\in A$
with $\alpha\ne0$ and $\alpha\sum_ic_i(\theta)u_i=\alpha_0\pit$.
\end{lemma}

\begin{proof}
Put $g=\sum_ic_if_{u_i}-h$; then $\sigma g=ag$, and $\sigma\omega=a\omega$ with
$\omega=f_{\pit}\ne0$.  So $\lambda=g/\omega\in L$ is fixed by $\sigma$, its
coefficients lie in $\Fq$, and $t^m\lambda\in\Fq[[t]]$ for some $m$.  Choose
$R\in\Ci[t]\smallsetminus\{0\}$ with $Rh\in\Ci[t]$; then $(t^m\lambda)(R\omega)
=t^mRg\in\Tate$ and $R\omega\in\Tate\smallsetminus\{0\}$, so by
Lemma~\ref{lem:F-R} there is $\ell\ne0$ in $\Fq[t]$ with
$\lambda_N:=\ell t^m\lambda\in\Fq[t]$.  With $\lambda_D=\ell t^m$,
$\sum_i(\lambda_Dc_i)(t)f_{u_i}-\lambda_N(t)\omega=\lambda_Dh\in B$.  Let
$\alpha=\lambda_D(\theta)$, $\alpha_0=\lambda_N(\theta)$ and
$w=\alpha\sum_ic_i(\theta)u_i-\alpha_0\pit$.  By the linearity properties above,
$f_w$ differs from the left side by a polynomial, so $f_w\in B$ and $w=0$ by
Lemma~\ref{lem:F-Z}; $\alpha\ne0$ because $\theta$ is transcendental over
$\Fq$.
\end{proof}

\subsection{Proof of \texorpdfstring{Proposition~\ref{prop:kummer}}{Proposition 5.2}}

(a) Let $\pit,u_1,\dots,u_n$ be linearly independent over $k$; then $\pit\ne0$
and $\omega=f_{\pit}\ne0$.  Apply Lemma~\ref{lem:F-A7} with $B=\Ci(t)$, which
satisfies (NC) by Lemma~\ref{lem:F-B}(c), $E=L$, $b_i=\eC(u_i)\in B$ and
$f_i=f_{u_i}$.  If $\omega,f_{u_1},\dots,f_{u_n}$ were algebraically dependent
over $B$, then $b$ would satisfy Rel, Lemma~\ref{lem:F-B}(e) would give $c\in
\Fq[t]^n\smallsetminus\{0\}$ and $h\in B$ with
$\sum_ic_i(t)\eC(u_i)=\sigma(h)-(t-\theta)h$, and Lemma~\ref{lem:F-C} would give
$\alpha\sum_ic_i(\theta)u_i=\alpha_0\pit$ with $\alpha\ne0$; as some
$c_i(\theta)\ne0$, this is a nontrivial $k$-linear relation among
$\pit,u_1,\dots,u_n$.

(b) For $u\in\Ci$ the definition gives $f_{\theta u}=\eC(u)+tf_u$, and by
$\Fq$-linearity and induction on $\deg\alpha$, $f_{\alpha u}-\alpha(t)f_u\in
\Ci[t]$ for every $\alpha\in A$.  Let $W=\langle u_1,\dots,u_n\rangle_k$.  If
$w=\sum_j(\alpha_j/\beta)w_j$ with $\alpha_j,\beta\in A$ and $\beta\ne0$, then
$\beta(t)f_w\equiv f_{\beta w}=\sum_jf_{\alpha_jw_j}\equiv\sum_j\alpha_j(t)f_{w_j}$
modulo $\Ci[t]$, so $\Ci(t)(f_w:w\in W)$ is generated over $\Ci(t)$ by
$f_{w_1},\dots,f_{w_n}$ for any $k$-basis $(w_j)$ of $W$.  If $\pit\notin W$,
apply~(a) to $u_1,\dots,u_n$.  If $\pit\in W$, choose a $k$-basis
$w_1=\pit,w_2,\dots,w_n$ of $W$; then $\pit,w_2,\dots,w_n$ are linearly
independent over~$k$, and~(a) shows that $\omega=f_{\pit},f_{w_2},\dots,
f_{w_n}$ are algebraically independent over $\Ci(t)$.  In both cases
$\trdeg_{\Ci(t)}\Ci(t)(f_{u_1},\dots,f_{u_n})=n$.  \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:torsion}}{Theorem 5}}
\label{app:torsion}

We keep the notation of Section~\ref{subsec:torsion}: $A_0=\Fq[T]$, $T\mapsto
t$, $\phi_T(X)=tX+g_1X^q+\dots+g_RX^{q^R}$ with $g_R\ne0$, and, in this
appendix, $Q=q^R$.  A place $v$ of a global function field $F\supseteq\Fq(t)$
is \emph{infinite} if $|t|_v>1$ and \emph{finite} otherwise.  Put
\[
  \beta=\frac1{2R+1},\qquad \alpha=\frac{\beta}{4(R+1)},\qquad
  C=10^6(R+1)^4Q^7;
\]
then $\alpha,\beta\le1/3$, $1/\alpha=E_R$ and $10CQ=C_{q,R}$.

\subsection{The marked space}

Let $x\ne0$ be a torsion point of exact monic order $a$, $n=\deg a$,
$N=q^n$, and replace $\phi$ by $x^{-1}\phi x$, so that $x=1$.  Put
$x_c=\phi_c(1)$ for $c\in A_0/(a)$, $x_i=x_{T^i}$ for $0\le i<n$,
$X=(x_0,\dots,x_{n-1})$ and $V=\langle x_0,\dots,x_{n-1}\rangle_{\Fq}$; the
$x_i$ form a basis of $V$, which is the set of the $x_c$, of size $N$, and
$\phi_T(V)\subseteq V$ since this action is multiplication by
$T$ on $A_0/(a)$. For $n>R$ use
$x_{i+1}=tx_i+\sum_{j=1}^R g_jx_i^{q^j}$ for $0\le i\le R$,
where $x_n=x_{T^n\bmod a}$ if $n=R+1$. The coefficient
matrix is the nonsingular Moore matrix of $x_0,\ldots,x_R$.
Thus $F=\Fq(x_0,\ldots,x_{n-1})$ contains $t,g_1,\ldots,g_R$.
Replace $L$ by $F$ and put $D=[F:\Fq(t)]$, which can only
lower the bound. For $n\le R$ keep $F=L$. The first bound
then holds directly since its base exceeds $q^2$ and $E_R>R$.
We may therefore assume $n>R$ below.

For each place $v$ of $F$ let $\lambda_v$, $h$, $H$ be as in
Section~\ref{subsec:torsion}, choose $\rho_v$ in an algebraic closure of
$F_v$ with $\log|\rho_v|_v=\lambda_v$, and let
$f_v(Z)=\rho_v\phi_T(Z/\rho_v)=tZ+\sum_ib_iZ^{q^i}$; then $|b_i|_v\le1$, with
equality for some $i$.  Put $m_v(y)=\log|\rho_vy|_v$,
\[
  \delta_v=(Q-1)\lambda_v-\log|g_R|_v\ge0,\qquad u_v=\log^+|t|_v,\qquad
  R_v=\delta_v+u_v,
\]
so that, by the product formula,
\begin{equation}\label{eq:G-sums}
  \textstyle\sum_vd_v\delta_v=(Q-1)h,\qquad \sum_vd_vu_v=D,\qquad
  \sum_vd_vm_v(y)=h\quad(y\in V\smallsetminus\{0\}).
\end{equation}

\begin{lemma}[local size window]
\label{lem:G-window}
Every torsion point $y$ of $f_v$ satisfies $\log|y|_v\le R_v$.  A nonzero
point killed by a monic $b\in A_0$ of degree $l$ satisfies $\log|y|_v\ge
-A_{b,v}$, where $A_{b,v}=lu_v+\log^-|b(t)|_v$; and $\sum_vd_vA_{b,v}=2lD$.
\end{lemma}

\begin{proof}
If $\log|y|_v=s>R_v$, the term of index $R$ has logarithmic size
$Qs-\delta_v$, which exceeds that of every other term and exceeds $s$, so the
forward iterates of $y$ escape and $y$ is not torsion.  At a finite place
$(\phi_b)_v$ has integral coefficients and linear coefficient $b(t)$, so for
$\log|y|_v<-\log^-|b(t)|_v$ its linear term strictly dominates.  At an infinite
place, if $\log|y|_v<-lu_v$, the first $l$ iterates under $f_v$ have strictly
increasing sizes $\log|y|_v+iu_v<0$, dominated by the linear term, which
contradicts a relation $\sum_{i\le l}c_if_v^{\circ i}(y)=0$ with $c_i\in\Fq$,
$c_l=1$.  Finally $\sum_vd_vu_v=h_F(t)=D$ and $\sum_vd_v\log^-|b(t)|_v$ is the
degree of the divisor of zeros of $b(t)$, which is $lD$.
\end{proof}

At each $v$ choose an $\Fq$-basis of $V$ adapted to the filtration by
closed balls, so that the size of a nonzero combination is the largest size
of an active basis element, and let $m_1(v)\ge\dots\ge m_n(v)$ be the sizes
$m_v$ of the basis elements.  The sizes lie in $\lambda_v+\mathbb Z$.  By
Lemma~\ref{lem:G-window} applied to $a$, and with $A_v:=A_{a,v}$,
\begin{equation}\label{eq:G-window}
  -A_v\le m_v(y)\le R_v\quad(y\in V\smallsetminus\{0\}),\qquad
  \textstyle\sum_vd_vA_v=2nD .
\end{equation}

\begin{lemma}[Fourier range bound]
\label{lem:G-fourier}
If $n>R$, then $N\le QH$.
\end{lemma}

\begin{proof}
Give the zero vector the value $m_n(v)$ at $v$.  The function
$m_1(v)-m_v(\cdot)$ on $V$ is a nonnegative combination of indicators of the
proper subspaces of the filtration, with coefficients the positive jumps.  By
\eqref{eq:G-sums}, $\sum_vd_v(m_1(v)-m_v(\cdot))$ is constant on
$V\smallsetminus\{0\}$, with extra value $\mathcal R=h-\sum_vd_vm_n(v)\le H$ at
$0$, by~\eqref{eq:G-window}.  For a nontrivial additive character $\chi$ of
$V$ trivial on a subspace $W$, the Fourier coefficient at $\chi$ of the
indicator of $W$ is $|W|$, and for any subspace indicator the
coefficient is either its subspace size or zero by character
orthogonality. Thus every jump
$c$ at a subspace $W$ satisfies $d_vc|W|\le\mathcal R$.  At an infinite place
let $\mathsf B=m_1(v)$.  At logarithmic radius $\mathsf B$ the linear term of
$f_v$ already has size $\mathsf B+u_v>\mathsf B$, while $f_v(\rho_vV)\subseteq
\rho_vV$; so the top residues of the vectors of size $\mathsf B$ satisfy a
nonzero additive residue polynomial of $q$-degree at most $R$, and the
vectors of size less than $\mathsf B$ form a subspace of codimension at most
$R$, nonzero since $n>R$.  The jump there is at least $1$, the sizes lying in
$\lambda_v+\mathbb Z$.  Hence $q^{n-R}\le\mathcal R\le H$.
\end{proof}

The Moore plateau, Lemma~\ref{lem:plateau}, is proved in
Appendix~\ref{app:torsionlemmas} from~\eqref{eq:G-sums}
and~\eqref{eq:G-window}.

\subsection{Local approximation with a power-saving budget}

Put $j=\lceil\beta n\rceil$ and $k_0=\lceil n/R\rceil$, so $M:=Q^{k_0}\ge N$.

\begin{lemma}[local approximation]
\label{lem:G-approx}
There are $B_v\ge0$ with $\sum_vd_vB_v\le40Q^3HN^{-\beta}$ such that, at every
place $v$ and for every torsion point $z$ of $f_v$ (of any order, over an
algebraic closure), at least $N/(2Q^j)$ points of $\rho_vV$ lie in the closed
ball of logarithmic radius $B_v$ about $z$.
\end{lemma}

\begin{proof}
Fix $v$.  Let $\mu$ be the uniform probability measure on $\rho_vV$ and $\nu$
that on the $M$ roots of $P=f_v^{\circ k_0}$, which is separable since $t\ne0$.
Let $l=-k_0u_v$, $K(y,z)=\max\{l,\log|y-z|_v\}$, and
$\mathcal E_v=-\iint K\,d(\mu-\nu)\,d(\mu-\nu)$.  Writing $K=\mathsf S-
\int_l^{\mathsf S}\mathbf 1[\log|y-z|_v\le s]\,ds$ for an upper bound
$\mathsf S$ of the distances and using that $\mu-\nu$ has total mass zero,
\begin{equation}\label{eq:G-energy}
  \mathcal E_v=\int_l^\infty\sum_{\mathcal B}\bigl(\mu(\mathcal B)-
  \nu(\mathcal B)\bigr)^2ds\ \ge0,
\end{equation}
the sum over the balls of logarithmic radius $s$ meeting the supports.

Let $\mathcal F(s)=\max(\log|t|_v+s,\ \log|b_i|_v+q^is)$ be the logarithmic
Gauss norm of $f_v$ at radius $s$; that of an iterate is the iterate of
$\mathcal F$, and an additive polynomial maps the disc of radius $s$ about
$y$ onto the disc of radius $\mathcal F(s)$ about its image.  One has
$\mathcal F^{k_0}(l)=0$: at finite places $l=0$ and some $|b_i|=1$; at
infinite places the linear term dominates at nonpositive radii, so
$\mathcal F^k(l)=l+ku_v$.  The leading coefficient of $P$ has logarithmic size
$-\delta_v(M-1)/(Q-1)$.  For $P=\mathrm{lead}\prod_z(X-z)$,
$\sup_{|w-y|\le q^l}|P(w)|=|\mathrm{lead}|\prod_z\max(q^l,|y-z|)$, and this
supremum is $\max(|P(y)|,1)$; hence
\[
  \int K(y,z)\,d\nu(z)=\frac{\delta_v}{Q-1}\Bigl(1-\frac1M\Bigr)+
  \frac1M\log^+|P(y)|_v ,
\]
where the last term vanishes on the support of $\nu$ and is at most $R_v/M$
on that of $\mu$ by Lemma~\ref{lem:G-window}.  By translation invariance,
$\iint K\,d\mu\,d\mu=\frac1N\bigl(l+\sum_{y\in V\smallsetminus0}\max(l,m_v(y))
\bigr)\ge\frac1N\bigl(l+\sum_{y\ne0}m_v(y)\bigr)$.  Expanding $\mathcal E_v$,
summing over $v$ with~\eqref{eq:G-sums}, and using $M\ge N$ and $k_0\le n$,
\begin{equation}\label{eq:G-energysum}
  \sum_vd_v\mathcal E_v\le\frac hN+\frac{k_0D}N+\frac{2((Q-1)h+D)}M
  \le(2Q+2)\frac HN .
\end{equation}

For $s\ge0$, $\mathcal F(s)\ge qs$.  If $z$ is torsion and $q^js\ge R_v$, the
image under $f_v^{\circ j}$ of the disc of radius $s$ about $z$ is a disc of
radius at least $R_v$ about a torsion point, so it contains every point of
$\phi[T^{k_0-j}]$ in the changed coordinates, whose sizes are at most $R_v$;
choosing one preimage in the disc for each target gives at least
$Q^{k_0-j}$ distinct points of $\phi[T^{k_0}]$ there. Thus the
disc has $\nu$-mass at least $Q^{-j}$.
Put $B_v=2R_vN^{-\beta}+8Q^{2j}
\mathcal E_v$.  For $s\in[B_v/2,B_v]$ we have $q^js\ge N^\beta s\ge R_v$; if
the ball of radius $B_v$ about $z$ had $\mu$-mass less than $1/(2Q^j)$, the
integrand in~\eqref{eq:G-energy} would exceed $1/(4Q^{2j})$ on that interval,
giving $\mathcal E_v>B_v/(8Q^{2j})$, a contradiction (if $B_v=0$, then $R_v=0$, so $z$ and every marked point are
already in the closed unit ball).  Summing, with $Q^{2j}\le Q^2N^{2R\beta}$,
\eqref{eq:G-energysum} and $2R\beta-1=-\beta$, gives the bound.
\end{proof}

\begin{lemma}[bad places]
\label{lem:G-bad}
Let $S_{\mathrm{bad}}$ be the set of finite places with $\delta_v>0$.  Then
$\sum_{v\in S_{\mathrm{bad}}}d_v\le Q^2\sum_vd_vB_v$.  (For $R=1$,
$S_{\mathrm{bad}}$ is empty.)
\end{lemma}

\begin{proof}
Let $v\in S_{\mathrm{bad}}$ and let $s$ be the largest index with $|b_s|_v=1$;
then $1\le s<R$.  The first break of the Newton polygon of $f_v$ above $s$,
at $\mathsf b=\min_{i>s,\,b_i\ne0}(-\log|b_i|_v)/(q^i-q^s)>0$, gives a
$T$-torsion point of size $\mathsf b$, and successive preimages along the
branch where the term of index $s$ dominates give torsion points of sizes
$\mathsf b/q^{ks}$.  The valuations of the $b_i$ have denominators dividing an
integer at most $Q-1$, so $\mathsf b\ge1/(Q-1)^2$, and the first of these
sizes below $1/(Q-1)$ is at least $1/Q^2$.  The positive sizes of points of
$\rho_vV$ lie in $\lambda_v+\mathbb Z$ and so are at least $1/(Q-1)$.  A ball
of radius less than $m$ about a point of size $m\in(0,1/(Q-1))$ therefore
contains no point of $\rho_vV$, and Lemma~\ref{lem:G-approx} forces
$B_v\ge1/Q^2$.
\end{proof}

Let $S$ consist of $S_{\mathrm{bad}}$, the infinite places and the places
where $a(t)=0$, and $\deg S=\sum_{v\in S}d_v$.  By
Lemmas~\ref{lem:G-approx} and~\ref{lem:G-bad},
\begin{equation}\label{eq:G-degS}
  \deg S\le40Q^5HN^{-\beta}+2nD .
\end{equation}
At a finite $v\notin S$, $\delta_v=u_v=0$ and $a(t)$ is a unit, so
\eqref{eq:G-window} gives $m_v(y)=0$ for $y\in V\smallsetminus0$; as $1\in V$,
$\lambda_v=0$, so every nonzero element of $V$ is a unit at $v$.

\subsection{The ramification dichotomy}

Let $b\ge0$ be the largest integer with $z:=t^{1/p^b}\in F$.  Then $z\notin
F^p$, so $z$ is a separating variable and $F/\Fq(z)$ is separable
\cite[VIII, Proposition~5.4 and Corollary~5.6]{Lan02}, \cite[Proposition~7.4]{Ros02};
let $e=[F:\Fq(z)]\le D$, $\mathfrak D=\deg\operatorname{Diff}(F/\Fq(z))$, and
$\Omega$ a Galois closure of $F/\Fq(z)$.  For a place $w$ of $\Omega$ over $v$
of $F$, write $e_w=e(w/v)$, $d_w=[\kappa(w):\Fq]$, and for an
$\Fq(z)$-embedding $\tau\colon F\to\Omega$, $\tau\ne1$, write $(w,\tau)$ if
$\tau$ is the restriction of an element of the inertia group $I_w$; put
$i(w,\tau)=v_w(\tau\pi_v-\pi_v)$ for a uniformizer $\pi_v$ of $F_v$.

\begin{lemma}[the different through embeddings]
\label{lem:G-diff}
$[\Omega:F]\,\mathfrak D=\sum_{\tau\ne1}\sum_{w:(w,\tau)}d_w\,i(w,\tau)$.
\end{lemma}

\begin{proof}
Fix $w$ over $v$ over the place $u$ of $\Fq(z)$, and let $k'$ be the maximal
unramified subextension of $F_v/\Fq(z)_u$, so $\mathcal O_{F_v}=\mathcal
O_{k'}[\pi_v]$ and the local different exponent is $v_v(g'(\pi_v))$ for the
minimal polynomial $g$ of $\pi_v$ over $k'$ \cite[III, \S6,
Corollary~2]{Ser79}.
The embeddings $\tau\ne1$ with $(w,\tau)$ correspond bijectively to the
$e(v/u)-1$ nontrivial $k'$-embeddings of $F_v$: an element of $I_w$ preserves
$w$, so it extends continuously to $F_v$ and fixes $k'$.
Conversely, a $k'$-embedding lifts to an element of the
decomposition group. Compose on the right with an element of
$\mathrm{Gal}(\Omega_w/F_v)$ inducing the inverse residue action,
possible by surjectivity onto the residue Galois group over
$\kappa(v)$. This preserves the restriction to $F_v$ and gives
an element of $I_w$.
Hence $\sum_{\tau:(w,\tau)}i(w,\tau)=e_w\,
v_v(g'(\pi_v))$, and summing $d_w$ times this over $w\mid v$, with
$\sum_{w\mid v}d_we_w=d_v[\Omega:F]$, and then over $v$ gives the claim.
\end{proof}

Since $i(w,\tau)\ge e_w$, the relative contact
\[
  c_{w,\tau}=i(w,\tau)/e_w\ \ (v\notin S),\qquad
  c_{w,\tau}=i(w,\tau)/e_w-1\ \ (v\in S)
\]
is nonnegative.  Writing $y=\pi^r\epsilon$ with $\epsilon$ a unit and using
that $\tau$ fixes $\mathcal O_{k'}$, one gets $v_w(\tau y-y)\ge v_w(y)+i(w,
\tau)-e_w$ for $y\in F^\times$, and $v_w(\tau y-y)\ge i(w,\tau)$ for units; by
the unit property outside $S$, for every nonzero $x\in V$,
\begin{equation}\label{eq:G-contact}
  v_w(\tau x-x)\ge v_w(x)+e_wc_{w,\tau}.
\end{equation}
For $\tau\ne1$ put $Y=\tau X$, and let $\psi$ be the conjugate module, so
$y_c=\tau(x_c)=\psi_c(1)$.  Put $m=\lfloor\alpha n\rfloor$, $P=q^{(R+1)m}$ and
$s_m=1+q+\dots+q^{m-1}$; if $n\ge2/\alpha$ then $m\ge1$, $2m+R<n$,
$N/(2Q^j)\ge P+1$, $P\le N^{\beta/4}$ and $q^{-m}\le qN^{-\alpha}$.  We assume
$n\ge2/\alpha$ until the closing step.

\emph{Independent rows.}  Suppose the $2m$ rows $X^{[q^l]},Y^{[q^l]}$,
$0\le l<m$, are linearly independent, and let $\Lambda$ be their exterior
product, a nonzero vector, so $h_\Omega(\Lambda)\ge0$.  At every place
$\|\Lambda\|_w\le\|W_m(X)\|_w\|W_m(Y)\|_w$.  At a pair $(w,\tau)$ replace each
row $Y^{[q^l]}$ by $(Y-X)^{[q^l]}$, which does not change $\Lambda$, and use
for both $X$ and $Y$ the $\Fq$-change of basis adapting $X$ at $v$; by
\eqref{eq:G-contact} the entries $(\tau e_k-e_k)^{q^l}$ gain $q^le_wc_{w,\tau}$
in valuation over $e_k^{q^l}$, and a Laplace expansion along the $X$-block
bounds every term by the product of two Moore maxima of $W_m(X)$ with a
saving of $s_me_wc_{w,\tau}$.  As $\tau$ comes from the decomposition group,
$\|W_m(Y)\|_w=\|W_m(X)\|_w$ there, and $h_\Omega(W_mY)=h_\Omega(W_mX)=
[\Omega:F]H_m(X)$.  Summing and using Lemma~\ref{lem:plateau},
\begin{equation}\label{eq:G-indep}
  \frac1{[\Omega:F]}\sum_{w:(w,\tau)}d_we_wc_{w,\tau}\le
  \frac{2H}{(q-1)s_m}\le4Hq^{-m}.
\end{equation}

\emph{Dependent rows.}  Otherwise $\tau$ fixes $\Fq(z)$ and hence $t=z^{p^b}$, so the
untwisted case of Lemma~\ref{lem:isog} gives monic $b_1,b_2$
of degree at most $m$ and isogenies $\eta,\nu$ with $\eta(x_c)=y_{b_1c}$,
$\nu(y_c)=x_{b_2c}$, $\nu\eta=\phi_{b_1b_2}$, of ordinary degree at most $P$.

\begin{lemma}\label{lem:G-dep}
In the dependent case, for every pair $(w,\tau)$ over $v$,
$c_{w,\tau}\le2P(B_v+A_v)+A_{b_1,v}+A_{b_2,v}$.
\end{lemma}

\begin{proof}
Write $c=c_{w,\tau}$ and suppose the bound fails.  Since $\tau$ comes from the
decomposition group, it extends to an isometric automorphism of the completed
algebraic closure carrying $(\phi,V)$ and its torsion to $(\psi,\tau V)$ and
its torsion, and the same $\rho_v$ normalizes both modules; we work in the
changed coordinates, where $|y_d-x_d|\le q^{-c}|x_d|$ by~\eqref{eq:G-contact}.
For $s\ge0$, integrality of the nonlinear coefficients gives
$\mathcal F(s)\le Qs+u_v$. Starting at $\mathsf B=B_v\ge0$,
the logarithmic Gauss norms of the iterates through step $m$
are bounded by
\[
 Q^m\mathsf B+\frac{Q^m-1}{Q-1}u_v\le Q^m(\mathsf B+u_v).
\]
The same bound holds for their $\Fq$-linear combinations, in
particular for $\phi_{b_1}$, and for the conjugate module since
the corresponding coefficient norms agree.
Let $U_1=\eta-\phi_{b_1}$, of degree at most $P$; on
marked points $|U_1(x_d)|=|y_{b_1d}-x_{b_1d}|\le q^{-c}|\phi_{b_1}(x_d)|$.  By
Lemma~\ref{lem:G-approx} at $z=0$ there are at least $P+1$ marked points in the
ball of radius $\mathsf B$ about $0$, with mutual differences of size at least
$-A_v$ by Lemma~\ref{lem:G-window}; Lagrange interpolation at them gives
$\log\|U_1\|_{\mathsf B}\le Q^m(\mathsf B+u_v)-c+P(\mathsf B+A_v)$.  Let
$z_1\in\ker\phi_{b_1}$; by Lemma~\ref{lem:G-approx} some marked $x_d$ has
$\log|x_d-z_1|\le\mathsf B$, and then
$\log|U_1(z_1)|\le\max(\log|U_1(x_d)|,\log\|U_1\|_{\mathsf B})$ (by
additivity $U_1(z_1)=U_1(x_d)-U_1(x_d-z_1)$, and
$\log|U_1(x_d)|\le\log|\phi_{b_1}(x_d-z_1)|-c\le Q^m(\mathsf B+u_v)-c$ because
$z_1\in\ker\phi_{b_1}$ and $\log|x_d-z_1|\le\mathsf B$) ${}\le
2P(\mathsf B+A_v)-c<-A_{b_1,v}$, using $Q^m\le P$ and $u_v\le A_v$.  But
$U_1(z_1)=\eta(z_1)\in\psi[b_1]$, so $U_1(z_1)=0$ by
Lemma~\ref{lem:G-window} for $\psi$.  Hence $\ker\phi_{b_1}\subseteq\ker\eta$,
and symmetrically $\ker\psi_{b_2}\subseteq\ker\nu$, so $\eta=U_2\phi_{b_1}$,
$\nu=W_2\psi_{b_2}$, and $\nu\eta=\phi_{b_1b_2}=\phi_{b_2}\phi_{b_1}$ gives
$W_2\psi_{b_2}U_2=\phi_{b_2}$ after cancelling $\phi_{b_1}$ on the right;
comparing $q$-degrees, $U_2$ and $W_2$ are scalars, and comparing linear
coefficients gives $W_2U_2=1$. Write $U_2=\gamma$.
Cancelling $\phi_{b_1}$ in the intertwining equation for $\eta$
shows that $\gamma\phi_T=\psi_T\gamma$. We have
$y_{b_1d}=\gamma x_{b_1d}$ for every $d$, and some
$x_{b_1d}\ne0$ since $\deg b_1<n$. Hence $|\gamma-1|\le q^{-c}$.
The additive map $\mathcal L(x_d)=y_d-\gamma x_d$ vanishes on
the image of $\phi_{b_1}$ on the marked space, takes values in
$\psi[b_1]$ by intertwining, and satisfies
$|\mathcal L(x_d)|\le q^{-c}|x_d|$. Choose $z_2$ with
$\phi_{b_1}(z_2)=x_d$. It is killed by $ab_1$, so
Lemma~\ref{lem:G-approx} gives a marked $x_f$ within logarithmic
radius $\mathsf B$ of $z_2$. Then $x_d-\phi_{b_1}(x_f)$ is
marked and of logarithmic size at most $Q^m(\mathsf B+u_v)$.
Its image under $\mathcal L$ equals $\mathcal L(x_d)$ and has
logarithmic size at most $Q^m(\mathsf B+u_v)-c<-A_{b_1,v}$,
so vanishes by Lemma~\ref{lem:G-window}. Thus $Y=\gamma X$.
The initial entries of both lists in the changed coordinates
are $\rho_v\ne0$, so $\gamma=1$. Undoing the scaling, $\tau$
fixes $F=\Fq(X)$, a contradiction.
\end{proof}

\emph{Summation.}  In the dependent case, summing Lemma~\ref{lem:G-dep} with
$\sum_{w\mid v}d_we_w=d_v[\Omega:F]$, Lemma~\ref{lem:G-approx}
and~\eqref{eq:G-window},
\[
  \frac1{[\Omega:F]}\sum_{w:(w,\tau)}d_we_wc_{w,\tau}\le
  2P\bigl(40Q^3HN^{-\beta}+2nD\bigr)+4mD .
\]
With Lemma~\ref{lem:G-diff}, \eqref{eq:G-indep}, the definition of the
contact (restoring the subtracted $1$ costs at most $[\Omega:F]\deg S$ for each
$\tau$), and the $e-1$ embeddings $\tau\ne1$,
\[
  \mathfrak D\le e\bigl(\deg S+4Hq^{-m}+2P(40Q^3HN^{-\beta}+2nD)+4mD\bigr),
\]
and by~\eqref{eq:G-degS}, $P\le N^{\beta/4}$, $q^{-m}\le qN^{-\alpha}$ and
$N^{-3\beta/4}\le N^{-\alpha}$,
\begin{equation}\label{eq:G-diffbound}
  \mathfrak D\le200Q^5eHN^{-\alpha}+10eDnN^{\beta/4}.
\end{equation}
The degree of $\Omega$ has cancelled, and wild ramification is included.

\subsection{Logarithmic differentials and closing}

For $y\in V\smallsetminus\{0\}$ put $l(y)=(dy/y)/dz$.
The nonzero elements of $V$ are $S$-units, so $dy/y$ has
at most simple poles, all in $S$. To compute $\operatorname{div}(dz)$
with arbitrary constants, use the notation of
Lemma~\ref{lem:G-diff}. Write $u_0$ for a uniformizer of the
base completion. The maximal unramified subextension has integer
ring $\kappa(v)[[u_0]]$. Write the Eisenstein polynomial of
$\pi_v$ as $g(X,u_0)$ over this ring. Its constant term has
$u_0$-order one, so $g_{u_0}(\pi_v,u_0)$ is a unit. Differentiate
$g(\pi_v,u_0)=0$ in $\kappa(v)[[\pi_v]]$. This gives
\[
 \ord_v(du_0/d\pi_v)=\ord_v g_X(\pi_v,u_0),
\]
the local different exponent by the same lemma. At a finite
place take $u_0=P(z)$ with $P$ the base prime and $P'(z)$ a
unit. At infinity take $u_0=1/z$. Thus
\[
 \operatorname{div}(dz)=\operatorname{Diff}(F/\Fq(z))
       -2\,\mathrm{con}((z)_\infty).
\]
Its positive part is bounded by the different. Consequently
$l(y)$ has pole divisor bounded by $S+\operatorname{Diff}$,
and with
$J=\deg S+\mathfrak D$,
$h_F(l(y))\le J$.  From $d(x+y)=dx+dy$, $(x+y)l(x+y)=xl(x)+yl(y)$, hence
\[
  \frac xy=\frac{l(y)-l(x+y)}{l(x+y)-l(x)}\qquad\text{if }l(x)\ne l(y),
\]
and then $x+y\ne0$ and $l(x+y)\ne l(x)$.  Since $F=\Fq(V)\not\subseteq F^p$,
some $y\in V$ has $dy\ne0$, so $l(y)\ne0$.  Using $l(1)=0$ and such a $y$, the
identity gives $h_F(x)\le6J$ for every $x\in V$.  Solving
$\sum_{j=1}^Rg_jx_i^{q^j}=x_{i+1}-tx_i$, $0\le i<R$, by Cramer's rule with the
nonsingular matrix $(x_i^{q^j})$, bounding the height of a determinant by the
sum of the heights of its rows' maximal entries, and using $h\le\sum_jh_F(g_j)$
and $h_F(t)=D$,
\begin{equation}\label{eq:G-mason}
  h\le100(R+1)^3Q\,(D+\deg S+\mathfrak D).
\end{equation}

\emph{Closing.}  By~\eqref{eq:G-degS}, \eqref{eq:G-diffbound},
\eqref{eq:G-mason} and $e\le D$,
\begin{equation}\label{eq:G-close}
  H\le C\bigl(DHN^{-\alpha}+D^2nN^{\beta/4}\bigr).
\end{equation}
If $N^\alpha\le2CD$, then $N\le(10CQD)^{1/\alpha}$.  Otherwise the first term
is less than $H/2$, so $H\le2CD^2nN^{\beta/4}$, and Lemma~\ref{lem:G-fourier}
gives $N^{1-\beta/4}\le2CQD^2n$; as $n\le3N^{1/4}$ for every $n$ and
$\beta\le1/3$,
$N^{2/3}\le6CQD^2$, and again $N\le(10CQD)^{1/\alpha}$, because
$1/\alpha\ge24$.  If $n<2/\alpha$, then $N<q^{2/\alpha}\le(10CQD)^{1/\alpha}$.
With $10CQ=C_{q,R}$ and $1/\alpha=E_R$ this is the first bound of
Theorem~\ref{thm:torsion}.  For the second, the first bound makes
$\phi(L)_{\mathrm{tors}}$ finite; a finite $A_0$-module has an element whose
order $a_*$ is its exponent, and the module lies in $\phi[a_*]$, of cardinality
$q^{R\deg a_*}\le(C_{q,R}D)^{RE_R}$.  \qed

\emph{On the constants.}  In the closing inequality the module enters only
through $H$, which occurs on the right only with the factor $CDN^{-\alpha}$,
and the number of bad places is bounded by
Lemmas~\ref{lem:G-approx}--\ref{lem:G-bad} in terms of $H$ and $N$; this is
the content of the paragraph ``Why the bound is uniform'' of
Section~\ref{subsec:torsion}.

\section{Proof of \texorpdfstring{Theorem~\ref{thm:vadic}}{Theorem 2}}
\label{app:vadic}

We use the notation of Section~\ref{sec:partII}: $v$ is the place of a monic
irreducible $P$ of degree $d$, $v(P)=1$, $c_v=1/(q^d-1)$.  Fix a finite field
$\kappa\supseteq\mathbb F_{q^d}$; all exponents $q^N$ below are taken with
$[\kappa:\Fq]\mid N$, so that $q^N$-th powers fix $\kappa$.  Let $\zeta\in\kappa$
be the Teichm\"uller lift of $\theta\bmod P$, so $v(\theta-\zeta)=1$.  For
vectors, $v$ is the minimum of the coordinate valuations.

\subsection{The leg function at \texorpdfstring{$v$}{v}}

Put $A_i(T)=\prod_{\nu=1}^i(T-\theta^{q^\nu})$, $A_0=1$, and for $v(y)>0$
\[
  F_y(T)=\sum_{i\ge0}\frac{y^{q^i}}{A_i(T)} .
\]
Since $A_i^{(1)}=A_{i+1}/(T-\theta^q)$, one has
$F_y^{(1)}=(T-\theta^q)(F_y-y)$, and $F_y(\theta)=\sum_iy^{q^i}/L_i=
\log_{C,v}(y)$ (Lemma~\ref{lem:vD}).  Iterating, for $i\ge0$,
\begin{equation}\label{eq:H-Li}
  F_y^{(i)}(T)=\mathcal L_i(T;F_y(T),y),\qquad
  \mathcal L_i(T;W,y)=A_i(T)W-\sum_{\nu<i}y^{q^\nu}\frac{A_i(T)}{A_\nu(T)},
\end{equation}
a polynomial; and $F_y^{(i)}(\theta)=F_y(\theta^{1/q^i})^{q^i}$, because
$A_\nu^{(i)}(\theta)=A_\nu(\theta^{1/q^i})^{q^i}$.  Also
$F_{C_\theta(y)}=TF_y+(\theta-T)y$, so for $a\in A$
\begin{equation}\label{eq:H-Ca}
  F_{C_a(y)}(T)=a(T)F_y(T)+Q_a(T,y),\qquad Q_a\in k[T,y],
\end{equation}
of total degree $q^{O(\deg a+1)}$; $C_a$ preserves $\{v(y)>0\}$.

It suffices to prove Theorem~\ref{thm:vadic} for $k$-linearly independent
$u_1,\dots,u_n$: for a general list, the field generated by a $k$-basis chosen
among the $u_i$ and their exponentials is contained in the field of the whole
list. If the basis is empty the inequality is immediate. So let $u_1,\dots,u_n$ be $k$-independent with $v(u_i)>c_v$, put
$y_i=e_{C,v}(u_i)$, so $v(y_i)=v(u_i)>0$ and $u_i=F_{y_i}(\theta)$, and
$p=(y,x)$ with $x_i=u_i$.  We must show $d_0:=\trdeg_kk(p)\ge n$.

\subsection{The effective distance lemma}

Let $\mathcal C$ be an algebraically closed valued field containing $\Fbar$,
with valuation trivial on $\Fbar$, and let $\mathbf b=(\theta,z_1,\dots,z_h)$
be a point with $0\le v(g(\mathbf b))\le\deg g$ for every nonzero polynomial
$g$ over $\Fbar$ (a \emph{Gauss marking}).

\begin{lemma}[effective distance]
\label{lem:H-ED}
Let $Y\subseteq\Aff^{h+1+a}_\kappa$ be irreducible over the finite
field $\kappa$, of degree $H$ and dominant over the base coordinates
$B$. Write $X$ for the other coordinates. Let $f\in\kappa[B,X]$
have degree at most $D\ge1$ and be nonzero on $Y$. For
$p=(\mathbf b,x)\in Y(\mathcal C)$ put $R=\max(0,-v(x))$ and
$M=HD$. If $T=v(f(p))>M+(M-1)R$, there is a point
$p'=(\mathbf b,x')\in(Y\cap V(f))(\mathcal C)$ with
$v(x'-x)\ge(T-(M-1)R)/M$ on a component irreducible over
$\kappa$, dominant over the base and of degree at most $HD$.
\end{lemma}

\begin{proof}
Every ground-field component of the cut through a point over
$\mathbf b$ dominates the base by genericity of $\mathbf b$,
and has degree at most $HD$ by the closed intersection bound
below. Thus if $f(p)=0$ take $p'=p$, with $v(0)=+\infty$.
Choose a geometric component $Y^0$ through $p$. It dominates
the base and $f$ is nonzero on it, since the geometric components
are conjugate over $\kappa$ and $f$ is defined there.
As $\mathbf b$ is algebraically
independent over $\Fbar$, its fibre $X=Y^0_{\mathbf b}$ is a base change of the
geometric generic fibre; put $r=\dim X$ and $Z=X\cap V(f)$, of dimension at
most $r-1$.  The reductions of the points of a projective
set of dimension $s$ lie in a closed set over the residue field of dimension
at most $s$ (reduce a row-echelon basis of its equations in each degree,
normalized at a maximal minor).  Choose an $r\times a$ matrix $L$ over $\Fbar$
whose projective kernel misses the directions at infinity of $X$ and whose
reduced kernel misses the reductions of the directions $[x'-x]$, $x'\in Z$;
both are nonempty open conditions, satisfiable over the infinite field $\Fbar$.
Then $L\colon X\to\Aff^r$ is finite, and $v(Lx'-Lx)=v(x'-x)$ for every $x'\in
Z$.  The closure of the image of $(B,X)\mapsto(B,LX,f(B,X))$ on $Y^0$ is an
irreducible hypersurface with equation $G(B,U,S)$ of degree at most $M$, and
$g(U)=G(\mathbf b,U,0)$ is a nonzero polynomial, since $G$ is not a multiple of
$S$ and $\mathbf b$ is generic.  Every zero of $g$ is $Lx'$ for some $x'\in Z$,
by finiteness and lying over.  With $u=Lx$, expanding $G(\mathbf b,u,f(p))=0$
in $S$ gives $v(g(u))\ge T-(M-1)R$.  If $\deg g=0$ this contradicts
$v(g(u))\le M$; otherwise choose a direction $\xi\in\Fbar^r$ of norm one in
which the top coefficient of $g(u+t\xi)$ has valuation at most $M-l$, $l=\deg
g$; a root $t_0$ of this polynomial has $v(t_0)\ge(T-(M-1)R-(M-l))/l$, and
the zero $x'$ with $Lx'=u+t_0\xi$ satisfies the required inequality, since $A'=T-(M-1)R>M$ and
$(A'-(M-l))/l\ge A'/M$ for $1\le l\le M$. Take a
ground-field component of the cut through this point as above.
The degree bound is
B\'ezout's inequality \cite[Theorem~1]{Hei83}, with the correction \cite{Hei85}.
\end{proof}

\subsection{Isolation, normalization and the approximation locus}

Let $V$ be the locus of $p$ over $\kbar$, of dimension $d_0$, and let $h$ be
the local analytic dimension at $p$ of the set of points of $V$ near $p$ with
$\Phi(y,x):=x-F_y(\theta)=0$.  Steps~H.3.1--H.3.8 below construct a point
$p_*$ over a field $E$ with the following properties: (i) $p_*$ is an isolated
zero of $\Phi$ in its algebraic locus after fixing $\theta$ and $z$, over every
complete field containing $E$; (ii) the $x_{*,i}=\log_{C,v}(y_{*,i})$ are
$k$-linearly independent; (iii) with $Y_0$ the locus over $\kappa$ of
$(\theta,z,\alpha,p_*)$ defined in Step~H.3.2,
$e_{Y_0}:=\trdeg_{\kappa(\theta,z)}\kappa(\theta,z,\alpha,p_*)\le d_0-h$; (iv)
the base $\mathbf b=(\theta,z)$ is a Gauss marking; (v) $E$ is finite over the
completed Gauss field $E_0$ of $K_0(z)$, for a finite extension $K_0$ of $k_v$,
and has discrete value group.  They follow Steps~1--5 of
Appendix~\ref{subsec:A-reduction} and Step~10 of
Appendix~\ref{subsec:A-isolated}, and each names the step it follows and the
change it needs: here there is no seed and there are no Teichm\"uller
constants, the incidence is $x=F_y(\theta)$, the base field is a finite
extension of $k_v$, and the new base point must be a Gauss marking.

\emph{Step H.3.1: the incidence algebra} (Step~1 of
Appendix~\ref{subsec:A-reduction}, with a polydisc about $p$ in place of the
domain $\mathcal P$).  Fix $\gamma_0=P^{s_0}$ with $s_0\ge1$, so that
$|\gamma_0|<1$, and a point $\mathbf c\in\kbar^{2n}$ with $|p-\mathbf
c|\le|\gamma_0|$.  Such a point exists because $\kbar$ is dense in $\Cv$: an
element of $\Cv$ is a limit of roots $\beta$ of monic polynomials $f$ over
$k_v$, and if $f_1$ is monic over $k$, of the same degree $N_f$ and with
coefficients close to those of $f$, then $f_1(\beta)=\prod_i(\beta-\beta_i)$
over the roots $\beta_i$ of $f_1$, so some $\beta_i$ satisfies
$|\beta-\beta_i|\le|f_1(\beta)-f(\beta)|^{1/N_f}$.  Let $\alpha$ be a finite
list of elements of $\kbar$ containing the coordinates of $\mathbf c$, a
generator of $\kappa$, and the coefficients of finitely many polynomials over
$\kbar$ that cut out $V$; put $K_\alpha=k(\alpha)$, which contains $\kappa$, and
$K_0=k_v(\alpha)\subseteq\Cv$, which is finite over $k_v$ and hence complete.
Let $\mathcal T=K_0\langle X_1,\dots,X_{2n}\rangle$ with the Gauss norm, and
read a polynomial in the coordinates $w=(y,x)$ as an element of $\mathcal T$
through $w=\mathbf c+\gamma_0X$.  For a complete field $\mathcal K\supseteq K_0$
and $w\in\mathcal K^{2n}$ with $|w-\mathbf c|\le|\gamma_0|$, every
$g\in\mathcal T$ has the value $g(w):=g((w-\mathbf c)/\gamma_0)$; evaluation is
a ring homomorphism, $|g(w)|\le\|g\|$, and $|g(w)-g(w')|\le\|g\|\,
|w-w'|/|\gamma_0|$, because $|\lambda^\beta-\lambda'^\beta|\le\|\lambda-\lambda'\|$ when
$\|\lambda\|,\|\lambda'\|\le1$.  The functions $\Phi_i$ lie in $\mathcal T$: writing
$y_i=\mathbf c_{y_i}+\gamma_0X_{y_i}$, additivity of $q^j$-th powers gives
$F_{y_i}(\theta)=\sum_{j\ge0}\bigl(\mathbf c_{y_i}^{\,q^j}+\gamma_0^{\,q^j}
X_{y_i}^{q^j}\bigr)/L_j$, and $v(\mathbf c_{y_i}^{\,q^j}/L_j)=q^jv(\mathbf
c_{y_i})-\lfloor j/d\rfloor\to\infty$ by Lemma~\ref{lem:vD}, because
$v(\mathbf c_{y_i})>0$ (as $v(y_i)>0$ and $|\gamma_0|<1$); the same holds with
$\gamma_0$ in place of $\mathbf c_{y_i}$.  Let $I_\theta\subseteq K_\alpha[w]$
be the ideal of the polynomials vanishing at $p$; its zero set is $V$, which is
defined over $K_\alpha$.  Let
$J=I_\theta\mathcal T+(\Phi_1,\dots,\Phi_n)\mathcal T$ and
$\mathfrak q_p=\{g\in\mathcal T:g(p)=0\}$, a prime ideal containing $J$.  The
points of $V$ near $p$ at which $\Phi$ vanishes are the zeros of $J$ in
$\Cv^{2n}$ near $p$.

\emph{Step H.3.2: a component, its normalization and its Gauss point}
(Steps~2 and~3 of Appendix~\ref{subsec:A-reduction}, with $\Cv$ in place of
$\Ci$ and without seed coordinates).  The ring $\mathcal T$ is noetherian
(Theorem~\ref{thm:affinoid}(b)), so $J$ has finitely many minimal primes.
Those not contained in $\mathfrak q_p$ contain an element not vanishing at
$p$, so their zero sets do not meet a neighbourhood of $p$.  For each minimal
prime $\mathfrak P'\subseteq\mathfrak q_p$, the quotient
$\mathcal T/\mathfrak P'$ is a nonzero affinoid domain.  A finite injection
$T_{h'}\to\mathcal T/\mathfrak P'$ over $K_0$ (Theorem~\ref{thm:affinoid}(a))
stays finite after completed base change to $\Cv$, so the base change has
dimension at most $h'$, and local dimensions are bounded by the dimension of
any affinoid neighbourhood (Theorem~\ref{thm:affinoid}(d)).  Hence some minimal
prime $\mathfrak P\subseteq\mathfrak q_p$ of $J$ has $\dim\mathcal T/\mathfrak
P\ge h$.  We fix it, and from now on $h$ denotes $\dim\mathcal T/\mathfrak P$;
this can only increase $h$.  By Theorem~\ref{thm:affinoid}(a), applied to the
nonzero affinoid domain $\mathcal T/\mathfrak P$ with the generators
$X_1,\dots,X_{2n}$, there is a finite injection
$T_h=K_0\langle Z_1,\dots,Z_h\rangle\to\mathcal T/\mathfrak P$ with
$Z_\nu\mapsto\Pi_\nu(X)$, where the $\Pi_\nu$ are polynomials with
coefficients in $\Fp$. Let $E_0$ be the common Gauss completion of
$\Frac T_h$ and $K_0(Z)$, since polynomials are dense in $T_h$ and
inversion is continuous on nonzero elements. Put $z=(Z_1,\dots,Z_h)\in E_0^h$,
and let $\mathcal M$ be the
completion of an algebraic closure of $E_0$.  As in~\eqref{eq:A-gausspoint},
an embedding of $\Frac(\mathcal T/\mathfrak P)$ into $\mathcal M$ over $\Frac
T_h$ gives an injective homomorphism $\iota\colon\mathcal T/\mathfrak
P\to\mathcal M$ over $T_h$ with $|\iota(f)|\le|f|_{\sup}$.  Put
$X_*=\iota(X)$, so that $\|X_*\|\le1$, put $p_*=\mathbf
c+\gamma_0X_*=(y_*,x_*)$, and let $E=E_0(p_*)$.  For $g\in\mathcal T$ the maps
$g\mapsto g(p_*)$ and $g\mapsto\iota(g\bmod\mathfrak P)$ agree on polynomials
and are both bounded by the Gauss norm, so
\begin{equation}\label{eq:H-kernel}
  g(p_*)=\iota(g\bmod\mathfrak P)\quad(g\in\mathcal T),\qquad\text{hence}\quad
  g(p_*)=0\iff g\in\mathfrak P .
\end{equation}
In particular every element of $J$ vanishes at $p_*$, and $\Pi_\nu(X_*)=z_\nu$,
that is, $z_\nu=\Pi_\nu((p_*-\mathbf c)/\gamma_0)$; this lies in
$K_\alpha[p_*]$, because the $\Pi_\nu$ have coefficients in $\Fp$ and $\mathbf
c$ and $\gamma_0$ lie in $K_\alpha$.  Put $\mathbf b=(\theta,z)$, and let $Y_0$
be the locus over $\kappa$ of $(\theta,z,\alpha,p_*)$, in coordinates
$(T,Z,A,w)$; the coordinates $A$ of $\alpha$, which are algebraic over
$\kappa(\theta)$, are carried as further coordinates of the fibre over the
base $\mathbf b$.

\emph{Step H.3.3: claim (i)} (Step~4 of Appendix~\ref{subsec:A-reduction}; the
change is that the other minimal primes are separated by an explicit radius, so
that the conclusion holds over every complete field).  Let $\mathfrak
P_1,\dots,\mathfrak P_s$ be the minimal primes of $J$ other than $\mathfrak P$.
Distinct minimal primes are incomparable, so we may choose
$\gamma_i\in\mathfrak P_i\smallsetminus\mathfrak P$; put
$\gamma_*=\prod_i\gamma_i$, and $\gamma_*=1$ if $s=0$.  Then
$\gamma_*\notin\mathfrak P$, so $\gamma_*(p_*)\ne0$ by~\eqref{eq:H-kernel}; and
for $g\in\mathfrak P$ the product $g\gamma_*$ lies in every minimal prime of
$J$, hence in $\sqrt J$, so $(g\gamma_*)^M\in J$ for some $M\ge1$.  Since
$\mathcal T/\mathfrak P$ is finite over $T_h$, each $X_j$ satisfies a relation
$X_j^{s_j}+\sum_{i=1}^{s_j}g_{ji}(\Pi(X))X_j^{s_j-i}\in\mathfrak P$ with
$g_{ji}\in T_h$, where $g_{ji}(\Pi(X))$ is the series obtained by substituting
$\Pi_\nu(X)$ for $Z_\nu$ (this converges, as $\|\Pi_\nu(X)\|\le1$).  Put
$r_\gamma=|\gamma_0|\,|\gamma_*(p_*)|/\max(1,\|\gamma_*\|)$.

Let $\mathcal K$ be a complete field containing $\mathcal M$, and let
$w\in\mathcal K^{2n}$ be a zero of $J$ with
$|w-p_*|<\min(|\gamma_0|,r_\gamma)$ and $\Pi((w-\mathbf c)/\gamma_0)=z$.  Then
$|w-\mathbf c|\le|\gamma_0|$, the Lipschitz bound of Step~H.3.1 gives
$|\gamma_*(w)|=|\gamma_*(p_*)|\ne0$, and so every $g\in\mathfrak P$ vanishes
at $w$.  Evaluating the relations above at $w$, where
$g_{ji}(\Pi((w-\mathbf c)/\gamma_0))=g_{ji}(z)$ is the element $g_{ji}$ of
$T_h\subseteq E_0$ ($z$ being the Gauss point), shows that each coordinate of
$(w-\mathbf c)/\gamma_0$ is a root of a fixed monic polynomial over $E_0$; as
$\mathcal M$ is algebraically closed, these roots lie in $\mathcal M$.  So
these points $w$ form a finite subset of $\mathcal M^{2n}$, the same for every
$\mathcal K$, and it contains $p_*$.  Let $r_{\mathrm{iso}}>0$ be less than
$|\gamma_0|$, $r_\gamma$ and the distances from $p_*$ to the other points of
this set.

For each coordinate of $\alpha$ take the distances between distinct
roots of its minimal polynomial over $\kappa(\theta)$. Let $r_c$
be the minimum of the union of these finite sets, or $1$ if the
union is empty. Suppose $(\theta,z,\alpha',w)\in Y_0(\mathcal K)$
with $|\alpha'-\alpha|<r_c$, $|w-p_*|<r_{\mathrm{iso}}$ and
$\Phi(w)=0$. The minimal polynomials with denominators cleared
vanish on $Y_0$, and their denominators do not vanish at $\theta$.
Consequently $\alpha'=\alpha$.
Every $g\in I_\theta$ can be written
$G(\theta,\alpha,w)/D_g$ with $G\in\Fq[T,A,w]$ and $0\ne D_g\in\Fq[\theta]$;
since $g\in J$, $g(p_*)=0$ by~\eqref{eq:H-kernel}, so $G$ is an equation of
$Y_0$, and $g(w)=0$.  The polynomials
$P(T)^{m_\nu}\bigl(Z_\nu-\Pi_\nu((w-\mathbf c(A))/P(T)^{s_0})\bigr)$, where
$\mathbf c(A)$ is the coordinate projection giving $\mathbf c$ from $\alpha$
and $m_\nu$ is large enough that they are polynomials over $\Fq$, vanish at
$(\theta,z,\alpha,p_*)$ and are therefore equations of $Y_0$; at
$(\theta,z,\alpha,w)$ they give $\Pi((w-\mathbf c)/\gamma_0)=z$, since
$P(\theta)\ne0$.  So $w$ is a zero of $I_\theta$ and of $\Phi$ with
$|w-\mathbf c|\le|\gamma_0|$, hence a zero of $J$, with $\Pi((w-\mathbf
c)/\gamma_0)=z$; by the last paragraph $w=p_*$.  This is claim~(i): for every
complete field $\mathcal K\supseteq\mathcal M$, the only point of the fibre of
$Y_0$ over $\mathbf b$ within $r_c$ of $\alpha$ and within $r_{\mathrm{iso}}$ of
$p_*$ at which $\Phi$ vanishes is $(\alpha,p_*)$.  A complete field containing
$E$ has a completed algebraic closure that contains a copy of $\mathcal M$ over
$E$, so the same holds over every complete field containing $E$.  Write $V_0$
for the fibre of $Y_0$ over $(\mathbf b,\alpha)$, a closed subscheme of
$\Aff^{2n}_{\mathcal M}$; near $(\alpha,p_*)$ the fibre of $Y_0$ over
$\mathbf b$ is $\{\alpha\}\times V_0$, and we identify its points there with
points of $V_0$.

\emph{Step H.3.4: claim (ii)} (Step~5 of Appendix~\ref{subsec:A-reduction}, in
which a nonvanishing minor survives at the Gauss point; here it is a linear
form).  If $g\in\mathcal T$ and $g(p)\ne0$, then $g\notin\mathfrak
q_p\supseteq\mathfrak P$, so $g(p_*)\ne0$ by~\eqref{eq:H-kernel}.  A nonzero
$k$-linear form $\ell=\sum_ic_ix_i$ lies in $K_\alpha[w]\subseteq\mathcal T$,
and $\ell(p)=\sum_ic_iu_i\ne0$, because the $u_i$ are linearly independent over
$k$; so $\ell(x_*)\ne0$, and the $x_{*,i}$ are linearly independent over $k$.
Since $\Phi_i(p_*)=0$, the expansion of Step~H.3.1 gives
$x_{*,i}=\sum_jy_{*,i}^{q^j}/L_j=\log_{C,v}(y_{*,i})$, where
$|y_{*,i}|\le\max(|\mathbf c_{y_i}|,|\gamma_0|)<1$.

\emph{Step H.3.5: claim (iii)} (inequality~\eqref{eq:A-r} of Step~3 of
Appendix~\ref{subsec:A-reduction}; here it is an equality).  For $g\in
K_\alpha[w]$, $g(p)=0$ gives $g\in I_\theta\subseteq\mathfrak P$, hence
$g(p_*)=0$; and $g(p_*)=0$ gives $g\in\mathfrak P\subseteq\mathfrak q_p$, hence
$g(p)=0$.  So the $K_\alpha$-algebra homomorphisms $K_\alpha[w]\to\Cv$,
$w\mapsto p$, and $K_\alpha[w]\to\mathcal M$, $w\mapsto p_*$, have the same
kernel, and $\trdeg_{K_\alpha}K_\alpha(p_*)=\trdeg_{K_\alpha}K_\alpha(p)=d_0$.
The $z_\nu$ lie in $K_\alpha[p_*]$ (Step~H.3.2), and they are algebraically
independent over $K_0\supseteq K_\alpha$, because $|g(z)|=\|g\|>0$ for every
nonzero $g\in K_0[Z]$.  Hence $\trdeg_{K_\alpha(z)}K_\alpha(z,p_*)=d_0-h$.
Since $\kappa(\theta,z,\alpha,p_*)=K_\alpha(z,p_*)$ and $K_\alpha(z)$ is
algebraic over $\kappa(\theta,z)$,
\[
  e_{Y_0}=\trdeg_{\kappa(\theta,z)}\kappa(\theta,z,\alpha,p_*)=d_0-h .
\]
The coefficients of the $\Pi_\nu$ lie in $\Fp$ by the normalization of
the nonzero affinoid domain in Step~H.3.2 (Theorem~\ref{thm:affinoid}(a)).
For normalizing coordinates with coefficients
outside $K_\alpha$ the $z_\nu$ need not be algebraic over $K_\alpha(p_*)$, and
the count would fail.  Also $Y_0$ dominates the base, because $\theta$ is
transcendental over $\kappa$ and $z$ is algebraically independent over
$K_0\ni\theta$.

\emph{Step H.3.6: claim (iv)} (no analogue in Appendix~\ref{app:thmA}, where no
such property of the base is needed).  The residue classes $\bar z$ of the
$z_\nu$ are algebraically independent over the residue field of $K_0$, because
$|g(z)|=\|g\|$ for $g\in K_0[Z]$; hence also over every algebraic extension of
it.  Let $g=\sum_\beta g_\beta(T)Z^\beta\in\Fbar[T,Z]$ be nonzero, with
coefficients in a finite field $\mathbb F_{q^m}$.  As $\theta$ is
transcendental over $\Fbar$, $g_\beta(\theta)\ne0$ whenever $g_\beta\ne0$;
choose $\beta_0$ with $|g_{\beta_0}(\theta)|=\max_\beta|g_\beta(\theta)|$.  The
quotients $g_\beta(\theta)/g_{\beta_0}(\theta)$ lie in the valuation ring of
$k_v(\mathbb F_{q^m})$, their residues $r_\beta$ are algebraic over $\Fq$, and
$r_{\beta_0}=1$; so $\sum_\beta r_\beta\bar z^\beta\ne0$, and
$|g(\theta,z)|=\max_\beta|g_\beta(\theta)|$.  Each nonzero $g_\beta(\theta)$ is
a nonzero element of $\Fbar$ times a product of $\deg g_\beta$ factors
$\theta-\zeta'$ with $\zeta'\in\Fbar$, and $v(\theta-\zeta')\in\{0,1\}$: if
$v(\theta-\zeta')>0$, then $v(\zeta'-\zeta)>0$, so $\zeta'=\zeta$, the nonzero
elements of $\Fbar$ being units, and $v(\theta-\zeta)=1$.  Hence $0\le
v(g(\theta,z))=\min_\beta v(g_\beta(\theta))\le\deg g$, so $\mathbf b$ is a
Gauss marking.

\emph{Step H.3.7: claim (v)} (no analogue in Appendix~\ref{app:thmA}).  The value
group of $E_0$ is that of $K_0$, because the Gauss norm of a polynomial is the
absolute value of one of its coefficients and a nonzero limit has eventually
constant absolute value; it is discrete, as $K_0$ is finite over $k_v$.  Each
$X_{*,j}=\iota(X_j)$ is integral over $T_h$, so $E=E_0(X_*)$ is finite over
$E_0$, hence complete.  Elements of $E$ whose absolute values lie in distinct
cosets of the value group of $E_0$ are linearly independent over $E_0$, so this
value group has finite index in that of $E$, which is therefore discrete.

\emph{Step H.3.8: the finite neighbourhood} (Step~10 of
Appendix~\ref{subsec:A-isolated}, with $\Phi$ in place of $E_I$ and $V_0$ in
place of $\mathcal U_l$; here the finite map is built directly over $\mathcal
M$).  Choose $\rho\in k^\times$ with $|\rho|\le|\gamma_0|$ and
$|\rho|<r_{\mathrm{iso}}$, put $\xi=(w-p_*)/\rho$, and let $\mathcal
T'=\mathcal M\langle\xi_1,\dots,\xi_{2n}\rangle$.  Let $G_1,\dots,G_t$ generate
the ideal of $V_0$, put $\widehat G_k(\xi)=G_k(p_*+\rho\xi)$, let
$\widehat\Phi_i\in\mathcal T'$ be the series obtained from $\Phi_i$ by
substituting $X_*+(\rho/\gamma_0)\xi$ for $X$, so that
$\widehat\Phi_i((w-p_*)/\rho)=\Phi_i(w)$ for $|w-p_*|\le|\rho|$, and let
$\mathfrak a=(\widehat G_1,\dots,\widehat G_t,\widehat\Phi_1,\dots,
\widehat\Phi_n)\subseteq\mathcal T'$.  By Theorem~\ref{thm:affinoid}(b), a
maximal ideal of $\mathcal T'$ is the ideal of a point $\xi_0$ with
$\|\xi_0\|\le1$, $\mathcal M$ being algebraically closed; it contains
$\mathfrak a$ exactly when $p_*+\rho\xi_0\in V_0$ and
$\Phi(p_*+\rho\xi_0)=0$, and then $\xi_0=0$ by Step~H.3.3.  By the
Nullstellensatz, $\sqrt{\mathfrak a}=(\xi_1,\dots,\xi_{2n})$, and as $\mathcal
T'$ is noetherian there are $e\ge1$ and $\hat a_{ji},\hat b_{jk}\in\mathcal
T'$ with
\begin{equation}\label{eq:H-loj}
  \xi_j^e=\sum_i\hat a_{ji}\widehat\Phi_i+\sum_k\hat b_{jk}\widehat G_k
  \qquad(1\le j\le2n).
\end{equation}
Put $M_1=\max(1,\max_{j,i}\|\hat a_{ji}\|)$, choose $\varepsilon_0\in
k^\times$ with $c_0:=|\varepsilon_0|M_1<1$, let
$U=\{w\in V_0:|w-p_*|\le|\rho|,\ \|\Phi(w)\|\le|\varepsilon_0|\}$, with affinoid
algebra $\mathcal O(U)=\mathcal M\langle\xi,\eta_1,\dots,\eta_n\rangle/
(\widehat G_k,\varepsilon_0\eta_i-\widehat\Phi_i)$, and let $\mathbb
B=\{y:\|y\|\le|\varepsilon_0|\}$, on which $\eta=y/\varepsilon_0$.  The
elements $g_j=\xi_j^e-\sum_i\varepsilon_0\hat a_{ji}\eta_i$ lie in the ideal
of $\mathcal O(U)$, by~\eqref{eq:H-loj}, and
$\|\varepsilon_0\hat a_{ji}\|\le c_0<1$.  For a series $F$ in
$\mathcal M\langle\xi,\eta\rangle$, sorting its monomials by the first index $j$
at which the $\xi$-exponent is at least $e$ gives
$F=\sum_jq_j(F)\xi_j^e+r(F)$, with $r(F)$ of $\xi$-exponents less than $e$ and
$\|q_j(F)\|,\|r(F)\|\le\|F\|$; so
$F=\sum_jq_j(F)g_j+r(F)+F'$ with $\|F'\|\le c_0\|F\|$.  Iterating on $F'$ and
summing the convergent series shows that $\mathcal O(U)$ is generated over
$\mathcal M\langle\eta\rangle$ by the classes of the $\xi^\beta$,
$\beta\in[0,e)^{2n}$.  So $\Phi\colon U\to\mathbb B$ is finite: by
Theorem~\ref{thm:affinoid}(b) the maximal ideals of $\mathcal O(U)$ correspond
to the points of $U$ over $\mathcal M$, the induced map to the maximal ideals
of $\mathcal M\langle\eta\rangle$ is $w\mapsto\Phi(w)/\varepsilon_0$, and by
lying over its image is the zero set of the kernel of $\mathcal
M\langle\eta\rangle\to\mathcal O(U)$.  For every complete field $\mathcal
K\supseteq\mathcal M$ and $w\in V_0(\mathcal K)$ with $|w-p_*|\le|\rho|$,
evaluating~\eqref{eq:H-loj} at $(w-p_*)/\rho$ gives
$|w-p_*|^e\le|\rho|^eM_1\|\Phi(w)\|$; in particular
$U\cap\Phi^{-1}(0)=\{p_*\}$ over every such $\mathcal K$.  By the Lipschitz
bound, $U$ contains every point of $V_0$ within
$|\rho|\min(1,|\varepsilon_0|/\max(1,\max_i\|\widehat\Phi_i\|))$ of $p_*$.
These data are fixed by $(V_0,\Phi,p_*)$, before anything that follows.

We prove $e_{Y_0}\ge n$; then $d_0\ge n+h\ge n$.
Suppose instead $e_{Y_0}<n$.

\emph{Dimension compensation.}  Let $Y\subseteq Y_0$ be $\kappa$-irreducible,
dominant over $\mathbf b$, with a point $p_Y$ of its fibre in $U$, and suppose
that on $Y$ there are $n-r$ independent relations
$\sum_iC_{d_{\lambda i}}(y_i)=0$, $d_{\lambda i}\in A$, together with the
corresponding relations $\sum_i(d_{\lambda i}(\theta)x_i+Q_{d_{\lambda
i}}(\theta,y_i))=0$.  By~\eqref{eq:H-Ca}, $\Phi(Y\cap U)$ lies in the
$r$-dimensional subspace $H_Y=\{w:\sum_id_{\lambda i}(\theta)w_i=0\}$.
The fibre over $\mathbf b$ is obtained by field extension from the
generic fibre of the integral variety $Y$, so it is equidimensional
of dimension $e_Y$. Fixing the algebraic coordinates $\alpha$ selects
an open and closed part on the underlying space, since there are only
finitely many possible values. At $p_Y$ the local dimension is
therefore $e_Y$, also on the affinoid neighbourhood in this fibre
by the completion argument of Appendix~\ref{subsec:A-easy}
and Theorem~\ref{thm:affinoid}(d).
The restriction to $Y\cap U$ is finite onto its image, since
the affinoid algebra is a quotient of a finite module over the
target algebra. By the image formula following
Theorem~\ref{thm:affinoid} this image is closed analytic of
dimension $\dim(Y\cap U)\ge e_Y$.
If $e_Y\ge r$, the image fills
$H_Y\cap\mathbb B$. Indeed this intersection is a closed
$r$-polydisc (solve for pivot coordinates using a maximal minor
of largest absolute value, so all coefficients have norm at most
one), and its Tate algebra is a domain of dimension $r$.
The image thus contains $0$, whence $p_*\in Y$ by isolation,
impossible for proper $Y$ by the definition of $Y_0$. So
\begin{equation}\label{eq:H-comp}
  e_Y<r\quad\text{for every such proper }Y,
\end{equation}
and also for $Y=Y_0$ with $r=n$, by (ii) and the assumption.

\emph{Selection of the approximation locus.}  Let $R_0\to\infty$, $a_0$ larger
than the ambient dimension, $B_0>10\cdot10^{a_0}+a_0$, and for $0\le j\le a_0$
choose multiples $N_j$ of $[\kappa:\Fq]$ with
$N_j\asymp R_0^{10^j}$, and put
$D_j^{\mathrm{test}}=q^{N_j^6}$, $T_j=q^{R_0^{B_0-j}}$.
Let $\xi_*=(\mathbf b,\alpha,p_*)$ and $R_*=\max(0,-v(\xi_*))$.
Start on $Y_0$ at $\xi_*$. At stage $j$ the current locus $Y$
has a point $\xi_Y$ over $\mathbf b$ with
$v(\xi_Y-\xi_*)\ge T_j^2$, in particular with the same $\alpha$
and remaining coordinates $p_Y$ in $U$ for large $R_0$.
Ask whether every $g\in\kappa[\text{coordinates}]$ of degree at
most $D_j^{\mathrm{test}}$ with $v(g(\xi_*))\ge T_j$ vanishes
on $Y$. For an offending $g$, telescoping each monomial gives
\[
 v(g(\xi_Y)-g(\xi_*))\ge
 T_j^2-(D_j^{\mathrm{test}}-1)R_*>T_j .
\]
Apply Lemma~\ref{lem:H-ED} there. With
$M=(\deg Y)D_j^{\mathrm{test}}$ we have
$\log_q M\le\log_q\deg Y_0+\sum_{i\le j}N_i^6=O(N_j^6)$.
Thus $(T_j-(M-1)R_*)/M>T_{j+1}^2$ for large $R_0$ by the
choice of $B_0$. This gives the next point and a proper dominant
component of degree at most $M$. Every failure drops dimension,
so the test succeeds by stage $a_0$. Write $N=N_j$, $T=T_j$,
$H=\deg Y$, $F=\kappa(Y)$ at that stage. For $j>0$ the preceding
cuts cost $\log_q H=O(1+N_{j-1}^6)=o(N_j)$, and for $j=0$
the degree is fixed. We suppress the fixed coordinates in the
point notation below.
Then
\begin{equation}\label{eq:H-scales}
  \log_qH=o(N),\quad v(p_Y-p_*)\ge T^2,\quad q^{N^6}\ll T,\quad
  \log_qT=o(q^{\eta N})\ \text{for every fixed }\eta>0,
\end{equation}
and every $g$ of degree at most $q^{N^6}$ with $v(g(p_*))\ge T$ vanishes on $Y$.

\emph{Short-relation-free coordinates.}  Take a maximal subset of size $r$ of
the $y_i$ with no nonzero Carlitz relation on $Y$ with coefficients of degree at
most $3N^2$.
For each omitted coordinate maximality gives a relation using it
with nonzero coefficient and otherwise only selected coordinates.
These $n-r$ rows are independent. Each vanishes at $p_Y$, hence
its Carlitz sum at $p_*$ has valuation at least $T^2$ by additivity
and integrality of the coefficients at $v$. The logarithm is an
isometry at this valuation. By~\eqref{eq:H-Ca} and
$Q_a(\theta,y)=0$ identically (iterate the $C_\theta$ identity
at $T=\theta$), the corresponding sum in the $x_{*,i}$ also has
valuation at least $T^2$. The linear row in the $x_i$ with
coefficients $d_{\lambda i}(\theta)$ is a polynomial over $\kappa$
in the full coordinates of degree at most $3N^2+1$, so the test
makes it vanish on $Y$. Thus~\eqref{eq:H-comp} gives $e_Y<r$,
in particular $r>0$.
From now on only the $r$ selected
coordinates are used; put $g=r$.

\subsection{Transfer between two scales}

Fix $0<\eta<1/(2n)$, and put $Q=q^N$, $L=\lfloor Q^{1-\eta}\rfloor$, $s=N^5$.
We use the following analogue of Lemma~\ref{lem:A-interp}.  Let $e_E$ be the
ramification index of $E$ over $k_v$ (so the value group of $E$ is
$\frac1{e_E}\mathbb Z$), let $L_0$ be the residue exponent of $E$ over $E_0$
defined before Lemma~\ref{lem:G2}, and fix $\delta>0$ with $\delta e_E<1$ and
$2\delta L_0<1$.  Since $[\kappa:\Fq]\mid N$ we have $\zeta^Q=\zeta$, so
$v(\theta^{1/Q}-\zeta)=v(\theta-\zeta)/Q=1/Q$.  For $c_{i\beta}\in E$ put
$S_i=\sum_\beta c_{i\beta}z^{\beta/Q}$.  Steps~1 and~2 of the proof of
Lemma~\ref{lem:G2}, with $K_0$ in place of $\ki$ and $E$ in place of $M$,
give $v(S_i)=\min_\beta v(c_{i\beta})$ once
$L_0(\delta Q+1)\le Q$. For $S_i\ne0$ this valuation belongs to
$\frac1{e_E}\mathbb Z$, since the coefficients lie in $E$.
For a zero sum we use $v(0)=+\infty$.
If two nonzero terms $S_i(\theta^{1/Q}-\zeta)^i$ and
$S_{i'}(\theta^{1/Q}-\zeta)^{i'}$ with $i\ne i'$ had the same valuation, then
$e_E(i-i')/Q$ would be an integer, while $0<e_E|i-i'|<e_E\delta Q<Q$.  So the
valuation of the sum is $\min_i(v(S_i)+i/Q)\le\min_{i,\beta}v(c_{i\beta})+\delta$;
that is, with $C_0=\delta$, for $c_{i\beta}\in E$, $0\le i<\delta Q$ and
$0\le\beta_j<\delta Q$,
\begin{equation}\label{eq:H-sep}
  v\Bigl(\sum_{i,\beta}c_{i\beta}(\theta^{1/Q}-\zeta)^iz^{\beta/Q}\Bigr)
  \le\min_{i,\beta}v(c_{i\beta})+C_0 .
\end{equation}

\begin{lemma}\label{lem:H-first}
There is a relation on $Y$
\[
  \sum_{\alpha,\beta,\nu}\theta^\alpha z^\beta B_{\alpha\beta\nu}^{\,Q}\,
  \mathcal L_N(\theta;x,y)^\nu=0,\qquad 0\le\alpha,\beta_j<\delta'Q,\ |\nu|\le
  L,\ \deg B_{\alpha\beta\nu}\le L,
\]
with $B_{\alpha\beta\nu}\in\kappa[Y]$ not all zero on $Y$, for a fixed small
$\delta'>0$.
\end{lemma}

\begin{proof}
The coefficients of the $B$ in a $\kappa$-basis of the polynomials of degree at
most $L$ on $Y$ are unknowns; the left side is $\kappa$-linear in them, since
$c^Q=c$ on $\kappa$.  Their number is $\gg Q^{h+1}L^{D_F+g}$, with
$D_F=\trdeg_\kappa F=e_Y+h+1$.  The left side has degree $O(QL)$, and the space
of polynomials of degree at most $U$ on $Y$ has dimension at most
$H^{O(1)}(U+1)^{D_F}$ (the Hilbert count of Step~5 of
Appendix~\ref{subsec:A-isolated}).  The ratio is $Q^{(1-\eta)g-e_Y-o(1)}$, with
positive exponent because $e_Y\le g-1$ and $\eta<1/(2g)$.
\end{proof}

\begin{lemma}\label{lem:H-second}
There is a nonzero polynomial over $F$, of degree $q^{O(N)}$ in a coefficient
variable $T_0$ and the $g$ output variables $W$, vanishing at the backward point
$\mathcal B_s(p)=(\theta^{1/q^s},\mathcal L_s(\theta;x,y)^{[-s]})$, where
$[-s]$ takes $q^s$-th roots of the coordinates.
\end{lemma}

\begin{proof}
In $\mathcal B_s(p)$, $p$ denotes the generic point of $Y$.
Dominance over the base identifies $\kappa(\theta,z)$ with a subfield
of $F$.  Write $\mathbf X$ for all the absolute coordinates, with
first coordinate $\Theta$ and selected coordinates $x,y$.
Let $\xi_*=(\theta,z,\alpha,p_*)$ and let $\xi_Y$ be the full
tuple at the nearby point of $Y$ in \eqref{eq:H-scales}.
Use Lemma~\ref{lem:H-first} with $0<\delta'<\delta$ (its count works
for every such fixed choice).  Write $a$ for the exponent of $\theta$
and choose representatives $B_{a\beta\nu}\in\kappa[\mathbf X]$ of
degree at most $L$ before evaluating at $\xi_*$, which need not lie
on $Y$.  Put
\[
  P_\beta(\mathbf X,U,W)=
    \sum_{a,\nu} B_{a\beta\nu}(\mathbf X)U^a W^\nu .
\]
Choose a fixed $r_0\ge0$ with $v(\xi_*)\ge-r_0$.  Then
$v(B_{a\beta\nu}(\xi_*))\ge-r_0L$, and $v(\xi_Y)\ge-r_0$ by
\eqref{eq:H-scales}.  For each monomial of degree $D\ge1$, the
difference of its values has valuation at least $T^2-(D-1)r_0$,
by changing one factor at a time.  Thus the left side of
Lemma~\ref{lem:H-first}, of degree $O(QL)$ and zero at $\xi_Y$,
has valuation at least $T^2-O(QL)$ at $\xi_*$.

Put $R=q^s$, $t_k=\theta^{1/q^k}$ for $k=N,s$, and
$f(U)=F_{y_*}(U)$ coordinatewise on the selected indices.  Write
$S_{\beta,k}=P_\beta(\xi_*,t_k,f(t_k))$.  Since
$x_*=F_{y_*}(\theta)$, \eqref{eq:H-Li} gives
$f(t_k)^{[q^k]}=\mathcal L_k(\theta;x_*,y_*)$.
At $\xi_*$ the sum in Lemma~\ref{lem:H-first} is the $Q$-th power of
$\sum_\beta z^{\beta/Q}S_{\beta,N}$, whence for a fixed $C\ge r_0$
\[
  v\Bigl(\sum_\beta z^{\beta/Q}S_{\beta,N}\Bigr)\ge T^2/Q-CL .
\]

Take $M=\lfloor cQ^\eta\rfloor$ with $0<c<\delta-\delta'$ and
let $f_{<M}$ retain the terms of indices $0\le j<M$ in $f$.
For $i\ge1$, the $q^k$-th power of $t_k-\theta^{q^i}$ is
$\theta-\theta^{q^{k+i}}$.  As $[\kappa:\Fq]\mid N\mid s$ and $d\mid[\kappa:\Fq]$,
we have $d\mid k$.  The proof of Lemma~\ref{lem:vD} therefore gives
\[
  v(A_j(t_k))=\lfloor j/d\rfloor/q^k,\qquad
  b_k:=v(A_M(t_k)^L)=L\lfloor M/d\rfloor/q^k .
\]
In particular the denominators are nonzero and $b_N\ge b_s\ge0$.
Fix $\lambda>0$ bounding all $v(y_{*,i})$ from below before the
selection of coordinates (Step~H.3.4).  For large $N$, each term
of index $j$ at either point has valuation at least
$\lambda q^j-j/Q\ge(\lambda/2)q^j$, since $j\le q^j$.
Thus $f(t_k)$ and $f_{<M}(t_k)$ are integral and their difference
has valuation at least $\tau_M=(\lambda/2)q^M$.
Telescoping the factors of each
monomial $W^\nu$ preserves this bound, with zero difference for
$\nu=0$.  As $t_k$ is integral, we obtain
\[
  v\bigl(S_{\beta,k}-P_\beta(\xi_*,t_k,f_{<M}(t_k))\bigr)
     \ge \tau_M-r_0L .
\]

Clear denominators separately for each $\beta$, writing
\[
  D_\beta(U)=A_M(U)^L P_\beta(\xi_*,U,f_{<M}(U))
            =\sum_i d_{i\beta}(U-\zeta)^i .
\]
Here $D_\beta\in E[U]$ since the entries of $\xi_*$ lie in $E$
and $A_j$ divides $A_M$ for $j<M$.  Each $A_M f_{<M}$ entry has
degree at most $M$, so $|\nu|\le L$ and $ML\le cQ$ give
$\deg_U D_\beta\le\delta'Q+ML<\delta Q$.
Put $\Lambda_N=\min(T^2/Q,\tau_M)-CL$.  Since $v(z_i)=0$ for each
Gauss variable and $C\ge r_0$, the two bounds at $t_N$ give
\[
  v\Bigl(\sum_\beta z^{\beta/Q}D_\beta(t_N)\Bigr)\ge \Lambda_N+b_N .
\]
Since also $\beta_j<\delta Q$ and $d_{i\beta}\in E$, \eqref{eq:H-sep}
gives $v(d_{i\beta})\ge \Lambda_N+b_N-C_0$ for every $i,\beta$.

Now fix $\beta$.  Since $(t_s-\zeta)^R=\theta-\zeta$ has valuation
one, $v((t_s-\zeta)^i)=i/R\ge0$.  Hence
$v(D_\beta(t_s))\ge \Lambda_N+b_N-C_0$.  Dividing by $A_M(t_s)^L$ gives
\[
  v\bigl(P_\beta(\xi_*,t_s,f_{<M}(t_s))\bigr)
      \ge \Lambda_N+b_N-b_s-C_0\ge \Lambda_N-C_0 .
\]
Restoring the tails preserves this bound since $\tau_M-r_0L\ge \Lambda_N$.
Thus $v(S_{\beta,s})\ge \Lambda_N-C_0$.  We have $\Lambda_N/T\to\infty$ by
\eqref{eq:H-scales}, since $T/Q\to\infty$, $L=o(T)$ and
$\log_q T=o(Q^\eta)$ while $M\sim cQ^\eta$.

Taking the $R$-th power and using \eqref{eq:H-Li} gives
$S_{\beta,s}^R=G_\beta(\xi_*)$, where
\[
  G_\beta(\mathbf X)=
    \sum_{a,\nu}\Theta^a B_{a\beta\nu}(\mathbf X)^R
                  \mathcal L_s(\Theta;x,y)^\nu
    \in\kappa[\mathbf X] .
\]
Here $\Theta$ replaces $\theta$ throughout, including in every factor
$\Theta-\Theta^{q^i}$.  In \eqref{eq:H-Li} the term indexed by
$j<s$ has degree $q^j+\sum_{i=j+1}^s q^i$, at most the bound
$1+\sum_{i=1}^s q^i=O(R)$ for the term $A_s(\Theta)x$.  Hence
$\deg G_\beta\le\delta'Q+RL+O(RL)<q^{N^6}$ since $s=N^5$, and
$v(G_\beta(\xi_*))=R\,v(S_{\beta,s})\ge R(\Lambda_N-C_0)>T$ for large $N$.
The test following \eqref{eq:H-scales} gives $G_\beta|_Y=0$.

Choose $\beta$ for which some $B_{a\beta\nu}(p)\ne0$.
Then $P_\beta(p,T_0,W)\in F[T_0,W]$ is nonzero by distinctness
of the monomials, and has degree at most $\delta'Q+L=q^{O(N)}$.
In $F^{1/R}$ we have
\[
  P_\beta\bigl(p,\mathcal B_s(p)\bigr)^R=G_\beta(p)=0 ,
\]
so injectivity of Frobenius gives the required vanishing.
\end{proof}

\subsection{Bounded equations and a plateau}

\begin{lemma}[Cartier presentation]
\label{lem:H-cartier}
Let $F=\kappa(Y)$ with $Y\subseteq\Aff^a$ irreducible of degree $H$, let $R'$ be
a power of $p$, and let $u_1,\dots,u_{m'}\in F^{1/R'}$ with each $u_i^{R'}$
represented by a polynomial of degree at most $R'B$ on $Y$.  The $F$-space of
linear relations among the $u_i$ has a basis whose entries are polynomials of
degree at most $20(a+1)m'(H+1)^7(B+H+1)$ on $Y$, with no factor $R'$.
\end{lemma}

\begin{proof}
Choose a separating transcendence basis $t_1,\dots,t_D$ of $F/\kappa$ among the
coordinates (\cite[\S27]{Mat80};
$\kappa$ is perfect), $K=\kappa(t)$, $e=[F:K]$, and a $K$-basis $e_1=1,\dots,e_e$
of monomials of degree less than $e$.  Traces of polynomials of degree $b'$ are
rational in $t$ of degree at most $H\max(1,b')$, by the hypersurface image of
$(t,g)$, so the trace Gram matrix and the multiplication matrices of the
coordinates have a common denominator $\Delta(t)$ with all degrees at most
$C_0'=4(a+1)(H+1)^5$.  The $e_i^{R'}$ are again a $K$-basis, $F/K$ being separable.
By Cramer's rule $u_j^{R'}=\Delta_1(t)^{-1}\sum_ia_{ij}(t)e_i^{R'}$ with degrees
at most $eC_0'R'(B+H)$; write $a_{ij}=\sum_{0\le\alpha_\nu<R'}t^\alpha
a_{ij,\alpha}^{R'}$, with $\deg a_{ij,\alpha}\le eC_0'(B+H)$.  As the $t^\alpha$
with $0\le\alpha_\nu<R'$ form a basis of $F$ over $F^{R'}$, $\sum_jc_ju_j=0$ if
and only if $\sum_jc_j\sum_ia_{ij,\alpha}e_i=0$ for all $\alpha$, linear
equations of bounded degree; maximal minors give the basis.
\end{proof}

\begin{lemma}[bounded inseparability]
\label{lem:H-insep}
There is a fixed $p^{a}$, independent of $N$ and $Y$, with $\theta\notin
F^{p^{a}}$.  Hence, writing $\theta=\theta_0^{p^c}$ with $\theta_0\notin F^p$ and
$c<a$, $[F(\theta^{1/q^i}):F]=q^i/p^c\ge q^i/p^a$ for $q^i\ge p^c$.
\end{lemma}

\begin{proof}
$E$ has discrete value group contained in $\frac1{e_E}\mathbb Z$; take
$p^a>e_E$, with $\zeta^{1/p^a}\in E$.  No $u\in E$ has $v(u^{p^a}-\theta)>1$,
since that would give $v(u-\zeta^{1/p^a})=1/p^a$.  If $\theta\in F^{p^a}$,
Lemma~\ref{lem:H-cartier} gives $\theta^{1/p^a}=A(p)/B(p)$ on $Y$ with $A,B$ of
degree $H^{O(1)}$ and $B\ne0$ on $Y$; the test property gives $v(B(p_*))<T$, and
$A^{p^a}-\theta B^{p^a}=0$ on $Y$ has valuation at least $T^2-H^{O(1)}$ at $p_*$,
so $v((A/B)(p_*)^{p^a}-\theta)>1$, a contradiction.  For the second statement,
$X^{p^j}-\theta_0$ is irreducible over $F$ when $\theta_0\notin F^p$: a monic
factor $(X-\beta)^{r'}$ with $r'=p^wr''<p^j$, $p\nmid r''$, would put
$\beta^{p^w}$ in $F$.
\end{proof}

Let $V$ be an irreducible affine closed set over a perfect field $K$,
let $t$ be a tuple of algebraically independent coordinates on $V$,
and let a coordinate $u$ be algebraic over $K(t)$. The closure
of the projection to $(t,u)$ is a hypersurface over $K$, and its
primitive equation has degree $[K(t,u):K(t)]$ in $u$ by Gauss's
lemma. This is at most the degree of the image closure, which
is at most $\deg V$ by the linear projection bound of
Appendix~\ref{app:method} \cite[Remark~2 and Lemma~2]{Hei83}.
These field degrees include inseparable parts.

\emph{Absolute models.}  For an orbit point $\mathcal B_i$ and a bound $B$, let
$Z(i,B)\subseteq\Aff^1_F\times\Aff^g_F$ be the common zero set of the polynomials
over $F$ of degree at most $B$ vanishing at $\mathcal B_i$.  By
Lemma~\ref{lem:H-cartier} and~\eqref{eq:H-Li} the whole equation space has a
basis represented by polynomials in the absolute coordinates of degree
$(HB)^{C_4}$; their zero set in $Y\times\Aff^1\times\Aff^g$ over $\kappa$ has
dominant components whose generic fibres are the components of $Z(i,B)$, and,
by the weighted degree bound of Appendix~\ref{app:method}
starting with $Y\times\Aff^1\times\Aff^g$ and imposing the
closed equations successively, each has degree at most
$(HB)^{C_5}$, independently of the number of equations.

\emph{Plateau.}  Let $q^{CN}$ bound the degree of the equation of
Lemma~\ref{lem:H-second}, put $m=N^2$, $\ell=N^4$, $i_j=s-j\ell$ for $0\le
j\le g+1$, $B_0'=q^{CN}$, $B_{j+1}'=C_6(\ell+1)B_j'$, and $Z_j=Z(i_j,B_j')$.  Let
$H_\ell$ be the map fixing $T_0$ and replacing $W$ by $\mathcal
L_\ell(T_0;W,y)$; then $H_\ell(\mathcal B_{i-\ell})=\mathcal B_i^{[q^\ell]}$, and
twisting equations gives $H_\ell(Z_{j+1})\subseteq Z_j^{(\ell)}$ on the open set
where $H_\ell$ is invertible. Every component through the orbit point
dominates the $T_0$-line. Otherwise its image is a closed point with
coordinate $u=\theta^{1/q^i}$, of degree $[F(u):F]\ge q^i/p^a$ by
Lemma~\ref{lem:H-insep}. Choose a coordinate transcendence basis
$t$ of $Y/\kappa$ and let $V_{\rm abs}$ be the corresponding dominant
absolute component over $\kappa$. Here $u$ is algebraic over $F$,
hence over $\kappa(t)$. Applying the degree bound to the projection
of $V_{\rm abs}$ over $\kappa$ and extending the coefficients of the
minimal polynomial to $F$ gives
\[
  [F(u):F]\le[\kappa(t,u):\kappa(t)]\le\deg V_{\rm abs}
  \le (HB)^{C_5}=q^{O(N)} .
\]
This is impossible at $i\ge s-(g+1)\ell$. Following components forward, the
dimensions do not decrease, lie between $1$ and $g$ (the last one is proper by
Lemma~\ref{lem:H-second}), and there are $g+1$ steps; so for some consecutive
components $V_0,V_1$,
\begin{equation}\label{eq:H-plateau}
  H_\ell(V_0)=V_1^{(\ell)}\quad\text{on the open set of invertibility},
\end{equation}
both proper, dominant over the line, with absolute models of degree
$q^{O(N)}$.  Base change along $c\mapsto c^{q^\ell}$ is a universal
homeomorphism, so components correspond.

\subsection{Carlitz arithmetic over the moving field}

Choose a transcendence basis of coordinates
$t_1=\theta,t_2,\ldots,t_{D_F}$ of $F=\kappa(Y)$ over $\kappa$.
Write $\mathbf t=(t_2,\ldots,t_{D_F})$ and $e=[F:\kappa(\theta,\mathbf t)]$,
including inseparability.
Apply the degree bound over $\kappa$ to $Y$ for each remaining coordinate
and adjoin them successively. The tower gives $e\le H^{N_{\mathrm{amb}}}$,
where $N_{\mathrm{amb}}$ is the number of coordinates,
so $e=q^{o(N)}$.
For each $j$ put $K_j=\kappa(t_i:i\ne j)$ and use
\[
 h_j(x)=\frac1e\sum_w[\kappa(w):K_j]\ord_w^-(x),
 \qquad h=\sum_jh_j ,
\]
where $w$ runs over the closed points of the normal projective
$K_j$-curve of $F$, with zero pole degree for $x=0$.
Thus $h(\theta)=1$. Projecting to the basis and one further
coordinate gives a primitive equation of degree at most $H$.
By the Gauss norm formula in $t_j$, its $t_j$-degree divided
by its degree in that coordinate bounds $h_j$ (use the
primitive irreducible factor over $K_j[t_j]$). Hence each
coordinate has $h\le D_FH$, including the basis coordinates.

For $j>1$ the coefficients of $C_a$ are constant for $h_j$,
so $h_j(C_a x)=q^{\deg a}h_j(x)$ for $a\ne0$ by pole orders.
For $a=0$ the image is zero and has height zero. If $x$ is
transcendental over $k$, extend $\theta,x$ to a transcendence
basis by exchange with some $t_j$, $j>1$, keeping all other
basis entries. Then $x$ is nonconstant over $K_j$, so
$h_j(x)\ge1/e$. For $j=1$ the finite places give exact scaling for the local
positive parts. At $w$ above infinity, writing $a_w=-\ord_w\theta$,
the one-step error is at most $qa_w/(q-1)$ by the escape
threshold $a_w/(q-1)$. Since
$\sum_{w\mid\infty}[\kappa(w):K_1]a_w=e$, telescoping bounds
the discrepancy for $h_1$ by $C_q=q/(q-1)^2$. Thus
$\widehat h(x)=\lim_{l\to\infty}q^{-l}h(C_{\theta^l}x)$ satisfies
$|\widehat h-h|\le C_q$, $\widehat h(C_ax)=q^{\deg a}\widehat h(x)$
for $a\ne0$ (and $\widehat h(C_0x)=0$),
and $\widehat h(x+y)\le\widehat h(x)+\widehat h(y)$, by
commutation with the iterates and additivity. In the transcendental
case the unchanged $j$-th summand gives $\widehat h(x)\ge1/e$.

\begin{lemma}[small heights]
\label{lem:H-small}
There are $c,C>0$, depending only on $q$ and $\kappa$, with $\widehat h(x)\ge
c(2e)^{-C}$ for every non-torsion $x\in F$.
\end{lemma}

\begin{proof}
For $x$ transcendental over $k$ this was just shown.  If $x$ is algebraic
over $k$, then $x\in\kbar$, $[k(x):k]\le e[\kappa:\Fq]$ (as
$[\kappa(\theta,\mathbf t)(x):\kappa(\theta,\mathbf t)]\le e$ and $\mathbf t$ is algebraically
independent over $\kappa(\theta,x)$),
and $\widehat h(x)$ is its usual Carlitz canonical height.
Indeed $x$ and its iterates are algebraic over each $K_j$ with
$j>1$, so those heights vanish. For $j=1$ the normalized height
on $F\cap\kbar$ is the absolute height with $h(\theta)=1$,
by invariance under finite extension and adjoining the independent
variables $\mathbf t$ to the constants (equivalently by the primitive
equation formula).
Lemma~\ref{lem:I-lehmer}, whose
proof uses only the arithmetic of the Carlitz module over $\kbar$, gives
$\widehat h(x)\ge1/(8192q^2[\kappa:\Fq]^5e^5)$.  Both lower bounds are at least
$c(2e)^{-5}$ with $c=1/(256q^2[\kappa:\Fq]^5)$.
\end{proof}

\begin{lemma}[auxiliary coefficient point]
\label{lem:H-aux}
There is $b\in\mathbb F_{q^m}$ of degree exactly $m$ over $\Fq$ such that the
fibres $U_i=V_i(b)$, $i=0,1$, are nonempty and proper in $\Aff^g$, and
\eqref{eq:H-plateau} specializes to $H_\ell(b,U_0)=U_1^{[q^\ell]}$.
\end{lemma}

\begin{proof}
Properness fails at the zeros of a nonzero coefficient of one equation of
$V_i$, at most $q^{O(N)}$ points.  For nonemptiness, extend $T_0$ by output
coordinates $W_J$ to a transcendence basis of a dominant geometric component;
the remaining coordinates satisfy equations of degree at most the degree, and
away from the zeros of the product of their leading coefficients, a polynomial
in $W_J$ vanishing identically at at most $q^{O(N)}$ points $b$, the projection
is integral and surjective.  The coefficient divisors of $H_\ell$ involve
$\theta^{q^\nu}$ and are avoided at constant points.  Since $m\mid\ell$, $b$ is
fixed by $q^\ell$.  At least $q^m-2q^{m/2}$ elements of $\mathbb F_{q^m}$ have
degree exactly $m$, which exceeds $q^{O(N)}$ for $m=N^2$.
\end{proof}

Let $\mathfrak p$ be the minimal polynomial of $b$ and $F^c=F\Fbar$.

\emph{Division equations.} For $M=t^{d_M}+\sum_{i<d_M}c_it^i$
in $\Fq[t]$, $d_M>0$, write $g=\sum_{i<d_M}g_it^i$ and
$z=g_{d_M-1}$. Comparing coefficients in
$g^{(1)}=(t-\theta)g-y\bmod M$ gives
\[
 g_{i-1}=C_\theta(g_i)+c_i z\quad(1\le i<d_M),\qquad
 C_\theta(g_0)+c_0z=-y .
\]
The recursion determines $g$ from $z$, and the constant equation
becomes $C_M(z)=-y$. For $M=1$ the quotient is zero and there
is no top coefficient. In the homogeneous case the top coefficient
identifies the solutions with $C[M]$, since multiplication by $t$
modulo $M$ sends that coefficient to $C_\theta(z)$.
For $M=\mathfrak p$, evaluation at $b$ identifies $A/\mathfrak p$
with $\mathbb F_{q^m}$. If a homogeneous $g$ vanishes at $b$,
then $g^{(1)}(b^q)=g(b)^q=0$ and $b^q-\theta\ne0$, so $g(b^q)=0$.
Iteration gives all $m$ conjugate roots and hence $g=0$.
Finally $G=(t-\theta)g$ satisfies
$G^{(1)}=(t-\theta^q)(G-y)$ modulo $\mathfrak p$, and evaluation
of a primitive homogeneous solution gives a nonzero scalar.

\emph{The cyclotomic scalar group.} Identify $\Fq[t]$ with $A$
by $t\mapsto\theta$ for the Carlitz action. Over
$K'=\Fbar(\theta,t_2,\ldots,t_{D_F})$, a simple linear factor of
$\mathfrak p(\theta)$ is an Eisenstein place for
$C_{\mathfrak p}(X)/X$ by the prime congruence in
Appendix~\ref{app:bm}, Arithmetic inputs. A nonzero root has
degree $q^m-1$ and generates all of $C[\mathfrak p]$ as an
$A$-module. Thus the Galois action is the full scalar group
$(A/\mathfrak p)^\times$. Since $[F^c:K']\le e$, its image
over $F^c$ has index at most $e$.

Separately, any torsion point $x\in F$ is algebraic over $k$,
so $[k(x):k]\le e[\kappa:\Fq]$ as in Lemma~\ref{lem:H-small}.
The all-moduli calculation in the same arithmetic paragraph of
Appendix~\ref{app:bm} gives $q^{\deg a}\le4(e[\kappa:\Fq])^2$ for
its exact monic order $a$. In particular $\deg a=O(\log_q(2e))$.

\begin{lemma}[full Kummer translations]
\label{lem:H-kummer}
For the $r$ selected coordinates, the group of translations of their
$\mathfrak p$-division points over the $\mathfrak p$-torsion field of $F^c$ is
$(A/\mathfrak p)^r$.
\end{lemma}

\begin{proof}
Put $L'=F^c(C[\mathfrak p])$, $D'=A/\mathfrak p$, and choose
$v_i$ with $C_{\mathfrak p}(v_i)=y_i$. Their differences under
Galois over $L'$ give an additive $\Fp$-subgroup of
$C[\mathfrak p]^r\simeq(D')^r$, stable by conjugation under
$G'=\mathrm{Gal}(L'/F^c)\subseteq(D')^\times$. Indeed the
division fields together with the torsion are splitting fields
of separable polynomials, and conjugation acts on differences
by the torsion action. For large $N$,
$|G'|\ge(q^m-1)/e>q^{m/2}-1$, larger than the unit group of
any proper subfield of $D'$. Thus $G'$ generates $D'$ as a
ring and the subgroup is a $D'$-space.

If it is proper, choose a nonzero annihilating row over $D'$,
with representatives $b_i\in A$. Then
$x_0=\sum_i C_{b_i}v_i$ is fixed by the translations, so
$x_0\in L'$ and $C_{\mathfrak p}x_0=Z:=\sum_i C_{b_i}y_i$.
Write $f_0(g)=gx_0-x_0\in C[\mathfrak p]$ for $g\in G'$.
Choose $c\ne1$ in $G'$. Since $G'$ is abelian the cocycle
identity gives $(c-1)f_0(g)=(g-1)f_0(c)$. Therefore for
$\delta=(c-1)^{-1}f_0(c)\in C[\mathfrak p]$ the point
$x=x_0-\delta$ lies in $F^c$ and satisfies $C_{\mathfrak p}x=Z$.
There is only one such point in $F^c$, since $c$ fixes no
nonzero $\mathfrak p$-torsion. As $Z\in F$ and $F^c/F$ is
Galois (a union of finite constant Galois extensions), uniqueness
gives $x\in F$.

Put $k_0=\lfloor(m-1)/r\rfloor$. On $u\in D'$ impose the
vanishing of the top $k_0$ coefficients of each standard
representative $b_i'$ of $ub_i\bmod\mathfrak p$. There are
$rk_0<m$ homogeneous $\Fq$-linear conditions, so take $u\ne0$
and lift it to $A$. Write $ub_i=b_i'+\mathfrak p d_i$. Then
\[
 x'=C_u x-\sum_i C_{d_i}y_i\in F,\qquad
 C_{\mathfrak p}x'=Z':=\sum_i C_{b_i'}y_i .
\]
The row is still nonzero modulo $\mathfrak p$ and
$\deg b_i'<m-k_0$ for its nonzero entries. Hence
\[
 \widehat h(x')\le q^{-k_0}r(D_FH+C_q)=q^{-\Omega(N^2)},
\]
where $m=N^2$, $1\le r\le n$ and $H=q^{o(N)}$.
Lemma~\ref{lem:H-small} gives a lower bound $q^{-o(N)}$
for a nontorsion point since $e=q^{o(N)}$. Thus $x'$ and
$Z'$ are torsion. The monic order of $Z'\in F$ has degree
$O(\log_q(2e))$ by the all-moduli bound above. Multiplying
the row by that order yields a nonzero exact relation with
coefficient degrees less than $3N^2$, contrary to selection.
\end{proof}

\subsection{The joint slice and the contradiction}

For each selected coordinate take the value at $b$ of an
inhomogeneous $G$ as above, giving a tuple $f$. Use the same
nonzero homogeneous value $\omega$ for all coordinates. The
division point for $+y_i$ is the negative of the corresponding
top coefficient.
Since $b$ is fixed by
$q^m$ and $m\mid\ell$, $H_\ell(b,f+\omega z)=f^{[q^\ell]}+\omega^{[q^\ell]}z$ and
$f^{[q^m]}=H_m(b,f)$, with the corresponding homogeneous equation for $\omega$.
Put $Z_i=\omega^{-1}(U_i-f)$; Lemma~\ref{lem:H-aux} becomes $Z_0=Z_1^{[q^\ell]}$.
Choose affine-linear equations over $\Fbar$ cutting $Z_1$ in a nonempty finite
set and an isolated point $z_1$ of the slice; then $z_0=z_1^{[q^\ell]}$ lies in
the corresponding slice of $Z_0$.

\begin{lemma}[joint slice]
\label{lem:H-slice}
The coordinates of $z_1$ lie in $\Fbar$.
\end{lemma}

\begin{proof}
Work over the generic point of a geometric component $Y^0$ of $Y$, with $F$
embedded in $\overline F\supseteq\Fbar(Y^0)$.  Form one algebraic set over $\Fbar$
in the variables $p$ (on $Y^0$), $f,\omega,z_0,z_1$ and the two outputs
$u_0,u_1$, imposing $(p,b,u_i)\in\overline V_i$ (the absolute models),
$u_i=f+\omega z_i$, the $m$-step equations for $f$ and $\omega$, and the slice
equations on $z_1$ and their powered forms on $z_0$; do \emph{not} impose
$z_0=z_1^{[q^\ell]}$.  All conditions have degree $q^{O(m+N)}$.  Over the generic
$p$ the selected tuple is isolated in its fibre, because the $m$-step
equations express $q^m$-th powers affine-linearly, $\omega$ is invertible, and
the slices are finite.  So the locus $W$ of the selected tuple over $\Fbar$ is a
component of dimension $D_F$, of degree $q^{O(m+N)}$.  If a coordinate $u$ of $z_1$
were nonconstant on $W$, extend it to a transcendence basis $u,u_2,\dots,u_{D_F}$ of
coordinates; the matching coordinate of $z_0$ is $u'=u^{q^\ell}$ on $W$, and
$X^{q^\ell}-u'$ is irreducible over $\Fbar(u',u_2,\dots,u_{D_F})$.
The degree bound for the projection of $W$ over $\Fbar$ to
$(u',u_2,\dots,u_{D_F},u)$ gives $q^\ell\le\deg W=q^{O(m+N)}$,
false for $\ell=N^4$, $m=N^2$.
\end{proof}

Thus $z_1\in\Fbar^r$ is fixed over $F^c$. Over
$F^c(C[\mathfrak p])$ the homogeneous value $\omega$ is fixed,
and Lemma~\ref{lem:H-kummer} and the evaluation isomorphism
give every translation of $f$ by $\omega\mathbb F_{q^m}^{\,r}$.
The minus sign on division points permutes this same grid.
Since $U_1$ is defined over $F^c$ and contains $f+\omega z_1$,
it contains $f+\omega z_1+\omega\mathbb F_{q^m}^{\,r}$.
But $U_1$ is contained in
the zero set of a nonzero polynomial of degree $q^{O(N)}<q^m$
(Lemma~\ref{lem:H-aux}), which cannot vanish on such a grid.  This contradiction
shows $e_{Y_0}\ge n$, hence $d_0\ge n+h\ge n$, and proves
Theorem~\ref{thm:vadic}.  \qed

\emph{Remarks on the inputs.}  The fields to which the cited statements are
applied are the finite field $\kappa$, its algebraic closure, function fields
over them, and finite extensions of the complete discretely valued fields
$K_0$ and $E_0$; Weil's bound is not needed for the case treated here, where
the coefficient curve is the line.  Nothing in the argument requires $q\ge3$ or
excludes a degree of $P$.

\section{Proof of \texorpdfstring{Theorem~\ref{thm:bm}}{Theorem 4}}
\label{app:bm}

Throughout this appendix $\log=\log_q$, $|\theta|_\infty=q$ and
$|a|=q^{\deg a}$ for $0\ne a\in A$, with $|0|=0$. Fields of
definition contain $k$. Curves are irreducible over the indicated
algebraically closed field, as in Theorem~\ref{thm:bm}. A curve
$Y\subseteq\Ga^m$ is \emph{free} if no nonzero row $a\in A^m$
makes $[a]|_Y$ constant.

\subsection{Reductions}

Let $W=\{a\in A^n:[a]|_X\text{ is constant}\}$.  It is saturated: if $[ca]|_X$
is constant with $c\ne0$, the irreducible image of $[a]$ lies in a finite fibre
of $C_c$.  By the Smith form there is $g\in\GL_n(A)$ with $[g]X=Y\times\{c\}$,
$Y\subseteq\Ga^m$ free, $c\in K^{n-m}$; under the hypothesis of
Theorem~\ref{thm:bm} the $c_j$ are independent modulo torsion, so the projection
$R_{(y,c)}\to A^m$ is injective, and the case $m=1$ is empty.  Multiplying by
annihilators of torsion values, it suffices to bound the points $y\in Y(K)$ with
\begin{equation}\label{eq:I-rel}
  [a_\ell]y+[\beta_\ell]c=0\qquad(\ell=1,2),\qquad a_1,a_2\text{ independent}.
\end{equation}
If $Y,c$ are defined over $E\supseteq k$, the first equation
cuts out a finite $E$-scheme on $Y$, since $a_1\ne0$ and $Y$
is free. In particular every such $y$ is algebraic over $E$.

\emph{Uniform inseparability.}  By Theorem~\ref{thm:contact} with $M=1$ and
the formal identity $[a](Y-Y(P))=\eC(\sum_ia_i\Lambda_i)$, there are a finite set
$\Sigma_Y$, containing the singular points of $Y$ and the points outside the
fixed \'etale charts, and an $N_0$ with
$\ord_P([a]Y-[a]Y(P))\le N_0$ for all $P\notin\Sigma_Y$ and $0\ne a\in A^m$.
For a field of definition $E_0\supseteq k$ of $Y,c$ and a
solution $y\notin\Sigma_Y$, the local length of this first cut
at $y$ after geometric base change is its order, hence at most
$N_0$. It is a multiple of $[E_0(y):E_0]_{\rm insep}$, since
each residue-field factor of a composition series contributes that
length at each geometric conjugate. Thus
$[E_0(y):E_0]_{\rm insep}\le N_0$.

\subsection{Coarsened heights and the negative end}

We use two height settings: on $\kbar$ the height $h$ with $h(\theta)=1$
(\emph{absolute}), and on $\overline{K(s)}$, $K$ algebraically closed and $s$
transcendental, the height $h_s$ with $h_s(s)=1$, $h_s(K)=0$
(\emph{relative}); $h(y)=\max_ih(y_i)$ for tuples.  Along a sequence of points
with heights $H\to\infty$, let $\Omega$ be the ultraproduct over a nonprincipal
ultrafilter and $F=\{z\in\Omega:h(z)=o(H)\}$; $F$ is an algebraically closed
field containing every fixed element.

\begin{lemma}[coefficient degrees]
\label{lem:I-coef}
Let $L\subseteq\Omega$ be a function field of one variable over $F$ with smooth
projective model $\mathcal D$, $t\in L$ with $h(t)\ge cH$, and $v\in\Omega^b$ with
a unique $L$-linear relation up to scaling, with coefficient vector
$f\in\mathbb P^{b-1}(L)$, and $h([v])\le CH+o(H)$.  Then $\deg(f\colon\mathcal
D\to\mathbb P^{b-1})$ is bounded in terms of $b,\mathcal D,t,C,c$.
\end{lemma}

\begin{proof}
Let $0\to S\to\mathcal O^b\to f^*\mathcal O(1)\to0$; $\deg S^\vee=\deg f$.  Take
$m_0>C/c$.  If $\deg f>(b-1)(m_0\deg(t)_\infty+g(\mathcal D)-1)$, Riemann--Roch gives
a nonzero section $u$ of $S^\vee(-m_0(t)_\infty)$, so $u$ and $t^{m_0}u$ are
sections of $S^\vee$, and $u(v)\ne0$ by uniqueness of the relation.  For
finitely many sections $u_i$ of $S^\vee$, each $u_i(v)$ satisfies an integral
equation $z^d+\sum_jU_j(v)z^{d-j}=0$ with $U_j$ homogeneous of degree $j$ over
$F$ (the image of the graph of $u_i$ in $\Aff^b\times\Aff^1$ is a closed cone
missing $(0,1)$, by properness), so the root bound gives
$h([u_1(v):\dots:u_l(v)])\le h([v])+o(H)$.  With $u,t^{m_0}u$ this gives
$m_0h(t)\le h([v])+o(H)$, a contradiction.
\end{proof}

Let $\mathcal G$ and $g_j$ be as in Section~\ref{subsec:bm}, and $G_N(y)=
\sum_{1\le j\le N}g_jy^{q^{-j}}$, $G_0=0$.

\begin{lemma}[negative tail]
\label{lem:I-tail}
Let $y$ be a generic point over $F$ of a free curve, $h(y)=H$, let
$a_1,\dots,a_r\in F^m$ be independent rows, and let $Z_1,\dots,Z_r\in\Omega$ be
algebraically dependent over $L=F(y)$.  Then the bounds
$h\bigl((Z_\ell-\sum_ia_{\ell i}G_N(y_i))^{q^N}\bigr)\le CH+o(H)$ for every fixed
$N$ and $\ell\le r$, with $C$ independent of $N$, cannot all hold.
\end{lemma}

\begin{proof}
Put $w_{\ell,N}=(Z_\ell-\sum_ia_{\ell i}G_N(y_i))^{q^N}$.  Then
\[
  w_{N+1}=w_N^{[q]}-d_{N+1},\qquad
  d_{\ell,N+1}=\textstyle\sum_i(a_{\ell i}g_{N+1})^{q^{N+1}}y_i .
\]
Let
$P_N$ be the monic element with least leading monomial, for a fixed graded
order, of the ideal of relations of $w_N$ over $L$; it is unique.  Since
$P_N^{[q]}(X+d_{N+1})$ is a relation at stage $N+1$ with the same leading
monomial, the leading monomials decrease and stabilize, and from some $N_*$ on
$P_{N+1}(X)=P_N^{[q]}(X+d_{N+1})$.  The monomial column up to the leading
monomial has a unique relation over $L$ and projective height $O(H)$, so by
Lemma~\ref{lem:I-coef}, with $t$ a coordinate of height $H$, the coefficients of
the $P_N$ have pole degrees bounded uniformly in $N$.  Let $X^\beta$ be the
largest monomial with nonzero coefficient in $P(X+U)-P(X)$; its index is the
same for all $N\ge N_*$.  The coefficients above $\beta$ satisfy
$f_{N+1,\alpha}=f_{N,\alpha}^q$ with bounded pole degree, so they lie in $F$, and
the coefficient at $\beta$ of the difference is a nonzero additive form
$\sum_{\ell,h}\gamma_{\ell h}^{q^N}U_\ell^{p^h}$ with all $\gamma_{\ell h}$ in
$F$.  Taking the
coefficient $f_N$ of $X^\beta$ and unwinding,
\[
  f_N^{q^{-N}}=f_{N_*}^{q^{-N_*}}+\sum_{\ell,h,i}\gamma_{\ell h}a_{\ell i}^{p^h}
  \sum_{j=N_*+1}^Ng_j^{p^h}y_i^{p^hq^{-j}} .
\]
The left side has principal parts with exponents of absolute value
$O(q^{-N})$; letting $N\to\infty$ coefficient by coefficient, all sufficiently
negative chain coefficients of $\sum_iP_i(\mathcal Gy_i)$, with
$P_i(U)=\sum_{\ell,h}\gamma_{\ell h}a_{\ell i}^{p^h}U^{p^h}$, vanish.  This row is
nonzero, as the rows $a_\ell^{[p^h]}$ are independent, and
Lemma~\ref{lem:twoended}(2) is contradicted.
\end{proof}

\subsection{The translated height theorem}

\begin{theorem}\label{thm:I-height}
Let $Y$ be free, $c$ fixed, and $y$ satisfy~\eqref{eq:I-rel}.  In the absolute
setting, if the entries of $a_1,a_2,\beta_1,\beta_2$ have degree at most $d$, then
$h(y)\le C_{Y,c}(1+d)$.  In the relative setting $h_s(y)\le C_{Y,c,s}$,
independently of $d$.
\end{theorem}

\begin{proof}
Suppose not: in the absolute case take $H=h(y)\to\infty$ with $d=o(H)$, in the
relative case $h_s(y)=H\to\infty$.  The data are defined over a finite extension
$E_0$ of $\Fq(\theta,s_1,\dots,s_l)$, and off $\Sigma_Y$ the inseparable degrees of
$E_0(y)$ over $\Fq(\theta,s_1,\dots,s_l)$ are bounded; let $P_0$ be a power of $p$
bounding them.  After adjoining $P_0$-th roots of the generators all point fields
are separable over the root field.  Put $\eta=\theta^{1/P_0}$ and apply the Hasse
substitution $\eta\mapsto\eta+T$, $s_i^{1/P_0}\mapsto s_i^{1/P_0}$, extended to the
separable closure; then $\theta'=\theta+T^{P_0}$.  In $\Omega$, $y$ is a generic
point of $Y_F$ and the row entries lie in $F$.  For $a\in A$ let $C_a^\bullet$ be
the $\theta$-derivative of the coefficients of $C_a$.  With $z=(y,c)$ and
$r_\ell=(a_\ell,\beta_\ell)$, subtracting~\eqref{eq:I-rel} from its substitution and
applying the formal logarithm $\lambda$ gives
$\sum_jr_{\ell j}\lambda(z_j'-z_j)\equiv0\bmod T^{P_0}$ and
\[
  Z_\ell:=[T^{P_0}]\sum_jr_{\ell j}\lambda(z_j'-z_j)=-\sum_jC^\bullet_{r_{\ell j}}(z_j),
\]
the whole sum being retained.  With a separating coordinate $t$ on $Y$ and
$t'-t=\sum_{j\le P_0}\delta_jT^j\bmod T^{P_0+1}$, both expressions are
$B_\ell(T,U)|_{U=\sum\delta_jT^j}$ with $B_\ell\in F(y)[[T,U]]$; if $j$ is the first
index with $\delta_j$ transcendental over $L=F(y)$, substituting
$U=\sum_{i<j}\delta_iT^i+T^jV$ shows inductively that the coefficients below order
$P_0$ vanish identically in $V$, so $Z_1,Z_2$ lie in an extension of $L$ of
transcendence degree at most one, and are algebraically dependent over $L$.

In the skew Laurent ring in $\tau^{-1}$, $\mathcal GC_\theta=\theta\mathcal G+1$, and by
induction $\mathcal GC_a=a\mathcal G+C_a^\bullet$.  Truncating at $N+d$ and applying it
to~\eqref{eq:I-rel},
\[
  Z_\ell-\sum_ia_{\ell i}G_N(y_i)=\sum_j\beta_{\ell j}G_N(c_j)+E_{\ell,N},
\]
with each summand of $E_{\ell,N}$ of the form $g_j[r_{\ell v},i]^{q^{-j}}
z_v^{q^{i-j}}$, $j-i>N$, $j\le N+d$, where $[a,i]$ is the coefficient of $X^{q^i}$ in
$C_a$ and $\deg_\theta[a,i]\le(\deg a-i)q^i$.  These coefficients are integral at
finite places, of logarithmic size at most $N+2d+O(1)$ at infinity, and of
height $0$ in the relative setting; the ultrametric inequality gives
$h((Z_\ell-\sum_ia_{\ell i}G_N(y_i))^{q^N})\le mH+q^N(N+2d+C_c)$, resp.\
$mH+q^NC_c$.  For each fixed $N$ this is the hypothesis of
Lemma~\ref{lem:I-tail} with $C=m$, a contradiction.
\end{proof}

\subsection{The expanding-radius count}

Fix a free curve $Y\subseteq\Ga^m$ over $\kbar$, embedded in $\Ci$, and put
$\mathcal L_R(Y)=\{u\in\Ci^m:\|u\|\le R,\ \eC(u)\in Y\}$.

\begin{theorem}\label{thm:I-count}
There are $B,C$, depending on $Y$ and $q$, such that for $R\ge1$, $H_1\ge2$, two
independent linear forms $w_1,w_2$ of coefficient norm at most $1$, and
$|\gamma_i|\le R$, the number of $u\in\mathcal L_R(Y)$ with $w_i(u)+\gamma_i\in k$
and $h(w_i(u)+\gamma_i)\le\log H_1$ ($i=1,2$) is at most $B(2+R+\log H_1)^C$.
\end{theorem}

\begin{proof}
\emph{A finite cover.} At $r=q^a$ with $a$ a positive integer,
$\log\|\eC\|_r=\max_{i\ge0}q^i(a-i)$ lies between $r/q$
and $O(r)$, by taking $i=a-1$ for the lower bound. Its last
maximizing index gives Weierstrass degree $d_r\le r$.
Choose a linear projection avoiding the finitely many points at
infinity of the projective closure in its centre, with nonzero
differential at the generic point. Both conditions are open and
nonempty, since the coordinates generate the function field over
the perfect field $\kbar$. The projection is finite and generically
separable. Translate a value outside the branch and singular images
to zero, obtaining an affine linear coordinate $t$ with \'etale
zero fibre. The coordinate ring is finite torsion-free, hence free
of some rank $d_Y$ over $\kbar[t]$.

Choose $S\ge q$ a power of $q$ with $\log S=O_Y(R+1)$ such that
$|t(\eC(u))|\le S/q$ for the points counted, using the exponential
bound at the next larger power of $q$. The multiplication matrices
of $Y_i$ in a fixed basis have polynomial entries in $t$. Their
norms for $|t|\le S$ are at most $C_Y S^{C_Y}$, so we can choose
$r=q^a\ge R$ as above with $r=O_Y(R+1)$ and
$\|\eC\|_r\ge C_Y S^{C_Y}$. First over the disc
$|x|\le\|\eC\|_r$ apply Weierstrass preparation and division
\cite[5.2.2/1 and 5.2.1/2]{BGR84} to $\eC(U)-x$ in $|U|\le r$.
After scaling, the last maximal coefficient is a unit and all
higher coefficients have norm less than one. This gives a free
algebra of rank $d_r$. Base change along $x=Y_i$ for each $i$
and tensor over the curve algebra above $|t|\le S$. The resulting
$\mathcal A$ is finite free over $\Ci\langle t/S\rangle$ of rank
$N=d_Yd_r^m\le C_Y(R+1)^m$, and includes all the points counted.

\emph{A zero bound.}  For a nonzero polynomial $P$ of degree at most $M$ and
coefficient norm $1$, let $\mathcal N_P$ be the norm of $P$ on $\mathcal A$; then
$\log\|\mathcal N_P\|_S\le NM\log r$.  At the fibre $t=0$, the exponential lifts
through a point $u^0$ are $u^0+\Lambda(t)$, $\Lambda_i(t)=\lambda(Y_i(t)-Y_i(0))$,
on a fixed disc of radius $\rho$.  By Theorem~\ref{thm:contact}, the matrix of
coefficients of the monomials $\Lambda^\alpha$, $|\alpha|\le M$, in orders up to
$C(M+1)^C$ has full rank. All entries belong to a fixed finite
extension of $k$. Indeed
the finitely many \'etale branches at zero use the fixed implicit
equations of Appendix~\ref{app:contact}. Through order $J$ their
jets have denominators and numerator degrees $O_Y(J+1)$ in those
fixed data, by the Taylor recursion there. In the logarithm only
$q^i\le J$ occur and their coefficients have height $O_q(q^i)$.
Using common denominators, products of at most $M$ series through
$J=C(M+1)^C$ and the minors of this matrix thus have polynomial
height in $M$. A nonzero full minor has absolute value at least
$q^{-C(M+1)^C}$ by the product formula. Cramer's rule, absorbing
the fixed radius factor $\min(1,\rho)^J$, gives
$\|Q(\Lambda)\|_\rho\ge q^{-C(M+1)^C}\|Q\|$ for all $Q$ of
degree at most $M$, even with coefficients in $\Ci$.
Take $\rho\le1$ small enough for all the inverse increments.
Translation by $u^0$ loses at most $r^M$ in this lower bound,
by applying the inverse translation. The branches split on this
disc since $\eC$ is additive with derivative one and the same
small inverse increment works for every lift. Multiplying the $N$
branch bounds gives
$\log\|\mathcal N_P\|_\rho\ge-N(C(M+1)^C+M\log r)$.
At a zero of the norm the order is the length of the cokernel
of multiplication by $P$ over the local discrete valuation ring,
by invariant factors. This is at least the number of distinct
vanishing points in that fibre, by reduction to the residue field.
The Newton polygon between $S/q$ and $S$ therefore bounds the
number of $u\in\mathcal L_R(Y)$ with $P(u)=0$ by
$C_Y(2+M+R)^{C_Y}$.

For the interpolation step, compare Binyamini and Kato
\cite[Proposition~4.3.3, p.~1613]{BK25} on hypersurface containment for
bounded-height observations in normalized rigid-analytic families.
Here interpolation and the zero count on the cover together bound the
number of lifts on expanding discs with two independent affine
observations of bounded height.

\emph{Interpolation.}  Put $f_i=w_i+\gamma_i$ and $L_M=\binom{M+2}2$.  If $L_M$ of
the points had a nonzero determinant $\Delta$ of the monomials of degree at most
$M$ in $f_1,f_2$, clearing denominators gives $|\Delta|\ge H_1^{-2ML_M}$.  Let
$\mathcal V_j$ be the subspace of polynomials in two variables
of degree at most $M$ whose substitution at
$(f_1,f_2)$ lies in $(t/S)^j\mathcal A$. Then
$\operatorname{codim}\mathcal V_j\le jN$. Choose a basis adapted
to the descending flag with integral coefficients and determinant
of absolute value one. Indeed start in the smallest nonzero space
of the finite flag needed, normalize a vector at a maximal
coordinate, clear its unit pivot in all larger spaces and continue
in the complementary coordinates. Thus the determinant norm is
unchanged. If a basis vector gives $(t/S)^j g$, on the boundary
$|t|=S$ all values of $g$ have norm at most $r^M$ since
$|f_i|\le r$. The coefficients of its multiplication
characteristic polynomial in degree $N-i$ are bounded there by
$r^{Mi}$ and hence on the whole disc by the maximum principle.
The root bound gives $|g|\le r^M$, so the original vector costs
at most $r^M q^{-j}$ on $|t|\le S/q$. The available orders sum to
at least $\sum_{i=0}^{L_M-1}\lfloor i/N\rfloor\ge L_M^2/(4N)$
when $L_M\ge4N$, by grouping in blocks of $N$. Thus
$|\Delta|\le r^{ML_M}q^{-L_M^2/(4N)}$, contradicting the lower
bound for $M\ge16N(1+\log r+2\log H_1)$. All such determinants
therefore vanish. The evaluation rows have rank less than $L_M$
even if there are fewer than $L_M$ points, so some nonzero
polynomial of degree at most $M$ in two variables vanishes at all projected
points, and its composition with $f_1,f_2$ is a nonzero polynomial in $u$; the
zero bound applies, with $M$ polynomial in $2+R+\log H_1$.
\end{proof}

\subsection{Arithmetic inputs}

For $x\in\kbar$ let $\widehat h(x)=\lim_{j\to\infty}
q^{-j}h(C_{\theta^j}x)$. At finite places $\log^+|x|_v$ scales
by $q$ under $C_\theta$. At infinity with $|\theta|_v=q$,
$s=\log^+|x|_v>1/(q-1)$ gives exact escape, and otherwise
both $qs$ and $\log^+|C_\theta x|_v$ are at most $q/(q-1)$.
Telescoping gives existence and $|h-\widehat h|\le q/(q-1)^2$.
Commuting $C_a$ with the iterates and using
$h(C_a z)=|a|h(z)+O_a(1)$ for fixed $a\ne0$ (leading term
dominance outside a bounded disc at each bad place) gives
$\widehat h(C_ax)=|a|\widehat h(x)$. Additivity of the iterates
gives $\widehat h(x+y)\le\widehat h(x)+\widehat h(y)$.
By the finite-place formula a non-integral $x$ of degree
$D$ has $\widehat h(x)\ge1/D$.

For a monic irreducible $P$ of degree $l$ one has
$C_P(X)\equiv X^{q^l}\pmod P$. Indeed for $0\le i<l$ the
coefficient $[P,i]$ is the divided difference of $P$ at
$\theta,\theta^q,\ldots,\theta^{q^i}$, by the recursion
$[\theta a,i]=\theta^{q^i}[a,i]+[a,i-1]$ with $[a,-1]=0$.
The nodes are distinct roots modulo $P$, and the top coefficient
is one. In particular $C_P(X)/X$ is Eisenstein at $P$.

We recall the all-moduli degree calculation
\cite[Proposition~12.4 and Theorem~12.8]{Ros02}.
For monic $a$ of positive degree a point $x$ of exact order $a$
generates $C[a]\simeq A/(a)$ by cardinality, since $C_a$ has
degree $|a|$ and derivative $a$. For $P^j\Vert a$,
$C_{a/P^j}x$ has exact order $P^j$ and satisfies the monic
Eisenstein equation
\[
 \left.(C_P(Z)/Z)\right|_{Z=C_{P^{j-1}}(X)}=0
\]
of degree $|P|^{j-1}(|P|-1)$. It stays Eisenstein at any place
over $P$ after adjoining torsion of order prime to $P$, since
those monic division polynomials have unit derivative there and
their splitting fields are unramified there by Hensel lifting over
the unramified extension splitting the reductions. Adjoining the
prime-power components successively and using B\'ezout in $A$
to recover $x$ gives
\[
 [k(x):k]=\Phi(a)=|(A/a)^\times|.
\]
The factor of $\Phi(a)^2/|a|$ at $P^j\Vert a$ is
$|P|^{j-2}(|P|-1)^2$, at least one except for $|P|=2$, $j=1$,
when it is $1/2$. There are at most two such primes. Thus
$|a|\le4[k(x):k]^2$, also for $x=0$ of order $1$.

\begin{lemma}[a polynomial Lehmer bound]
\label{lem:I-lehmer}
If $x\in\kbar$ is not torsion and $D=[k(x):k]$, then
$\widehat h(x)\ge1/(8192q^2D^5)$.
\end{lemma}

\begin{proof}
We may assume $x$ integral over $A$.  Let $x_1,\dots,x_s$ be its conjugates,
$D=sd_i$, and $F(X)=\prod_j(X-x_j)^{d_i}\in A[X]$.  Put
$t_0=\lceil16q/(q-1)\rceil$, $T=d_it_0$, $L=4t_0D^2$ and take
the least positive $l$ with $q^l\ge2lL$. At most
$\sum_{j=1}^{\lfloor l/2\rfloor}q^j\le q^l/2$ elements of
$\mathbb F_{q^l}$ have smaller degree (for $l=1$ the sum is
empty, for $l=2,3$ use $q\le q^l/2$, and for $l\ge4$ use
$2q^{\lfloor l/2\rfloor}$). Choose $L$ monic irreducibles of
degree $l$ as $\mathcal P$. For distinct labels
$P,Q\in\mathcal P\cup\{1\}$ an equality $C_Px_j=C_Qx_i$,
iterated under a conjugation taking $x_j$ to $x_i$ around its
cycle of length $b$, gives $C_{P^b-Q^b}x_j=0$, impossible.
For equal prime labels distinct conjugates would differ by
nonzero $P$-torsion, of degree $q^l-1>D^2$. Hence the original
nodes $x_j$ with multiplicity $T$ and the $C_Px_j$,
$P\in\mathcal P$, with multiplicity one are distinct as labelled.
Use their confluent Vandermonde determinant $\Delta$, with Hasse
derivatives, in the monic basis
$f_r=\prod_{v\le I}C_{\theta^v}(X)^{d_v}$, $r=\sum d_vq^v$, $I=\lfloor\log N\rfloor$,
$N=s(T+L)$; it is a nonzero integral element.  Since $F(C_Px_j)\equiv
F(x_j)^{q^l}=0\bmod P$, the cross factors between $C_Px_j$ and the original nodes
have product $F(C_Px_j)^{t_0}$ up to sign, and the normalized finite-place
vanishing of $\Delta$ is at least $Lst_0l$. At each infinite
place the disc of radius $q^{-I}$ about $z$ maps under
$C_{\theta^v}$ for $0\le v\le I$ into the unit disc about
$C_{\theta^v}z$, by iteration. The Hasse coefficient of order
$\nu$ thus costs at most $\nu I$ plus the logarithm of the
Gauss bound for the basis element. If $\widehat h_w$ denotes
the local escape rate, each digit factor costs at most
$q^v\widehat h_w(z)+1/(q-1)$ by the escape threshold above.
Since $\sum d_vq^v<N$ and $\sum d_v\le(q-1)(I+1)$, after
summing the normalized infinite-place contributions a column costs
at most $\nu I+qN\widehat h(z)+(I+1)q/(q-1)$. Applying the
product formula and dividing by $s$ gives
$qN(T+Lq^l)\widehat h(x)\ge Lt_0l-(T+L)(I+1)\frac q{q-1}-IT^2/2$; with
$T\le L$, $N\le2sL$, $I+1\le2l$, the two subtracted terms are each at most
$Lt_0l/4$, and $q^l\le2qlL$, so $\widehat h(x)\ge t_0l/(8qsLq^l)\ge
1/(8192q^2D^5)$.
\end{proof}

\begin{lemma}[short relations]
\label{lem:I-short}
Let $z_1,\dots,z_n\in E$, $[E:k]=D_E$, $\widehat h(z_i)\le H_0$, and let $s$ be the
rank of $\sum_iC_A(z_i)$ modulo torsion.  There are $n-s$ independent exact
relations among the $z_i$ with coefficients of degree at most
$sJ+1+\lceil\log(4D_E^2)\rceil$, where
$J=\lceil\log((s+1)(H_0+1)8192q^2D_E^5)\rceil$.
\end{lemma}

\begin{proof}
Choose $s$ independent generators and add one more.  With $l=sJ+1$ and $j=l+J$,
the $q^{l(s+1)}$ combinations with coefficients of degree less than $l$ collide
modulo $C_{\theta^j}$ of the module modulo torsion, which has $q^{js}$ classes; the
difference is $C_{\theta^j}\gamma$ up to torsion, and $\widehat h(\gamma)\le
(s+1)q^{l-1-j}H_0<1/(8192q^2D_E^5)$ forces $\gamma$ torsion by
Lemma~\ref{lem:I-lehmer}. The resulting torsion difference belongs
to $E$, so its annihilator has norm at most $4D_E^2$ by the
preceding calculation. Multiplying through gives an exact relation.
The added entry has nonzero coefficient by independence of the first
$s$ modulo torsion. Repeating for each omitted generator yields
$n-s$ independent rows, each with its own nonzero extra entry.
\end{proof}

\emph{Height bound over $\kbar$.}  If $Y,c$ are defined over a finite $K_0/k$ and
$y$ satisfies~\eqref{eq:I-rel}, with $D=[k(y):k]$, Lemma~\ref{lem:I-short} in
$K_0(y)$ and the injectivity of the projection give two relations with
independent moving parts and $d\le C_{Y,c}(1+\log(2D)+\log(1+h(y)))$, and
Theorem~\ref{thm:I-height} gives
\begin{equation}\label{eq:I-HT}
  h(y)\le C_{Y,c}(1+\log(2D)).
\end{equation}

\subsection{The theorem over \texorpdfstring{$\kbar$}{the algebraic closure of k}}

Take $u=0$ for $x=0$. For $0\ne x\in\Ci$ the Newton polygon
gives $\eC(u)=x$ with $|u|\le q^2\max(1,\log|x|)$, by the
Gauss lower bound above at the first $q^a$, $a\ge1$, with
$q^{a-1}\ge\max(1,\log|x|)$. Recall that
$\ker\eC=A\pit$ \cite[\S\S1.2.1--1.2.2]{Pap08}.
Let $y$ satisfy~\eqref{eq:I-rel} off $\Sigma_Y$ and put $H=h(y)$,
$D=[k(y):k]$. Average over all $k$-embeddings
$\sigma\colon K_0(y)\to\Ci$. The mean of
$\log^+\|\sigma y\|$ is at most $\sum_i h(y_i)\le mH$,
since these are the infinite-place contributions with equal
inseparable multiplicities. Hence at least half have
$\log^+\|\sigma y\|\le2mH$, including the case $H=0$.
Partition now by restriction to $K_0$. Each restriction has
$[K_0(y):K_0]_{\rm sep}\ge D/([K_0:k]N_0)$ extensions by the
inseparability bound, distinct on $y$ within this class. Some
restriction $\iota$ thus gives at least $D/(2[K_0:k]N_0)$
distinct points on $\iota Y$ with logarithms $u^\sigma$ of
norm at most $R=q^2\max(1,2mH)$. Choose two relations
\eqref{eq:I-rel} of degree $d=O(1+\log(2D))$ as above.
Since all these embeddings agree on $c$,
$a_\ell\cdot(u^\sigma-u^{\sigma_0})\in A\pit$; with
$w_\ell(u)=a_\ell\cdot u/(\theta^d\pit)$ and $\gamma_\ell=-w_\ell(u^{\sigma_0})$ the
forms are independent of norm at most one, $|\gamma_\ell|\le R$, and the values
lie in $k$ with height at most $d+\log R+1$.  By~\eqref{eq:I-HT},
$R+\log H_1=O(1+\log(2D))$ with $H_1=q^{d+1}\max(2,R)$, and
Theorem~\ref{thm:I-count}, applied to the finitely many conjugate curves, gives
$D\le C_{Y,c}(2+\log(2D))^{C_{Y,c}}$.  So $D$ is bounded, $h(y)$ is bounded
by~\eqref{eq:I-HT}, and by Northcott's finiteness (a point of degree $d$ with
primitive minimal polynomial $\sum a_i(\theta)X^i$ has $\max\deg a_i=d\,h(x)$, and
$\Fq$ is finite) the points are finitely many.  This proves Theorem~\ref{thm:bm}
for $K=\kbar$.

\subsection{Removing the algebraic-coefficient restriction}

Assume Theorem~\ref{thm:bm} over an algebraically closed field
$K\supseteq k$. We prove it over $\overline{K(s)}$, with $s$
transcendental over $K$. Make the reduction of Appendix~\ref{app:bm}
to~\eqref{eq:I-rel}. After a finite extension of $K(s)$ we may
define the data, the smooth projective model of the geometric curve
$Y$, the coordinate functions $Y_i$ on it, all their poles and
a local parameter at each pole. Indeed these objects and the
birational maps require only finitely many coefficients. We allow
inseparable extensions, and include also the finitely many Frobenius
roots used in the symbols of Appendix~\ref{app:twoended}. Write the
resulting field as $K(B)$ with $B/K$ a smooth projective curve.

Over a nonempty open $B^0\subset B$ take a smooth projective model
$\mathcal D\to B^0$ with geometrically integral curve fibres. To do
this, take a projective closure over the base, discard the image of
the nonsmooth locus by properness, and shrink for geometric
irreducibility \cite[Tag~0559]{Stacks}. Spread the marked points to
disjoint sections $P$ and the parameters to relative parameters $w$
along them. Shrink so that the $c_j$ are regular, the $Y_i$ are
regular away from the sections and near each section
\[
 Y_i=w^{-d_{iP}}U_{iP},\qquad d_{iP}=\ord_P^-Y_i,
\]
with $U_{iP}$ regular and a unit along $P$ when $d_{iP}>0$.
These are finitely many open conditions after removing the vertical
poles and the intersections of the sections. In particular the pole
orders persist, while the leading coefficients may vary.

For each section take the finitely many blocks $(\rho,r)$ of
Appendix~\ref{app:twoended} occurring in these principal parts.
In each block choose an $\Fq$-basis of the span of all coefficients
of the polynomials $S_{i,\rho,r}(T)$ in $K(B)[T]$. Make the basis
elements and the Laurent coefficients and roots used to form the
symbols regular on $B^0$. Remove also the zeros of every nonzero
$\Fq$-linear combination of the basis elements in each block.
There are only finitely many such combinations. The finite Laurent
jets specialize in the parameter $w$, and the roots specialize to
the required roots by uniqueness. Thus the chosen bases remain
independent and the matrices in these bases over $\Fq[T]$ are
unchanged. As $S(C_aY_i)=a(T)S(Y_i)$ and the change from principal
parts to symbols is triangular and invertible on each chain, the
kernel
\[
 W_P=\{a\in A^m:[a]Y\text{ is regular at }P\}
\]
is the same on every fibre, for rows of all degrees at once.
The intersection of these kernels is zero by generic freeness.
On each complete integral fibre absence of poles means constancy,
so $Y_b=(Y_{1,b},\ldots,Y_{m,b})$ is free there as well.

\emph{Finite sets on fibres.} Fix $b\in B^0(K)$.
In $M_b=\sum_j C_A(c_j(b))$ lift an $A$-basis of the free quotient
$M_b/(M_b)_{\rm tors}$ to a tuple $c^*(b)$, possibly empty.
Each $c_j(b)$ is a Carlitz combination of that tuple plus torsion.
The closure of the image of $(Y_b,c^*(b))$ away from the pole
sections is an irreducible curve. An identically zero row on it has
zero moving part by freeness, then zero constant part by the basis
property. At any finite specialization of~\eqref{eq:I-rel}, replacing
the constants as above gives two torsion-valued rows with unchanged
independent moving parts. The induction hypothesis therefore puts
the image in a finite set. Its inverse image $S_b$ off the sections
is finite too, since the map from the integral curve is nonconstant.

\emph{Contact for varying rows.} At $P_0\in S_b$ apply
Theorem~\ref{thm:contact} with $M=1$ to the regular germs of the
free tuple $Y_b$ on $\mathcal D_b$. This gives one $N(b,P_0)$ for
all $0\ne a\in A^m$ and all $\delta\in K$ such that
$[a]Y_b+\delta$ vanishes at $P_0$. Indeed the germ is then
\[
 [a](Y_b-Y_b(P_0))=
 \eC\left(\sum_i a_i\lambda(Y_{i,b}-Y_{i,b}(P_0))\right).
\]
The linear form is nonzero and $\eC$ preserves positive order.
Put $F_b=\sum_{P_0\in S_b}N(b,P_0)$.

At a pole section with $W_P\ne0$ choose an $A$-basis $r_1,\ldots,r_h$
of $W_P$ and put $f_j=[r_j]Y$. These functions are regular along
$P$ after shrinking and are free on the geometric generic fibre,
by independence of the rows and freeness of $Y$. By
Theorem~\ref{thm:contact} there, the columns of coefficients of
$\lambda(f_j-f_j(P))$ through some order $N_P$ in $w$ have rank
$h$. A nonzero maximal minor is an element of $K(B)$.
After shrinking, its finite jets specialize and it stays nonzero.
Writing $0\ne a\in W_P$ in this basis and applying the same formal
identity gives
\[
 \ord_{P_b}([a]Y_b-([a]Y_b)(P_b))\le N_P
\]
on every remaining fibre. Put $N_P=0$ if $W_P=0$, and set
$N_\infty=\max_P N_P$, $d_\infty=\max_{i,P}d_{iP}$.
All shrinkings and both maxima are independent of the point $y$.

\emph{Degree of a multisection.} Discard the finitely many geometric
points of $Y$ outside the open where the smooth model and $Y$ are
isomorphic. For a remaining solution set $E_y=K(B)(y)$,
$D_y=[E_y:K(B)]$, and let $B_y$ be the normalization of $B$ in
$E_y$. By Theorem~\ref{thm:I-height} in the relative setting,
\[
 \sum_{b'\in B_y}\ord^-_{b'}(y_i)=[E_y:K(s)]h_s(y_i)
 \le H_BD_y,\qquad H_B=[K(B):K(s)]C_{Y,c,s}.
\]
Let $Z$ be the reduced closure in $\mathcal D$ of the closed point
of the generic fibre determined by $y$. It is an integral curve
with function field $E_y$. It is proper over $B^0$ with finite
fibres, hence finite \cite[Tag~02LS]{Stacks}. Its normalization
is $B_y$ over $B^0$. For a parameter $u$ at $b\in B^0(K)$ put
$e_{b'}=\ord_{b'}u$. The finite map of normal curves has
$\sum_{b'\mid b}e_{b'}=D_y$, by freeness over the base discrete
valuation ring and residue fields $K$, also for inseparable maps.

At a point $P_0$ of $Z_b$ off the pole sections both relations
specialize, so $P_0\in S_b$. Put $R=\mathcal O_{Z,P_0}$ and let
$\widetilde R$ be its finite semilocal normalization. Then
\[
 \sum_{b'\mapsto P_0}e_{b'}
 =\dim_K\widetilde R/u\widetilde R=\dim_K R/uR
 \le\ord_{P_0}([a_1]Y_b+[\beta_1]c(b))\le N(b,P_0).
\]
Indeed multiplication by $u$ on $\widetilde R/R$ has kernel and
cokernel of equal finite length, and is injective on both rings.
The first relation vanishes on $Z$ near $P_0$ by integrality.
The quotient of the smooth fibre local ring by this specialized
relation thus surjects onto $R/uR$. This bounds the sum for all
branches there even when $Z$ is singular.

Now let $b'$ map to $P_b$ on a pole section. In the completed local
ring $K[[u,w]]$ write $e'=\ord_{b'}u$ and $v'=\ord_{b'}w>0$.
The latter is finite since $Z$ is generically off the section.
Some $d_{iP}>0$ has unit leading term, so
$\sum_i\ord^-_{b'}y_i\ge v'$. If $e'>d_\infty v'$, the differences
$Y_i(u,w)-Y_i(0,w)$ have branch order at least $e'-d_\infty v'$
by the displayed local expressions, and $c_j(u)-c_j(0)$ have
order at least $e'$. Carlitz polynomials have coefficients in $K$
and do not decrease positive order. Subtracting the first relation
on the branch therefore gives
\[
 \ord_{b'}\bigl([a_1]Y(0,w)+[\beta_1]c(b)\bigr)
 \ge e'-d_\infty v'>0.
\]
The Laurent series in $w$ here is nonzero by fibrewise freeness.
Substitution along the branch multiplies its order by $v'$.
Thus $0\ne a_1\in W_P$, the series vanishes at $P_b$, and the
pole contact estimate bounds its branch order by $N_Pv'$.
If $W_P=0$ this case is impossible. Including $e'\le d_\infty v'$
we obtain
\[
 e_{b'}\le(N_\infty+d_\infty)\sum_i\ord^-_{b'}y_i .
\]
Choose a finite $I\subset B^0(K)$ with
$|I|>(N_\infty+d_\infty)mH_B+1$. Summing over $I$ gives
\[
 \bigl(|I|-(N_\infty+d_\infty)mH_B\bigr)D_y
 \le\sum_{b\in I} F_b,\qquad D_y\le D_*:=1+\sum_{b\in I}F_b .
\]

\emph{Finiteness.} Both $[K(s,y):K(s)]\le [K(B):K(s)]D_*$
and the heights $h_s(y_i)$ are bounded. For each coordinate take
its primitive irreducible equation $F_i(s,Z)\in K[s,Z]$, unique up
to $K^\times$. Its $Z$-degree is the field degree of $y_i$ over
$K(s)$, and $\deg_sF_i=(\deg_ZF_i)h_s(y_i)$ by Gauss
multiplicativity applied to the linear factors with multiplicities
(the finite coefficient content is trivial). Fix a common bound
$B_1$ for both degrees.

Choose more than $2B_1^2+mH_BD_*$ further points $b\in B^0(K)$
with pairwise distinct finite values $s(b)$, possible since $K$ is
infinite and $B\to\mathbb P^1$ is finite and surjective. For each
$y$ choose one branch above each $b$ and record its image in $S_b$
or a single pole symbol. There are finitely many records. A pole
symbol costs at least one in the sum of the coordinate pole degrees,
so equal records have more than $2B_1^2$ common finite entries.
For each $i$ the two corresponding equations then have a common
finite root at each of these distinct $s$-values. Their resultant
in $Z$, of $s$-degree at most $2B_1^2$, vanishes identically.
By irreducibility and primitivity the equations agree up to
scalars. Thus each record permits only finitely many tuples of
roots, proving finiteness.

\emph{Induction.} Start with $\kbar$ as proved above and adjoin
one transcendental at a time, taking algebraic closures. Over an
arbitrary algebraically closed extension of $k$, the curve and the
reduced data descend to a finite extension of some
$k(s_1,\ldots,s_l)$. The first nonconstant cut in~\eqref{eq:I-rel}
puts every counted point over its algebraic closure, where the
induction applies. This proves Theorem~\ref{thm:bm}. \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:ccm}}{Theorem 3}}
\label{app:ccm}

Throughout, $k=\Fq(\theta)$, $A=\Fq[\theta]$, and $v=(P)$ with
$P\in A$ monic irreducible of degree $d$.  Fix embeddings
$\iota_\infty\colon\kbar\to\Ci$ and $\iota_v\colon\kbar\to\Cv$ over $k$;
relations ``over $\kbar$'' are vectors in $\kbar^m$, acting at each place
through its embedding.  Twists act on coefficients and fix $t$:
$f^{(i)}$ raises the coefficients of $f$ to the $q^i$-th power, and here
$\sigma f=f^{(-1)}$.  Put $\Delta=t-\theta$ and
$\mathcal L_i(t)=\prod_{j=1}^i(t-\theta^{q^j})$, so $\mathcal L_i(\theta)=L_i$
and $\mathcal L_i^{(-1)}=\Delta\mathcal L_{i-1}$ for $i\ge1$.

\subsection{The Anderson--Thakur column}
Let $D_i=\prod_{j=0}^{i-1}(\theta^{q^i}-\theta^{q^j})$,
$\Pi(m)=\prod_iD_i^{m_i}$ for $m=\sum_im_iq^i$ in base $q$,
$\Gamma_n=\Pi(n-1)$ and $\Gamma_{\mathbf s}=\prod_a\Gamma_{s_a}$.
Put $\mathrm{wt}(\varnothing)=0$ and $\Gamma_\varnothing=1$.
For the empty word both readings of $F_\varnothing$ below are $1$,
so Definition~\ref{def:J-value} gives $z^\diamond_{\varnothing,v}=1$. The star expansions and their
domain conditions below concern positive depth.
The
Anderson--Thakur polynomials $H_m\in A[t]$ are defined by
\begin{equation}\label{eq:J-AT}
  \sum_{m\ge0}\frac{H_m(t)}{\Pi(m)|_{\theta=t}}X^m
  =\Bigl(1-\sum_{j\ge0}\frac{\prod_{a=1}^j(t^{q^j}-\theta^{q^a})}
  {D_j|_{\theta=t}}X^{q^j}\Bigr)^{-1}.
\end{equation}
They satisfy, for $n\ge1$ and $j\ge0$,
\begin{equation}\label{eq:J-interp}
  H_{n-1}^{(j)}(\theta)=\Gamma_nL_j^{\,n}S_j(n),\qquad
  S_j(n)=\sum_{a\in A_+,\ \deg a=j}a^{-n}.
\end{equation}
The interpolation identity is \cite[(3.7.4), p.~186]{AT90},
in the notation of \cite[\S\S2.4.1--2.4.3]{AT09}
and \cite[arXiv v2, (5.1.4)]{CM21}.
We use a slight sharpening of \cite[(3.7.3)]{AT90}.
For $m\ge1$ each coefficient of $H_m$ has $\theta$-degree at most
$(m-1)q/(q-1)$. Indeed, a product contributing to $X^m$ in
\eqref{eq:J-AT} has $r\ge1$ factors with $\sum_i q^{j_i}=m$.
Its $\theta$-degree over $\Fq(t)$ is at most
$\sum_i q(q^{j_i}-1)/(q-1)=q(m-r)/(q-1)$.
The factor $\Pi(m)|_{\theta=t}$ is independent of $\theta$.

For an index $\mathbf s=(s_1,\dots,s_r)$ put
\begin{equation}\label{eq:J-F}
  F_{\mathbf s}(t)=\sum_{i_1>\dots>i_r\ge0}\ \prod_{a=1}^r
  \frac{H_{s_a-1}^{(i_a)}(t)}{\mathcal L_{i_a}(t)^{s_a}},\qquad F_\varnothing=1 .
\end{equation}
It has two readings: $F_{\mathbf s,\infty}$, the $\infty$-adic series,
which converges uniformly on $|t|<|\theta|^q$ (there
$|\mathcal L_i(t)|=|\theta|^{q(q^i-1)/(q-1)}$, and by the degree bound the
$a$-th factor of a term is at most
$|\theta|^{\frac q{q-1}(s_a-2q^{i_a})+O(1)}$ for $s_a\ge2$ and
$|\theta|^{-\frac q{q-1}(q^{i_a}-1)}$ for $s_a=1$),
and $F_{\mathbf s,*}\in k((1/t))$, the formal Laurent series at $t=\infty$
(each term has $1/t$-order at least $\sum_as_ai_a-\sum_a\deg_tH_{s_a-1}$).  For
a word $u$ of weight $a$ and a letter $m$, splitting according to whether
the last index is $0$ or positive gives, in both readings,
\begin{equation}\label{eq:J-rec}
  \sigma F_{um}=\Delta^{-(a+m)}F_{um}+H_{m-1}^{(-1)}\Delta^{-a}F_u ,
\end{equation}
and by \eqref{eq:J-interp}, $F_{\mathbf s,\infty}(\theta)=\Gamma_{\mathbf s}
\zeta_A(\mathbf s)$.  For a finite prefix-closed set $\mathcal I$ of
indices, the column $F=(F_u)_{u\in\mathcal I}$ satisfies
\begin{equation}\label{eq:J-sys}
  \sigma F=\mathsf A(t)F,\qquad \mathsf A=\mathsf B\,\mathrm{diag}_{u}
  (\Delta^{-\mathrm{wt}(u)}),
\end{equation}
with $\mathsf B$ lower unitriangular (for an order refining the prefix
order), polynomial, with $\mathsf B^{-1}$ polynomial.  Let
$\Omega(t)=(-\theta)^{-q/(q-1)}\prod_{i\ge1}(1-t/\theta^{q^i})$, so that
$\sigma\Omega=\Delta\Omega$ and $\Omega(\theta)\ne0$, and
$x=\Omega^{-1}$, $x(\theta)=-\pit$.  For $M\ge\max_u\mathrm{wt}(u)$,
$\Omega^MF_\infty$ is entire: in each term the factors $(t-\theta^{q^j})$
of the denominator, at most $M$ for each $j$, cancel against $\Omega^M$.

\subsection{Evaluation of formal series at the finite place}
Put $T=1/P(t)$ and $\Theta=1/P(\theta)$, so $|\Theta|_v>1$.  The ring
$R=\{f/P^a:\deg f\le ad\}$ of functions on $\mathbb P^1\smallsetminus V(P)$ is
free over $\Fq[T]$ on $e_0=1$, $e_j=t^j/P(t)$ ($1\le j<d$): division by $P$
gives spanning, and the orders $\mathrm{ord}_{1/t}(e_jT^n)=nd+o_j$
($o_0=0$, $o_j=d-j$) are distinct, which gives independence and shows that
$(g_j)\mapsto\sum_je_jg_j(T)$ is a bijection $\Cv[[T]]^d\to\Cv[[1/t]]$
without cancellation between monomials.  Write $e_ie_j=\sum_mc_{ijm}(T)e_m$,
$c_{ijm}\in\Fq[T]$.  Let $\mathcal O_v$ be the ring of entire power series in
$T$ over $\Cv$, $\mathcal E_v=\bigoplus_je_j\mathcal O_v\subset\Cv[[1/t]]$ (a
subring), with the norms $\|\sum e_jg_j\|_{R_0}=\max_j\sup_{|T|\le R_0}|g_j|$,
and $\mathrm{ev}_\theta(\sum_je_jg_j)=\sum_je_j(\theta)g_j(\Theta)$.  Since
$e_ie_j=\sum c_{ijm}e_m$ holds at $t=\theta$ (where $P(\theta)\ne0$) and
$T(\theta)=\Theta$, $\mathrm{ev}_\theta$ is a continuous ring homomorphism.
Let $V_v=\{g/h:g,h\in\mathcal E_v,\ \mathrm{ev}_\theta(h)\ne0\}\subset\Cv((1/t))$
and $(g/h)|_{v,\theta}=\mathrm{ev}_\theta(g)/\mathrm{ev}_\theta(h)$.

\begin{lemma}\label{lem:J-eval}
(1) $V_v$ is a ring, $|_{v,\theta}$ is a well defined ring homomorphism, and
$\kbar(t)_{(t-\theta)}\subseteq V_v$ (rational functions expanded at
$t=\infty$, coefficients through $\iota_v$) with $f|_{v,\theta}=f(\theta)$
there.  (2) Let $M,D\ge0$ and $l$ with $ld\ge D$.  If
$\tau=N(t)/\prod_{m=1}^n(t-\theta^{q^m})^{c_m}$ with $N\in\kbar[t]$ of degree
at most $D$, coefficients of absolute value at most $\eta$, and denominator multiplicities $c_m\in\{0,\ldots,M\}$,
then $\Omega_\Theta^MT^l\tau\in\mathcal E_v$ with
$\|\Omega_\Theta^MT^l\tau\|_{R_0}\le C(R_0)^{n+1}\eta$, where
$\Omega_\Theta(T)=(-\Theta)^{-q/(q-1)}\prod_{j\ge1}(1-T/\Theta^{q^j})$ and $C(R_0)$
depends only on $R_0,P,q,M,D,l$.  (3) If $(\tau_\alpha)$ is a countable family as
in (2), with common $M,D,l$, such that $C(R_0)^{n_\alpha+1}\eta_\alpha\to0$ for
every $R_0$ and $\mathrm{ord}_{1/t}\tau_\alpha\to\infty$, then
$f=\sum_\alpha\tau_\alpha\in V_v$ and $f|_{v,\theta}=\sum_\alpha\tau_\alpha(\theta)$.
\end{lemma}

\begin{proof}
(1) is the universal property of localization; for $f=n/m\in\kbar(t)$ with
$m(\theta)\ne0$, $nT^l,mT^l\in R\otimes\kbar\subseteq\mathcal E_v$ for large $l$,
with values $n(\theta)\Theta^l$, $m(\theta)\Theta^l\ne0$.  (2) For
$|c|\le1$ put $\kappa(c)=(P(t)-P(c))/(P(t)(t-c))$, an element of $R\otimes\Cv$.
In the basis $(e_j)$ its $e_0$-coefficient is a multiple of $T$
and its other coefficients are constants, with the scalar coefficients
of norm at most $1$. Thus $\|\kappa(c)\|_{R_0}\le\max(1,R_0)$.
Since $P(\theta)^{q^m}=P(\theta^{q^m})$, $(1-T/\Theta^{q^m})/(t-\theta^{q^m})=
\kappa(\theta^{q^m})$, and
$\Omega_\Theta^M\tau=(-\Theta)^{-\frac{Mq}{q-1}}N\prod_{m\le n}
\kappa(\theta^{q^m})^{c_m}(1-T/\Theta^{q^m})^{M-c_m}\prod_{m>n}(1-T/\Theta^{q^m})^M$.
The scalar products of the $(1-T/\Theta^{q^m})$ are entire and bounded on
$|T|\le R_0$ independently of $n$; $T^lN\in R\otimes\kbar$ has norm
$O_{R_0}(\eta)$; and each of the at most $Mn+4$ products in $\mathcal E_v$
costs a factor $\max(1,\max\sup|c_{ijm}|)$.  (3) The sum
$\sum\Omega_\Theta^MT^l\tau_\alpha$ converges in $\mathcal E_v$; its limit is
the formal sum, because Fr\'echet convergence controls each $T$-coefficient
and $\mathrm{ord}_{1/t}\to\infty$ makes each formal coefficient a finite sum.
Continuity of $\mathrm{ev}_\theta$ and (1) give the value.
\end{proof}

More generally, for signed integers $c_m\le M$ the conclusions
of parts (2) and (3) hold under the exact regularity condition
$\deg N\le ld+\sum_m c_m$ for each nonzero numerator. Indeed,
the cleared order at $1/t=0$ is $ld+\sum_m c_m-\deg N$ since
$\Omega_\Theta$ is a formal unit, so this condition is necessary
for (2). Move the negative powers into the numerator, obtaining
$N'$ of degree at most $ld+s$ with $s=\sum_m\max(c_m,0)\le Mn$.
Its coefficients still have norm at most $\eta$ since $|\theta|_v\le1$.
In the factorization in (2) with these nonnegative multiplicities
there are $s$ factors $\kappa(c)$. For a monomial $t^h$ of $N'$,
assign each of the $\max(0,h-ld)$ excess powers of $t$ to a
different such factor. Both $\kappa(c)$ and
$t\kappa(c)=1-P(c)T+c\kappa(c)$ have norm at most $\max(1,R_0)$.
The remaining factor $T^lt^{\min(h,ld)}$ ranges over a fixed
finite set in $R$. The same product estimate and the ultrametric
inequality give the bound of (2), and the proof of (3) is unchanged.

\emph{Star polylogarithms at $v$-integral points.}  For an index
$\mathbf s$ and $\mathbf z\in\kbar^r$ put
\[
  \mathrm{Li}^\star_{\mathbf s}(\mathbf z;t)=\sum_{i_1\ge\dots\ge i_r\ge0}
  \prod_az_a^{q^{i_a}}/\mathcal L_{i_a}(t)^{s_a},
\]
read in $\kbar((1/t))$.
In reversed order, $a_b=s_{r+1-b}$, $u_b=z_{r+1-b}$, $d_j=a_j+\dots+a_r$,
put $L=k(\mathbf z)$ with the place induced by $\iota_v$, and let
$\rho$ be the $t$-module on $\bigoplus_j\{X_j\in L[t]:\deg X_j<d_j\}$
given by $\rho_tX=tX-\mathcal D\mathbf x_1+E\mathbf x_1^{(1)}$, where
$\mathcal D=\mathrm{diag}(\Delta^{d_j})$, $\mathbf x_1$ is the column of
leading coefficients $X_{j,1}$ in $X_j=\sum_hX_{j,h}\Delta^{d_j-h}$, and
$E_{jk}=(-1)^{k-j}u_j\cdots u_{k-1}$ ($j\le k$).
Take $E_{jk}=0$ for $j>k$. In the expression $Ee_ru_r$ below,
$e_r$ denotes the last standard column of length $r$.
Put
$\mathscr L(X;t)=\sum_{i\ge0}B_iX^{(i)}$ with $B_0=1$,
$B_{i+1}=B_iE^{(i)}(\mathcal D^{(i+1)})^{-1}$.  Then
$\mathrm{ord}_{1/t}B_i\ge i$; $\mathscr L(\rho_tX)=t\mathscr L(X)-\mathcal
D\mathbf x_1$ (the twisted terms telescope); hence
$a(t)\mathscr L(X)=\mathscr L(\rho_aX)+\mathcal DR_{a,X}$ with $R_{a,X}$
polynomial, for $a\in\Fq[t]$; and for $X=Ee_ru_r$,
$\mathscr L(X;t)_j=(-1)^{r-j}\mathrm{Li}^\star_{\mathbf s_{\le r+1-j}}
(\mathbf z_{\le r+1-j};t)$, because both sides are the unique solution of
$Z=X+E(\mathcal D^{(1)})^{-1}Z^{(1)}$ (split off the trailing zero indices in the displayed weakly decreasing
order, or equivalently the initial zeros in the reversed order).

\begin{lemma}\label{lem:J-star}
If $|\iota_vz_a|\le1$ for all $a$, every prefix series
$\mathrm{Li}^\star_{\mathbf s_{\le j}}(\mathbf z_{\le j};t)$ lies in $V_v$.  If
moreover $|z_1|_v<1$, its value is the $v$-adically convergent series
$\sum\prod_az_a^{q^{i_a}}/L_{i_a}^{s_a}$.
\end{lemma}

\begin{proof}
Assume the arguments are $v$-integral. The $\Delta$-coordinates
of $X=Ee_ru_r$ are integral. The formula for $\rho_t$ preserves
integrality, since $t=\Delta+\theta$, the leading terms cancel
and $E$ has integral entries. It therefore induces an $\Fq$-linear
endomorphism on $\bigoplus_j\kappa_L^{d_j}$, where $\kappa_L$
is the residue field at the chosen place of $L$. This is a finite
$\Fq$-space since $L/k$ is finite. Let $a\in\Fq[t]$ be the
characteristic polynomial of this endomorphism. Then $a\ne0$
and Cayley--Hamilton gives
$Y=\rho_aX$ with $\varepsilon=\max_{j,h}|Y_{j,h}|_v<1$.
The $i$-th term of $\mathscr L(Y;t)$ is a sum
of at most $r^i$ terms $\tau$ as in Lemma~\ref{lem:J-eval}(2) with $n=i$,
$c_m\le d_1$, $\deg N<d_1$ and $\eta=\varepsilon^{q^i}$, and
$\mathrm{ord}_{1/t}\tau\ge i-d_1$; so Lemma~\ref{lem:J-eval}(3) applies.
Then $\mathscr L(X)=a(t)^{-1}(\mathscr L(Y)+\mathcal DR_{a,X})$ with
$a(\theta)\ne0$.  For the second assertion apply Lemma~\ref{lem:J-eval}(3)
directly to the terms, with $\eta\le|z_1|^{q^{i_1}}$.
\end{proof}

Write $H_{s_a-1}=\sum_ju_{a,j}t^j$ with $u_{a,j}\in A$.  Expanding the
$H^{(i)}$ in \eqref{eq:J-F} and passing from strict to weak inequalities by
inclusion--exclusion over consecutive partitions $\mathcal B$ of
$\{1,\dots,r\}$ gives the finite identity, in $\kbar((1/t))$ and for the
$\infty$-adic sums,
\begin{equation}\label{eq:J-pres}
  F_{\mathbf s}=\sum_{\mathbf j}t^{|\mathbf j|}\sum_{\mathcal B}
  (-1)^{r-|\mathcal B|}\mathrm{Li}^\star_{\mathbf s_{\mathcal B}}
  (\mathbf u_{\mathbf j,\mathcal B};t),
\end{equation}
where $\mathbf s_{\mathcal B}$ adds and $\mathbf u_{\mathbf j,\mathcal B}$
multiplies within blocks.  The arguments lie in $A$.  By
Lemmas~\ref{lem:J-eval}(1) and~\ref{lem:J-star}, every $F_{u,*}$ lies in
$V_v$.

\begin{definition}\label{def:J-value}
$z^\diamond_{\mathbf s,v}=\Gamma_{\mathbf s}^{-1}F_{\mathbf s,*}|_{v,\theta}$.
\end{definition}

\subsection{Transfer from the infinite place}
Call $(\mathbf s,\mathbf z)$, $\mathbf z\in\kbar^r$, \emph{admissible} if
$|\iota_vz_a|_v\le1$ for all $a$ and, for every $j$, the terms of the
$\infty$-adic series $\mathrm{Li}^\star_{\mathbf s_{\le j}}(\mathbf z_{\le j})$
tend to $0$.
This holds if $|z_1|_\infty<|\theta|_\infty^{s_1q/(q-1)}$
and $|z_a|_\infty\le|\theta|_\infty^{s_aq/(q-1)}$ for $a\ge2$.
Fix a prefix of length $h$. If one of its arguments is zero, all
its terms vanish. Otherwise put $Q=|\theta|_\infty>1$ and
$c_a=\log_Q|z_a|_\infty-s_aq/(q-1)$.
Since $|L_i|_\infty=Q^{q(q^i-1)/(q-1)}$, the logarithm to base $Q$
of the norm of a term is
\[
  \sum_{a=1}^h q^{i_a}c_a+\frac q{q-1}\sum_{a=1}^h s_a
  \le q^{i_1}c_1+\frac q{q-1}\sum_{a=1}^h s_a .
\]
Here $c_1<0$ and only finitely many tuples have bounded $i_1$.
By the degree
bound for $H_m$, the data $(\mathbf s_{\mathcal B},\mathbf u_{\mathbf
j,\mathcal B})$ of \eqref{eq:J-pres} are admissible at every finite $v$.

\begin{proposition}\label{prop:J-transfer}
Let $(\mathbf s_\ell,\mathbf z_\ell)$, $1\le\ell\le n$, be admissible and
$b_0,\dots,b_n\in\kbar$.  If
$b_0+\sum_\ell b_\ell\mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf z_\ell)=0$ in
$\Ci$, then $b_0+\sum_\ell b_\ell\,\mathrm{Li}^\star_{\mathbf s_\ell}
(\mathbf z_\ell;t)|_{v,\theta}=0$ in $\Cv$.
\end{proposition}

\begin{proof}
Let $G$ be the column of $1$ and of all prefix series
$\mathrm{Li}^\star_{(\mathbf s_\ell)_{\le j}}((\mathbf z_\ell)_{\le j};t)$, in
either reading.  Splitting by whether the last index is positive,
$\sigma G_j=\sum_{k\le j}(z_{k+1}\cdots z_j)^{(-1)}\Delta^{-w_k}G_k$ within each
block ($w_k$ the prefix weights), so $\sigma G=\mathsf A G$ with
$\mathsf A=\mathsf B\,\mathrm{diag}(\Delta^{-w})$ and $\mathsf B$ lower
unitriangular with constant entries.  Let $M$ be the largest weight.  In the
$\infty$-reading $\psi=\Omega^MG_\infty$ is entire (each factor
$(t-\theta^{q^m})$ of a denominator occurs at most $M$ times and cancels
against $\Omega^M$, and the terms tend to $0$ uniformly on discs by
admissibility: on $|t|\le R$, after the cancellation each term of $\psi$ is at
most $C_R$ times the absolute value of the corresponding term at $t=\theta$,
which tends to $0$ by admissibility), $\sigma\psi=\Phi\psi$ with
$\Phi=\Delta^M\mathsf A\in\Mat(\kbar[t])$, $\det\Phi$ a power of $\Delta$,
and the Taylor coefficients of $\psi$ lie in a finite extension of $\ki$.
The relation $\lambda=(b_0,\dots)$ (with $0$ at the proper prefixes)
satisfies $\lambda\psi(\theta)=0$, since $G_\infty(\theta)$ is the column of
values.  By the criterion of Anderson, Brownawell and Papanikolas
\cite[Theorem~3.1.1]{ABP04},
there is $\varrho\in\kbar[t]^{1\times|G|}$ with $\varrho G_\infty=0$ and
$\varrho(\theta)=\lambda$.  The space $\mathcal V$ of rows
$r\in\kbar(t)^{1\times|G|}$ with $rG_\infty=0$ is stable under
$r\mapsto r^{(-1)}\mathsf A$.  On $\kbar((1/t))^{|G|}$ the map
$Z\mapsto\mathsf A^{(1)}Z^{(1)}$ preserves
$\mathcal V^\perp\otimes\kbar((1/t))$ (a closed subspace) and contracts
differences with zero first coordinate, each diagonal step raising the
$1/t$-order by at least $1$ and the off-diagonal entries being constants
times powers of $\Delta^{-1}$; it fixes $G_*$, the unique formal solution with
first coordinate $1$; and $\mathcal V^\perp$ contains a rational vector with
first coordinate $1$ (otherwise $e_\varnothing^*\in\mathcal V$, i.e.\ $1=0$).
So $G_*\in\mathcal V^\perp\otimes\kbar((1/t))$, $\varrho G_*=0$, and
Lemma~\ref{lem:J-eval}(1) gives $\lambda\,G_*|_{v,\theta}=0$.
\end{proof}

So $\Phi^\diamond_v\colon b_0+\sum b_\ell\mathrm{Li}^\star_{\mathbf
s_\ell}(\mathbf z_\ell)\mapsto b_0+\sum b_\ell\mathrm{Li}^\star_{\mathbf
s_\ell}(\mathbf z_\ell;t)|_{v,\theta}$ is a well-defined $\kbar$-linear map on the
$\kbar$-span $\mathbb L^{\mathrm{adm}}_\infty$ of $1$ and the admissible
$\mathrm{Li}^\star$-values.  By \eqref{eq:J-pres} at both readings and
$F_{\mathbf s,\infty}(\theta)=\Gamma_{\mathbf s}\zeta_A(\mathbf s)$,
\begin{equation}\label{eq:J-diamond}
  \zeta_A(\mathbf s)\in\mathbb L^{\mathrm{adm}}_\infty,\qquad
  \Phi^\diamond_v(\zeta_A(\mathbf s))=z^\diamond_{\mathbf s,v}.
\end{equation}

\subsection{The values of Chang and Mishiba}
For each finite place $v$ we use the following statements of Chang, Chen
and Mishiba and of Chang and Mishiba, with the embeddings $\iota_\infty$
and $\iota_v$ fixed above and in the notation of \cite{CCM22}:
$D^{\mathrm{Def}}_{\mathbf s,\kbar}$ is the set of $\mathbf x\in\kbar^r$ with
$|x_1|_\infty<|\theta|^{s_1q/(q-1)}$, $|x_a|_\infty\le|\theta|^{s_aq/(q-1)}$
$(a\ge2)$ and $|x_a|_v\le1$ for \emph{all} $1\le a\le r$.
The subset $D^{\mathrm{Conv}}_{\mathbf s,\kbar}$ additionally
requires $|x_1|_v<1$. The spans in \textup{(E1)} include $1$ and range over
all indices of positive depth.
\begin{enumerate}[label=(E\arabic*)]
\item The $\kbar$-spans of $1$ and the $\infty$-adic star values at
$D^{\mathrm{Conv}}$ and at $D^{\mathrm{Def}}$ coincide
\cite[arXiv v1, (1.3.1)--(1.3.5), Definition~1.3.6 and
Theorem~4.2.1]{CCM22}.
\item There is a $\kbar$-algebra homomorphism $\varphi_v$ from this span
to $\Cv$ taking $\mathrm{Li}^\star_{\mathbf s}(\mathbf x)$ to
$\mathrm{Li}^\star_{\mathbf s}(\mathbf x)_v$
\cite[arXiv v1, Theorem~5.1.5, Proposition~2.2.3 and \S5.2]{CCM22}.
\item On $D^{\mathrm{Def}}$ these are the continued values of Chang
and Mishiba. On $D^{\mathrm{Conv}}$ they agree with the convergent
$v$-adic series, including when some later coordinates have norm $1$
\cite[Definition~4.1.2 and Remark~4.1.3(1)]{CM19},
\cite[arXiv v1, (1.3.2)--(1.3.5) and \S2.3]{CCM22}.
\item Write $b_\ell=(-1)^{\mathrm{dep}(\mathbf s_\ell)-1}
b_\ell^{\mathrm{CM}}/\Gamma_{\mathbf s}$, where
$b_\ell^{\mathrm{CM}}\in A$ denotes the coefficient in
\cite[arXiv v2, Theorem~5.2.5]{CM21}. Then
\[
 \zeta_A(\mathbf s)=\sum_\ell b_\ell
 \mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf u_\ell),\qquad
 \zeta_A(\mathbf s)_v=\sum_\ell b_\ell
 \mathrm{Li}^\star_{\mathbf s_\ell}(\mathbf u_\ell)_v
\]
by \cite[arXiv v2, \S6.1.2 and Definition~6.1.1]{CM21}.
For these very triples we have
\textup{(E4(H))} $\mathbf u_\ell\in D^{\mathrm{Def}}_{\mathbf s_\ell,\kbar}$.
Indeed Chang and Mishiba state that every $\mathbf u_\ell$ is an integral
point, in $A^{\mathrm{dep}(\mathbf s_\ell)}$, and that each coordinate
$x_a$ of $\mathbf u_\ell$ satisfies $|x_a|_\infty<|\theta|^{s_aq/(q-1)}$,
where $s_a$ is the $a$-th entry of $\mathbf s_\ell$
\cite[arXiv v2, Remark~4.1.3, Theorem~5.2.5 and \S5.3, p.~28]{CM21}; this
is \textup{(E4(H))}.  In detail, \cite[arXiv v2, (5.1.7)--(5.1.8),
Proposition~5.2.2 and Remark~5.2.6, (5.2.7)]{CM21} indexes the terms, with
multiplicity,
by the coefficient choices $\mathbf j$ and consecutive partitions
$\mathcal B$ of \eqref{eq:J-pres}, using the identity partition in
depth one. In a block $B$ the argument $\prod_{a\in B}u_{a,j_a}$
belongs to $A$, hence has norm at most $1$ at $v$, and its norm
at infinity is strictly less than
$|\theta|_\infty^{(\sum_{a\in B}s_a)q/(q-1)}$.
Moreover $b_\ell^{\mathrm{CM}}=(-1)^{r-1}\theta^{|\mathbf j|}$,
so $b_\ell=(-1)^{r-|\mathcal B|}\theta^{|\mathbf j|}/\Gamma_{\mathbf s}$.
The same coefficients occur at both places. We divide in $k$ by
$\Gamma_{\mathbf s}\ne0$, which need not be a unit at $v$.
\end{enumerate}

\begin{proposition}\label{prop:J-ident}
Assume \textup{(E1)--(E4)}.  Then $z^\diamond_{\mathbf s,v}=\zeta_A(\mathbf s)_v$
for every index $\mathbf s$ and every finite place $v$.
\end{proposition}

\begin{proof}
The empty index gives $1$ on both sides. Fix $v$ and a nonempty
index $\mathbf s$. Every point of $D^{\mathrm{Def}}$ is admissible by the
prefix estimate above. On $1$ and on each generator from
$D^{\mathrm{Conv}}$, the maps $\Phi^\diamond_v$ and $\varphi_v$
agree by Lemma~\ref{lem:J-star} and \textup{(E2)--(E3)}.
By linearity and \textup{(E1)} they agree on the whole
$D^{\mathrm{Def}}$ span. The convergent presentation in this
argument may depend on $v$ and may involve other indices.

By \eqref{eq:J-pres} and the coefficient bounds, $\zeta_A(\mathbf s)$
belongs to this span. On the zeta algebra we have
$\varphi_v|_{\Zbar}=\phi_v$ by
\cite[arXiv v1, (2.3.4)--(2.3.5) and the opening of \S5.2]{CCM22}.
Indeed, \textup{(E4(H))} places each term of the specified first
expansion in \textup{(E4)} in the domain of the generator rule
\textup{(E2)}. Its image is the corresponding continued term in
the second expansion with the same coefficient. Thus
\eqref{eq:J-diamond} gives
\[
 z^\diamond_{\mathbf s,v}
 =\Phi^\diamond_v(\zeta_A(\mathbf s))
 =\varphi_v(\zeta_A(\mathbf s))
 =\phi_v(\zeta_A(\mathbf s))=\zeta_A(\mathbf s)_v .
\]
\end{proof}

\subsection{An entire column at the finite place}
Fix a finite prefix-closed set $\mathcal I$ containing $\varnothing$,
put $m=|\mathcal I|$, $J=\sum_{u\in\mathcal I}\mathrm{wt}(u)$,
and take an integer $M\ge\max_u\mathrm{wt}(u)$.
For all the finitely many terms of \eqref{eq:J-pres} for this
family, let $b\in\Fq[t]$ be the product of the nonzero multipliers
$a$ from Lemma~\ref{lem:J-star}, with empty product $1$.
Since $B_{i+1}\mathcal D^{(i+1)}=B_iE^{(i)}$, the cancellation
in the multiplier identity gives
\[
 b\mathscr L(X)=(b/a)\mathscr L(Y)+(b/a)\mathcal D R_{a,X}.
\]
Thus $bF_{u,*}$ is a polynomial plus a finite sum of polynomial
multiples of coordinates of $\mathscr L(Y)$. Each such $Y$ has
$\varepsilon<1$. At level $i$ the denominator multiplicities are
bounded by the weight of the term, hence by $M$. The fixed
polynomial factors add only a bounded numerator degree and a
constant factor to the coefficient bound $\varepsilon^{q^i}$
for the terms from $\mathscr L(Y)$.
The orders at $1/t=0$ are at least $i-O(1)$ since each
successive factor of $B_i$ contributes at least one denominator
power.
For $l$ large enough to clear all these numerator degrees and
polynomial remainders, Lemma~\ref{lem:J-eval}(2) gives, on each
disc of radius $R_0$, a bound
$C(R_0)^{i+1}\varepsilon^{q^i}$ after multiplication by
$\Omega_\Theta^MT^l$, enlarging $C(R_0)$ if necessary.
This tends to zero, and there are finitely many terms at each
level. By the ultrametric inequality and the formal convergence
argument of Lemma~\ref{lem:J-eval}(3),
$\Omega_\Theta^MbT^l F_{u,*}\in\mathcal E_v$ for all $u$
and all sufficiently large $l$.
Choose sufficiently large integers $l_u$, increasing with the weight,
such that $d(l_u-l_{u'})\ge\deg_t\mathsf B_{uu'}$ whenever
$\mathsf B_{uu'}\ne0$. This is possible since every off-diagonal
nonzero entry comes from a proper prefix and the diagonal is $1$.
Write
$S_u=\Omega_\Theta^MbT^{l_u}F_{u,*}=\sum_je_j\Psi_{u,j}(T)$ with $\Psi_{u,j}$
entire.  Since $\sigma$ fixes $t$, $T$, $e_j$ and $b$, and
$\sigma\Omega_\Theta=(T-\Theta)\Omega_\Theta$,
\[
  \sigma S=\mathfrak A\,S,\qquad
  \mathfrak A=(T-\Theta)^M\,\mathbf D_l\mathsf A\mathbf D_l^{-1},\quad
  \mathbf D_l=\mathrm{diag}(T^{l_u}).
\]
Put $R_{\kbar}=R\otimes_{\Fq}\kbar$. In fact
$H_m\in\Fq[\theta^q,t]$, since $H_m\in A[t]$ and
\eqref{eq:J-AT} expresses it in $\Fq(t)[\theta^q]$.
Thus $H_m^{(-1)}\in A[t]$ and \eqref{eq:J-rec} gives
$\mathsf B_{uu'}\in A[t]$. For a nonzero entry put
$w=\mathrm{wt}(u')$. We have
\[
 \mathfrak A_{uu'}=
 \bigl(T^{l_u-l_{u'}}\mathsf B_{uu'}\bigr)
 \left(\frac{T-\Theta}{t-\theta}\right)^w
 (T-\Theta)^{M-w}\in R_{\kbar}.
\]
Indeed the first factor lies in $R\otimes_{\Fq}A$ by the
degree inequality, $w\le M$, and
\[
 \frac{T-\Theta}{t-\theta}
  =\frac{P(\theta)-P(t)}{P(t)P(\theta)(t-\theta)}
  \in R\otimes_{\Fq} k
\]
since the divided difference has $t$-degree at most $d-1$.
Taking multiplication matrices in the basis $(e_j)$ of the free
$\kbar[T]$-module $R_{\kbar}$ gives
\begin{equation}\label{eq:J-Psi}
  \sigma\Psi_v=\Phi_v(T)\Psi_v,\qquad \Phi_v\in\Mat_{dm}(\kbar[T]),\qquad
  \det\Phi_v=c\,T^J(T-\Theta)^{dmM-J},\ c\in\kbar^\times ,
\end{equation}
because $\det\Phi_v$ is the norm from $\kbar(t)$ to $\kbar(T)$ of
$\det\mathfrak A=(T-\Theta)^{mM}\Delta^{-J}$, and, $t$ being a root of the monic
$P(X)-1/T$, the norm of $t-\theta$ is $(-1)^d(T-\Theta)/(\Theta T)$.  In
particular $\det\Phi_v(\Theta^{1/q^i})\ne0$ for $i\ge1$.  Let $\mathcal P(t)$ be
the matrix $(X_{u,j})\mapsto(\sum_je_j(t)X_{u,j}/(b(t)T^{l_u}))_u$, with
entries in $\Fq(t)$, regular at every $\theta_i=\theta^{1/q^i}$, $i\ge0$.  Then
\begin{equation}\label{eq:J-proj}
  \mathcal P\Phi_v=(T-\Theta)^M\mathsf A\,\mathcal P,\qquad
  \mathcal P\Psi_v=\Omega_\Theta^MF_*,\qquad
  F_*|_{v,\theta}=\Omega_\Theta(\Theta)^{-M}\mathcal P(\theta)\Psi_v(\Theta),
\end{equation}
the last by Lemma~\ref{lem:J-eval}.
The coordinates of $\Psi_v/\Omega_\Theta^M$ belong to $k[[T]]$,
since $bT^{l_u}F_{u,*}\in k[[1/t]]$ and
$(g_j)\mapsto\sum_je_jg_j$ is a bijection $k[[T]]^d\to k[[1/t]]$.
Write $\Omega_\Theta=\sum_{n\ge0}a_nT^n$ and put $a_{-1}=0$.
The twist equation gives
$a_n=(a_{n-1}-\Theta a_n)^q$, so $a_n\in\kbar$ by induction.
The product for $\Omega_\Theta$ puts all $a_n$ in
$\Fq((1/\Theta))((-\Theta)^{1/(q-1)})$.
Thus the Taylor coefficients of $\Psi_v$ are algebraic over
$\Fq(\Theta)$ and lie together in a finite extension of
$\Fq((1/\Theta))$, since $k/\Fq(\Theta)$ is finite.
We adapt the finite-place construction of
\cite[v2, Definition~2.3, (6), Propositions~3.3 and~3.5, (11)]{Tsu26a}.
Tsui uses strict sums with nonzero algebraic arguments, the first
of $v$-norm less than $1$ and the others of norm at most $1$,
and a column with one scalar and $rd$ trace coordinates for an
index of depth $r$. Here we use $dm$ basis coordinates for the
prefix family. The multiplier argument above supplies the extension
to the $v$-integral star arguments of \eqref{eq:J-pres}.

\subsection{Lifting at the finite place}
Use Chang's refined criterion \cite[Theorem~1.2(1)]{Cha09}
in the entire-series form of
\cite[arXiv v1, \S2.1 and Theorem~2.2.1]{Che25}, with rational
parameter $\Theta$, variable $T$ and evaluation point $\Theta$.
Indeed $k/\Fq(\Theta)$ is finite since $P(\theta)=1/\Theta$.
The place below $v$ is infinity for $\Fq(\Theta)$, so $k_v$ is
finite over $\Fq((1/\Theta))$. We may therefore use $\kbar$ and
$\Cv$ as the algebraic closure and the completed local algebraic
closure, respectively, rescaling the absolute value by a positive
power to give $|\Theta|=q$. This preserves infinite radius.
The $dm$ entries of $\Psi_v$ are entire with algebraic coefficients
in a common finite local extension as just proved. They satisfy
\eqref{eq:J-Psi} with a square polynomial matrix and coefficientwise
inverse $q$-Frobenius. Since $\Theta$ is nonzero and transcendental
over $\Fq$, each $\Theta^{1/q^i}$ for $i\ge1$ avoids both $0$ and
$\Theta$, hence is not a zero of the determinant.
Thus for every $\rho\in\kbar^{1\times dm}$ with $\rho\Psi_v(\Theta)=0$
there is $r\in\kbar[T]^{1\times dm}$ with $r(\Theta)=\rho$ and $r\Psi_v=0$.

For a subspace $W$ of $\kbar(t)^N$ and $a\in\kbar$, the fibre $W[a]$ is the
reduction modulo $t-a$ of $W\cap\kbar[t]_{(t-a)}^N$; it has dimension $\dim W$,
and $(W^\perp)[a]=W[a]^\perp$.  Let $W_0\subseteq\kbar(T)^{dm}$ be the smallest
subspace whose scalar extension contains $\Psi_v$, let
$W=\kbar(t)\otimes_{\kbar(T)}W_0$ and $U=\mathcal PW\subseteq\kbar(t)^m$.

\begin{lemma}\label{lem:J-rank}
\textup{(1)} $\sigma W=\Phi_vW$ and $\sigma U=\mathsf AU$; $W_0$ is defined over
$k(T)$ and $U$ over $k(t)$.  \textup{(2)} If $\lambda\in\kbar^{1\times m}$
satisfies $\lambda\,F_*|_{v,\theta}=0$, then $\lambda\,U[\theta]=0$.
\end{lemma}

\begin{proof}
(1) The row relations $r$ of $\Psi_v$ satisfy $r\mapsto\sigma(r)\Phi_v$, with
equality of dimensions, so $\sigma W_0=\Phi_vW_0$; apply $\mathcal P$, which is
$\sigma$-fixed, and \eqref{eq:J-proj}.  A relation over $\kbar[T]$, with
coefficients expanded in a $k$-basis $(\varepsilon_\beta)$ of a finite extension,
splits into relations over $k[T]$, because $\Psi_v/\Omega_\Theta^M$ has
coordinates in $k[[T]]$ and $\sum\varepsilon_\beta f_\beta=0$ with $f_\beta\in
k[[T]]$ forces every $f_\beta=0$.

(2) By \eqref{eq:J-proj}, $\lambda\mathcal P(\theta)\Psi_v(\Theta)=0$; the
criterion gives $r$ with $r\Psi_v=0$, $r(\Theta)=\lambda\mathcal P(\theta)$, so
$r\in W^\perp$ is regular at $t=\theta$ with value $\lambda\mathcal P(\theta)$,
and $\lambda\mathcal P(\theta)W[\theta]=0$.  Put
$\delta_i=\dim\mathcal P(\theta_i)W[\theta_i]$.  Since $(\sigma f)(a^{1/q})=
f(a)^{1/q}$, taking fibres in $\sigma W=\Phi_vW$ at $\theta_i$ ($i\ge1$), where
$\Phi_v(T(\theta_i))$ and $\mathsf A(\theta_i)$ are invertible and
$T(\theta_i)\ne\Theta$, gives
$\overline\sigma\bigl(\mathcal P(\theta_{i-1})W[\theta_{i-1}]\bigr)=
(T(\theta_i)-\Theta)^M\mathsf A(\theta_i)\mathcal P(\theta_i)W[\theta_i]$, with
$\overline\sigma$ the coordinatewise $q$-th root; so $\delta_{i-1}=\delta_i$.  The
$\theta_i$ are pairwise distinct (Lemma~\ref{lem:G0}), and outside finitely many points
$\mathcal P(a)W[a]$ has dimension $\dim U$; hence $\delta_0=\dim U=\dim U[\theta]$.
Since $\mathcal P$ is regular at $\theta$, $\mathcal P(\theta)W[\theta]\subseteq
U[\theta]$, hence equality, and $\lambda U[\theta]=0$.
\end{proof}

\subsection{Descent through the infinite place}
Let $\mathcal K_\infty$ be the fraction field of $\Ci\langle t\rangle$.  For
$u,j\in\mathcal I$ put $Y_{u,j}=x^{\mathrm{wt}(j)}F_{\beta,\infty}$ if
$u=j\beta$, and $Y_{u,j}=0$ if $j$ is not a prefix of $u$.
Here $\beta$ may be empty, and $F_\beta$ is defined for all
suffixes whether or not they belong to $\mathcal I$.
By
\eqref{eq:J-rec} applied to the tail $\beta$, each column of $Y$ solves
$\sigma Z=\mathsf AZ$, so $\sigma Y=\mathsf AY$; $Y$ is triangular with
diagonal entries $x^{\mathrm{wt}(j)}\ne0$, so $Y\in\GL_m(\mathcal K_\infty)$,
and its row $\varnothing$ is $e_\varnothing$.

\begin{proposition}\label{prop:J-descent}
There is $c\in\Fq(t)^m$ with $c_\varnothing=1$, $c_j=0$ unless
$(q-1)\mid\mathrm{wt}(j)$, such that every $\lambda\in\kbar^{1\times m}$ with
$\lambda\,F_*|_{v,\theta}=0$ satisfies $\lambda\,(Yc)(\theta)=0$ in $\Ci$.
\end{proposition}

\begin{proof}
Let $U_{\mathcal K}=\mathcal K_\infty\otimes U$ and $C=Y^{-1}U_{\mathcal K}$.  By
Lemma~\ref{lem:J-rank}(1), $\sigma C=(\mathsf AY)^{-1}\mathsf AU_{\mathcal K}=C$.
The reduced echelon basis of a $\sigma$-stable subspace is $\sigma$-fixed, by
uniqueness; by Lemma~\ref{lem:R2} its entries lie in $\Fq(t)$, so
$C=\mathcal K_\infty\otimes C_0$ with $C_0\subseteq\Fq(t)^m$.  The
$\varnothing$-coordinate is nonzero on $U$, because the scalar extension of
$W_0$ contains $\Psi_v$ and so $U$ contains $\Omega_\Theta^MF_*$ after scalar
extension, with $\varnothing$-coordinate $\Omega_\Theta^M\ne0$; since row
$\varnothing$ of $Y$ and of $Y^{-1}$ is $e_\varnothing$, it is nonzero on $C$,
hence on $C_0$.  This gives $c\in C_0$ with $c_\varnothing=1$, and $Yc\in
U_{\mathcal K}$.

The extension $\ki((-\theta)^{1/(q-1)})/\ki$ is cyclic of degree $q-1$; for
$\lambda\in\Fq^\times$ let $\gamma_\lambda$ be an automorphism of $\Ci$ over
$\ki$ with $\gamma_\lambda((-\theta)^{1/(q-1)})=\lambda(-\theta)^{1/(q-1)}$,
acting on $\mathcal K_\infty$ through the coefficients.  It commutes with
$\sigma$, fixes $t$, $k$, the $F_{\beta,\infty}$ (whose coefficients lie in
$\ki$) and $c$, and maps $x$ to $\lambda x$ (as $\lambda^q=\lambda$).  Since $U$
is defined over $k(t)$, $\gamma_\lambda(U_{\mathcal K})=U_{\mathcal K}$, and
$\gamma_\lambda(Yc)=Y\,\mathrm{diag}(\lambda^{\mathrm{wt}(j)})c\in U_{\mathcal
K}$.  Averaging over $\Fq^\times$, with $q-1$ invertible in $\Fq$, replaces
$c_j$ by $0$ when $(q-1)\nmid\mathrm{wt}(j)$ and keeps $c_\varnothing=1$.

The entries of $Yc$ are meromorphic on $|t|<|\theta|^q$ and regular at
$t=\theta$ ($c$ has its poles in $\Fbar$, $\Omega(\theta)\ne0$).  Let
$r_1,\dots,r_s$ be a basis of $U^\perp\cap\kbar[t]_{(t-\theta)}^{1\times m}$
over $\kbar[t]_{(t-\theta)}$; their values at $\theta$ span
$U[\theta]^\perp$.  Each $r_i(Yc)$ vanishes in $\mathcal K_\infty$, hence on
the disc, hence at $\theta$; so $(Yc)(\theta)\in U[\theta]\otimes\Ci$.  By
Lemma~\ref{lem:J-rank}(2), $\lambda\,(Yc)(\theta)=0$.
\end{proof}

\subsection{End of the proof of \texorpdfstring{Theorem~\ref{thm:ccm}}{Theorem 3}}
Let $K'$ be either $k$ or $\kbar$, and write $\mathcal Z(K')$
for $\cZ$ or $\Zbar$, respectively. Take $f\in\mathcal Z(K')$
with $\phi_v(f)=0$. By \cite[Theorem~3(ii)--(iii)]{Tha10}
the $\Fp$-span of the positive-depth values at infinity is closed
under products. Adjoining $1$ and taking the $K'$-span inside
$\Ci$ gives a $K'$-algebra by distributivity, hence precisely
$\mathcal Z(K')$. Write
$f=\sum_{u\in\mathcal I}a_u\zeta_A(u)$ with $a_u\in K'$,
taking $\mathcal I$ to be the prefix closure of the finitely
many indices used together with $\varnothing$ and setting unused
coefficients to zero.
Set $\lambda=(a_u/\Gamma_u)_{u\in\mathcal I}$. Using
Proposition~\ref{prop:J-ident} for nonempty $u$ and
$F_\varnothing=1=\phi_v(1)$ for the empty index, we obtain in $\Cv$
\[
  \lambda\, F_*|_{v,\theta}
    =\sum_{u\in\mathcal I}\iota_v(a_u)\zeta_A(u)_v
    =\phi_v(f)=0 ,
\]
where the row on the left acts via $\iota_v$.
By Proposition~\ref{prop:J-descent}, $\lambda(Yc)(\theta)=0$ at
infinity. The terms with $j=\varnothing$ sum to $f$ since
$c_\varnothing=1$. Moving the other terms to the opposite side
and using $x(\theta)=-\pit$ and
$F_{\beta,\infty}(\theta)=\Gamma_\beta\zeta_A(\beta)$,
including $\beta=\varnothing$ when $j=u$, gives
\[
  f=-\sum_ua_u\Gamma_u^{-1}\sum_{\substack{u=j\beta,\ j\ne\varnothing\\
  (q-1)\mid\mathrm{wt}(j)}}c_j(\theta)\,(-\pit)^{\mathrm{wt}(j)}\,
  \Gamma_\beta\,\zeta_A(\beta),
\]
with $c_j(\theta)\in k$, since $c_j\in\Fq(t)$ and $\theta$ is
transcendental over $\Fq$. Write $q=p^e$. For $n=q-1>0$ the
Euler--Carlitz formula \cite[\S4.4.1, Theorem~4.4.2, (11)]{CPY11}
gives
\[
 \zeta_A(q-1)=\gamma\,\pit^{\,q-1},
 \qquad \gamma\in\Fp(\theta)\subseteq k .
\]
Here the monic sum is for $\mathbb F_{p^e}[\theta]$, and changing
the generator of the period lattice by an element of $\Fq^\times$
does not change its $(q-1)$st power. The unique monic term of
degree zero is $1$, while the entire positive-degree tail has norm
at most $|\theta|_\infty^{-(q-1)}<1$. Hence $\gamma\ne0$.
For each nonempty prefix in the sum put
$h=\mathrm{wt}(j)/(q-1)\in\mathbb Z_{\ge1}$. Then
\[
 (-\pit)^{\mathrm{wt}(j)}
 =\zeta_A(q-1)\,(-1)^{h(q-1)}\gamma^{-h}\zeta_A(q-1)^{h-1}.
\]
All remaining scalar factors belong to $K'$, so
$f\in\zeta_A(q-1)\mathcal Z(K')$.
Conversely $\phi_v$ kills $\zeta_A(q-1)$ by
\cite[Theorem~1.2.3(2)]{CCM22} and is an algebra homomorphism
on both algebras. This proves the two equalities. \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:skew}}{Theorem 8.5}}
\label{app:skew}

Notation: $[i]=\theta^{q^i}-\theta$, $D_0=1$, $D_i=[i]D_{i-1}^q$, $c_i=D_i^{-1}$,
so $\mathbf E=\sum_ic_i\tau^{ei}$.  For $f=\sum f_r\tau^r\in\cD$ let
$\mathrm{low}(f)=\min\{r:f_r\ne0\}$.  It suffices that $B$ is perfect.  A
prime is a monic irreducible $P\in A$, of degree $m$, with $Q_m=q^m$.  We prove:
\emph{if $N\in\cD^{h\times h'}$ satisfies $MN=0$ and the rows of $XN$ are
$k$-linearly independent, then every $b\in\cD^{1\times n}$ with $bM=0$ is
zero.}  This implies Theorem~\ref{thm:skew}: by Gaussian elimination over
the division ring $\cD$ there is $N$ with $MN=0$ such that every solution of
$Mw=0$ in a left $\cD$-module is $Nw'$; if $c\in k^n$ and $cXN=0$ then
$c(Xw)=0$, so $c=0$.

\subsection{Reductions}
(a) $\cD$ is a division ring, $\mathrm{low}(fg)=\mathrm{low}f+\mathrm{low}g$,
and $\mathbf E\in\mathcal R^\times$ since $c_0=1$.  (b) Replacing $b$ by
$\tau^sb$ and $N$ by $N\tau^{s'}$ we may assume $b\in\mathcal R^{1\times n}$,
$N\in\mathcal R^{h\times h'}$, so $Z=XN\in\mathcal R^{n\times h'}$.  (c) The
$k$-independence of the rows of $Z=(\sum_sz_{ijs}\tau^s)$ is witnessed by a
finite set $\mathcal W$ of pairs $(j,s)$: the subspaces
$\{c\in k^n:\sum_ic_iz_{ijs}=0\ \forall(j,s)\in\mathcal W\}$ decrease with
$\mathcal W$, have intersection $0$, and stabilize.  (d) Since
$X^{q^j}-X$ is separable with root set $\mathbb F_{q^j}$, $[j]$ is the product
of the primes of degree dividing $j$, each once: $v_P([j])=1$ if $m\mid j$
and $0$ otherwise; hence
$v_P(D_i)=\sum_{j\le i,\,m\mid j}q^{i-j}$, $c_i$ is $P$-integral iff $i<m$,
and $D_i\mid D_{i+1}$.

\subsection{Tame series and transport to a global field}
For a finitely generated $A$-subalgebra $R\subseteq B$ put $R\langle
I\rangle=R[D_I^{-1}]$ ($I\ge0$), $R\langle I\rangle=R$ ($I<0$), and call
$f\in\cD$ \emph{$(R,s,t)$-tame} if $f_r^{p^s}\in R\langle\lfloor(r+t)/e
\rfloor\rangle$ for all $r$.  Elements of $B\{\tau\}$ and $\mathbf E$ are tame;
sums, products and inverses of tame series are tame (for a product, with
$s_1+s_2+\max(0,-\mathrm{low}f)$ and pole shift
$\max(t_1-\mathrm{low}g,t_2-\mathrm{low}f)$; for $f^{-1}$, with the ring $R\langle I_0\rangle[a^{-p^s}]$,
$I_0=\lfloor(\mathrm{low}f+t)/e\rfloor$, $a=f_{\mathrm{low}f}$, depth
$s+\max(0,\mathrm{low}f)$ and pole shift $t+2\,\mathrm{low}f$, from the
explicit inverse $f^{-1}=(1+g)^{-1}\tau^{-\mathrm{low}f}a^{-1}$; in
$(1+g)^{-1}=\sum_k(-g)^k$ the coefficient of $\tau^n$ is a finite sum of
products of coefficients of $g$ raised to nonnegative powers of $p$, so
the depth does not grow with $k$); so the tame series form a
division subring $\mathcal T\subseteq\cD$ containing the entries of $M$.
Gaussian elimination over $\mathcal T$ computes the same rank as over $\cD$,
so if a nonzero $b$ with $bM=0$ exists, one exists over $\mathcal T$, and the
right kernel has a basis $\tilde N$ over $\mathcal T$ with $N=\tilde NC$; the
rows of $X\tilde N$ are still $k$-independent.  Fix one $(R,s,t)$ for the
finitely many series involved.

\emph{Specialization.}  Let $R_k=R[(A\smallsetminus0)^{-1}]$, a finitely
generated $k$-domain, $V$ the $k$-span of the $z_{ijs}^{p^s}$, $(j,s)\in
\mathcal W$, and $f_1$ the $p^s$-th power of a nonzero coefficient of $b$.
There is a $k$-algebra map $\psi\colon R_k\to\kbar$, injective on $V$ and with
$\psi(f_1)\ne0$: take a Noether normalization $k[t_1,\dots,t_\delta]\subseteq
R_k$, the norm form $\Phi(c,t)=N(\sum c_\mu v_\mu)\in k[t][c]$ and
$\prod_iN(f_i)$, a point $\xi$ of $\kbar^\delta$ with
$\xi_\ell=\beta^{(\Delta+1)^{\ell-1}}$ for $\beta$ of degree
$>(\Delta+1)^\delta$ over $k$ ($\Delta$ a bound for the partial degrees in $t$ of $\Phi(c,t)$, uniform in $c$, and of the $N(f_i)$), at which no
nonzero polynomial of partial degrees $\le\Delta$ vanishes, and a maximal
ideal of $R_k$ over $(t-\xi)$; Cayley--Hamilton shows that $\psi(x)=0$ forces
$N(x)(\xi)=0$.  Applying $\psi$ coefficientwise (extended to $p$-power roots
and to the $R\langle I\rangle$, which is possible since $\psi(D_I)=D_I\ne0$)
preserves $bM=0$, $M\tilde N=0$, $b\ne0$, and the witnesses of independence.
So we may assume $B=\kbar$, with all coefficients in $L^{1/p^{s}}$ for a
finite extension $L/k$; let $L_0$ be the Galois closure of the separable
closure of $k$ in $L$, $L^{p^{t'}}\subseteq L_0$, $s_1=s+t'$, and replace $b$
by $\tau^{s_1}b$.  Then: \emph{the coefficients of $b$ and of $b\mathbf E$ lie
in $L_0$, those of $X,N,Z$ in $L'=L_0^{1/p^{s_1}}$; and there are a finite set
$S_{\mathrm{bad}}$ of primes, containing the primes ramified in $L_0$, and
$s_0\ge1$ such that for every prime $P\notin S_{\mathrm{bad}}$ of degree $m$
every coefficient of index $r\le em-s_0$ of $b,N,Z,b\mathbf E,X,Y$ is integral
at every place above $P$} (the coefficient of index $r$ of a tame series has
denominators dividing $D_{\lfloor(r+t)/e\rfloor}$, a $P$-unit when
$\lfloor(r+t)/e\rfloor<m$).

\subsection{The polar identity}
Write $B_{ir}=(b_i\mathbf E)_r\in L_0$ and $z_{ijs}$ for the coefficients of
$Z=XN$.

\begin{lemma}\label{lem:S-pp}
Let $P$ be a prime of degree $m$.  (1) $c_m+P^{-1}$ is $P$-integral.
(2) For $0\le j<m$, $c_{m+j}-c_m^{q^j}c_j$ is $P$-integral.
\end{lemma}

\begin{proof}
(1) $[m]=PR_m$ with $P\nmid R_m$; differentiating in $\theta$,
$-1=[m]'=P'R_m+PR_m'$, so $R_m\equiv-1/P'\pmod P$.  With
$\bar\alpha=\theta\bmod P$,
$D_{m-1}^q=\prod_{j<m}[j]^{q^{m-j}}\equiv\prod_{j<m}(\bar\alpha-
\bar\alpha^{q^{m-j}})=P'(\bar\alpha)$.  So $D_m/P=R_mD_{m-1}^q\equiv-1$.
(2) $D_{m+j}=D_m^{q^j}\prod_{i\le j}[m+i]^{q^{j-i}}$ and $[m+i]=[i]+[m]^{q^i}$;
for $1\le i\le j<m$, $[m+i]/[i]=1+\varepsilon_i$ with
$v_P(\varepsilon_i)\ge q^i$, so $D_{m+j}/(D_m^{q^j}D_j)=1+O(P^{q^j})$ and
$c_{m+j}-c_m^{q^j}c_j=c_m^{q^j}c_j\cdot O(P^{q^j})$ is integral.
\end{proof}

\begin{lemma}\label{lem:S-polar}
Let $l\ge0$, let $j$ be a column, and let $P\notin S_{\mathrm{bad}}$ have degree
$m$ with $em\ge l+2s_0$.  Then
$F_{l,j}=\sum_{r=0}^l\sum_ic_m^{p^r}B_{ir}z_{ij,l-r}^{p^rQ_m}$ is integral at
every place above $P$.
\end{lemma}

\begin{proof}
Let $T_0=\lfloor(em+l)/2\rfloor+1$, so $2T_0>em+l$, $T_0-1\le em-s_0$ and
$T_0>l$, and let $\bar b,\bar N$ be the truncations of $b,N$ to exponents
$<T_0$.  Since
$bM=0$ and $MN=0$, $\bar bM\bar N=(\bar b-b)M(\bar N-N)$, whose exponents are
at least $2T_0$; so its coefficient of index $em+l$ vanishes.  In
$\bar bY\bar N$ all coefficients that occur are integral.  In
$\bar b\mathbf E(X\bar N)$ the coefficient of index $em+l$ is
$\sum b_{i,r}c_{i'}^{p^r}W_{ij,s}^{p^{r+ei'}}$ over $r+ei'+s=em+l$, $r<T_0$, with
$W=X\bar N$ integral.  The terms with $i'<m$ are integral.  For $i'=m+j'$,
$r+s=l-ej'<T_0$, so $b_{i,r}$ and $W_{ij,s}=z_{ijs}$ are true coefficients, and
$j'<m$; by Lemma~\ref{lem:S-pp}(2),
$c_{m+j'}^{p^r}=c_m^{p^{r+ej'}}c_{j'}^{p^r}+(\text{integral})$, and
$p^{r+e(m+j')}=p^{r+ej'}Q_m$.  Collecting by $r'=r+ej'$ and using
$B_{ir'}=\sum_{r+ej'=r'}b_{i,r}c_{j'}^{p^r}$, the non-integral candidates add
up to $F_{l,j}$.
\end{proof}

\subsection{Local expansion at a place with Frobenius \texorpdfstring{$\sigma$}{sigma}}
Let $G=\mathrm{Gal}(L_0/k)$, $O$ the integral closure of $A$ in $L_0$, and
$\zeta_{ijs}=z_{ijs}^{p^{s_1}}\in L_0$.  For $P\notin S_{\mathrm{bad}}$ and
$\mathfrak P\mid P$, the completion of $L_0$ at $\mathfrak P$ is
$\kappa(\mathfrak P)((z))$ with $z=\theta-\hat\alpha$, $\hat\alpha$ the lift of
$\theta\bmod\mathfrak P$ to the coefficient field \cite[II~\S4, Theorem~2]{Ser79};
$P$ is unramified, so $z$ is a uniformizer.  Write $\iota$ for this embedding
and $\mathrm{coeff}_c$ for the coefficient of $z^c$.  If $\sigma\in G$ is a
Frobenius at $\mathfrak P$ ($\sigma x\equiv x^{Q_m}\bmod\mathfrak P$ on $O$), then
$\mathrm{coeff}_0\iota(\sigma\zeta)=(\mathrm{coeff}_0\iota\zeta)^{Q_m}$ for
$\mathfrak P$-integral $\zeta$.  Since $L_0/k$ is separable, $1,\theta,\dots,
\theta^{p^r-1}$ is a basis of $L_0$ over $L_0^{p^r}$; write
$B_{ir}=\sum_{a<p^r}d_{ira}^{p^r}\theta^a$ and
$\Delta^{[c]}B_{ir}=\sum_{a\ge c}\binom ac\theta^{a-c}d_{ira}^{p^r}$.  Then for
$c<p^r$, $\mathrm{coeff}_c\iota(B_{ir})=\mathrm{coeff}_0\iota(\Delta^{[c]}B_{ir})$,
because $\iota(d^{p^r})$ has no terms $z^{c}$ with $0<c<p^r$ and
$\iota(\theta^a)=(\hat\alpha+z)^a$.

For $\sigma\in G$, $l$, $j$ and $1\le b_0$ put
\[
  \widetilde G_{\sigma,l,j,b_0}(T)=\sum_{r\le l,\ p^r\ge b_0}\
  \sum_i\bigl(\Delta^{[p^r-b_0]}B_{ir}\bigr)^{p^{s_1}}\sigma(\zeta_{ij,l-r})^{p^r}
  \,T^{p^{r+s_1}}\in L_0[T].
\]
Enlarge $S_{\mathrm{bad}}$ to $S'_{\mathrm{bad}}$ by the finitely many primes at
which some $d_{ira}$ ($r\le l$) or $\zeta_{ijs}$ ($s\le l$) is not integral.

\begin{lemma}\label{lem:S-pole}
If $P\notin S'_{\mathrm{bad}}$ has degree $m$ with $em\ge l+2s_0$ and $em\ge
s_1$, and $\sigma$ is a Frobenius at $\mathfrak P\mid P$, then
$v_{\mathfrak P}\bigl(\widetilde G_{\sigma,l,j,b_0}(-1/P'(\theta))\bigr)\ge1$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:S-polar}, $\iota(F_{l,j})$ has no negative powers of $z$.
By Lemma~\ref{lem:S-pp}(1) and $\iota(P)=z(P'(\hat\alpha)+O(z))$,
$\iota(c_m)^{p^r}=(-1/P'(\hat\alpha))^{p^r}z^{-p^r}+O(1)$, and
$\iota(z_{ijs}^{p^rQ_m})=\bar\zeta^{p^{r+em-s_1}}+O(z^{p^{r+em-s_1}})$ with
$\bar\zeta=\mathrm{coeff}_0\iota\zeta_{ijs}$.  The coefficient of $z^{-b_0}$ in
$\iota(F_{l,j})$ is therefore
\[
  \sum_{r,\,p^r\ge b_0}(-1/P'(\hat\alpha))^{p^r}\sum_i\mathrm{coeff}_{p^r-b_0}
  \iota(B_{ir})\,\bar\zeta_{ij,l-r}^{p^{r+em-s_1}}=0.
\]  Raise it to the
$p^{s_1}$-th power and use the two formulas above and
$\bar\zeta^{p^{r+em}}=\mathrm{coeff}_0\iota(\sigma\zeta)^{p^r}$: it becomes
$\mathrm{coeff}_0\iota\bigl(\widetilde G(-1/P'(\theta))\bigr)=0$.
\end{proof}

\begin{lemma}\label{lem:S-cheb}
Every $\widetilde G_{\sigma,l,j,b_0}$ is zero.
\end{lemma}

\begin{proof}
If $\widetilde G\ne0$, its norm $\prod_{\gamma\in G}\gamma\widetilde G\in k[T]$ is
nonzero; clearing denominators and reversing gives $0\ne H\in A[S]$ and a
finite set $S_G$ of primes such that, for $P\notin S_G$,
$v_{\mathfrak P}(\widetilde G(-1/P'(\theta)))\ge1$ implies $P\mid
H(\theta,P'(\theta))$.  The number of primes $P$ of degree $m$ with $P\mid
H(\theta,P'(\theta))$ is at most
$(a+b)q^{(m-1)-\lfloor(m-1)/p\rfloor}+bq^{\lfloor(m-1)/p\rfloor+1}=o(q^m/m)$,
where $a,b$ bound the degrees of $H$ in $\theta$ and in $S$: the map
$P\mapsto P'$ on monic polynomials of degree $m$ has fibres of size
$q^{\lfloor(m-1)/p\rfloor+1}$, and for a fixed derivative $H(\theta,P')$ is
either nonzero of degree at most $a+b(m-1)$ or zero for at most $b$ values.
Let $C$ be the conjugacy class of $\sigma$ in $G$. Write
$L_0\cap\Fbar=\mathbb F_{q^{\nu}}$ and let $\sigma$ act there
by $\mathrm{Frob}_q^{a_\sigma}$, where $\mathrm{Frob}_q(x)=x^q$.
For sufficiently large $m\equiv a_\sigma\pmod{\nu}$, the number
of unramified monic primes of degree $m$ with Frobenius class $C$
is
\[
 \frac{\nu|C|}{|G|}\frac{q^m}{m}+O_{L_0}(q^{m/2}/m)
\]
by \cite[arXiv:1810.06201v2, \S1.2, p.~4, (4)--(5)]{BGKS20}, the Chebotarev
density theorem for function fields in a form that allows an arbitrary
field of constants $\mathbb F_{q^\nu}$ and counts on the degrees
$m\equiv a_\sigma\pmod{\nu}$, those with
$\mathrm{Frob}_q^m=\mathrm{Frob}_q^{a_\sigma}$ on $\mathbb F_{q^\nu}$;
see also \cite[Proposition~6.4.8]{FJ05}, cited there for the error term.
Here $L_0/k$
is finite Galois and only finitely many primes ramify. If $\sigma'$
is Frobenius at $\mathfrak P'$ and
$\gamma\sigma'\gamma^{-1}=\sigma$, apply $\gamma$ to the
Frobenius congruence for $\gamma^{-1}x$. This gives
$\sigma x\equiv x^{q^m}\pmod{\gamma\mathfrak P'}$ for $x\in O$,
so $\mathfrak P=\gamma\mathfrak P'$ is a place as required.
Thus at least $\kappa q^m/m$ primes have such a place, with
$\kappa=\nu|C|/(2|G|)$.
For large such $m$, one of
them lies outside $S'_{\mathrm{bad}}\cup S_G$ and does not divide
$H(\theta,P'(\theta))$; Lemma~\ref{lem:S-pole} contradicts this.
\end{proof}

\subsection{Descent}
Fix $j$, $r$, $s$ and $\sigma$.  Lemma~\ref{lem:S-cheb} with $l=r+s$ and
$b_0=1,\dots,p^r$ gives, with $c=p^r-b_0$,
$\sum_{a\ge c}\binom ac\theta^{(a-c)p^{s_1}}W_a=0$ for all $0\le c<p^r$, where
$W_a=\sum_id_{ira}^{p^{r+s_1}}\sigma(\zeta_{ijs})^{p^r}$.  The system is
unitriangular, so every $W_a=0$, that is
$\sum_id_{ira}\,\sigma(z_{ijs})=0$ in $L'$, with $\sigma$ extended to $L'$ by
$p^{s_1}$-th roots.  This holds for every $\sigma\in G$, so under
$L_0\otimes_kL'\cong\prod_{\sigma\in G}L'$, $x\otimes y\mapsto(\sigma(x)y)_\sigma$,
the element $\sum_id_{ira}\otimes z_{ijs}$ vanishes, for every $(j,s)$.  The
$k$-linear map $c\mapsto(\sum_ic_iz_{ijs})_{(j,s)\in\mathcal W}$ is injective,
and so is its tensor product with $L_0$; hence $d_{ira}=0$ for all $i,r,a$.
So $b\mathbf E=0$, and $b=0$ since $\mathbf E$ is a unit.  \qed

\section{Proof of \texorpdfstring{Theorem~\ref{thm:axs}}{Theorem 7}}
\label{app:axs}

Let $d=\trdeg_BK$, $\rho=\rho_L(K)$, and suppose $n>d-\rho$; we derive a
contradiction.  Put $K_l=K\cap L^{p^l}$ and
$B_j=\bigcap_{l\ge j}K^{p^j}K_l$ (composita in $L$), and for $j<0$ let
$K^{p^j}$ be the set of $x\in L^{\mathrm{perf}}$ with $x^{p^{-j}}\in K$.

\subsection{The stationary filtration}
(a) We have $\bigcap_{j\ge0}L^{p^j}=B$.
The ring $R$ is a complete noetherian local domain, hence Nagata.
As $L=\Frac R$ is a reduced localization of $R$, its subring
$\tilde R$ of elements integral over $R$ is finite over $R$
\cite[Tags~032W and~03GH]{Stacks}. A finite algebra over a complete
noetherian local ring is a product of complete noetherian local
rings \cite[Tag~0325]{Stacks}. Here there is just one factor since
$\tilde R$ is a domain. Its maximal ideal $\mathfrak m$ lies over
$\mathfrak m_R$, and its residue field is finite over $B$, hence
equals $B$ via the coefficient field since $B$ is algebraically closed.

Take $0\ne x\in\bigcap_{j\ge0}L^{p^j}$ and write
$x=y_j^{p^j}$ with $y_j\in L$. At every height-one prime of
$\tilde R$ the normalized order of $x$ is divisible by every
$p^j$, hence zero. Thus each $y_j$ also has order zero there.
The noetherian normal domain $\tilde R$ is the intersection in
$L$ of its height-one localizations, which are discrete valuation
rings \cite[Tags~031T and~00PD]{Stacks}. Applying this to the
elements and their inverses gives $x,y_j\in\tilde R^\times$.
Write $\bar x,\beta_j\in B$ for the residues of $x,y_j$,
viewed as constants. Then $\beta_j^{p^j}=\bar x$ and
\[
 x-\bar x=(y_j-\beta_j)^{p^j}\in\mathfrak m^{p^j}
 \qquad(j\ge0).
\]
By Krull's intersection theorem \cite[Tag~00IP]{Stacks},
$x=\bar x\in B$. Zero is immediate and the reverse inclusion
follows from perfection of $B$.

(b) The
chain $(K^{p^j}K_l)_l$ is eventually constant (intermediate fields of the
finite extension $K/K^{p^j}$); $K^{p^j}\subseteq B_j\subseteq K_j$;
$B_j=B_{j+1}K^{p^j}$; $B_{j-1}^p\subseteq B_j\subseteq B_{j-1}$; $B\subseteq
B_j$ and $\bigcap_jB_j=B$ by (a).  (c) So
$B_{j+1}^p\subseteq B_j^p\subseteq B_{j+1}$, and
$a_j=\log_p[B_{j+1}:B_j^p]\in[0,d]$ (as $[B_{j+1}:B_{j+1}^p]=p^d$) is
nondecreasing (from $B_{j+1}=B_{j+2}K^{p^{j+1}}$ and
$[EG:FG]\le[E:F]$), hence equal to some $a$ for $j\ge J$.  Also
$\log_p[B_j:K^{p^j}]=\sum_{i<j}a_i$, and since $B_j\subseteq L^{p^j}$,
$[L^{p^j}K:L^{p^j}]\le[K:B_j]=p^{dj-\sum_{i<j}a_i}$; so
\begin{equation}\label{eq:X-a}
  a\le d-\rho<n .
\end{equation}
(d) For $j>J$, $[B_jB_J^p:B_J^p]=[B_{J+1}:B_J^p]=p^a=[B_j:B_{j-1}^p]$ (by
$B_{j+i}B_j^p=B_{j+1}$), so $B_j$ and $B_J^p$ are linearly disjoint over
$B_{j-1}^p$, and $B_j\cap B_J^p=B_{j-1}^p$.

\subsection{Admissible rows and differentials}
Write $y_i=\sum_lc_lx_i^{q^l}$, $c_l=D_l^{-1}$, and
$\varphi_{i,j}=y_i-\sum_{el<j}c_lx_i^{q^l}$.  Then
$\varphi_{i,j}=(\sum_{el\ge j}c_l^{p^{-j}}x_i^{p^{el-j}})^{p^j}\in R^{p^j}$, and
$\varphi_{i,j}-\varphi_{i,l'}\in K^{p^j}$ for $l'\ge j$; hence
$\varphi_{i,j}\in B_j$.  For $U\in\mathcal R^{1\times n}$ put
$[U]_j=\sum_i\sum_{r\le j}u_{ir}\varphi_{i,j-r}^{p^r}\in B_j$; then
$[U]_{j+1}-[U]_j\in K^{p^j}$ and $[\tau^cU]_j=[U]_{j-c}^{p^c}$.  For
$G\in\cD^{1\times n}$ let $[G]_j=([\tau^bG]_{j+b})^{1/p^b}$ for any $b$ with
$\tau^bG\in\mathcal R^{1\times n}$; call $G$ \emph{admissible} if
$[G]_j\in B_j$ for $j\ge J$; then $[G]_{j+1}-[G]_j\in K^{p^j}$ for all $j$.
For admissible $G$ and $j>J$, $d[G]_j\in\Omega_{B_J/B}$ is independent of $j$
(the differences lie in $K^{p^{J+1}}\subseteq B_J^p$); call it $\partial G$.
By the differential criterion for $p$-bases \cite[(38.B), Theorem~86(i)--(ii)]{Mat80}, \cite[Tag~07P2]{Stacks}
and (d): for $j>J$ let $t_1,\dots,t_a$ be a $p$-basis of $B_j$ over $B_{j-1}^p$; by
(d) it stays $p$-independent over $B_J^p$, so $dt_1,\dots,dt_a$ are
$B_J$-independent and span the $B_J$-span of $d(B_jB_J^p)=d(B_{J+1})$,
which contains every $\partial G$; and for $x\in B_j$,
$dx=\sum_\mu(\partial x/\partial t_\mu)\,dt_\mu$ with coefficients in $B_j$.  Hence
\emph{the $\partial G$ span a $B_J$-space of dimension at most $a$};
\emph{if $\partial G^{(1)},\dots,\partial G^{(c')}$ are independent and
$\partial G^{(0)}=\sum\lambda_\nu\partial G^{(\nu)}$, then $\lambda_\nu\in B$}
(the $\lambda_\nu$ solve a linear system over $B_j$ for every $j>J$, and
$\bigcap B_j=B$); and \emph{if $\partial G=0$ then $\tau^{-1}G$ is admissible}
($d[G]_j=0$ gives $[G]_j\in B_J^p\cap B_j=B_{j-1}^p$).  The standard rows
$e_i$ are admissible.

\subsection{A formal relation}
Choose admissible $G_1,\dots,G_{c'}$ with $\partial G_\nu$ a maximal
independent family; $c'\le a<n$, so some $e_{i_0}$ is not in the left $\cD$-span of the
$G_\nu$.  Put $v_0=e_{i_0}$ and, recursively, $c_{m\nu}\in B$ with
$\partial v_m=\sum_\nu c_{m\nu}\partial G_\nu$ and
$v_{m+1}=\tau^{-1}(v_m-\sum_\nu c_{m\nu}G_\nu)$, admissible.  With $h$ such that
$\tau^hG_\nu\in\mathcal R^{1\times n}$ and $\gamma_\nu=\sum_m\tau^mc_{m\nu}$, put
$U=\tau^h(e_{i_0}-\sum_\nu\gamma_\nu G_\nu)\in\mathcal R^{1\times n}$, nonzero.
For each $j$, with $N_j=j+1$, $U=\tau^{h+N_j}v_{N_j}+(\text{an element of }\tau^{N_j}
\mathcal R^{1\times n})$, so $[U]_j=([v_{N_j}]_{i_*})^{p^{h+N_j}}$ with
$i_*=j-h-N_j<0$; and $[v_{N_j}]_{i_*}=[v_{N_j}]_J-\sum_{i=i_*}^{J-1}([v_{N_j}]_{i+1}-[v_{N_j}]_i)
\in K^{p^{i_*}}$.  Hence $[U]_j\in K^{p^j}$ for all $j$.

Let $S=B[x,y]\subseteq R$, $\mathfrak m_0=\mathfrak m_R\cap S$, $\hat S$ the
completion of $S_{\mathfrak m_0}$, and
$F=\sum_i\sum_ru_{ir}(Y_i-\sum_lc_lX_i^{q^l})^{p^r}\in B[[X,Y]]$.  Then
$F-[U]^{\mathrm{poly}}_j\in(X,Y)^{p^j}$, and $[U]_j=g^{p^j}$ with $g\in K$
integral over $S$, so $g$ lies in the integral closure $\tilde S$ of $S$ in $K$, which is
finite over $S$ (it lies in the algebraic closure of $\operatorname{Frac}S$
in the finitely generated field $K$, a finite extension), and $g$ lies in
every maximal ideal $\mathfrak n$ of $\tilde S$ above $\mathfrak m_0$; so the image of $F$ in
each completion at $\mathfrak n$ lies in $\bigcap_j\mathfrak n^{p^j}=0$, and,
completion being exact on finite modules, $F\mapsto0$ in $\hat S$.

\subsection{The additive subgroup}
Let $\Lambda'\subseteq\Ga^{2n}$ be the Zariski closure of the image of
$\mathrm{Spec}\,S$ under $(x,y)$, an irreducible variety through $0$, and $W$
the closed connected subgroup it generates; $W$ is the closure of the image
of $\Lambda'^{2N}$ under $\mu_N(u,u')=\sum u_\iota-\sum u'_\iota$ for some $N$
\cite[I.2.2]{Bor91}.
Here zero belongs to $\Lambda'$, so shorter lists can be padded
with zeros. Give the closed subgroup $W$ its reduced structure.
It is smooth since $B$ is perfect and translations carry the
nonempty smooth locus to all closed points. Put $h=\dim W$.
Over the algebraically closed field $B$, the closed connected
subgroup $W\subseteq\Ga^{2n}$ is isomorphic to $\Ga^h$ as an
algebraic group by \cite[arXiv:1812.08692v2, Lemma~2.2, p.~6]{BCD22},
taking $G=\Ga$ and $e=1$ in that lemma; see also
\cite[Lemma~B.1.10]{CGP10}, to which its proof refers in this case.
The composite $\Ga^h\simeq W\hookrightarrow\Ga^{2n}$ is a closed
immersion given by a $2n$ by $h$ matrix over $B\{\tau\}$.
Indeed each coordinate is the sum of its restrictions to the
individual factors, which are finite additive $p$-polynomials
\cite[arXiv:1003.5683v1, Theorem~1 and (3), p.~3]{Kuh06}.

Since $B$ is perfect, both division algorithms hold in $B\{\tau\}$
by \cite[arXiv:1003.5683v1, Theorem~2, p.~4]{Kuh06}. Move a nonzero
entry to the pivot position. Divide the other entries in its
column with quotients on the left, and those in its row with
quotients on the right. Elementary row and column operations
replace the entries by the remainders. A nonzero remainder gives
a pivot of strictly smaller $\tau$-degree, so eventually the
column and row can be cleared. Repeat on the smaller matrix.
These operations are automorphisms of the target and source vector
groups. The scheme kernel is trivial, hence no source column is
zero and each nonzero diagonal polynomial has ordinary degree one,
since its kernel has length equal to its degree. Rescaling and
permuting gives the inclusion of the last $h$ coordinates.

Thus $W=Q(0\times\Ga^h)$ for an invertible additive matrix $Q$.
Taking $\Phi$ to be the first $2n-h$ rows of $Q^{-1}$ gives
$W=\ker\Phi$ and $\Phi Q=(I_{2n-h}\ \ 0)$. Let
$\binom{X}{Y}$ be the last $h$ columns of $Q$. The point
$(x,y)$ factors through $\Lambda'\subseteq W$ and reduces to
zero. Its last $h$ coordinates under $Q^{-1}$ therefore form
$t_0\in\mathfrak m_R^h$ with $\binom{x}{y}=\binom{X}{Y}t_0$.

\subsection{The relation on the subgroup}
The map $\mu_N\circ(x,y)^{2N}\colon(\mathrm{Spec}\,S)^{2N}\to W$
is dominant by construction and sends $o=(\mathfrak m_0,\ldots,
\mathfrak m_0)$ to zero. Each summand sends the marked point
to zero, so the pullback is defined on completions. Additivity
and the vanishing of $F$ in $\hat S$ give
$\sum_\iota\mathrm{pr}_\iota^*F-\sum_\iota
(\mathrm{pr}'_\iota)^*F=0$ in the completed local ring at $o$.

The product $(\mathrm{Spec}\,S)^{2N}$ is integral since $S$ is
a finitely generated domain over the algebraically closed field
$B$. Dominance and the indicated base points give a local inclusion
$\mathcal O_{W,0}\hookrightarrow\mathcal O_o$ of domains, both
essentially of finite type over $B$. Smoothness at the $B$-point
$0$ makes $\widehat{\mathcal O}_{W,0}$ a power series ring
over $B$, so the source is analytically irreducible.
By Zariski's subspace theorem in the form given in
\cite[MSRI Publications~67, Theorem~2.3, p.~143]{Cut15}
(see also \cite[10.6]{Abh98}, cited there),
the map $\widehat{\mathcal O}_{W,0}\to\widehat{\mathcal O}_o$
is injective. This form allows the fraction fields to differ.
Thus $F$ vanishes in $\widehat{\mathcal O}_{W,0}$.
Pulling back by $t\mapsto(Xt,Yt)$ and using
$[fg](T)=[f]([g](T))$ for $[f](T)=\sum_r f_r T^{p^r}$ gives
$\sum_\ell[(U(Y-\mathbf EX))_\ell](t_\ell)=0$ in $B[[t]]$.
Set all variables but one to zero in turn and compare the
coefficients of $t_\ell^{p^r}$. We get
\[
  U(Y-\mathbf EX)=0,\qquad U\ne0 .
\]

\subsection{The contradiction}
Let $V=\bigcup_N\mathfrak m_{R^{1/p^N}}\subseteq L^{\mathrm{perf}}$, a left
$\cD$-module by $f\cdot v=\sum_rf_rv^{p^r}$ (the series converges in the complete
local ring $R^{1/p^{N+s}}$ when $\mathrm{low}f\ge-s$, and the composition rule
gives associativity).  Then $\mathbf E\cdot x_i=\sum_lc_lx_i^{q^l}=y_i$, so
$t_0\in V^h$ satisfies $(Y-\mathbf EX)t_0=y-\mathbf E\cdot x=0$, and the entries of
$Xt_0=x$ have no nonzero $k$-linear relation.  By
Theorem~\ref{thm:skew}, $Y-\mathbf EX$ has full row rank, against $U\ne0$.
So $n\le d-\rho$, that is $\trdeg_BK\ge n+\rho_L(K)$.  \qed

\section*{Changes from Version~2}

Version~3 writes out several arguments in full and adds exact locators.
Theorems~\ref{thm:axs} and~\ref{thm:skew} are again stated as in
Version~1.1, without the hypotheses that Version~2 added: the
function-field Chebotarev count, the defining equations and matrix normal
form of the additive subgroup, and injectivity on completed local rings.
Their proofs take these inputs from the published sources cited in
Lemma~\ref{lem:S-cheb} and Appendices~L.4 and~L.5, which treat the
generality used, and the abstract and the consequence stated after
Theorem~\ref{thm:axs} no longer carry the hypotheses.  No other result of the
paper changes.
The arguments written out are the degree bounds for the Hasse derivatives
and the unit-ideal certificate in Appendix~\ref{app:contact}, which now
applies Theorem~\ref{thm:kollar}; the two statements on the Frobenius rank
after Definition~\ref{def:rhoL}, which give the case $R=B[[s]]$ after
Theorem~\ref{thm:axs}; the inverse relation between $e_{C,v}$ and
$\log_{C,v}$ in Lemma~\ref{lem:vD}; the equality $\mathrm{End}(C)=A$ in
Remark~\ref{rem:carlitz-everyplace}; the equality $\dim T_d=d$ after
Theorem~\ref{thm:affinoid}; the nonvanishing of a block coefficient in
Appendix~\ref{app:twoended}; and the degree of the Chow forms in Step~6 of
the proof of Proposition~\ref{prop:A-isolated}.  Locators are added for the
Gauss norm, for Papanikolas's theory after Proposition~\ref{prop:kummer},
for Scanlon's theorem in Sections~\ref{subsec:partIII-intro}
and~\ref{subsec:bm}, and for the inputs of Chang and Mishiba in
Appendix~\ref{app:ccm}, and a Stacks Project tag in Appendix~L.1 is
replaced by a more direct one.  Theorem~\ref{thm:affinoid}(a), a standard fact
recalled from the literature, now states $d=\dim A$ for every nonzero $A$;
Version~2 stated it for domains.  Remark~\ref{rem:main-scope}(1) no longer
asserts that $p_0$ differs in general from the nullity of the matrix of
first derivatives of the observation equations.

\section*{Changes from Version~1.1}

Theorems~\ref{thm:axs} and~\ref{thm:skew} are stated as in Version~1.1.
Their proofs now cite the function-field Chebotarev density theorem in the
form of \cite[\S1.2, (4)--(5)]{BGKS20}, the structure of closed connected
subgroups of $\Ga^{2n}$ \cite[Lemma~2.2]{BCD22}, the form of additive polynomials and the division algorithms in
$B\{\tau\}$ \cite[Theorems~1 and~2]{Kuh06}, and Zariski's subspace theorem
in the form of \cite[Theorem~2.3]{Cut15}.
The attribution after Theorem~\ref{thm:bm} now records that Brownawell and
Masser formulate their conjecture for prime $q=p$, and the abstract now
names the Brownawell--Masser finiteness conclusion where Version~1.1 named
their conjecture. The statements of
Theorems~\ref{thm:DS}--\ref{thm:contact}, A and~B and of
Corollary~\ref{cor:tower} are unchanged.

In the abstract, the result on comparison periods now carries its
hypotheses on the $t$-motive and on the comparison solution, the incidence
formula for Drinfeld modules at finite places is stated for inputs in the
domain of convergence of the exponential, and a new sentence notes that
several proofs use heights of auxiliary algebraic data.
Appendices~\ref{app:thmA}--\ref{app:axs} are new. They give the proofs of
Theorems~A, \ref{thm:vadic}--\ref{thm:torsion} and~\ref{thm:axs}, of
Proposition~\ref{prop:kummer} and of Theorem~\ref{thm:skew}, for which
Version~1.1 gave the structure of the argument.
Section~\ref{sec:partII} now also gives the proofs of Theorem~B and
Theorem~\ref{thm:packet}, for which Version~1.1 likewise gave the
structure. Lemma~\ref{lem:isog} now
gives isogenies in both directions for $\Fq(t)$-embeddings and, for a
general $\Fq$-embedding, the same conclusion after a Frobenius twist;
Version~1.1 stated the untwisted conclusion for every embedding.
Definition~\ref{def:good} and Remark~\ref{rem:everyplace} are revised, and
Lemma~6.3 of Version~1.1 is removed. New statements in
Sections~\ref{sec:method}, \ref{sec:main} and~\ref{sec:partII} shift some
numbers: Lemma~3.10, Remarks~3.11 and~4.2, Lemma~6.4, Theorems~6.5--6.8
and Remark~6.9 of Version~1.1 are Lemma~\ref{lem:approx},
Remarks~\ref{rem:charp} and~\ref{rem:main-scope}, Lemma~\ref{lem:invsub},
Theorems~\ref{thm:twoplace}, \ref{thm:motivic}, \ref{thm:packet}
and~\ref{thm:drinfeld-incidence} and Remark~\ref{rem:carlitz-everyplace}
here. The discussion of earlier work is extended.

\section*{Declaration of generative AI assistance}

The author used Claude (Anthropic) and ChatGPT/Codex (OpenAI) as research and
software-assistance tools for exploratory mathematics, drafting, manuscript
organization, citation checking and language editing.  The author reviewed
and approved the final manuscript and accepts full responsibility for its
contents.

\end{document}